\documentclass[11pt]{amsart}

\usepackage[margin=1.05in]{geometry}
\usepackage{amsmath,amssymb}
\usepackage{tikz}
\usetikzlibrary{cd}
\usepackage{enumitem}
\usepackage{array}
\usepackage{booktabs}
\usepackage{xcolor}
\usepackage[hidelinks]{hyperref}
\usepackage[capitalise,nameinlink]{cleveref}
\allowdisplaybreaks
\newcommand{\vblue}[1]{\textcolor{blue!80!black}{#1}}
\newcommand{\vgreen}[1]{\textcolor{green!50!black}{#1}}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\numberwithin{equation}{section}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\newtheorem{propdef}[theorem]{Proposition and Definition}
\newtheorem{defprop}[theorem]{Definition and Proposition}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\newtheorem{notation}[theorem]{Notation}
\newtheorem{observation}[theorem]{Observation}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\theoremstyle{plain}
\newtheorem{thmx}{Theorem}

\newtheorem{thmAzig}{Theorem}

\newtheorem{thmAchern}{Theorem}

\newtheorem{thmBzig}{Theorem}

\newtheorem{thmBchern}{Theorem}

\theoremstyle{definition}
\newtheorem*{problemx}{Problem}

\crefname{section}{Section}{Sections}
\crefname{subsection}{Section}{Sections}
\crefname{subsubsection}{Section}{Sections}
\crefname{thmx}{Theorem}{Theorems}
\crefname{thmAzig}{Theorem}{Theorems}
\crefname{thmAchern}{Theorem}{Theorems}
\crefname{thmBzig}{Theorem}{Theorems}
\crefname{thmBchern}{Theorem}{Theorems}
\crefname{propdef}{Proposition}{Propositions}
\crefname{defprop}{Proposition}{Propositions}
\crefname{deflem}{Lemma}{Lemmas}
\crefname{notation}{Notation}{Notations}
\crefname{observation}{Observation}{Observations}
\crefname{figure}{Figure}{Figures}
\crefformat{equation}{#2(#1)#3}
\Crefformat{equation}{#2(#1)#3}
\crefrangeformat{equation}{#3(#1)#4--#5(#2)#6}
\Crefrangeformat{equation}{#3(#1)#4--#5(#2)#6}
\newlist{relations}{enumerate}{1}
\setlist[relations]{label=\textup{(R\arabic*)},ref=R\arabic*,leftmargin=*,align=left}
\crefformat{relationsi}{#2(#1)#3}
\Crefformat{relationsi}{#2(#1)#3}
\crefrangeformat{relationsi}{#3(#1)#4--#5(#2)#6}
\Crefrangeformat{relationsi}{#3(#1)#4--#5(#2)#6}

\newcommand{\CC}{\mathbb C}
\newcommand{\QQ}{\mathbb Q}
\newcommand{\ZZ}{\mathbb Z}

\newcommand{\PP}{\mathbb P}
\providecommand{\RR}{\mathbb R}
\newcommand{\HH}{\mathbb H}
\newcommand{\CM}{\mathcal{CM}}
\newcommand{\cZ}{\mathcal{Z}}
\newcommand{\cF}{\mathcal{F}}%
\newcommand{\cJ}{\mathcal{J}}%
\newcommand{\Bico}{\mathrm{Bico}}
\newcommand{\cU}{\mathcal{U}}%
\newcommand{\Uf}{\mathcal{U}^{\mathrm{form}}}
\newcommand{\del}{\partial}
\newcommand{\dbar}{\bar\partial}
\newcommand{\board}[1]{\{0,\dots,#1\}^2}
\newcommand{\pic}[1]{\vcenter{\hbox{#1}}}
\newcommand{\g}{\mathfrak g}
\newcommand{\os}[2]{\langle #1\rangle_{#2}}%
\newcommand{\gen}[1]{\mathsf{#1}}%
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\rk}{rk}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\Tot}{Tot}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\ad}{ad}
\DeclareMathOperator{\gr}{gr}
\DeclareMathOperator{\ch}{ch}
\DeclareMathOperator{\td}{td}

\tikzset{
  gridline/.style={gray!22, line width=0.25pt},
  boardframe/.style={black, line width=0.5pt},
  zz/.style={black, line width=0.5pt},
  zzf/.style={gray!35, line width=0.35pt},
  alt/.style={blue!70!black, line width=0.5pt},
  faint/.style={gray!35},
  axis/.style={font=\tiny, gray!70},
  lab/.style={font=\scriptsize},
  coef/.style={font=\tiny, inner sep=0.3pt},
  pin/.style={red!25},
  corner/.style={gray!60},
  cellA/.style={blue!18},
  cellB/.style={red!20},
  cellC/.style={green!30!gray!60},
  cellD/.style={orange!35},
  cellE/.style={gray!45},
}
\newcommand{\schemgrid}{%
  \foreach \x in {0,1,2,3,5,6,7,8} \foreach \y in {0,1,2,3,5,6,7,8}
     \draw[gridline] (\x,\y) rectangle (\x+1,\y+1);
}
\newcommand{\schemlabels}{%
  \foreach \x/\l in {0/0,1/1,2/2,3/3,5/{n{-}3},8/n}
     \node[axis] at (\x+0.5,-0.4) {$\l$};
  \foreach \y/\l in {0/0,1/1,2/2,3/3,5/{n{-}3},6/{n{-}2},7/{n{-}1},8/n}
     \node[axis, anchor=east] at (-0.12,\y+0.5) {$\l$};
}
\newcommand{\arIndecIntro}{%
\begin{tikzpicture}[baseline={(current bounding box.center)},>=latex,vs/.style={inner sep=1.5pt},idlab/.style={font=\scriptsize,inner sep=1.5pt}]
  \node[vs] (s00) at (0.00,0.00) {$\CC$};
  \node[vs] (s01) at (0.00,1.00) {$\CC$};
  \node[vs] (s10) at (1.00,0.00) {$\CC$};
  \node[vs] (s11) at (1.00,1.00) {$\CC$};
  \draw[->] (s00) -- node[idlab, below] {$\mathrm{Id}$} (s10);
  \draw[->] (s01) -- node[idlab, above] {$\mathrm{Id}$} (s11);
  \draw[->] (s00) -- node[idlab, left] {$\mathrm{Id}$} (s01);
  \draw[->] (s10) -- node[idlab, right] {$-\mathrm{Id}$} (s11);
  \node[lab] at (0.50,-0.85) {square};
  \node[vs] (z000) at (2.40,0.50) {$\CC$};
  \node[vs] (z100) at (3.80,0.50) {$\CC$};
  \node[vs] (z110) at (4.80,0.50) {$\CC$};
  \draw[->] (z100) -- node[idlab, above] {$\mathrm{Id}$} (z110);
  \node[vs] (z201) at (6.20,1.00) {$\CC$};
  \node[vs] (z210) at (7.20,0.00) {$\CC$};
  \node[vs] (z211) at (7.20,1.00) {$\CC$};
  \draw[->] (z201) -- node[idlab, above] {$\mathrm{Id}$} (z211);
  \draw[->] (z210) -- node[idlab, right] {$\mathrm{Id}$} (z211);
  \node[vs] (z301) at (8.60,1.00) {$\CC$};
  \node[vs] (z310) at (9.60,0.00) {$\CC$};
  \node[vs] (z311) at (9.60,1.00) {$\CC$};
  \node[vs] (z320) at (10.60,0.00) {$\CC$};
  \draw[->] (z301) -- node[idlab, above] {$\mathrm{Id}$} (z311);
  \draw[->] (z310) -- node[idlab, right] {$\mathrm{Id}$} (z311);
  \draw[->] (z310) -- node[idlab, above] {$\mathrm{Id}$} (z320);
  \node at (12.00,0.50) {$\cdots$};
  \node[lab] at (7.20,-0.85) {zigzags};
\end{tikzpicture}}
\newcommand{\arCohGammaZ}{%
\begin{tikzpicture}[scale=0.36,baseline={(current bounding box.center)}]
  \draw[gridline] (0,0) grid (3,3);
  \draw[zz] (0.640,1.500) -- (1.360,1.500);
  \draw[zz] (1.500,0.640) -- (1.500,1.360);
  \fill (0.500,1.500) circle (0.09);
  \fill (1.500,0.500) circle (0.09);
  \fill (1.500,1.500) circle (0.09);
\end{tikzpicture}}
\newcommand{\arCohGammaDol}{%
\begin{tikzpicture}[scale=0.36,baseline={(current bounding box.center)}]
  \fill[cellA] (0,1) rectangle (1,2);
  \draw[gridline] (0,0) grid (3,3);
  \draw[zz] (0.640,1.500) -- (1.360,1.500);
  \draw[zz] (1.500,0.640) -- (1.500,1.360);
  \fill (0.500,1.500) circle (0.09);
  \fill (1.500,0.500) circle (0.09);
  \fill (1.500,1.500) circle (0.09);
\end{tikzpicture}}
\newcommand{\arCohGammaDel}{%
\begin{tikzpicture}[scale=0.36,baseline={(current bounding box.center)}]
  \fill[cellB] (1,0) rectangle (2,1);
  \draw[gridline] (0,0) grid (3,3);
  \draw[zz] (0.640,1.500) -- (1.360,1.500);
  \draw[zz] (1.500,0.640) -- (1.500,1.360);
  \fill (0.500,1.500) circle (0.09);
  \fill (1.500,0.500) circle (0.09);
  \fill (1.500,1.500) circle (0.09);
\end{tikzpicture}}
\newcommand{\arCohGammaBC}{%
\begin{tikzpicture}[scale=0.36,baseline={(current bounding box.center)}]
  \fill[cellC] (1,1) rectangle (2,2);
  \draw[gridline] (0,0) grid (3,3);
  \draw[zz] (0.640,1.500) -- (1.360,1.500);
  \draw[zz] (1.500,0.640) -- (1.500,1.360);
  \fill (0.500,1.500) circle (0.09);
  \fill (1.500,0.500) circle (0.09);
  \fill (1.500,1.500) circle (0.09);
\end{tikzpicture}}
\newcommand{\arCohGammaA}{%
\begin{tikzpicture}[scale=0.36,baseline={(current bounding box.center)}]
  \fill[cellD] (0,1) rectangle (1,2);
  \fill[cellD] (1,0) rectangle (2,1);
  \draw[gridline] (0,0) grid (3,3);
  \draw[zz] (0.640,1.500) -- (1.360,1.500);
  \draw[zz] (1.500,0.640) -- (1.500,1.360);
  \fill (0.500,1.500) circle (0.09);
  \fill (1.500,0.500) circle (0.09);
  \fill (1.500,1.500) circle (0.09);
\end{tikzpicture}}
\newcommand{\arCohGammadR}{%
\begin{tikzpicture}[scale=0.36,baseline={(current bounding box.center)}]
  \fill[cellE] (1,0) rectangle (2,1);
  \draw[gridline] (0,0) grid (5,1);
\end{tikzpicture}}
\newcommand{\arCohElbowZ}{%
\begin{tikzpicture}[scale=0.36,baseline={(current bounding box.center)}]
  \draw[gridline] (0,0) grid (3,3);
  \draw[zz] (1.640,1.500) -- (2.360,1.500);
  \draw[zz] (1.500,1.640) -- (1.500,2.360);
  \fill (1.500,1.500) circle (0.09);
  \fill (1.500,2.500) circle (0.09);
  \fill (2.500,1.500) circle (0.09);
\end{tikzpicture}}
\newcommand{\arCohElbowDol}{%
\begin{tikzpicture}[scale=0.36,baseline={(current bounding box.center)}]
  \fill[cellA] (2,1) rectangle (3,2);
  \draw[gridline] (0,0) grid (3,3);
  \draw[zz] (1.640,1.500) -- (2.360,1.500);
  \draw[zz] (1.500,1.640) -- (1.500,2.360);
  \fill (1.500,1.500) circle (0.09);
  \fill (1.500,2.500) circle (0.09);
  \fill (2.500,1.500) circle (0.09);
\end{tikzpicture}}
\newcommand{\arCohElbowDel}{%
\begin{tikzpicture}[scale=0.36,baseline={(current bounding box.center)}]
  \fill[cellB] (1,2) rectangle (2,3);
  \draw[gridline] (0,0) grid (3,3);
  \draw[zz] (1.640,1.500) -- (2.360,1.500);
  \draw[zz] (1.500,1.640) -- (1.500,2.360);
  \fill (1.500,1.500) circle (0.09);
  \fill (1.500,2.500) circle (0.09);
  \fill (2.500,1.500) circle (0.09);
\end{tikzpicture}}
\newcommand{\arCohElbowBC}{%
\begin{tikzpicture}[scale=0.36,baseline={(current bounding box.center)}]
  \fill[cellC] (1,2) rectangle (2,3);
  \fill[cellC] (2,1) rectangle (3,2);
  \draw[gridline] (0,0) grid (3,3);
  \draw[zz] (1.640,1.500) -- (2.360,1.500);
  \draw[zz] (1.500,1.640) -- (1.500,2.360);
  \fill (1.500,1.500) circle (0.09);
  \fill (1.500,2.500) circle (0.09);
  \fill (2.500,1.500) circle (0.09);
\end{tikzpicture}}
\newcommand{\arCohElbowA}{%
\begin{tikzpicture}[scale=0.36,baseline={(current bounding box.center)}]
  \fill[cellD] (1,1) rectangle (2,2);
  \draw[gridline] (0,0) grid (3,3);
  \draw[zz] (1.640,1.500) -- (2.360,1.500);
  \draw[zz] (1.500,1.640) -- (1.500,2.360);
  \fill (1.500,1.500) circle (0.09);
  \fill (1.500,2.500) circle (0.09);
  \fill (2.500,1.500) circle (0.09);
\end{tikzpicture}}
\newcommand{\arCohElbowdR}{%
\begin{tikzpicture}[scale=0.36,baseline={(current bounding box.center)}]
  \fill[cellE] (3,0) rectangle (4,1);
  \draw[gridline] (0,0) grid (5,1);
\end{tikzpicture}}
\newcommand{\arCohEvenZ}{%
\begin{tikzpicture}[scale=0.36,baseline={(current bounding box.center)}]
  \draw[gridline] (0,0) grid (3,3);
  \draw[zz] (1.640,1.500) -- (2.360,1.500);
  \draw[zz] (1.500,1.640) -- (1.500,2.360);
  \draw[zz] (0.640,2.500) -- (1.360,2.500);
  \fill (0.500,2.500) circle (0.09);
  \fill (1.500,1.500) circle (0.09);
  \fill (1.500,2.500) circle (0.09);
  \fill (2.500,1.500) circle (0.09);
\end{tikzpicture}}
\newcommand{\arCohEvenDol}{%
\begin{tikzpicture}[scale=0.36,baseline={(current bounding box.center)}]
  \fill[cellA] (0,2) rectangle (1,3);
  \fill[cellA] (2,1) rectangle (3,2);
  \draw[gridline] (0,0) grid (3,3);
  \draw[zz] (1.640,1.500) -- (2.360,1.500);
  \draw[zz] (1.500,1.640) -- (1.500,2.360);
  \draw[zz] (0.640,2.500) -- (1.360,2.500);
  \fill (0.500,2.500) circle (0.09);
  \fill (1.500,1.500) circle (0.09);
  \fill (1.500,2.500) circle (0.09);
  \fill (2.500,1.500) circle (0.09);
\end{tikzpicture}}
\newcommand{\arCohEvenDel}{%
\begin{tikzpicture}[scale=0.36,baseline={(current bounding box.center)}]
  \draw[gridline] (0,0) grid (3,3);
  \draw[zz] (1.640,1.500) -- (2.360,1.500);
  \draw[zz] (1.500,1.640) -- (1.500,2.360);
  \draw[zz] (0.640,2.500) -- (1.360,2.500);
  \fill (0.500,2.500) circle (0.09);
  \fill (1.500,1.500) circle (0.09);
  \fill (1.500,2.500) circle (0.09);
  \fill (2.500,1.500) circle (0.09);
\end{tikzpicture}}
\newcommand{\arCohEvenBC}{%
\begin{tikzpicture}[scale=0.36,baseline={(current bounding box.center)}]
  \fill[cellC] (1,2) rectangle (2,3);
  \fill[cellC] (2,1) rectangle (3,2);
  \draw[gridline] (0,0) grid (3,3);
  \draw[zz] (1.640,1.500) -- (2.360,1.500);
  \draw[zz] (1.500,1.640) -- (1.500,2.360);
  \draw[zz] (0.640,2.500) -- (1.360,2.500);
  \fill (0.500,2.500) circle (0.09);
  \fill (1.500,1.500) circle (0.09);
  \fill (1.500,2.500) circle (0.09);
  \fill (2.500,1.500) circle (0.09);
\end{tikzpicture}}
\newcommand{\arCohEvenA}{%
\begin{tikzpicture}[scale=0.36,baseline={(current bounding box.center)}]
  \fill[cellD] (0,2) rectangle (1,3);
  \fill[cellD] (1,1) rectangle (2,2);
  \draw[gridline] (0,0) grid (3,3);
  \draw[zz] (1.640,1.500) -- (2.360,1.500);
  \draw[zz] (1.500,1.640) -- (1.500,2.360);
  \draw[zz] (0.640,2.500) -- (1.360,2.500);
  \fill (0.500,2.500) circle (0.09);
  \fill (1.500,1.500) circle (0.09);
  \fill (1.500,2.500) circle (0.09);
  \fill (2.500,1.500) circle (0.09);
\end{tikzpicture}}
\newcommand{\arCohEvendR}{%
\begin{tikzpicture}[scale=0.36,baseline={(current bounding box.center)}]
  \draw[gridline] (0,0) grid (5,1);
\end{tikzpicture}}
\newcommand{\arExtremalZero}{%
\begin{tikzpicture}[scale=0.4,baseline={(current bounding box.center)}]
  \draw[gridline] (0,0) grid (4,4);
  \draw[zz] (0.640,2.500) -- (1.360,2.500);
  \draw[zz] (1.640,1.500) -- (2.360,1.500);
  \draw[zz] (1.500,1.640) -- (1.500,2.360);
  \draw[zz] (2.500,0.640) -- (2.500,1.360);
  \fill (0.500,2.500) circle (0.09);
  \fill (1.500,1.500) circle (0.09);
  \fill (1.500,2.500) circle (0.09);
  \fill (2.500,0.500) circle (0.09);
  \fill (2.500,1.500) circle (0.09);
  \node[lab] at (2.0,-0.5) {$S^{0,0}_2$};
\end{tikzpicture}}
\newcommand{\arExtremalK}{%
\begin{tikzpicture}[scale=0.4,baseline={(current bounding box.center)}]
  \draw[gridline] (0,0) grid (4,4);
  \draw[zz] (0.640,1.500) -- (1.360,1.500);
  \draw[zz] (0.500,1.640) -- (0.500,2.360);
  \draw[zz] (1.640,0.500) -- (2.360,0.500);
  \draw[zz] (1.500,0.640) -- (1.500,1.360);
  \fill (0.500,1.500) circle (0.09);
  \fill (0.500,2.500) circle (0.09);
  \fill (1.500,0.500) circle (0.09);
  \fill (1.500,1.500) circle (0.09);
  \fill (2.500,0.500) circle (0.09);
  \node[lab] at (2.0,-0.5) {$S^{2,2}_2$};
\end{tikzpicture}}
\newcommand{\arCautL}{%
\begin{tikzpicture}[scale=0.36,baseline={(current bounding box.center)}]
  \draw[gridline] (0,0) grid (2,2);
  \draw[zz] (0.640,1.500) -- (1.360,1.500);
  \draw[zz] (1.500,0.640) -- (1.500,1.360);
  \fill (0.500,1.500) circle (0.09);
  \fill (1.500,0.500) circle (0.09);
  \fill (1.500,1.500) circle (0.09);
\end{tikzpicture}}
\newcommand{\arCautRevL}{%
\begin{tikzpicture}[scale=0.36,baseline={(current bounding box.center)}]
  \draw[gridline] (0,0) grid (2,2);
  \draw[zz] (0.640,0.500) -- (1.360,0.500);
  \draw[zz] (0.500,0.640) -- (0.500,1.360);
  \fill (0.500,0.500) circle (0.09);
  \fill (0.500,1.500) circle (0.09);
  \fill (1.500,0.500) circle (0.09);
\end{tikzpicture}}
\newcommand{\arCautDotA}{%
\begin{tikzpicture}[scale=0.36,baseline={(current bounding box.center)}]
  \draw[gridline] (0,0) grid (2,2);
  \fill (0.500,1.500) circle (0.09);
\end{tikzpicture}}
\newcommand{\arCautDotB}{%
\begin{tikzpicture}[scale=0.36,baseline={(current bounding box.center)}]
  \draw[gridline] (0,0) grid (2,2);
  \fill (1.500,0.500) circle (0.09);
\end{tikzpicture}}
\newcommand{\arProdOddAPic}{%
\pic{\begin{tikzpicture}[scale=0.4,baseline={(current bounding box.center)}]
  \draw[gridline] (0,0) grid (2,2);
  \draw[zz] (0.640,1.500) -- (1.360,1.500);
  \draw[zz] (1.500,0.640) -- (1.500,1.360);
  \fill (0.500,1.500) circle (0.09);
  \fill (1.500,0.500) circle (0.09);
  \fill (1.500,1.500) circle (0.09);
\end{tikzpicture}}
\cdot
\pic{\begin{tikzpicture}[scale=0.4,baseline={(current bounding box.center)}]
  \draw[gridline] (0,0) grid (2,2);
  \draw[zz] (0.640,1.500) -- (1.360,1.500);
  \draw[zz] (1.500,0.640) -- (1.500,1.360);
  \fill (0.500,1.500) circle (0.09);
  \fill (1.500,0.500) circle (0.09);
  \fill (1.500,1.500) circle (0.09);
\end{tikzpicture}}
=
\pic{\begin{tikzpicture}[scale=0.4,baseline={(current bounding box.center)}]
  \draw[gridline] (0,0) grid (3,3);
  \draw[zz] (0.640,2.500) -- (1.360,2.500);
  \draw[zz] (1.640,1.500) -- (2.360,1.500);
  \draw[zz] (1.500,1.640) -- (1.500,2.360);
  \draw[zz] (2.500,0.640) -- (2.500,1.360);
  \fill (0.500,2.500) circle (0.09);
  \fill (1.500,1.500) circle (0.09);
  \fill (1.500,2.500) circle (0.09);
  \fill (2.500,0.500) circle (0.09);
  \fill (2.500,1.500) circle (0.09);
\end{tikzpicture}}}
\newcommand{\arProdOddAEq}{%
S^{0,0}_{1}\cdot S^{0,0}_{1}=S^{0,0}_{2}}
\newcommand{\arProdOddBPic}{%
\pic{\begin{tikzpicture}[scale=0.4,baseline={(current bounding box.center)}]
  \draw[gridline] (0,0) grid (2,2);
  \draw[zz] (0.640,1.500) -- (1.360,1.500);
  \draw[zz] (1.500,0.640) -- (1.500,1.360);
  \fill (0.500,1.500) circle (0.09);
  \fill (1.500,0.500) circle (0.09);
  \fill (1.500,1.500) circle (0.09);
\end{tikzpicture}}
\cdot
\pic{\begin{tikzpicture}[scale=0.4,baseline={(current bounding box.center)}]
  \draw[gridline] (0,0) grid (2,2);
  \draw[zz] (0.640,0.500) -- (1.360,0.500);
  \draw[zz] (0.500,0.640) -- (0.500,1.360);
  \fill (0.500,0.500) circle (0.09);
  \fill (0.500,1.500) circle (0.09);
  \fill (1.500,0.500) circle (0.09);
\end{tikzpicture}}
=
\pic{\begin{tikzpicture}[scale=0.4,baseline={(current bounding box.center)}]
  \draw[gridline] (0,0) grid (3,3);
  \fill (1.500,1.500) circle (0.09);
\end{tikzpicture}}}
\newcommand{\arProdOddBEq}{%
S^{0,0}_{1}\cdot S^{1,1}_{1}=S^{1,1}_{2}}
\newcommand{\arProdMixedAPic}{%
\pic{\begin{tikzpicture}[scale=0.4,baseline={(current bounding box.center)}]
  \draw[gridline] (0,0) grid (2,2);
  \draw[zz] (0.640,1.500) -- (1.360,1.500);
  \draw[zz] (1.500,0.640) -- (1.500,1.360);
  \fill (0.500,1.500) circle (0.09);
  \fill (1.500,0.500) circle (0.09);
  \fill (1.500,1.500) circle (0.09);
\end{tikzpicture}}
\cdot
\pic{\begin{tikzpicture}[scale=0.4,baseline={(current bounding box.center)}]
  \draw[gridline] (0,0) grid (3,3);
  \draw[zz] (0.640,1.500) -- (1.360,1.500);
  \draw[zz] (1.640,0.500) -- (2.360,0.500);
  \draw[zz] (1.500,0.640) -- (1.500,1.360);
  \fill (0.500,1.500) circle (0.09);
  \fill (1.500,0.500) circle (0.09);
  \fill (1.500,1.500) circle (0.09);
  \fill (2.500,0.500) circle (0.09);
\end{tikzpicture}}
=
\pic{\begin{tikzpicture}[scale=0.4,baseline={(current bounding box.center)}]
  \draw[gridline] (0,0) grid (4,4);
  \draw[zz] (1.640,1.500) -- (2.360,1.500);
  \draw[zz] (1.500,1.640) -- (1.500,2.360);
  \draw[zz] (0.640,2.500) -- (1.360,2.500);
  \fill (0.500,2.500) circle (0.09);
  \fill (1.500,1.500) circle (0.09);
  \fill (1.500,2.500) circle (0.09);
  \fill (2.500,1.500) circle (0.09);
\end{tikzpicture}}}
\newcommand{\arProdMixedAEq}{%
S^{0,0}_{1}\cdot S^{0,1}_{1,2}=S^{0,2}_{1,2}}
\newcommand{\arProdMixedBPic}{%
\pic{\begin{tikzpicture}[scale=0.4,baseline={(current bounding box.center)}]
  \draw[gridline] (0,0) grid (2,2);
  \draw[zz] (0.640,1.500) -- (1.360,1.500);
  \draw[zz] (1.500,0.640) -- (1.500,1.360);
  \fill (0.500,1.500) circle (0.09);
  \fill (1.500,0.500) circle (0.09);
  \fill (1.500,1.500) circle (0.09);
\end{tikzpicture}}
\cdot
\pic{\begin{tikzpicture}[scale=0.4,baseline={(current bounding box.center)}]
  \draw[gridline] (0,0) grid (3,3);
  \draw[zz] (1.500,0.640) -- (1.500,1.360);
  \draw[zz] (0.640,1.500) -- (1.360,1.500);
  \draw[zz] (0.500,1.640) -- (0.500,2.360);
  \fill (0.500,1.500) circle (0.09);
  \fill (0.500,2.500) circle (0.09);
  \fill (1.500,0.500) circle (0.09);
  \fill (1.500,1.500) circle (0.09);
\end{tikzpicture}}
=
\pic{\begin{tikzpicture}[scale=0.4,baseline={(current bounding box.center)}]
  \draw[gridline] (0,0) grid (4,4);
  \draw[zz] (1.640,1.500) -- (2.360,1.500);
  \draw[zz] (1.500,1.640) -- (1.500,2.360);
  \draw[zz] (2.500,0.640) -- (2.500,1.360);
  \fill (1.500,1.500) circle (0.09);
  \fill (1.500,2.500) circle (0.09);
  \fill (2.500,0.500) circle (0.09);
  \fill (2.500,1.500) circle (0.09);
\end{tikzpicture}}}
\newcommand{\arProdMixedBEq}{%
S^{0,0}_{1}\cdot S^{1,0}_{2,2}=S^{2,0}_{2,2}}
\newcommand{\arProdEvenAPic}{%
\pic{\begin{tikzpicture}[scale=0.4,baseline={(current bounding box.center)}]
  \draw[gridline] (0,0) grid (2,2);
  \draw[zz] (0.640,0.500) -- (1.360,0.500);
  \fill (0.500,0.500) circle (0.09);
  \fill (1.500,0.500) circle (0.09);
\end{tikzpicture}}
\cdot
\pic{\begin{tikzpicture}[scale=0.4,baseline={(current bounding box.center)}]
  \draw[gridline] (0,0) grid (3,3);
  \draw[zz] (0.640,1.500) -- (1.360,1.500);
  \draw[zz] (1.640,0.500) -- (2.360,0.500);
  \draw[zz] (1.500,0.640) -- (1.500,1.360);
  \fill (0.500,1.500) circle (0.09);
  \fill (1.500,0.500) circle (0.09);
  \fill (1.500,1.500) circle (0.09);
  \fill (2.500,0.500) circle (0.09);
\end{tikzpicture}}
=
\pic{\begin{tikzpicture}[scale=0.4,baseline={(current bounding box.center)}]
  \draw[gridline] (0,0) grid (4,4);
  \draw[zz] (0.640,1.500) -- (1.360,1.500);
  \fill (0.500,1.500) circle (0.09);
  \fill (1.500,1.500) circle (0.09);
\end{tikzpicture}}
+
\pic{\begin{tikzpicture}[scale=0.4,baseline={(current bounding box.center)}]
  \draw[gridline] (0,0) grid (4,4);
  \draw[zz] (2.640,0.500) -- (3.360,0.500);
  \fill (2.500,0.500) circle (0.09);
  \fill (3.500,0.500) circle (0.09);
\end{tikzpicture}}}
\newcommand{\arProdEvenAEq}{%
S^{0,0}_{1,1}\cdot S^{0,1}_{1,2}=S^{0,1}_{1,1}+S^{2,0}_{1,1}}
\newcommand{\arProdEvenBPic}{%
\pic{\begin{tikzpicture}[scale=0.4,baseline={(current bounding box.center)}]
  \draw[gridline] (0,0) grid (2,2);
  \draw[zz] (0.640,0.500) -- (1.360,0.500);
  \fill (0.500,0.500) circle (0.09);
  \fill (1.500,0.500) circle (0.09);
\end{tikzpicture}}
\cdot
\pic{\begin{tikzpicture}[scale=0.4,baseline={(current bounding box.center)}]
  \draw[gridline] (0,0) grid (2,2);
  \draw[zz] (0.500,0.640) -- (0.500,1.360);
  \fill (0.500,0.500) circle (0.09);
  \fill (0.500,1.500) circle (0.09);
\end{tikzpicture}}
=
0}
\newcommand{\arProdEvenBEq}{%
S^{0,0}_{1,1}\cdot S^{0,0}_{2,1}=0}

\newcommand{\arPone}{%
\begin{tikzpicture}[scale=0.4,baseline={(current bounding box.center)}]
  \draw[gridline] (0,0) grid (2,2);
  \fill (0.500,0.500) circle (0.09);
  \fill (1.500,1.500) circle (0.09);
\end{tikzpicture}}

\newcommand{\arHopf}{%
\begin{tikzpicture}[scale=0.4,baseline={(current bounding box.center)}]
  \draw[gridline] (0,0) grid (3,3);
  \fill (0.500,0.500) circle (0.09);
  \fill (2.500,2.500) circle (0.09);
  \draw[zz] (0.419,1.279) -- (1.139,1.279);
  \draw[zz] (1.279,0.419) -- (1.279,1.139);
  \fill (0.279,1.279) circle (0.09);
  \fill (1.279,0.279) circle (0.09);
  \fill (1.279,1.279) circle (0.09);
  \draw[zz] (1.861,1.721) -- (2.581,1.721);
  \draw[zz] (1.721,1.861) -- (1.721,2.581);
  \fill (1.721,1.721) circle (0.09);
  \fill (1.721,2.721) circle (0.09);
  \fill (2.721,1.721) circle (0.09);
\end{tikzpicture}}
\newcommand{\arPoneA}{%
\begin{tikzpicture}[scale=0.4,baseline={(current bounding box.center)}]
  \draw[gridline] (0,0) grid (2,2);
  \fill (0.500,0.500) circle (0.09);
\end{tikzpicture}}
\newcommand{\arPoneB}{%
\begin{tikzpicture}[scale=0.4,baseline={(current bounding box.center)}]
  \draw[gridline] (0,0) grid (2,2);
  \fill (1.500,1.500) circle (0.09);
\end{tikzpicture}}
\newcommand{\arHopfA}{%
\begin{tikzpicture}[scale=0.4,baseline={(current bounding box.center)}]
  \draw[gridline] (0,0) grid (3,3);
  \fill (0.500,0.500) circle (0.09);
\end{tikzpicture}}
\newcommand{\arHopfB}{%
\begin{tikzpicture}[scale=0.4,baseline={(current bounding box.center)}]
  \draw[gridline] (0,0) grid (3,3);
  \draw[zz] (0.640,1.500) -- (1.360,1.500);
  \draw[zz] (1.500,0.640) -- (1.500,1.360);
  \fill (0.500,1.500) circle (0.09);
  \fill (1.500,0.500) circle (0.09);
  \fill (1.500,1.500) circle (0.09);
\end{tikzpicture}}
\newcommand{\arHopfC}{%
\begin{tikzpicture}[scale=0.4,baseline={(current bounding box.center)}]
  \draw[gridline] (0,0) grid (3,3);
  \draw[zz] (1.640,1.500) -- (2.360,1.500);
  \draw[zz] (1.500,1.640) -- (1.500,2.360);
  \fill (1.500,1.500) circle (0.09);
  \fill (1.500,2.500) circle (0.09);
  \fill (2.500,1.500) circle (0.09);
\end{tikzpicture}}
\newcommand{\arHopfD}{%
\begin{tikzpicture}[scale=0.4,baseline={(current bounding box.center)}]
  \draw[gridline] (0,0) grid (3,3);
  \fill (2.500,2.500) circle (0.09);
\end{tikzpicture}}
\newcommand{\arRone}{%
\begin{tikzpicture}[scale=0.4,baseline={(current bounding box.center)}]
  \draw[gridline] (0,0) grid (4,4);
  \draw[zz] (1.861,0.279) -- (2.581,0.279);
  \draw[zz] (1.721,0.419) -- (1.721,1.139);
  \fill (1.721,0.279) circle (0.09);
  \fill (1.721,1.279) circle (0.09);
  \fill (2.721,0.279) circle (0.09);
  \draw[alt] (0.419,1.721) -- (1.139,1.721);
  \draw[alt] (0.279,1.861) -- (0.279,2.581);
  \fill[alt] (0.279,1.721) circle (0.09);
  \fill[alt] (0.279,2.721) circle (0.09);
  \fill[alt] (1.279,1.721) circle (0.09);
\end{tikzpicture}}
\newcommand{\arRtwo}{%
\begin{tikzpicture}[scale=0.4,baseline={(current bounding box.center)}]
  \draw[gridline] (0,0) grid (4,4);
  \draw[zz] (1.640,0.500) -- (2.360,0.500);
  \draw[zz] (1.500,0.640) -- (1.500,1.360);
  \fill (1.500,0.500) circle (0.09);
  \fill (1.500,1.500) circle (0.09);
  \fill (2.500,0.500) circle (0.09);
  \draw[alt] (1.640,3.500) -- (2.360,3.500);
  \draw[alt] (2.500,2.640) -- (2.500,3.360);
  \fill[alt] (1.500,3.500) circle (0.09);
  \fill[alt] (2.500,2.500) circle (0.09);
  \fill[alt] (2.500,3.500) circle (0.09);
\end{tikzpicture}}
\newcommand{\arRthree}{%
\begin{tikzpicture}[scale=0.4,baseline={(current bounding box.center)}]
  \fill[corner] (0,0) rectangle (1,1);
  \fill[corner] (3,0) rectangle (4,1);
  \fill[corner] (0,3) rectangle (1,4);
  \fill[corner] (3,3) rectangle (4,4);
  \draw[gridline] (0,0) grid (4,4);
  \draw[zz] (0.640,0.500) -- (1.360,0.500);
  \fill (0.500,0.500) circle (0.09);
  \fill (1.500,0.500) circle (0.09);
\end{tikzpicture}}
\newcommand{\arRfour}{%
\begin{tikzpicture}[scale=0.4,baseline={(current bounding box.center)}]
  \draw[gridline] (0,0) grid (3,3);
  \draw[zz] (0.640,1.500) -- (1.360,1.500);
  \fill (0.500,1.500) circle (0.09);
  \fill (1.500,1.500) circle (0.09);
\end{tikzpicture}}

\newcommand{\arTwThreeClass}{%
\pic{\begin{tikzpicture}[scale=0.36,baseline={(current bounding box.center)}]
  \draw[gridline] (0,0) grid (4,4);
  \fill (0.500,0.500) circle (0.09);
  \fill (1.500,1.500) circle (0.09);
\end{tikzpicture}}
+
4\,\pic{\begin{tikzpicture}[scale=0.36,baseline={(current bounding box.center)}]
  \draw[gridline] (0,0) grid (4,4);
  \draw[zz] (0.419,1.279) -- (1.139,1.279);
  \draw[zz] (1.279,0.419) -- (1.279,1.139);
  \fill (0.279,1.279) circle (0.09);
  \fill (1.279,0.279) circle (0.09);
  \fill (1.279,1.279) circle (0.09);
  \draw[zz] (1.861,1.721) -- (2.581,1.721);
  \draw[zz] (1.721,1.861) -- (1.721,2.581);
  \fill (1.721,1.721) circle (0.09);
  \fill (1.721,2.721) circle (0.09);
  \fill (2.721,1.721) circle (0.09);
\end{tikzpicture}}
+
3\,\pic{\begin{tikzpicture}[scale=0.36,baseline={(current bounding box.center)}]
  \draw[gridline] (0,0) grid (4,4);
  \fill (1.500,1.500) circle (0.09);
  \fill (2.500,2.500) circle (0.09);
\end{tikzpicture}}
+
3\,\pic{\begin{tikzpicture}[scale=0.36,baseline={(current bounding box.center)}]
  \draw[gridline] (0,0) grid (4,4);
  \draw[zz] (0.419,2.279) -- (1.139,2.279);
  \draw[zz] (1.419,1.279) -- (2.139,1.279);
  \draw[zz] (1.279,1.419) -- (1.279,2.139);
  \draw[zz] (2.279,0.419) -- (2.279,1.139);
  \fill (0.279,2.279) circle (0.09);
  \fill (1.279,1.279) circle (0.09);
  \fill (1.279,2.279) circle (0.09);
  \fill (2.279,0.279) circle (0.09);
  \fill (2.279,1.279) circle (0.09);
  \draw[zz] (1.861,2.721) -- (2.581,2.721);
  \draw[zz] (1.721,2.861) -- (1.721,3.581);
  \draw[zz] (2.861,1.721) -- (3.581,1.721);
  \draw[zz] (2.721,1.861) -- (2.721,2.581);
  \fill (1.721,2.721) circle (0.09);
  \fill (1.721,3.721) circle (0.09);
  \fill (2.721,1.721) circle (0.09);
  \fill (2.721,2.721) circle (0.09);
  \fill (3.721,1.721) circle (0.09);
\end{tikzpicture}}
+
4\,\pic{\begin{tikzpicture}[scale=0.36,baseline={(current bounding box.center)}]
  \draw[gridline] (0,0) grid (4,4);
  \draw[zz] (1.419,2.279) -- (2.139,2.279);
  \draw[zz] (2.279,1.419) -- (2.279,2.139);
  \fill (1.279,2.279) circle (0.09);
  \fill (2.279,1.279) circle (0.09);
  \fill (2.279,2.279) circle (0.09);
  \draw[zz] (2.861,2.721) -- (3.581,2.721);
  \draw[zz] (2.721,2.861) -- (2.721,3.581);
  \fill (2.721,2.721) circle (0.09);
  \fill (2.721,3.721) circle (0.09);
  \fill (3.721,2.721) circle (0.09);
\end{tikzpicture}}
+
\pic{\begin{tikzpicture}[scale=0.36,baseline={(current bounding box.center)}]
  \draw[gridline] (0,0) grid (4,4);
  \fill (2.500,2.500) circle (0.09);
  \fill (3.500,3.500) circle (0.09);
\end{tikzpicture}}}
\newcommand{\arTwThreeDol}{%
\begin{tikzpicture}[scale=0.42,baseline={(current bounding box.center)}]
  \draw[gridline] (0,0) grid (4,4);
  \node[lab] at (0.5,0.5) {$1$};
  \node[lab] at (0.5,1.5) {$4$};
  \node[lab] at (0.5,2.5) {$3$};
  \node[lab, faint] at (0.5,3.5) {$0$};
  \node[lab, faint] at (1.5,0.5) {$0$};
  \node[lab] at (1.5,1.5) {$4$};
  \node[lab] at (1.5,2.5) {$4$};
  \node[lab, faint] at (1.5,3.5) {$0$};
  \node[lab, faint] at (2.5,0.5) {$0$};
  \node[lab] at (2.5,1.5) {$4$};
  \node[lab] at (2.5,2.5) {$4$};
  \node[lab, faint] at (2.5,3.5) {$0$};
  \node[lab, faint] at (3.5,0.5) {$0$};
  \node[lab] at (3.5,1.5) {$3$};
  \node[lab] at (3.5,2.5) {$4$};
  \node[lab] at (3.5,3.5) {$1$};
  \node[lab] at (2.0,-0.55) {$h_{\dbar}^{p,q}$};
\end{tikzpicture}}
\newcommand{\arTwThreeBC}{%
\begin{tikzpicture}[scale=0.42,baseline={(current bounding box.center)}]
  \draw[gridline] (0,0) grid (4,4);
  \node[lab] at (0.5,0.5) {$1$};
  \node[lab, faint] at (0.5,1.5) {$0$};
  \node[lab, faint] at (0.5,2.5) {$0$};
  \node[lab, faint] at (0.5,3.5) {$0$};
  \node[lab, faint] at (1.5,0.5) {$0$};
  \node[lab] at (1.5,1.5) {$8$};
  \node[lab] at (1.5,2.5) {$7$};
  \node[lab] at (1.5,3.5) {$3$};
  \node[lab, faint] at (2.5,0.5) {$0$};
  \node[lab] at (2.5,1.5) {$7$};
  \node[lab] at (2.5,2.5) {$11$};
  \node[lab] at (2.5,3.5) {$4$};
  \node[lab, faint] at (3.5,0.5) {$0$};
  \node[lab] at (3.5,1.5) {$3$};
  \node[lab] at (3.5,2.5) {$4$};
  \node[lab] at (3.5,3.5) {$1$};
  \node[lab] at (2.0,-0.55) {$h_{BC}^{p,q}$};
\end{tikzpicture}}
\newcommand{\arTwThreeA}{%
\begin{tikzpicture}[scale=0.42,baseline={(current bounding box.center)}]
  \draw[gridline] (0,0) grid (4,4);
  \node[lab] at (0.5,0.5) {$1$};
  \node[lab] at (0.5,1.5) {$4$};
  \node[lab] at (0.5,2.5) {$3$};
  \node[lab, faint] at (0.5,3.5) {$0$};
  \node[lab] at (1.5,0.5) {$4$};
  \node[lab] at (1.5,1.5) {$11$};
  \node[lab] at (1.5,2.5) {$7$};
  \node[lab, faint] at (1.5,3.5) {$0$};
  \node[lab] at (2.5,0.5) {$3$};
  \node[lab] at (2.5,1.5) {$7$};
  \node[lab] at (2.5,2.5) {$8$};
  \node[lab, faint] at (2.5,3.5) {$0$};
  \node[lab, faint] at (3.5,0.5) {$0$};
  \node[lab, faint] at (3.5,1.5) {$0$};
  \node[lab, faint] at (3.5,2.5) {$0$};
  \node[lab] at (3.5,3.5) {$1$};
  \node[lab] at (2.0,-0.55) {$h_{A}^{p,q}$};
\end{tikzpicture}}
\newcommand{\arTwSummandDol}{%
\begin{tikzpicture}[scale=0.42,baseline={(current bounding box.center)}]
  \fill[cellA] (1,3) rectangle (2,4);
  \fill[cellE] (1,4) rectangle (2,5);
  \fill[cellE] (2,2) rectangle (3,3);
  \fill[cellE] (2,3) rectangle (3,4);
  \fill[cellE] (2,4) rectangle (3,5);
  \fill[cellE] (3,1) rectangle (4,2);
  \fill[cellE] (3,2) rectangle (4,3);
  \fill[cellE] (3,3) rectangle (4,4);
  \fill[cellE] (4,1) rectangle (5,2);
  \fill[cellA] (4,2) rectangle (5,3);
  \draw[gridline] (0,0) grid (6,6);
  \node[axis] at (0.5,-0.35) {0};
  \node[axis] at (-0.35,0.5) {0};
  \node[axis] at (1.5,-0.35) {1};
  \node[axis] at (-0.35,1.5) {1};
  \node[axis] at (2.5,-0.35) {2};
  \node[axis] at (-0.35,2.5) {2};
  \node[axis] at (3.5,-0.35) {3};
  \node[axis] at (-0.35,3.5) {3};
  \node[axis] at (4.5,-0.35) {4};
  \node[axis] at (-0.35,4.5) {4};
  \node[axis] at (5.5,-0.35) {5};
  \node[axis] at (-0.35,5.5) {5};
  \node[lab] at (1.5,3.5) {$3$};
  \node[lab] at (4.5,2.5) {$3$};
\end{tikzpicture}}
\newcommand{\arTwSummandClass}{%
3\cdot\pic{\begin{tikzpicture}[scale=0.42,baseline={(current bounding box.center)}]
  \draw[gridline] (0,0) grid (6,6);
  \node[axis] at (0.5,-0.35) {0};
  \node[axis] at (-0.35,0.5) {0};
  \node[axis] at (1.5,-0.35) {1};
  \node[axis] at (-0.35,1.5) {1};
  \node[axis] at (2.5,-0.35) {2};
  \node[axis] at (-0.35,2.5) {2};
  \node[axis] at (3.5,-0.35) {3};
  \node[axis] at (-0.35,3.5) {3};
  \node[axis] at (4.5,-0.35) {4};
  \node[axis] at (-0.35,4.5) {4};
  \node[axis] at (5.5,-0.35) {5};
  \node[axis] at (-0.35,5.5) {5};
  \draw[zz] (2.419,2.279) -- (3.139,2.279);
  \draw[zz] (2.279,2.419) -- (2.279,3.139);
  \draw[zz] (3.279,1.419) -- (3.279,2.139);
  \draw[zz] (1.419,3.279) -- (2.139,3.279);
  \fill (1.279,3.279) circle (0.09);
  \fill (2.279,2.279) circle (0.09);
  \fill (2.279,3.279) circle (0.09);
  \fill (3.279,1.279) circle (0.09);
  \fill (3.279,2.279) circle (0.09);
  \draw[zz] (2.861,3.721) -- (3.581,3.721);
  \draw[zz] (2.721,3.861) -- (2.721,4.581);
  \draw[zz] (3.861,2.721) -- (4.581,2.721);
  \draw[zz] (3.721,2.861) -- (3.721,3.581);
  \fill (2.721,3.721) circle (0.09);
  \fill (2.721,4.721) circle (0.09);
  \fill (3.721,2.721) circle (0.09);
  \fill (3.721,3.721) circle (0.09);
  \fill (4.721,2.721) circle (0.09);
\end{tikzpicture}}}
\newcommand{\arStabOddZ}{%
\begin{tikzpicture}[scale=0.36,baseline={(current bounding box.center)}]
  \draw[gridline] (0,0) grid (4,4);
  \draw[zz] (1.500,1.640) -- (1.500,2.360);
  \draw[zz] (0.640,2.500) -- (1.360,2.500);
  \fill (0.500,2.500) circle (0.09);
  \fill (1.500,1.500) circle (0.09);
  \fill (1.500,2.500) circle (0.09);
\end{tikzpicture}}
\newcommand{\arStabOddT}{%
\begin{tikzpicture}[scale=0.36,baseline={(current bounding box.center)}]
  \draw[gridline] (0,0) grid (4,4);
  \draw[zz] (1.640,1.500) -- (2.360,1.500);
  \draw[zz] (2.500,0.640) -- (2.500,1.360);
  \fill (1.500,1.500) circle (0.09);
  \fill (2.500,0.500) circle (0.09);
  \fill (2.500,1.500) circle (0.09);
\end{tikzpicture}}
\newcommand{\arStabOddS}{%
\begin{tikzpicture}[scale=0.36,baseline={(current bounding box.center)}]
  \draw[gridline] (0,0) grid (4,4);
  \draw[zz] (2.640,1.500) -- (3.360,1.500);
  \draw[zz] (2.500,1.640) -- (2.500,2.360);
  \fill (2.500,1.500) circle (0.09);
  \fill (2.500,2.500) circle (0.09);
  \fill (3.500,1.500) circle (0.09);
\end{tikzpicture}}
\newcommand{\arStabOddST}{%
\begin{tikzpicture}[scale=0.36,baseline={(current bounding box.center)}]
  \draw[gridline] (0,0) grid (4,4);
  \draw[zz] (1.640,2.500) -- (2.360,2.500);
  \draw[zz] (1.500,2.640) -- (1.500,3.360);
  \fill (1.500,2.500) circle (0.09);
  \fill (1.500,3.500) circle (0.09);
  \fill (2.500,2.500) circle (0.09);
\end{tikzpicture}}
\newcommand{\arStabSymZ}{%
\begin{tikzpicture}[scale=0.36,baseline={(current bounding box.center)}]
  \draw[gridline] (0,0) grid (4,4);
  \draw[zz] (1.640,2.500) -- (2.360,2.500);
  \draw[zz] (2.500,1.640) -- (2.500,2.360);
  \fill (1.500,2.500) circle (0.09);
  \fill (2.500,1.500) circle (0.09);
  \fill (2.500,2.500) circle (0.09);
\end{tikzpicture}}
\newcommand{\arStabSymT}{%
\begin{tikzpicture}[scale=0.36,baseline={(current bounding box.center)}]
  \draw[gridline] (0,0) grid (4,4);
  \draw[zz] (1.640,2.500) -- (2.360,2.500);
  \draw[zz] (2.500,1.640) -- (2.500,2.360);
  \fill (1.500,2.500) circle (0.09);
  \fill (2.500,1.500) circle (0.09);
  \fill (2.500,2.500) circle (0.09);
\end{tikzpicture}}
\newcommand{\arStabSymS}{%
\begin{tikzpicture}[scale=0.36,baseline={(current bounding box.center)}]
  \draw[gridline] (0,0) grid (4,4);
  \draw[zz] (1.640,1.500) -- (2.360,1.500);
  \draw[zz] (1.500,1.640) -- (1.500,2.360);
  \fill (1.500,1.500) circle (0.09);
  \fill (1.500,2.500) circle (0.09);
  \fill (2.500,1.500) circle (0.09);
\end{tikzpicture}}
\newcommand{\arStabSymST}{%
\begin{tikzpicture}[scale=0.36,baseline={(current bounding box.center)}]
  \draw[gridline] (0,0) grid (4,4);
  \draw[zz] (1.640,1.500) -- (2.360,1.500);
  \draw[zz] (1.500,1.640) -- (1.500,2.360);
  \fill (1.500,1.500) circle (0.09);
  \fill (1.500,2.500) circle (0.09);
  \fill (2.500,1.500) circle (0.09);
\end{tikzpicture}}
\newcommand{\arStabEvenZ}{%
\begin{tikzpicture}[scale=0.36,baseline={(current bounding box.center)}]
  \draw[gridline] (0,0) grid (4,4);
  \draw[zz] (1.640,1.500) -- (2.360,1.500);
  \draw[zz] (1.500,1.640) -- (1.500,2.360);
  \draw[zz] (0.640,2.500) -- (1.360,2.500);
  \fill (0.500,2.500) circle (0.09);
  \fill (1.500,1.500) circle (0.09);
  \fill (1.500,2.500) circle (0.09);
  \fill (2.500,1.500) circle (0.09);
\end{tikzpicture}}
\newcommand{\arStabEvenT}{%
\begin{tikzpicture}[scale=0.36,baseline={(current bounding box.center)}]
  \draw[gridline] (0,0) grid (4,4);
  \draw[zz] (1.640,1.500) -- (2.360,1.500);
  \draw[zz] (1.500,1.640) -- (1.500,2.360);
  \draw[zz] (2.500,0.640) -- (2.500,1.360);
  \fill (1.500,1.500) circle (0.09);
  \fill (1.500,2.500) circle (0.09);
  \fill (2.500,0.500) circle (0.09);
  \fill (2.500,1.500) circle (0.09);
\end{tikzpicture}}
\newcommand{\arStabEvenS}{%
\begin{tikzpicture}[scale=0.36,baseline={(current bounding box.center)}]
  \draw[gridline] (0,0) grid (4,4);
  \draw[zz] (1.640,2.500) -- (2.360,2.500);
  \draw[zz] (2.640,1.500) -- (3.360,1.500);
  \draw[zz] (2.500,1.640) -- (2.500,2.360);
  \fill (1.500,2.500) circle (0.09);
  \fill (2.500,1.500) circle (0.09);
  \fill (2.500,2.500) circle (0.09);
  \fill (3.500,1.500) circle (0.09);
\end{tikzpicture}}
\newcommand{\arStabEvenST}{%
\begin{tikzpicture}[scale=0.36,baseline={(current bounding box.center)}]
  \draw[gridline] (0,0) grid (4,4);
  \draw[zz] (1.640,2.500) -- (2.360,2.500);
  \draw[zz] (1.500,2.640) -- (1.500,3.360);
  \draw[zz] (2.500,1.640) -- (2.500,2.360);
  \fill (1.500,2.500) circle (0.09);
  \fill (1.500,3.500) circle (0.09);
  \fill (2.500,1.500) circle (0.09);
  \fill (2.500,2.500) circle (0.09);
\end{tikzpicture}}
\newcommand{\arGenL}{%
\begin{tikzpicture}[scale=0.4,baseline={(current bounding box.center)}]
  \schemgrid
  \schemlabels
  \draw[zzf] (1.721,8.581) -- (1.721,7.861);
  \draw[zzf] (1.861,7.721) -- (2.581,7.721);
  \draw[zzf] (2.721,7.581) -- (2.721,6.861);
  \draw[zzf] (2.861,6.721) -- (3.581,6.721);
  \draw[zzf] (3.721,6.581) -- (3.721,5.861);
  \draw[zzf] (3.861,5.721) -- (4.000,5.721);
  \draw[zzf, dotted] (4.000,5.721) -- (4.721,5.721);
  \draw[zzf, dotted] (4.721,5.721) -- (4.721,4.721);
  \draw[zzf, dotted] (4.721,4.721) -- (5.721,4.721);
  \draw[zzf, dotted] (5.721,4.721) -- (5.721,4.000);
  \draw[zzf] (5.721,4.000) -- (5.721,3.861);
  \draw[zzf] (5.861,3.721) -- (6.581,3.721);
  \draw[zzf] (6.721,3.581) -- (6.721,2.861);
  \draw[zzf] (6.861,2.721) -- (7.581,2.721);
  \draw[zzf] (7.721,2.581) -- (7.721,1.861);
  \draw[zzf] (7.861,1.721) -- (8.581,1.721);
  \fill[faint] (1.721,8.721) circle (0.09);
  \fill[faint] (1.721,7.721) circle (0.09);
  \fill[faint] (2.721,7.721) circle (0.09);
  \fill[faint] (2.721,6.721) circle (0.09);
  \fill[faint] (3.721,6.721) circle (0.09);
  \fill[faint] (3.721,5.721) circle (0.09);
  \fill[faint] (5.721,3.721) circle (0.09);
  \fill[faint] (6.721,3.721) circle (0.09);
  \fill[faint] (6.721,2.721) circle (0.09);
  \fill[faint] (7.721,2.721) circle (0.09);
  \fill[faint] (7.721,1.721) circle (0.09);
  \fill[faint] (8.721,1.721) circle (0.09);
  \draw[zz] (0.419,7.279) -- (1.139,7.279);
  \draw[zz] (1.279,7.139) -- (1.279,6.419);
  \draw[zz] (1.419,6.279) -- (2.139,6.279);
  \draw[zz] (2.279,6.139) -- (2.279,5.419);
  \draw[zz] (2.419,5.279) -- (3.139,5.279);
  \draw[zz] (3.279,5.139) -- (3.279,5.000);
  \draw[zz, dotted] (3.279,5.000) -- (3.279,4.279);
  \draw[zz, dotted] (3.279,4.279) -- (4.279,4.279);
  \draw[zz, dotted] (4.279,4.279) -- (4.279,3.279);
  \draw[zz, dotted] (4.279,3.279) -- (5.000,3.279);
  \draw[zz] (5.000,3.279) -- (5.139,3.279);
  \draw[zz] (5.279,3.139) -- (5.279,2.419);
  \draw[zz] (5.419,2.279) -- (6.139,2.279);
  \draw[zz] (6.279,2.139) -- (6.279,1.419);
  \draw[zz] (6.419,1.279) -- (7.139,1.279);
  \draw[zz] (7.279,1.139) -- (7.279,0.419);
  \fill (0.279,7.279) circle (0.09);
  \fill (1.279,7.279) circle (0.09);
  \fill (1.279,6.279) circle (0.09);
  \fill (2.279,6.279) circle (0.09);
  \fill (2.279,5.279) circle (0.09);
  \fill (3.279,5.279) circle (0.09);
  \fill (5.279,3.279) circle (0.09);
  \fill (5.279,2.279) circle (0.09);
  \fill (6.279,2.279) circle (0.09);
  \fill (6.279,1.279) circle (0.09);
  \fill (7.279,1.279) circle (0.09);
  \fill (7.279,0.279) circle (0.09);
\end{tikzpicture}}
\newcommand{\arGenM}{%
\begin{tikzpicture}[scale=0.4,baseline={(current bounding box.center)}]
  \schemgrid
  \schemlabels
  \draw[zzf] (1.640,8.500) -- (2.360,8.500);
  \draw[zzf] (2.500,8.360) -- (2.500,7.640);
  \draw[zzf] (2.640,7.500) -- (3.360,7.500);
  \draw[zzf] (3.500,7.360) -- (3.500,6.640);
  \draw[zzf] (3.640,6.500) -- (4.000,6.500);
  \draw[zzf, dotted] (4.000,6.500) -- (4.500,6.500);
  \draw[zzf, dotted] (4.500,6.500) -- (4.500,4.500);
  \draw[zzf, dotted] (4.500,4.500) -- (6.500,4.500);
  \draw[zzf, dotted] (6.500,4.500) -- (6.500,4.000);
  \draw[zzf] (6.500,4.000) -- (6.500,3.640);
  \draw[zzf] (6.640,3.500) -- (7.360,3.500);
  \draw[zzf] (7.500,3.360) -- (7.500,2.640);
  \draw[zzf] (7.640,2.500) -- (8.360,2.500);
  \draw[zzf] (8.500,2.360) -- (8.500,1.640);
  \fill[faint] (1.500,8.500) circle (0.09);
  \fill[faint] (2.500,8.500) circle (0.09);
  \fill[faint] (2.500,7.500) circle (0.09);
  \fill[faint] (3.500,7.500) circle (0.09);
  \fill[faint] (3.500,6.500) circle (0.09);
  \fill[faint] (6.500,3.500) circle (0.09);
  \fill[faint] (7.500,3.500) circle (0.09);
  \fill[faint] (7.500,2.500) circle (0.09);
  \fill[faint] (8.500,2.500) circle (0.09);
  \fill[faint] (8.500,1.500) circle (0.09);
  \draw[zz] (0.500,7.360) -- (0.500,6.640);
  \draw[zz] (0.640,6.500) -- (1.360,6.500);
  \draw[zz] (1.500,6.360) -- (1.500,5.640);
  \draw[zz] (1.640,5.500) -- (2.360,5.500);
  \draw[zz] (2.500,5.360) -- (2.500,5.000);
  \draw[zz, dotted] (2.500,5.000) -- (2.500,4.500);
  \draw[zz, dotted] (2.500,4.500) -- (4.500,4.500);
  \draw[zz, dotted] (4.500,4.500) -- (4.500,2.500);
  \draw[zz, dotted] (4.500,2.500) -- (5.000,2.500);
  \draw[zz] (5.000,2.500) -- (5.360,2.500);
  \draw[zz] (5.500,2.360) -- (5.500,1.640);
  \draw[zz] (5.640,1.500) -- (6.360,1.500);
  \draw[zz] (6.500,1.360) -- (6.500,0.640);
  \draw[zz] (6.640,0.500) -- (7.360,0.500);
  \fill (0.500,7.500) circle (0.09);
  \fill (0.500,6.500) circle (0.09);
  \fill (1.500,6.500) circle (0.09);
  \fill (1.500,5.500) circle (0.09);
  \fill (2.500,5.500) circle (0.09);
  \fill (5.500,2.500) circle (0.09);
  \fill (5.500,1.500) circle (0.09);
  \fill (6.500,1.500) circle (0.09);
  \fill (6.500,0.500) circle (0.09);
  \fill (7.500,0.500) circle (0.09);
\end{tikzpicture}}
\newcommand{\arGenE}{%
\begin{tikzpicture}[scale=0.4,baseline={(current bounding box.center)}]
  \schemgrid
  \schemlabels
  \draw[zzf] (1.500,7.035) -- (1.500,6.315);
  \draw[zzf] (1.640,6.175) -- (2.360,6.175);
  \draw[zzf] (2.500,6.035) -- (2.500,5.315);
  \draw[zzf] (2.640,5.175) -- (3.360,5.175);
  \draw[zzf] (3.500,5.035) -- (3.500,5.000);
  \draw[zzf, dotted] (3.500,5.000) -- (3.500,4.175);
  \draw[zzf, dotted] (3.500,4.175) -- (4.500,4.175);
  \draw[zzf, dotted] (4.500,4.175) -- (4.500,3.175);
  \draw[zzf, dotted] (4.500,3.175) -- (5.000,3.175);
  \draw[zzf] (5.000,3.175) -- (5.360,3.175);
  \draw[zzf] (5.500,3.035) -- (5.500,2.315);
  \draw[zzf] (5.640,2.175) -- (6.360,2.175);
  \draw[zzf] (6.500,2.035) -- (6.500,1.315);
  \draw[zzf] (6.640,1.175) -- (7.360,1.175);
  \draw[zzf] (7.500,1.035) -- (7.500,0.315);
  \fill[faint] (1.500,7.175) circle (0.09);
  \fill[faint] (1.500,6.175) circle (0.09);
  \fill[faint] (2.500,6.175) circle (0.09);
  \fill[faint] (2.500,5.175) circle (0.09);
  \fill[faint] (3.500,5.175) circle (0.09);
  \fill[faint] (5.500,3.175) circle (0.09);
  \fill[faint] (5.500,2.175) circle (0.09);
  \fill[faint] (6.500,2.175) circle (0.09);
  \fill[faint] (6.500,1.175) circle (0.09);
  \fill[faint] (7.500,1.175) circle (0.09);
  \fill[faint] (7.500,0.175) circle (0.09);
  \draw[zzf] (1.965,7.500) -- (2.685,7.500);
  \draw[zzf] (2.825,7.360) -- (2.825,6.640);
  \draw[zzf] (2.965,6.500) -- (3.685,6.500);
  \draw[zzf] (3.825,6.360) -- (3.825,5.640);
  \draw[zzf] (3.965,5.500) -- (4.000,5.500);
  \draw[zzf, dotted] (4.000,5.500) -- (4.825,5.500);
  \draw[zzf, dotted] (4.825,5.500) -- (4.825,4.500);
  \draw[zzf, dotted] (4.825,4.500) -- (5.825,4.500);
  \draw[zzf, dotted] (5.825,4.500) -- (5.825,4.000);
  \draw[zzf] (5.825,4.000) -- (5.825,3.640);
  \draw[zzf] (5.965,3.500) -- (6.685,3.500);
  \draw[zzf] (6.825,3.360) -- (6.825,2.640);
  \draw[zzf] (6.965,2.500) -- (7.685,2.500);
  \draw[zzf] (7.825,2.360) -- (7.825,1.640);
  \draw[zzf] (7.965,1.500) -- (8.685,1.500);
  \fill[faint] (1.825,7.500) circle (0.09);
  \fill[faint] (2.825,7.500) circle (0.09);
  \fill[faint] (2.825,6.500) circle (0.09);
  \fill[faint] (3.825,6.500) circle (0.09);
  \fill[faint] (3.825,5.500) circle (0.09);
  \fill[faint] (5.825,3.500) circle (0.09);
  \fill[faint] (6.825,3.500) circle (0.09);
  \fill[faint] (6.825,2.500) circle (0.09);
  \fill[faint] (7.825,2.500) circle (0.09);
  \fill[faint] (7.825,1.500) circle (0.09);
  \fill[faint] (8.825,1.500) circle (0.09);
  \draw[zzf] (1.500,8.685) -- (1.500,7.965);
  \draw[zzf] (1.640,7.825) -- (2.360,7.825);
  \draw[zzf] (2.500,7.685) -- (2.500,6.965);
  \draw[zzf] (2.640,6.825) -- (3.360,6.825);
  \draw[zzf] (3.500,6.685) -- (3.500,5.965);
  \draw[zzf] (3.640,5.825) -- (4.000,5.825);
  \draw[zzf, dotted] (4.000,5.825) -- (4.500,5.825);
  \draw[zzf, dotted] (4.500,5.825) -- (4.500,4.825);
  \draw[zzf, dotted] (4.500,4.825) -- (5.500,4.825);
  \draw[zzf, dotted] (5.500,4.825) -- (5.500,4.000);
  \draw[zzf] (5.500,4.000) -- (5.500,3.965);
  \draw[zzf] (5.640,3.825) -- (6.360,3.825);
  \draw[zzf] (6.500,3.685) -- (6.500,2.965);
  \draw[zzf] (6.640,2.825) -- (7.360,2.825);
  \draw[zzf] (7.500,2.685) -- (7.500,1.965);
  \fill[faint] (1.500,8.825) circle (0.09);
  \fill[faint] (1.500,7.825) circle (0.09);
  \fill[faint] (2.500,7.825) circle (0.09);
  \fill[faint] (2.500,6.825) circle (0.09);
  \fill[faint] (3.500,6.825) circle (0.09);
  \fill[faint] (3.500,5.825) circle (0.09);
  \fill[faint] (5.500,3.825) circle (0.09);
  \fill[faint] (6.500,3.825) circle (0.09);
  \fill[faint] (6.500,2.825) circle (0.09);
  \fill[faint] (7.500,2.825) circle (0.09);
  \fill[faint] (7.500,1.825) circle (0.09);
  \draw[zz] (0.315,7.500) -- (1.035,7.500);
  \draw[zz] (1.175,7.360) -- (1.175,6.640);
  \draw[zz] (1.315,6.500) -- (2.035,6.500);
  \draw[zz] (2.175,6.360) -- (2.175,5.640);
  \draw[zz] (2.315,5.500) -- (3.035,5.500);
  \draw[zz] (3.175,5.360) -- (3.175,5.000);
  \draw[zz, dotted] (3.175,5.000) -- (3.175,4.500);
  \draw[zz, dotted] (3.175,4.500) -- (4.175,4.500);
  \draw[zz, dotted] (4.175,4.500) -- (4.175,3.500);
  \draw[zz, dotted] (4.175,3.500) -- (5.000,3.500);
  \draw[zz] (5.000,3.500) -- (5.035,3.500);
  \draw[zz] (5.175,3.360) -- (5.175,2.640);
  \draw[zz] (5.315,2.500) -- (6.035,2.500);
  \draw[zz] (6.175,2.360) -- (6.175,1.640);
  \draw[zz] (6.315,1.500) -- (7.035,1.500);
  \fill (0.175,7.500) circle (0.09);
  \fill (1.175,7.500) circle (0.09);
  \fill (1.175,6.500) circle (0.09);
  \fill (2.175,6.500) circle (0.09);
  \fill (2.175,5.500) circle (0.09);
  \fill (3.175,5.500) circle (0.09);
  \fill (5.175,3.500) circle (0.09);
  \fill (5.175,2.500) circle (0.09);
  \fill (6.175,2.500) circle (0.09);
  \fill (6.175,1.500) circle (0.09);
  \fill (7.175,1.500) circle (0.09);
\end{tikzpicture}}
\newcommand{\arGenEp}{%
\begin{tikzpicture}[scale=0.4,baseline={(current bounding box.center)}]
  \schemgrid
  \schemlabels
  \draw[zzf] (0.279,7.581) -- (0.279,6.861);
  \draw[zzf] (0.419,6.721) -- (1.139,6.721);
  \draw[zzf] (1.279,6.581) -- (1.279,5.861);
  \draw[zzf] (1.419,5.721) -- (2.139,5.721);
  \draw[zzf] (2.279,5.581) -- (2.279,5.000);
  \draw[zzf, dotted] (2.279,5.000) -- (2.279,4.721);
  \draw[zzf, dotted] (2.279,4.721) -- (4.279,4.721);
  \draw[zzf, dotted] (4.279,4.721) -- (4.279,2.721);
  \draw[zzf, dotted] (4.279,2.721) -- (5.000,2.721);
  \draw[zzf] (5.000,2.721) -- (5.139,2.721);
  \draw[zzf] (5.279,2.581) -- (5.279,1.861);
  \draw[zzf] (5.419,1.721) -- (6.139,1.721);
  \draw[zzf] (6.279,1.581) -- (6.279,0.861);
  \fill[faint] (0.279,7.721) circle (0.09);
  \fill[faint] (0.279,6.721) circle (0.09);
  \fill[faint] (1.279,6.721) circle (0.09);
  \fill[faint] (1.279,5.721) circle (0.09);
  \fill[faint] (2.279,5.721) circle (0.09);
  \fill[faint] (5.279,2.721) circle (0.09);
  \fill[faint] (5.279,1.721) circle (0.09);
  \fill[faint] (6.279,1.721) circle (0.09);
  \fill[faint] (6.279,0.721) circle (0.09);
  \draw[zzf] (1.419,8.721) -- (2.139,8.721);
  \draw[zzf] (2.279,8.581) -- (2.279,7.861);
  \draw[zzf] (2.419,7.721) -- (3.139,7.721);
  \draw[zzf] (3.279,7.581) -- (3.279,6.861);
  \draw[zzf] (3.419,6.721) -- (4.000,6.721);
  \draw[zzf, dotted] (4.000,6.721) -- (4.279,6.721);
  \draw[zzf, dotted] (4.279,6.721) -- (4.279,4.721);
  \draw[zzf, dotted] (4.279,4.721) -- (6.279,4.721);
  \draw[zzf, dotted] (6.279,4.721) -- (6.279,4.000);
  \draw[zzf] (6.279,4.000) -- (6.279,3.861);
  \draw[zzf] (6.419,3.721) -- (7.139,3.721);
  \draw[zzf] (7.279,3.581) -- (7.279,2.861);
  \draw[zzf] (7.419,2.721) -- (8.139,2.721);
  \fill[faint] (1.279,8.721) circle (0.09);
  \fill[faint] (2.279,8.721) circle (0.09);
  \fill[faint] (2.279,7.721) circle (0.09);
  \fill[faint] (3.279,7.721) circle (0.09);
  \fill[faint] (3.279,6.721) circle (0.09);
  \fill[faint] (6.279,3.721) circle (0.09);
  \fill[faint] (7.279,3.721) circle (0.09);
  \fill[faint] (7.279,2.721) circle (0.09);
  \fill[faint] (8.279,2.721) circle (0.09);
  \draw[zzf] (2.721,8.139) -- (2.721,7.419);
  \draw[zzf] (2.861,7.279) -- (3.581,7.279);
  \draw[zzf] (3.721,7.139) -- (3.721,6.419);
  \draw[zzf] (3.861,6.279) -- (4.000,6.279);
  \draw[zzf, dotted] (4.000,6.279) -- (4.721,6.279);
  \draw[zzf, dotted] (4.721,6.279) -- (4.721,4.279);
  \draw[zzf, dotted] (4.721,4.279) -- (6.721,4.279);
  \draw[zzf, dotted] (6.721,4.279) -- (6.721,4.000);
  \draw[zzf] (6.721,4.000) -- (6.721,3.419);
  \draw[zzf] (6.861,3.279) -- (7.581,3.279);
  \draw[zzf] (7.721,3.139) -- (7.721,2.419);
  \draw[zzf] (7.861,2.279) -- (8.581,2.279);
  \draw[zzf] (8.721,2.139) -- (8.721,1.419);
  \fill[faint] (2.721,8.279) circle (0.09);
  \fill[faint] (2.721,7.279) circle (0.09);
  \fill[faint] (3.721,7.279) circle (0.09);
  \fill[faint] (3.721,6.279) circle (0.09);
  \fill[faint] (6.721,3.279) circle (0.09);
  \fill[faint] (7.721,3.279) circle (0.09);
  \fill[faint] (7.721,2.279) circle (0.09);
  \fill[faint] (8.721,2.279) circle (0.09);
  \fill[faint] (8.721,1.279) circle (0.09);
  \draw[zz] (0.861,6.279) -- (1.581,6.279);
  \draw[zz] (1.721,6.139) -- (1.721,5.419);
  \draw[zz] (1.861,5.279) -- (2.581,5.279);
  \draw[zz] (2.721,5.139) -- (2.721,5.000);
  \draw[zz, dotted] (2.721,5.000) -- (2.721,4.279);
  \draw[zz, dotted] (2.721,4.279) -- (4.721,4.279);
  \draw[zz, dotted] (4.721,4.279) -- (4.721,2.279);
  \draw[zz, dotted] (4.721,2.279) -- (5.000,2.279);
  \draw[zz] (5.000,2.279) -- (5.581,2.279);
  \draw[zz] (5.721,2.139) -- (5.721,1.419);
  \draw[zz] (5.861,1.279) -- (6.581,1.279);
  \draw[zz] (6.721,1.139) -- (6.721,0.419);
  \draw[zz] (6.861,0.279) -- (7.581,0.279);
  \fill (0.721,6.279) circle (0.09);
  \fill (1.721,6.279) circle (0.09);
  \fill (1.721,5.279) circle (0.09);
  \fill (2.721,5.279) circle (0.09);
  \fill (5.721,2.279) circle (0.09);
  \fill (5.721,1.279) circle (0.09);
  \fill (6.721,1.279) circle (0.09);
  \fill (6.721,0.279) circle (0.09);
  \fill (7.721,0.279) circle (0.09);
\end{tikzpicture}}
\newcommand{\arGenF}{%
\begin{tikzpicture}[scale=0.4,baseline={(current bounding box.center)}]
  \schemgrid
  \schemlabels
  \draw[zzf] (0.279,6.581) -- (0.279,5.861);
  \draw[zzf] (0.419,5.721) -- (1.139,5.721);
  \draw[zzf] (1.279,5.581) -- (1.279,5.000);
  \draw[zzf, dotted] (1.279,5.000) -- (1.279,4.721);
  \draw[zzf, dotted] (1.279,4.721) -- (4.279,4.721);
  \draw[zzf, dotted] (4.279,4.721) -- (4.279,1.721);
  \draw[zzf, dotted] (4.279,1.721) -- (5.000,1.721);
  \draw[zzf] (5.000,1.721) -- (5.139,1.721);
  \draw[zzf] (5.279,1.581) -- (5.279,0.861);
  \fill[faint] (0.279,6.721) circle (0.09);
  \fill[faint] (0.279,5.721) circle (0.09);
  \fill[faint] (1.279,5.721) circle (0.09);
  \fill[faint] (5.279,1.721) circle (0.09);
  \fill[faint] (5.279,0.721) circle (0.09);
  \draw[zzf] (2.419,8.721) -- (3.139,8.721);
  \draw[zzf] (3.279,8.581) -- (3.279,7.861);
  \draw[zzf] (3.419,7.721) -- (4.000,7.721);
  \draw[zzf, dotted] (4.000,7.721) -- (4.279,7.721);
  \draw[zzf, dotted] (4.279,7.721) -- (4.279,4.721);
  \draw[zzf, dotted] (4.279,4.721) -- (7.279,4.721);
  \draw[zzf, dotted] (7.279,4.721) -- (7.279,4.000);
  \draw[zzf] (7.279,4.000) -- (7.279,3.861);
  \draw[zzf] (7.419,3.721) -- (8.139,3.721);
  \fill[faint] (2.279,8.721) circle (0.09);
  \fill[faint] (3.279,8.721) circle (0.09);
  \fill[faint] (3.279,7.721) circle (0.09);
  \fill[faint] (7.279,3.721) circle (0.09);
  \fill[faint] (8.279,3.721) circle (0.09);
  \draw[zzf] (3.721,8.139) -- (3.721,7.419);
  \draw[zzf] (3.861,7.279) -- (4.000,7.279);
  \draw[zzf, dotted] (4.000,7.279) -- (4.721,7.279);
  \draw[zzf, dotted] (4.721,7.279) -- (4.721,4.279);
  \draw[zzf, dotted] (4.721,4.279) -- (7.721,4.279);
  \draw[zzf, dotted] (7.721,4.279) -- (7.721,4.000);
  \draw[zzf] (7.721,4.000) -- (7.721,3.419);
  \draw[zzf] (7.861,3.279) -- (8.581,3.279);
  \draw[zzf] (8.721,3.139) -- (8.721,2.419);
  \fill[faint] (3.721,8.279) circle (0.09);
  \fill[faint] (3.721,7.279) circle (0.09);
  \fill[faint] (7.721,3.279) circle (0.09);
  \fill[faint] (8.721,3.279) circle (0.09);
  \fill[faint] (8.721,2.279) circle (0.09);
  \draw[zz] (0.861,5.279) -- (1.581,5.279);
  \draw[zz] (1.721,5.139) -- (1.721,5.000);
  \draw[zz, dotted] (1.721,5.000) -- (1.721,4.279);
  \draw[zz, dotted] (1.721,4.279) -- (4.721,4.279);
  \draw[zz, dotted] (4.721,4.279) -- (4.721,1.279);
  \draw[zz, dotted] (4.721,1.279) -- (5.000,1.279);
  \draw[zz] (5.000,1.279) -- (5.581,1.279);
  \draw[zz] (5.721,1.139) -- (5.721,0.419);
  \draw[zz] (5.861,0.279) -- (6.581,0.279);
  \fill (0.721,5.279) circle (0.09);
  \fill (1.721,5.279) circle (0.09);
  \fill (5.721,1.279) circle (0.09);
  \fill (5.721,0.279) circle (0.09);
  \fill (6.721,0.279) circle (0.09);
\end{tikzpicture}}
\newcommand{\arPageA}{%
\begin{tikzpicture}[scale=0.32,baseline={(current bounding box.center)}]
  \schemgrid
  \draw[zzf] (0.279,6.581) -- (0.279,5.861);
  \draw[zzf] (0.419,5.721) -- (1.139,5.721);
  \draw[zzf] (1.279,5.581) -- (1.279,5.000);
  \draw[zzf, dotted] (1.279,5.000) -- (1.279,4.721);
  \draw[zzf, dotted] (1.279,4.721) -- (4.279,4.721);
  \draw[zzf, dotted] (4.279,4.721) -- (4.279,1.721);
  \draw[zzf, dotted] (4.279,1.721) -- (5.000,1.721);
  \draw[zzf] (5.000,1.721) -- (5.139,1.721);
  \draw[zzf] (5.279,1.581) -- (5.279,0.861);
  \fill[faint] (0.279,6.721) circle (0.09);
  \fill[faint] (0.279,5.721) circle (0.09);
  \fill[faint] (1.279,5.721) circle (0.09);
  \fill[faint] (5.279,1.721) circle (0.09);
  \fill[faint] (5.279,0.721) circle (0.09);
  \draw[zzf] (2.419,8.721) -- (3.139,8.721);
  \draw[zzf] (3.279,8.581) -- (3.279,7.861);
  \draw[zzf] (3.419,7.721) -- (4.000,7.721);
  \draw[zzf, dotted] (4.000,7.721) -- (4.279,7.721);
  \draw[zzf, dotted] (4.279,7.721) -- (4.279,4.721);
  \draw[zzf, dotted] (4.279,4.721) -- (7.279,4.721);
  \draw[zzf, dotted] (7.279,4.721) -- (7.279,4.000);
  \draw[zzf] (7.279,4.000) -- (7.279,3.861);
  \draw[zzf] (7.419,3.721) -- (8.139,3.721);
  \fill[faint] (2.279,8.721) circle (0.09);
  \fill[faint] (3.279,8.721) circle (0.09);
  \fill[faint] (3.279,7.721) circle (0.09);
  \fill[faint] (7.279,3.721) circle (0.09);
  \fill[faint] (8.279,3.721) circle (0.09);
  \draw[zzf] (3.721,8.139) -- (3.721,7.419);
  \draw[zzf] (3.861,7.279) -- (4.000,7.279);
  \draw[zzf, dotted] (4.000,7.279) -- (4.721,7.279);
  \draw[zzf, dotted] (4.721,7.279) -- (4.721,4.279);
  \draw[zzf, dotted] (4.721,4.279) -- (7.721,4.279);
  \draw[zzf, dotted] (7.721,4.279) -- (7.721,4.000);
  \draw[zzf] (7.721,4.000) -- (7.721,3.419);
  \draw[zzf] (7.861,3.279) -- (8.581,3.279);
  \draw[zzf] (8.721,3.139) -- (8.721,2.419);
  \fill[faint] (3.721,8.279) circle (0.09);
  \fill[faint] (3.721,7.279) circle (0.09);
  \fill[faint] (7.721,3.279) circle (0.09);
  \fill[faint] (8.721,3.279) circle (0.09);
  \fill[faint] (8.721,2.279) circle (0.09);
  \draw[zz] (0.861,5.279) -- (1.581,5.279);
  \draw[zz] (1.721,5.139) -- (1.721,5.000);
  \draw[zz, dotted] (1.721,5.000) -- (1.721,4.279);
  \draw[zz, dotted] (1.721,4.279) -- (4.721,4.279);
  \draw[zz, dotted] (4.721,4.279) -- (4.721,1.279);
  \draw[zz, dotted] (4.721,1.279) -- (5.000,1.279);
  \draw[zz] (5.000,1.279) -- (5.581,1.279);
  \draw[zz] (5.721,1.139) -- (5.721,0.419);
  \draw[zz] (5.861,0.279) -- (6.581,0.279);
  \fill (0.721,5.279) circle (0.09);
  \fill (1.721,5.279) circle (0.09);
  \fill (5.721,1.279) circle (0.09);
  \fill (5.721,0.279) circle (0.09);
  \fill (6.721,0.279) circle (0.09);
  \node[lab] at (4.5,-0.5) {$\gen O_1$};
\end{tikzpicture}}
\newcommand{\arPageB}{%
\begin{tikzpicture}[scale=0.32,baseline={(current bounding box.center)}]
  \schemgrid
  \draw[zzf] (1.721,6.139) -- (1.721,5.419);
  \draw[zzf] (1.861,5.279) -- (2.581,5.279);
  \draw[zzf] (2.721,5.139) -- (2.721,5.000);
  \draw[zzf, dotted] (2.721,5.000) -- (2.721,4.279);
  \draw[zzf, dotted] (2.721,4.279) -- (4.721,4.279);
  \draw[zzf, dotted] (4.721,4.279) -- (4.721,2.279);
  \draw[zzf, dotted] (4.721,2.279) -- (5.000,2.279);
  \draw[zzf] (5.000,2.279) -- (5.581,2.279);
  \draw[zzf] (5.721,2.139) -- (5.721,1.419);
  \draw[zzf] (5.861,1.279) -- (6.581,1.279);
  \draw[zzf] (6.721,1.139) -- (6.721,0.419);
  \fill[faint] (1.721,6.279) circle (0.09);
  \fill[faint] (1.721,5.279) circle (0.09);
  \fill[faint] (2.721,5.279) circle (0.09);
  \fill[faint] (5.721,2.279) circle (0.09);
  \fill[faint] (5.721,1.279) circle (0.09);
  \fill[faint] (6.721,1.279) circle (0.09);
  \fill[faint] (6.721,0.279) circle (0.09);
  \draw[zzf] (2.861,7.279) -- (3.581,7.279);
  \draw[zzf] (3.721,7.139) -- (3.721,6.419);
  \draw[zzf] (3.861,6.279) -- (4.000,6.279);
  \draw[zzf, dotted] (4.000,6.279) -- (4.721,6.279);
  \draw[zzf, dotted] (4.721,6.279) -- (4.721,4.279);
  \draw[zzf, dotted] (4.721,4.279) -- (6.721,4.279);
  \draw[zzf, dotted] (6.721,4.279) -- (6.721,4.000);
  \draw[zzf] (6.721,4.000) -- (6.721,3.419);
  \draw[zzf] (6.861,3.279) -- (7.581,3.279);
  \draw[zzf] (7.721,3.139) -- (7.721,2.419);
  \draw[zzf] (7.861,2.279) -- (8.581,2.279);
  \fill[faint] (2.721,7.279) circle (0.09);
  \fill[faint] (3.721,7.279) circle (0.09);
  \fill[faint] (3.721,6.279) circle (0.09);
  \fill[faint] (6.721,3.279) circle (0.09);
  \fill[faint] (7.721,3.279) circle (0.09);
  \fill[faint] (7.721,2.279) circle (0.09);
  \fill[faint] (8.721,2.279) circle (0.09);
  \draw[zzf] (2.279,8.581) -- (2.279,7.861);
  \draw[zzf] (2.419,7.721) -- (3.139,7.721);
  \draw[zzf] (3.279,7.581) -- (3.279,6.861);
  \draw[zzf] (3.419,6.721) -- (4.000,6.721);
  \draw[zzf, dotted] (4.000,6.721) -- (4.279,6.721);
  \draw[zzf, dotted] (4.279,6.721) -- (4.279,4.721);
  \draw[zzf, dotted] (4.279,4.721) -- (6.279,4.721);
  \draw[zzf, dotted] (6.279,4.721) -- (6.279,4.000);
  \draw[zzf] (6.279,4.000) -- (6.279,3.861);
  \draw[zzf] (6.419,3.721) -- (7.139,3.721);
  \draw[zzf] (7.279,3.581) -- (7.279,2.861);
  \fill[faint] (2.279,8.721) circle (0.09);
  \fill[faint] (2.279,7.721) circle (0.09);
  \fill[faint] (3.279,7.721) circle (0.09);
  \fill[faint] (3.279,6.721) circle (0.09);
  \fill[faint] (6.279,3.721) circle (0.09);
  \fill[faint] (7.279,3.721) circle (0.09);
  \fill[faint] (7.279,2.721) circle (0.09);
  \draw[zz] (0.419,6.721) -- (1.139,6.721);
  \draw[zz] (1.279,6.581) -- (1.279,5.861);
  \draw[zz] (1.419,5.721) -- (2.139,5.721);
  \draw[zz] (2.279,5.581) -- (2.279,5.000);
  \draw[zz, dotted] (2.279,5.000) -- (2.279,4.721);
  \draw[zz, dotted] (2.279,4.721) -- (4.279,4.721);
  \draw[zz, dotted] (4.279,4.721) -- (4.279,2.721);
  \draw[zz, dotted] (4.279,2.721) -- (5.000,2.721);
  \draw[zz] (5.000,2.721) -- (5.139,2.721);
  \draw[zz] (5.279,2.581) -- (5.279,1.861);
  \draw[zz] (5.419,1.721) -- (6.139,1.721);
  \fill (0.279,6.721) circle (0.09);
  \fill (1.279,6.721) circle (0.09);
  \fill (1.279,5.721) circle (0.09);
  \fill (2.279,5.721) circle (0.09);
  \fill (5.279,2.721) circle (0.09);
  \fill (5.279,1.721) circle (0.09);
  \fill (6.279,1.721) circle (0.09);
  \node[lab] at (4.5,-0.5) {$\gen O_2$};
\end{tikzpicture}}
\newcommand{\arPageC}{%
\begin{tikzpicture}[scale=0.32,baseline={(current bounding box.center)}]
  \schemgrid
  \draw[zzf] (2.500,6.035) -- (2.500,5.315);
  \draw[zzf] (2.640,5.175) -- (3.360,5.175);
  \draw[zzf] (3.500,5.035) -- (3.500,5.000);
  \draw[zzf, dotted] (3.500,5.000) -- (3.500,4.175);
  \draw[zzf, dotted] (3.500,4.175) -- (4.500,4.175);
  \draw[zzf, dotted] (4.500,4.175) -- (4.500,3.175);
  \draw[zzf, dotted] (4.500,3.175) -- (5.000,3.175);
  \draw[zzf] (5.000,3.175) -- (5.360,3.175);
  \draw[zzf] (5.500,3.035) -- (5.500,2.315);
  \draw[zzf] (5.640,2.175) -- (6.360,2.175);
  \draw[zzf] (6.500,2.035) -- (6.500,1.315);
  \draw[zzf] (6.640,1.175) -- (7.360,1.175);
  \draw[zzf] (7.500,1.035) -- (7.500,0.315);
  \fill[faint] (2.500,6.175) circle (0.09);
  \fill[faint] (2.500,5.175) circle (0.09);
  \fill[faint] (3.500,5.175) circle (0.09);
  \fill[faint] (5.500,3.175) circle (0.09);
  \fill[faint] (5.500,2.175) circle (0.09);
  \fill[faint] (6.500,2.175) circle (0.09);
  \fill[faint] (6.500,1.175) circle (0.09);
  \fill[faint] (7.500,1.175) circle (0.09);
  \fill[faint] (7.500,0.175) circle (0.09);
  \draw[zzf] (2.965,6.500) -- (3.685,6.500);
  \draw[zzf] (3.825,6.360) -- (3.825,5.640);
  \draw[zzf] (3.965,5.500) -- (4.000,5.500);
  \draw[zzf, dotted] (4.000,5.500) -- (4.825,5.500);
  \draw[zzf, dotted] (4.825,5.500) -- (4.825,4.500);
  \draw[zzf, dotted] (4.825,4.500) -- (5.825,4.500);
  \draw[zzf, dotted] (5.825,4.500) -- (5.825,4.000);
  \draw[zzf] (5.825,4.000) -- (5.825,3.640);
  \draw[zzf] (5.965,3.500) -- (6.685,3.500);
  \draw[zzf] (6.825,3.360) -- (6.825,2.640);
  \draw[zzf] (6.965,2.500) -- (7.685,2.500);
  \draw[zzf] (7.825,2.360) -- (7.825,1.640);
  \draw[zzf] (7.965,1.500) -- (8.685,1.500);
  \fill[faint] (2.825,6.500) circle (0.09);
  \fill[faint] (3.825,6.500) circle (0.09);
  \fill[faint] (3.825,5.500) circle (0.09);
  \fill[faint] (5.825,3.500) circle (0.09);
  \fill[faint] (6.825,3.500) circle (0.09);
  \fill[faint] (6.825,2.500) circle (0.09);
  \fill[faint] (7.825,2.500) circle (0.09);
  \fill[faint] (7.825,1.500) circle (0.09);
  \fill[faint] (8.825,1.500) circle (0.09);
  \draw[zzf] (1.500,8.685) -- (1.500,7.965);
  \draw[zzf] (1.640,7.825) -- (2.360,7.825);
  \draw[zzf] (2.500,7.685) -- (2.500,6.965);
  \draw[zzf] (2.640,6.825) -- (3.360,6.825);
  \draw[zzf] (3.500,6.685) -- (3.500,5.965);
  \draw[zzf] (3.640,5.825) -- (4.000,5.825);
  \draw[zzf, dotted] (4.000,5.825) -- (4.500,5.825);
  \draw[zzf, dotted] (4.500,5.825) -- (4.500,4.825);
  \draw[zzf, dotted] (4.500,4.825) -- (5.500,4.825);
  \draw[zzf, dotted] (5.500,4.825) -- (5.500,4.000);
  \draw[zzf] (5.500,4.000) -- (5.500,3.965);
  \draw[zzf] (5.640,3.825) -- (6.360,3.825);
  \draw[zzf] (6.500,3.685) -- (6.500,2.965);
  \fill[faint] (1.500,8.825) circle (0.09);
  \fill[faint] (1.500,7.825) circle (0.09);
  \fill[faint] (2.500,7.825) circle (0.09);
  \fill[faint] (2.500,6.825) circle (0.09);
  \fill[faint] (3.500,6.825) circle (0.09);
  \fill[faint] (3.500,5.825) circle (0.09);
  \fill[faint] (5.500,3.825) circle (0.09);
  \fill[faint] (6.500,3.825) circle (0.09);
  \fill[faint] (6.500,2.825) circle (0.09);
  \draw[zz] (0.315,7.500) -- (1.035,7.500);
  \draw[zz] (1.175,7.360) -- (1.175,6.640);
  \draw[zz] (1.315,6.500) -- (2.035,6.500);
  \draw[zz] (2.175,6.360) -- (2.175,5.640);
  \draw[zz] (2.315,5.500) -- (3.035,5.500);
  \draw[zz] (3.175,5.360) -- (3.175,5.000);
  \draw[zz, dotted] (3.175,5.000) -- (3.175,4.500);
  \draw[zz, dotted] (3.175,4.500) -- (4.175,4.500);
  \draw[zz, dotted] (4.175,4.500) -- (4.175,3.500);
  \draw[zz, dotted] (4.175,3.500) -- (5.000,3.500);
  \draw[zz] (5.000,3.500) -- (5.035,3.500);
  \draw[zz] (5.175,3.360) -- (5.175,2.640);
  \draw[zz] (5.315,2.500) -- (6.035,2.500);
  \fill (0.175,7.500) circle (0.09);
  \fill (1.175,7.500) circle (0.09);
  \fill (1.175,6.500) circle (0.09);
  \fill (2.175,6.500) circle (0.09);
  \fill (2.175,5.500) circle (0.09);
  \fill (3.175,5.500) circle (0.09);
  \fill (5.175,3.500) circle (0.09);
  \fill (5.175,2.500) circle (0.09);
  \fill (6.175,2.500) circle (0.09);
  \node[lab] at (4.5,-0.5) {$\gen O_3$};
\end{tikzpicture}}
\newcommand{\arPageD}{%
\begin{tikzpicture}[scale=0.32,baseline={(current bounding box.center)}]
  \schemgrid
  \draw[zzf] (0.279,7.581) -- (0.279,6.861);
  \draw[zzf] (0.419,6.721) -- (1.139,6.721);
  \draw[zzf] (1.279,6.581) -- (1.279,5.861);
  \draw[zzf] (1.419,5.721) -- (2.139,5.721);
  \draw[zzf] (2.279,5.581) -- (2.279,5.000);
  \draw[zzf, dotted] (2.279,5.000) -- (2.279,4.721);
  \draw[zzf, dotted] (2.279,4.721) -- (4.279,4.721);
  \draw[zzf, dotted] (4.279,4.721) -- (4.279,2.721);
  \draw[zzf, dotted] (4.279,2.721) -- (5.000,2.721);
  \draw[zzf] (5.000,2.721) -- (5.139,2.721);
  \draw[zzf] (5.279,2.581) -- (5.279,1.861);
  \fill[faint] (0.279,7.721) circle (0.09);
  \fill[faint] (0.279,6.721) circle (0.09);
  \fill[faint] (1.279,6.721) circle (0.09);
  \fill[faint] (1.279,5.721) circle (0.09);
  \fill[faint] (2.279,5.721) circle (0.09);
  \fill[faint] (5.279,2.721) circle (0.09);
  \fill[faint] (5.279,1.721) circle (0.09);
  \draw[zzf] (1.419,8.721) -- (2.139,8.721);
  \draw[zzf] (2.279,8.581) -- (2.279,7.861);
  \draw[zzf] (2.419,7.721) -- (3.139,7.721);
  \draw[zzf] (3.279,7.581) -- (3.279,6.861);
  \draw[zzf] (3.419,6.721) -- (4.000,6.721);
  \draw[zzf, dotted] (4.000,6.721) -- (4.279,6.721);
  \draw[zzf, dotted] (4.279,6.721) -- (4.279,4.721);
  \draw[zzf, dotted] (4.279,4.721) -- (6.279,4.721);
  \draw[zzf, dotted] (6.279,4.721) -- (6.279,4.000);
  \draw[zzf] (6.279,4.000) -- (6.279,3.861);
  \draw[zzf] (6.419,3.721) -- (7.139,3.721);
  \fill[faint] (1.279,8.721) circle (0.09);
  \fill[faint] (2.279,8.721) circle (0.09);
  \fill[faint] (2.279,7.721) circle (0.09);
  \fill[faint] (3.279,7.721) circle (0.09);
  \fill[faint] (3.279,6.721) circle (0.09);
  \fill[faint] (6.279,3.721) circle (0.09);
  \fill[faint] (7.279,3.721) circle (0.09);
  \draw[zzf] (3.721,7.139) -- (3.721,6.419);
  \draw[zzf] (3.861,6.279) -- (4.000,6.279);
  \draw[zzf, dotted] (4.000,6.279) -- (4.721,6.279);
  \draw[zzf, dotted] (4.721,6.279) -- (4.721,4.279);
  \draw[zzf, dotted] (4.721,4.279) -- (6.721,4.279);
  \draw[zzf, dotted] (6.721,4.279) -- (6.721,4.000);
  \draw[zzf] (6.721,4.000) -- (6.721,3.419);
  \draw[zzf] (6.861,3.279) -- (7.581,3.279);
  \draw[zzf] (7.721,3.139) -- (7.721,2.419);
  \draw[zzf] (7.861,2.279) -- (8.581,2.279);
  \draw[zzf] (8.721,2.139) -- (8.721,1.419);
  \fill[faint] (3.721,7.279) circle (0.09);
  \fill[faint] (3.721,6.279) circle (0.09);
  \fill[faint] (6.721,3.279) circle (0.09);
  \fill[faint] (7.721,3.279) circle (0.09);
  \fill[faint] (7.721,2.279) circle (0.09);
  \fill[faint] (8.721,2.279) circle (0.09);
  \fill[faint] (8.721,1.279) circle (0.09);
  \draw[zz] (1.861,5.279) -- (2.581,5.279);
  \draw[zz] (2.721,5.139) -- (2.721,5.000);
  \draw[zz, dotted] (2.721,5.000) -- (2.721,4.279);
  \draw[zz, dotted] (2.721,4.279) -- (4.721,4.279);
  \draw[zz, dotted] (4.721,4.279) -- (4.721,2.279);
  \draw[zz, dotted] (4.721,2.279) -- (5.000,2.279);
  \draw[zz] (5.000,2.279) -- (5.581,2.279);
  \draw[zz] (5.721,2.139) -- (5.721,1.419);
  \draw[zz] (5.861,1.279) -- (6.581,1.279);
  \draw[zz] (6.721,1.139) -- (6.721,0.419);
  \draw[zz] (6.861,0.279) -- (7.581,0.279);
  \fill (1.721,5.279) circle (0.09);
  \fill (2.721,5.279) circle (0.09);
  \fill (5.721,2.279) circle (0.09);
  \fill (5.721,1.279) circle (0.09);
  \fill (6.721,1.279) circle (0.09);
  \fill (6.721,0.279) circle (0.09);
  \fill (7.721,0.279) circle (0.09);
  \node[lab] at (4.5,-0.5) {$\gen O_4$};
\end{tikzpicture}}
\newcommand{\arPageE}{%
\begin{tikzpicture}[scale=0.32,baseline={(current bounding box.center)}]
  \schemgrid
  \draw[zzf] (1.175,7.360) -- (1.175,6.640);
  \draw[zzf] (1.315,6.500) -- (2.035,6.500);
  \draw[zzf] (2.175,6.360) -- (2.175,5.640);
  \draw[zzf] (2.315,5.500) -- (3.035,5.500);
  \draw[zzf] (3.175,5.360) -- (3.175,5.000);
  \draw[zzf, dotted] (3.175,5.000) -- (3.175,4.500);
  \draw[zzf, dotted] (3.175,4.500) -- (4.175,4.500);
  \draw[zzf, dotted] (4.175,4.500) -- (4.175,3.500);
  \draw[zzf, dotted] (4.175,3.500) -- (5.000,3.500);
  \draw[zzf] (5.000,3.500) -- (5.035,3.500);
  \draw[zzf] (5.175,3.360) -- (5.175,2.640);
  \draw[zzf] (5.315,2.500) -- (6.035,2.500);
  \draw[zzf] (6.175,2.360) -- (6.175,1.640);
  \fill[faint] (1.175,7.500) circle (0.09);
  \fill[faint] (1.175,6.500) circle (0.09);
  \fill[faint] (2.175,6.500) circle (0.09);
  \fill[faint] (2.175,5.500) circle (0.09);
  \fill[faint] (3.175,5.500) circle (0.09);
  \fill[faint] (5.175,3.500) circle (0.09);
  \fill[faint] (5.175,2.500) circle (0.09);
  \fill[faint] (6.175,2.500) circle (0.09);
  \fill[faint] (6.175,1.500) circle (0.09);
  \draw[zzf] (1.640,7.825) -- (2.360,7.825);
  \draw[zzf] (2.500,7.685) -- (2.500,6.965);
  \draw[zzf] (2.640,6.825) -- (3.360,6.825);
  \draw[zzf] (3.500,6.685) -- (3.500,5.965);
  \draw[zzf] (3.640,5.825) -- (4.000,5.825);
  \draw[zzf, dotted] (4.000,5.825) -- (4.500,5.825);
  \draw[zzf, dotted] (4.500,5.825) -- (4.500,4.825);
  \draw[zzf, dotted] (4.500,4.825) -- (5.500,4.825);
  \draw[zzf, dotted] (5.500,4.825) -- (5.500,4.000);
  \draw[zzf] (5.500,4.000) -- (5.500,3.965);
  \draw[zzf] (5.640,3.825) -- (6.360,3.825);
  \draw[zzf] (6.500,3.685) -- (6.500,2.965);
  \draw[zzf] (6.640,2.825) -- (7.360,2.825);
  \fill[faint] (1.500,7.825) circle (0.09);
  \fill[faint] (2.500,7.825) circle (0.09);
  \fill[faint] (2.500,6.825) circle (0.09);
  \fill[faint] (3.500,6.825) circle (0.09);
  \fill[faint] (3.500,5.825) circle (0.09);
  \fill[faint] (5.500,3.825) circle (0.09);
  \fill[faint] (6.500,3.825) circle (0.09);
  \fill[faint] (6.500,2.825) circle (0.09);
  \fill[faint] (7.500,2.825) circle (0.09);
  \draw[zzf] (2.825,7.360) -- (2.825,6.640);
  \draw[zzf] (2.965,6.500) -- (3.685,6.500);
  \draw[zzf] (3.825,6.360) -- (3.825,5.640);
  \draw[zzf] (3.965,5.500) -- (4.000,5.500);
  \draw[zzf, dotted] (4.000,5.500) -- (4.825,5.500);
  \draw[zzf, dotted] (4.825,5.500) -- (4.825,4.500);
  \draw[zzf, dotted] (4.825,4.500) -- (5.825,4.500);
  \draw[zzf, dotted] (5.825,4.500) -- (5.825,4.000);
  \draw[zzf] (5.825,4.000) -- (5.825,3.640);
  \draw[zzf] (5.965,3.500) -- (6.685,3.500);
  \draw[zzf] (6.825,3.360) -- (6.825,2.640);
  \draw[zzf] (6.965,2.500) -- (7.685,2.500);
  \draw[zzf] (7.825,2.360) -- (7.825,1.640);
  \fill[faint] (2.825,7.500) circle (0.09);
  \fill[faint] (2.825,6.500) circle (0.09);
  \fill[faint] (3.825,6.500) circle (0.09);
  \fill[faint] (3.825,5.500) circle (0.09);
  \fill[faint] (5.825,3.500) circle (0.09);
  \fill[faint] (6.825,3.500) circle (0.09);
  \fill[faint] (6.825,2.500) circle (0.09);
  \fill[faint] (7.825,2.500) circle (0.09);
  \fill[faint] (7.825,1.500) circle (0.09);
  \draw[zz] (1.640,6.175) -- (2.360,6.175);
  \draw[zz] (2.500,6.035) -- (2.500,5.315);
  \draw[zz] (2.640,5.175) -- (3.360,5.175);
  \draw[zz] (3.500,5.035) -- (3.500,5.000);
  \draw[zz, dotted] (3.500,5.000) -- (3.500,4.175);
  \draw[zz, dotted] (3.500,4.175) -- (4.500,4.175);
  \draw[zz, dotted] (4.500,4.175) -- (4.500,3.175);
  \draw[zz, dotted] (4.500,3.175) -- (5.000,3.175);
  \draw[zz] (5.000,3.175) -- (5.360,3.175);
  \draw[zz] (5.500,3.035) -- (5.500,2.315);
  \draw[zz] (5.640,2.175) -- (6.360,2.175);
  \draw[zz] (6.500,2.035) -- (6.500,1.315);
  \draw[zz] (6.640,1.175) -- (7.360,1.175);
  \fill (1.500,6.175) circle (0.09);
  \fill (2.500,6.175) circle (0.09);
  \fill (2.500,5.175) circle (0.09);
  \fill (3.500,5.175) circle (0.09);
  \fill (5.500,3.175) circle (0.09);
  \fill (5.500,2.175) circle (0.09);
  \fill (6.500,2.175) circle (0.09);
  \fill (6.500,1.175) circle (0.09);
  \fill (7.500,1.175) circle (0.09);
  \node[lab] at (4.5,-0.5) {$\gen O_5$};
\end{tikzpicture}}
\newcommand{\arThreeBoards}{%
\begin{tikzpicture}[scale=0.34,baseline={(current bounding box.center)}]
  \schemgrid
  \schemlabels
  \draw[blue!70, line width=0.7pt] (0.08,0.08) rectangle (6.92,6.92);\draw[green!55!black, line width=0.7pt, dashed] (1.08,1.08) rectangle (7.92,7.92);\draw[orange!90!black, line width=0.7pt, dash dot] (2.08,2.08) rectangle (8.92,8.92);
\end{tikzpicture}}
\newcommand{\arSmallA}{%
\begin{tikzpicture}[scale=0.4,baseline={(current bounding box.center)}]
  \draw[gridline] (0,0) grid (7,7);
  \draw[zzf] (3.721,1.419) -- (3.721,2.139);
  \draw[zzf] (2.861,2.279) -- (3.581,2.279);
  \fill[faint] (2.721,2.279) circle (0.09);
  \fill[faint] (3.721,1.279) circle (0.09);
  \fill[faint] (3.721,2.279) circle (0.09);
  \draw[zzf] (4.861,3.279) -- (5.581,3.279);
  \draw[zzf] (4.721,3.419) -- (4.721,4.139);
  \fill[faint] (4.721,3.279) circle (0.09);
  \fill[faint] (4.721,4.279) circle (0.09);
  \fill[faint] (5.721,3.279) circle (0.09);
  \draw[zzf] (3.419,4.721) -- (4.139,4.721);
  \draw[zzf] (3.279,4.861) -- (3.279,5.581);
  \fill[faint] (3.279,4.721) circle (0.09);
  \fill[faint] (3.279,5.721) circle (0.09);
  \fill[faint] (4.279,4.721) circle (0.09);
  \draw[zz] (1.419,3.721) -- (2.139,3.721);
  \draw[zz] (2.279,2.861) -- (2.279,3.581);
  \fill (1.279,3.721) circle (0.09);
  \fill (2.279,2.721) circle (0.09);
  \fill (2.279,3.721) circle (0.09);
  \draw[blue!70, line width=0.7pt] (0.08,0.08) rectangle (4.92,4.92);
\end{tikzpicture}}
\newcommand{\arSmallB}{%
\begin{tikzpicture}[scale=0.4,baseline={(current bounding box.center)}]
  \draw[gridline] (0,0) grid (7,7);
  \draw[zzf] (2.315,3.500) -- (3.035,3.500);
  \draw[zzf] (2.175,3.640) -- (2.175,4.360);
  \fill[faint] (2.175,3.500) circle (0.09);
  \fill[faint] (2.175,4.500) circle (0.09);
  \fill[faint] (3.175,3.500) circle (0.09);
  \draw[zzf] (3.640,2.175) -- (4.360,2.175);
  \draw[zzf] (3.500,2.315) -- (3.500,3.035);
  \fill[faint] (3.500,2.175) circle (0.09);
  \fill[faint] (3.500,3.175) circle (0.09);
  \fill[faint] (4.500,2.175) circle (0.09);
  \draw[zzf] (3.965,3.500) -- (4.685,3.500);
  \draw[zzf] (4.825,2.640) -- (4.825,3.360);
  \fill[faint] (3.825,3.500) circle (0.09);
  \fill[faint] (4.825,2.500) circle (0.09);
  \fill[faint] (4.825,3.500) circle (0.09);
  \draw[zz] (2.640,4.825) -- (3.360,4.825);
  \draw[zz] (3.500,3.965) -- (3.500,4.685);
  \fill (2.500,4.825) circle (0.09);
  \fill (3.500,3.825) circle (0.09);
  \fill (3.500,4.825) circle (0.09);
  \draw[green!55!black, line width=0.7pt, dashed] (1.08,1.08) rectangle (5.92,5.92);
\end{tikzpicture}}
\newcommand{\arSmallC}{%
\begin{tikzpicture}[scale=0.4,baseline={(current bounding box.center)}]
  \draw[gridline] (0,0) grid (7,7);
  \draw[zzf] (1.419,2.721) -- (2.139,2.721);
  \draw[zzf] (1.279,2.861) -- (1.279,3.581);
  \fill[faint] (1.279,2.721) circle (0.09);
  \fill[faint] (1.279,3.721) circle (0.09);
  \fill[faint] (2.279,2.721) circle (0.09);
  \draw[zzf] (2.861,1.279) -- (3.581,1.279);
  \draw[zzf] (2.721,1.419) -- (2.721,2.139);
  \fill[faint] (2.721,1.279) circle (0.09);
  \fill[faint] (2.721,2.279) circle (0.09);
  \fill[faint] (3.721,1.279) circle (0.09);
  \draw[zzf] (4.861,4.279) -- (5.581,4.279);
  \draw[zzf] (5.721,3.419) -- (5.721,4.139);
  \fill[faint] (4.721,4.279) circle (0.09);
  \fill[faint] (5.721,3.279) circle (0.09);
  \fill[faint] (5.721,4.279) circle (0.09);
  \draw[zz] (4.279,4.861) -- (4.279,5.581);
  \draw[zz] (3.419,5.721) -- (4.139,5.721);
  \fill (3.279,5.721) circle (0.09);
  \fill (4.279,4.721) circle (0.09);
  \fill (4.279,5.721) circle (0.09);
  \draw[orange!90!black, line width=0.7pt, dash dot] (2.08,2.08) rectangle (6.92,6.92);
\end{tikzpicture}}
\newcommand{\arLowA}{%
\begin{tikzpicture}[scale=0.36,baseline={(current bounding box.center)}]
  \draw[gridline] (0,0) grid (2,2);
  \fill[faint] (1.500,1.500) circle (0.09);
  \fill (0.500,0.500) circle (0.09);
  \node[lab] at (1.0,-0.45) {$\gen A$};
\end{tikzpicture}
\;
\begin{tikzpicture}[scale=0.36,baseline={(current bounding box.center)}]
  \draw[gridline] (0,0) grid (2,2);
  \fill[faint] (0.500,1.500) circle (0.09);
  \fill (1.500,0.500) circle (0.09);
  \node[lab] at (1.0,-0.45) {$\gen B$};
\end{tikzpicture}}
\newcommand{\arLowB}{%
\begin{tikzpicture}[scale=0.36,baseline={(current bounding box.center)}]
  \draw[gridline] (0,0) grid (3,3);
  \fill (1.500,1.500) circle (0.09);
  \node[lab] at (1.5,-0.45) {$\gen C$};
\end{tikzpicture}
\;
\begin{tikzpicture}[scale=0.36,baseline={(current bounding box.center)}]
  \draw[gridline] (0,0) grid (3,3);
  \draw[zzf] (1.861,1.721) -- (2.581,1.721);
  \draw[zzf] (1.721,1.861) -- (1.721,2.581);
  \fill[faint] (1.721,1.721) circle (0.09);
  \fill[faint] (1.721,2.721) circle (0.09);
  \fill[faint] (2.721,1.721) circle (0.09);
  \draw[zz] (0.419,1.279) -- (1.139,1.279);
  \draw[zz] (1.279,0.419) -- (1.279,1.139);
  \fill (0.279,1.279) circle (0.09);
  \fill (1.279,0.279) circle (0.09);
  \fill (1.279,1.279) circle (0.09);
  \node[lab] at (1.5,-0.45) {$\gen L$};
\end{tikzpicture}}
\newcommand{\arLowCa}{%
\begin{tikzpicture}[scale=0.36,baseline={(current bounding box.center)}]
  \draw[gridline] (0,0) grid (4,4);
  \draw[zzf] (1.861,2.721) -- (2.581,2.721);
  \draw[zzf] (1.721,2.861) -- (1.721,3.581);
  \draw[zzf] (2.861,1.721) -- (3.581,1.721);
  \draw[zzf] (2.721,1.861) -- (2.721,2.581);
  \fill[faint] (1.721,2.721) circle (0.09);
  \fill[faint] (1.721,3.721) circle (0.09);
  \fill[faint] (2.721,1.721) circle (0.09);
  \fill[faint] (2.721,2.721) circle (0.09);
  \fill[faint] (3.721,1.721) circle (0.09);
  \draw[zz] (0.419,2.279) -- (1.139,2.279);
  \draw[zz] (1.419,1.279) -- (2.139,1.279);
  \draw[zz] (1.279,1.419) -- (1.279,2.139);
  \draw[zz] (2.279,0.419) -- (2.279,1.139);
  \fill (0.279,2.279) circle (0.09);
  \fill (1.279,1.279) circle (0.09);
  \fill (1.279,2.279) circle (0.09);
  \fill (2.279,0.279) circle (0.09);
  \fill (2.279,1.279) circle (0.09);
  \node[lab] at (2.0,-0.45) {$\gen L_3$};
\end{tikzpicture}
\;
\begin{tikzpicture}[scale=0.36,baseline={(current bounding box.center)}]
  \draw[gridline] (0,0) grid (4,4);
  \draw[zzf] (2.640,2.500) -- (3.360,2.500);
  \draw[zzf] (2.500,2.640) -- (2.500,3.360);
  \draw[zzf] (3.500,1.640) -- (3.500,2.360);
  \draw[zzf] (1.640,3.500) -- (2.360,3.500);
  \fill[faint] (1.500,3.500) circle (0.09);
  \fill[faint] (2.500,2.500) circle (0.09);
  \fill[faint] (2.500,3.500) circle (0.09);
  \fill[faint] (3.500,1.500) circle (0.09);
  \fill[faint] (3.500,2.500) circle (0.09);
  \draw[zz] (0.640,1.500) -- (1.360,1.500);
  \draw[zz] (0.500,1.640) -- (0.500,2.360);
  \draw[zz] (1.640,0.500) -- (2.360,0.500);
  \draw[zz] (1.500,0.640) -- (1.500,1.360);
  \fill (0.500,1.500) circle (0.09);
  \fill (0.500,2.500) circle (0.09);
  \fill (1.500,0.500) circle (0.09);
  \fill (1.500,1.500) circle (0.09);
  \fill (2.500,0.500) circle (0.09);
  \node[lab] at (2.0,-0.45) {$\gen L_3'$};
\end{tikzpicture}
\;
\begin{tikzpicture}[scale=0.36,baseline={(current bounding box.center)}]
  \draw[gridline] (0,0) grid (4,4);
  \draw[zzf] (1.640,1.175) -- (2.360,1.175);
  \draw[zzf] (1.500,1.315) -- (1.500,2.035);
  \draw[zzf] (2.500,0.315) -- (2.500,1.035);
  \fill[faint] (1.500,1.175) circle (0.09);
  \fill[faint] (1.500,2.175) circle (0.09);
  \fill[faint] (2.500,0.175) circle (0.09);
  \fill[faint] (2.500,1.175) circle (0.09);
  \draw[zzf] (1.965,2.500) -- (2.685,2.500);
  \draw[zzf] (2.965,1.500) -- (3.685,1.500);
  \draw[zzf] (2.825,1.640) -- (2.825,2.360);
  \fill[faint] (1.825,2.500) circle (0.09);
  \fill[faint] (2.825,1.500) circle (0.09);
  \fill[faint] (2.825,2.500) circle (0.09);
  \fill[faint] (3.825,1.500) circle (0.09);
  \draw[zzf] (1.640,2.825) -- (2.360,2.825);
  \draw[zzf] (1.500,2.965) -- (1.500,3.685);
  \draw[zzf] (2.500,1.965) -- (2.500,2.685);
  \fill[faint] (1.500,2.825) circle (0.09);
  \fill[faint] (1.500,3.825) circle (0.09);
  \fill[faint] (2.500,1.825) circle (0.09);
  \fill[faint] (2.500,2.825) circle (0.09);
  \draw[zz] (1.315,1.500) -- (2.035,1.500);
  \draw[zz] (1.175,1.640) -- (1.175,2.360);
  \draw[zz] (0.315,2.500) -- (1.035,2.500);
  \fill (0.175,2.500) circle (0.09);
  \fill (1.175,1.500) circle (0.09);
  \fill (1.175,2.500) circle (0.09);
  \fill (2.175,1.500) circle (0.09);
  \node[lab] at (2.0,-0.45) {$\gen E_3$};
\end{tikzpicture}
\;
\begin{tikzpicture}[scale=0.36,baseline={(current bounding box.center)}]
  \draw[gridline] (0,0) grid (4,4);
  \draw[zzf] (1.279,0.861) -- (1.279,1.581);
  \draw[zzf] (0.419,1.721) -- (1.139,1.721);
  \draw[zzf] (0.279,1.861) -- (0.279,2.581);
  \fill[faint] (0.279,1.721) circle (0.09);
  \fill[faint] (0.279,2.721) circle (0.09);
  \fill[faint] (1.279,0.721) circle (0.09);
  \fill[faint] (1.279,1.721) circle (0.09);
  \draw[zzf] (1.419,3.721) -- (2.139,3.721);
  \draw[zzf] (2.419,2.721) -- (3.139,2.721);
  \draw[zzf] (2.279,2.861) -- (2.279,3.581);
  \fill[faint] (1.279,3.721) circle (0.09);
  \fill[faint] (2.279,2.721) circle (0.09);
  \fill[faint] (2.279,3.721) circle (0.09);
  \fill[faint] (3.279,2.721) circle (0.09);
  \draw[zzf] (3.721,1.419) -- (3.721,2.139);
  \draw[zzf] (2.861,2.279) -- (3.581,2.279);
  \draw[zzf] (2.721,2.419) -- (2.721,3.139);
  \fill[faint] (2.721,2.279) circle (0.09);
  \fill[faint] (2.721,3.279) circle (0.09);
  \fill[faint] (3.721,1.279) circle (0.09);
  \fill[faint] (3.721,2.279) circle (0.09);
  \draw[zz] (0.861,1.279) -- (1.581,1.279);
  \draw[zz] (1.861,0.279) -- (2.581,0.279);
  \draw[zz] (1.721,0.419) -- (1.721,1.139);
  \fill (0.721,1.279) circle (0.09);
  \fill (1.721,0.279) circle (0.09);
  \fill (1.721,1.279) circle (0.09);
  \fill (2.721,0.279) circle (0.09);
  \node[lab] at (2.0,-0.45) {$\gen E_3'$};
\end{tikzpicture}
\;
\begin{tikzpicture}[scale=0.36,baseline={(current bounding box.center)}]
  \draw[gridline] (0,0) grid (4,4);
  \draw[zzf] (0.419,1.721) -- (1.139,1.721);
  \draw[zzf] (0.279,1.861) -- (0.279,2.581);
  \fill[faint] (0.279,1.721) circle (0.09);
  \fill[faint] (0.279,2.721) circle (0.09);
  \fill[faint] (1.279,1.721) circle (0.09);
  \draw[zzf] (3.721,1.419) -- (3.721,2.139);
  \draw[zzf] (2.861,2.279) -- (3.581,2.279);
  \fill[faint] (2.721,2.279) circle (0.09);
  \fill[faint] (3.721,1.279) circle (0.09);
  \fill[faint] (3.721,2.279) circle (0.09);
  \draw[zzf] (1.419,3.721) -- (2.139,3.721);
  \draw[zzf] (2.279,2.861) -- (2.279,3.581);
  \fill[faint] (1.279,3.721) circle (0.09);
  \fill[faint] (2.279,2.721) circle (0.09);
  \fill[faint] (2.279,3.721) circle (0.09);
  \draw[zz] (1.861,0.279) -- (2.581,0.279);
  \draw[zz] (1.721,0.419) -- (1.721,1.139);
  \fill (1.721,0.279) circle (0.09);
  \fill (1.721,1.279) circle (0.09);
  \fill (2.721,0.279) circle (0.09);
  \node[lab] at (2.0,-0.45) {$\os{S^{2,1}_{2}}{3}$};
\end{tikzpicture}
\;
\begin{tikzpicture}[scale=0.36,baseline={(current bounding box.center)}]
  \draw[gridline] (0,0) grid (4,4);
  \draw[zzf] (1.419,1.279) -- (2.139,1.279);
  \draw[zzf] (1.279,1.419) -- (1.279,2.139);
  \fill[faint] (1.279,1.279) circle (0.09);
  \fill[faint] (1.279,2.279) circle (0.09);
  \fill[faint] (2.279,1.279) circle (0.09);
  \draw[zz] (1.861,2.721) -- (2.581,2.721);
  \draw[zz] (2.721,1.861) -- (2.721,2.581);
  \fill (1.721,2.721) circle (0.09);
  \fill (2.721,1.721) circle (0.09);
  \fill (2.721,2.721) circle (0.09);
  \node[lab] at (2.0,-0.45) {$\os{S^{1,1}_{3}}{3}$};
\end{tikzpicture}}
\newcommand{\arLowCb}{%
\begin{tikzpicture}[scale=0.36,baseline={(current bounding box.center)}]
  \draw[gridline] (0,0) grid (4,4);
  \draw[zzf] (1.721,0.419) -- (1.721,1.139);
  \fill[faint] (1.721,0.279) circle (0.09);
  \fill[faint] (1.721,1.279) circle (0.09);
  \draw[zzf] (2.861,2.279) -- (3.581,2.279);
  \fill[faint] (2.721,2.279) circle (0.09);
  \fill[faint] (3.721,2.279) circle (0.09);
  \draw[zzf] (2.279,2.861) -- (2.279,3.581);
  \fill[faint] (2.279,2.721) circle (0.09);
  \fill[faint] (2.279,3.721) circle (0.09);
  \draw[zz] (0.419,1.721) -- (1.139,1.721);
  \fill (0.279,1.721) circle (0.09);
  \fill (1.279,1.721) circle (0.09);
  \node[lab] at (2.0,-0.45) {$\os{S^{0,1}_{1,1}}{3}$};
\end{tikzpicture}
\;
\begin{tikzpicture}[scale=0.36,baseline={(current bounding box.center)}]
  \draw[gridline] (0,0) grid (4,4);
  \draw[zzf] (2.279,0.419) -- (2.279,1.139);
  \fill[faint] (2.279,0.279) circle (0.09);
  \fill[faint] (2.279,1.279) circle (0.09);
  \draw[zzf] (2.861,1.721) -- (3.581,1.721);
  \fill[faint] (2.721,1.721) circle (0.09);
  \fill[faint] (3.721,1.721) circle (0.09);
  \draw[zzf] (1.721,2.861) -- (1.721,3.581);
  \fill[faint] (1.721,2.721) circle (0.09);
  \fill[faint] (1.721,3.721) circle (0.09);
  \draw[zz] (0.419,2.279) -- (1.139,2.279);
  \fill (0.279,2.279) circle (0.09);
  \fill (1.279,2.279) circle (0.09);
  \node[lab] at (2.0,-0.45) {$\os{S^{0,2}_{1,1}}{3}$};
\end{tikzpicture}
\;
\begin{tikzpicture}[scale=0.36,baseline={(current bounding box.center)}]
  \draw[gridline] (0,0) grid (4,4);
  \draw[zzf] (0.500,1.640) -- (0.500,2.360);
  \fill[faint] (0.500,1.500) circle (0.09);
  \fill[faint] (0.500,2.500) circle (0.09);
  \draw[zzf] (1.640,3.500) -- (2.360,3.500);
  \fill[faint] (1.500,3.500) circle (0.09);
  \fill[faint] (2.500,3.500) circle (0.09);
  \draw[zzf] (3.500,1.640) -- (3.500,2.360);
  \fill[faint] (3.500,1.500) circle (0.09);
  \fill[faint] (3.500,2.500) circle (0.09);
  \draw[zz] (1.640,0.500) -- (2.360,0.500);
  \fill (1.500,0.500) circle (0.09);
  \fill (2.500,0.500) circle (0.09);
  \node[lab] at (2.0,-0.45) {$\os{S^{1,0}_{1,1}}{3}$};
\end{tikzpicture}
\;
\begin{tikzpicture}[scale=0.36,baseline={(current bounding box.center)}]
  \draw[gridline] (0,0) grid (4,4);
  \draw[zzf] (1.175,1.640) -- (1.175,2.360);
  \fill[faint] (1.175,1.500) circle (0.09);
  \fill[faint] (1.175,2.500) circle (0.09);
  \draw[zzf] (1.640,2.825) -- (2.360,2.825);
  \fill[faint] (1.500,2.825) circle (0.09);
  \fill[faint] (2.500,2.825) circle (0.09);
  \draw[zzf] (2.825,1.640) -- (2.825,2.360);
  \fill[faint] (2.825,1.500) circle (0.09);
  \fill[faint] (2.825,2.500) circle (0.09);
  \draw[zz] (1.640,1.175) -- (2.360,1.175);
  \fill (1.500,1.175) circle (0.09);
  \fill (2.500,1.175) circle (0.09);
  \node[lab] at (2.0,-0.45) {$\os{S^{1,1}_{1,1}}{3}$};
\end{tikzpicture}}
\newcommand{\arLowD}{%
\begin{tikzpicture}[scale=0.36,baseline={(current bounding box.center)}]
  \draw[gridline] (0,0) grid (5,5);
  \draw[zzf] (1.861,3.721) -- (2.581,3.721);
  \draw[zzf] (1.721,3.861) -- (1.721,4.581);
  \draw[zzf] (2.861,2.721) -- (3.581,2.721);
  \draw[zzf] (2.721,2.861) -- (2.721,3.581);
  \draw[zzf] (3.861,1.721) -- (4.581,1.721);
  \draw[zzf] (3.721,1.861) -- (3.721,2.581);
  \fill[faint] (1.721,3.721) circle (0.09);
  \fill[faint] (1.721,4.721) circle (0.09);
  \fill[faint] (2.721,2.721) circle (0.09);
  \fill[faint] (2.721,3.721) circle (0.09);
  \fill[faint] (3.721,1.721) circle (0.09);
  \fill[faint] (3.721,2.721) circle (0.09);
  \fill[faint] (4.721,1.721) circle (0.09);
  \draw[zz] (1.419,2.279) -- (2.139,2.279);
  \draw[zz] (1.279,2.419) -- (1.279,3.139);
  \draw[zz] (2.419,1.279) -- (3.139,1.279);
  \draw[zz] (2.279,1.419) -- (2.279,2.139);
  \draw[zz] (0.419,3.279) -- (1.139,3.279);
  \draw[zz] (3.279,0.419) -- (3.279,1.139);
  \fill (0.279,3.279) circle (0.09);
  \fill (1.279,2.279) circle (0.09);
  \fill (1.279,3.279) circle (0.09);
  \fill (2.279,1.279) circle (0.09);
  \fill (2.279,2.279) circle (0.09);
  \fill (3.279,0.279) circle (0.09);
  \fill (3.279,1.279) circle (0.09);
  \node[lab] at (2.5,-0.45) {$\gen L_4$};
\end{tikzpicture}
\;
\begin{tikzpicture}[scale=0.36,baseline={(current bounding box.center)}]
  \draw[gridline] (0,0) grid (5,5);
  \draw[zzf] (2.640,3.500) -- (3.360,3.500);
  \draw[zzf] (2.500,3.640) -- (2.500,4.360);
  \draw[zzf] (3.640,2.500) -- (4.360,2.500);
  \draw[zzf] (3.500,2.640) -- (3.500,3.360);
  \draw[zzf] (4.500,1.640) -- (4.500,2.360);
  \draw[zzf] (1.640,4.500) -- (2.360,4.500);
  \fill[faint] (1.500,4.500) circle (0.09);
  \fill[faint] (2.500,3.500) circle (0.09);
  \fill[faint] (2.500,4.500) circle (0.09);
  \fill[faint] (3.500,2.500) circle (0.09);
  \fill[faint] (3.500,3.500) circle (0.09);
  \fill[faint] (4.500,1.500) circle (0.09);
  \fill[faint] (4.500,2.500) circle (0.09);
  \draw[zz] (0.640,2.500) -- (1.360,2.500);
  \draw[zz] (0.500,2.640) -- (0.500,3.360);
  \draw[zz] (1.640,1.500) -- (2.360,1.500);
  \draw[zz] (1.500,1.640) -- (1.500,2.360);
  \draw[zz] (2.640,0.500) -- (3.360,0.500);
  \draw[zz] (2.500,0.640) -- (2.500,1.360);
  \fill (0.500,2.500) circle (0.09);
  \fill (0.500,3.500) circle (0.09);
  \fill (1.500,1.500) circle (0.09);
  \fill (1.500,2.500) circle (0.09);
  \fill (2.500,0.500) circle (0.09);
  \fill (2.500,1.500) circle (0.09);
  \fill (3.500,0.500) circle (0.09);
  \node[lab] at (2.5,-0.45) {$\gen L_4'$};
\end{tikzpicture}
\;
\begin{tikzpicture}[scale=0.36,baseline={(current bounding box.center)}]
  \draw[gridline] (0,0) grid (5,5);
  \draw[zzf] (1.640,2.175) -- (2.360,2.175);
  \draw[zzf] (1.500,2.315) -- (1.500,3.035);
  \draw[zzf] (2.640,1.175) -- (3.360,1.175);
  \draw[zzf] (2.500,1.315) -- (2.500,2.035);
  \draw[zzf] (3.500,0.315) -- (3.500,1.035);
  \fill[faint] (1.500,2.175) circle (0.09);
  \fill[faint] (1.500,3.175) circle (0.09);
  \fill[faint] (2.500,1.175) circle (0.09);
  \fill[faint] (2.500,2.175) circle (0.09);
  \fill[faint] (3.500,0.175) circle (0.09);
  \fill[faint] (3.500,1.175) circle (0.09);
  \draw[zzf] (1.965,3.500) -- (2.685,3.500);
  \draw[zzf] (2.965,2.500) -- (3.685,2.500);
  \draw[zzf] (2.825,2.640) -- (2.825,3.360);
  \draw[zzf] (3.965,1.500) -- (4.685,1.500);
  \draw[zzf] (3.825,1.640) -- (3.825,2.360);
  \fill[faint] (1.825,3.500) circle (0.09);
  \fill[faint] (2.825,2.500) circle (0.09);
  \fill[faint] (2.825,3.500) circle (0.09);
  \fill[faint] (3.825,1.500) circle (0.09);
  \fill[faint] (3.825,2.500) circle (0.09);
  \fill[faint] (4.825,1.500) circle (0.09);
  \draw[zzf] (2.640,2.825) -- (3.360,2.825);
  \draw[zzf] (2.500,2.965) -- (2.500,3.685);
  \draw[zzf] (3.500,1.965) -- (3.500,2.685);
  \draw[zzf] (1.640,3.825) -- (2.360,3.825);
  \draw[zzf] (1.500,3.965) -- (1.500,4.685);
  \fill[faint] (1.500,3.825) circle (0.09);
  \fill[faint] (1.500,4.825) circle (0.09);
  \fill[faint] (2.500,2.825) circle (0.09);
  \fill[faint] (2.500,3.825) circle (0.09);
  \fill[faint] (3.500,1.825) circle (0.09);
  \fill[faint] (3.500,2.825) circle (0.09);
  \draw[zz] (1.315,2.500) -- (2.035,2.500);
  \draw[zz] (1.175,2.640) -- (1.175,3.360);
  \draw[zz] (2.315,1.500) -- (3.035,1.500);
  \draw[zz] (2.175,1.640) -- (2.175,2.360);
  \draw[zz] (0.315,3.500) -- (1.035,3.500);
  \fill (0.175,3.500) circle (0.09);
  \fill (1.175,2.500) circle (0.09);
  \fill (1.175,3.500) circle (0.09);
  \fill (2.175,1.500) circle (0.09);
  \fill (2.175,2.500) circle (0.09);
  \fill (3.175,1.500) circle (0.09);
  \node[lab] at (2.5,-0.45) {$\gen E_4$};
\end{tikzpicture}
\;
\begin{tikzpicture}[scale=0.36,baseline={(current bounding box.center)}]
  \draw[gridline] (0,0) grid (5,5);
  \draw[zzf] (0.419,2.721) -- (1.139,2.721);
  \draw[zzf] (0.279,2.861) -- (0.279,3.581);
  \draw[zzf] (1.419,1.721) -- (2.139,1.721);
  \draw[zzf] (1.279,1.861) -- (1.279,2.581);
  \draw[zzf] (2.279,0.861) -- (2.279,1.581);
  \fill[faint] (0.279,2.721) circle (0.09);
  \fill[faint] (0.279,3.721) circle (0.09);
  \fill[faint] (1.279,1.721) circle (0.09);
  \fill[faint] (1.279,2.721) circle (0.09);
  \fill[faint] (2.279,0.721) circle (0.09);
  \fill[faint] (2.279,1.721) circle (0.09);
  \draw[zzf] (2.419,3.721) -- (3.139,3.721);
  \draw[zzf] (2.279,3.861) -- (2.279,4.581);
  \draw[zzf] (3.419,2.721) -- (4.139,2.721);
  \draw[zzf] (3.279,2.861) -- (3.279,3.581);
  \draw[zzf] (1.419,4.721) -- (2.139,4.721);
  \fill[faint] (1.279,4.721) circle (0.09);
  \fill[faint] (2.279,3.721) circle (0.09);
  \fill[faint] (2.279,4.721) circle (0.09);
  \fill[faint] (3.279,2.721) circle (0.09);
  \fill[faint] (3.279,3.721) circle (0.09);
  \fill[faint] (4.279,2.721) circle (0.09);
  \draw[zzf] (2.861,3.279) -- (3.581,3.279);
  \draw[zzf] (2.721,3.419) -- (2.721,4.139);
  \draw[zzf] (3.861,2.279) -- (4.581,2.279);
  \draw[zzf] (3.721,2.419) -- (3.721,3.139);
  \draw[zzf] (4.721,1.419) -- (4.721,2.139);
  \fill[faint] (2.721,3.279) circle (0.09);
  \fill[faint] (2.721,4.279) circle (0.09);
  \fill[faint] (3.721,2.279) circle (0.09);
  \fill[faint] (3.721,3.279) circle (0.09);
  \fill[faint] (4.721,1.279) circle (0.09);
  \fill[faint] (4.721,2.279) circle (0.09);
  \draw[zz] (0.861,2.279) -- (1.581,2.279);
  \draw[zz] (1.861,1.279) -- (2.581,1.279);
  \draw[zz] (1.721,1.419) -- (1.721,2.139);
  \draw[zz] (2.861,0.279) -- (3.581,0.279);
  \draw[zz] (2.721,0.419) -- (2.721,1.139);
  \fill (0.721,2.279) circle (0.09);
  \fill (1.721,1.279) circle (0.09);
  \fill (1.721,2.279) circle (0.09);
  \fill (2.721,0.279) circle (0.09);
  \fill (2.721,1.279) circle (0.09);
  \fill (3.721,0.279) circle (0.09);
  \node[lab] at (2.5,-0.45) {$\gen E_4'$};
\end{tikzpicture}
\;
\begin{tikzpicture}[scale=0.36,baseline={(current bounding box.center)}]
  \draw[gridline] (0,0) grid (5,5);
  \draw[zzf] (1.279,0.861) -- (1.279,1.581);
  \draw[zzf] (0.419,1.721) -- (1.139,1.721);
  \draw[zzf] (0.279,1.861) -- (0.279,2.581);
  \fill[faint] (0.279,1.721) circle (0.09);
  \fill[faint] (0.279,2.721) circle (0.09);
  \fill[faint] (1.279,0.721) circle (0.09);
  \fill[faint] (1.279,1.721) circle (0.09);
  \draw[zzf] (2.419,4.721) -- (3.139,4.721);
  \draw[zzf] (3.419,3.721) -- (4.139,3.721);
  \draw[zzf] (3.279,3.861) -- (3.279,4.581);
  \fill[faint] (2.279,4.721) circle (0.09);
  \fill[faint] (3.279,3.721) circle (0.09);
  \fill[faint] (3.279,4.721) circle (0.09);
  \fill[faint] (4.279,3.721) circle (0.09);
  \draw[zzf] (3.861,3.279) -- (4.581,3.279);
  \draw[zzf] (3.721,3.419) -- (3.721,4.139);
  \draw[zzf] (4.721,2.419) -- (4.721,3.139);
  \fill[faint] (3.721,3.279) circle (0.09);
  \fill[faint] (3.721,4.279) circle (0.09);
  \fill[faint] (4.721,2.279) circle (0.09);
  \fill[faint] (4.721,3.279) circle (0.09);
  \draw[zz] (0.861,1.279) -- (1.581,1.279);
  \draw[zz] (1.861,0.279) -- (2.581,0.279);
  \draw[zz] (1.721,0.419) -- (1.721,1.139);
  \fill (0.721,1.279) circle (0.09);
  \fill (1.721,0.279) circle (0.09);
  \fill (1.721,1.279) circle (0.09);
  \fill (2.721,0.279) circle (0.09);
  \node[lab] at (2.5,-0.45) {$\gen E_4''$};
\end{tikzpicture}
\;
\begin{tikzpicture}[scale=0.36,baseline={(current bounding box.center)}]
  \draw[gridline] (0,0) grid (5,5);
  \draw[zzf] (1.721,0.419) -- (1.721,1.139);
  \fill[faint] (1.721,0.279) circle (0.09);
  \fill[faint] (1.721,1.279) circle (0.09);
  \draw[zzf] (3.861,3.279) -- (4.581,3.279);
  \fill[faint] (3.721,3.279) circle (0.09);
  \fill[faint] (4.721,3.279) circle (0.09);
  \draw[zzf] (3.279,3.861) -- (3.279,4.581);
  \fill[faint] (3.279,3.721) circle (0.09);
  \fill[faint] (3.279,4.721) circle (0.09);
  \draw[zz] (0.419,1.721) -- (1.139,1.721);
  \fill (0.279,1.721) circle (0.09);
  \fill (1.279,1.721) circle (0.09);
  \node[lab] at (2.5,-0.45) {$\os{S^{0,1}_{1,1}}{4}$};
\end{tikzpicture}}
\newcommand{\arThreeLA}{%
\begin{tikzpicture}[scale=0.4,baseline={(current bounding box.center)}]
  \draw[gridline] (0,0) grid (4,4);
  \draw[zzf] (2.640,2.500) -- (3.360,2.500);
  \draw[zzf] (2.500,2.640) -- (2.500,3.360);
  \fill[faint] (2.500,2.500) circle (0.09);
  \fill[faint] (2.500,3.500) circle (0.09);
  \fill[faint] (3.500,2.500) circle (0.09);
  \draw[zz] (0.640,1.500) -- (1.360,1.500);
  \draw[zz] (1.500,0.640) -- (1.500,1.360);
  \fill (0.500,1.500) circle (0.09);
  \fill (1.500,0.500) circle (0.09);
  \fill (1.500,1.500) circle (0.09);
\end{tikzpicture}}
\newcommand{\arThreeLAs}{%
\begin{tikzpicture}[scale=0.4,baseline={(current bounding box.center)}]
  \draw[gridline] (0,0) grid (4,4);
  \draw[zzf] (1.419,1.279) -- (2.139,1.279);
  \draw[zzf] (1.279,1.419) -- (1.279,2.139);
  \fill[faint] (1.279,1.279) circle (0.09);
  \fill[faint] (1.279,2.279) circle (0.09);
  \fill[faint] (2.279,1.279) circle (0.09);
  \draw[zz] (1.861,2.721) -- (2.581,2.721);
  \draw[zz] (2.721,1.861) -- (2.721,2.581);
  \fill (1.721,2.721) circle (0.09);
  \fill (2.721,1.721) circle (0.09);
  \fill (2.721,2.721) circle (0.09);
\end{tikzpicture}}
\newcommand{\arThreeLB}{%
\begin{tikzpicture}[scale=0.4,baseline={(current bounding box.center)}]
  \draw[gridline] (0,0) grid (4,4);
  \draw[zzf] (1.175,1.640) -- (1.175,2.360);
  \draw[zzf] (0.315,2.500) -- (1.035,2.500);
  \fill[faint] (0.175,2.500) circle (0.09);
  \fill[faint] (1.175,1.500) circle (0.09);
  \fill[faint] (1.175,2.500) circle (0.09);
  \draw[zzf] (2.965,1.500) -- (3.685,1.500);
  \draw[zzf] (2.825,1.640) -- (2.825,2.360);
  \fill[faint] (2.825,1.500) circle (0.09);
  \fill[faint] (2.825,2.500) circle (0.09);
  \fill[faint] (3.825,1.500) circle (0.09);
  \draw[zzf] (1.640,2.825) -- (2.360,2.825);
  \draw[zzf] (1.500,2.965) -- (1.500,3.685);
  \fill[faint] (1.500,2.825) circle (0.09);
  \fill[faint] (1.500,3.825) circle (0.09);
  \fill[faint] (2.500,2.825) circle (0.09);
  \draw[zz] (1.640,1.175) -- (2.360,1.175);
  \draw[zz] (2.500,0.315) -- (2.500,1.035);
  \fill (1.500,1.175) circle (0.09);
  \fill (2.500,0.175) circle (0.09);
  \fill (2.500,1.175) circle (0.09);
\end{tikzpicture}}
\newcommand{\arFourI}{%
\begin{tikzpicture}[scale=0.3,baseline={(current bounding box.center)}]
  \draw[gridline] (0,0) grid (5,5);
  \draw[zzf] (0.500,1.640) -- (0.500,2.360);
  \fill[faint] (0.500,1.500) circle (0.09);
  \fill[faint] (0.500,2.500) circle (0.09);
  \draw[zzf] (2.640,4.500) -- (3.360,4.500);
  \fill[faint] (2.500,4.500) circle (0.09);
  \fill[faint] (3.500,4.500) circle (0.09);
  \draw[zzf] (4.500,2.640) -- (4.500,3.360);
  \fill[faint] (4.500,2.500) circle (0.09);
  \fill[faint] (4.500,3.500) circle (0.09);
  \draw[zz] (1.640,0.500) -- (2.360,0.500);
  \fill (1.500,0.500) circle (0.09);
  \fill (2.500,0.500) circle (0.09);
  \node[lab] at (2.5,-0.45) {$\gen I_{1,0}$};
\end{tikzpicture}
\;
\begin{tikzpicture}[scale=0.3,baseline={(current bounding box.center)}]
  \draw[gridline] (0,0) grid (5,5);
  \draw[zzf] (0.500,2.640) -- (0.500,3.360);
  \fill[faint] (0.500,2.500) circle (0.09);
  \fill[faint] (0.500,3.500) circle (0.09);
  \draw[zzf] (1.640,4.500) -- (2.360,4.500);
  \fill[faint] (1.500,4.500) circle (0.09);
  \fill[faint] (2.500,4.500) circle (0.09);
  \draw[zzf] (4.500,1.640) -- (4.500,2.360);
  \fill[faint] (4.500,1.500) circle (0.09);
  \fill[faint] (4.500,2.500) circle (0.09);
  \draw[zz] (2.640,0.500) -- (3.360,0.500);
  \fill (2.500,0.500) circle (0.09);
  \fill (3.500,0.500) circle (0.09);
  \node[lab] at (2.5,-0.45) {$\gen I_{2,0}$};
\end{tikzpicture}
\;
\begin{tikzpicture}[scale=0.3,baseline={(current bounding box.center)}]
  \draw[gridline] (0,0) grid (5,5);
  \draw[zzf] (1.721,0.419) -- (1.721,1.139);
  \fill[faint] (1.721,0.279) circle (0.09);
  \fill[faint] (1.721,1.279) circle (0.09);
  \draw[zzf] (3.861,3.279) -- (4.581,3.279);
  \fill[faint] (3.721,3.279) circle (0.09);
  \fill[faint] (4.721,3.279) circle (0.09);
  \draw[zzf] (3.279,3.861) -- (3.279,4.581);
  \fill[faint] (3.279,3.721) circle (0.09);
  \fill[faint] (3.279,4.721) circle (0.09);
  \draw[zz] (0.419,1.721) -- (1.139,1.721);
  \fill (0.279,1.721) circle (0.09);
  \fill (1.279,1.721) circle (0.09);
  \node[lab] at (2.5,-0.45) {$\gen I_{0,1}$};
\end{tikzpicture}
\;
\begin{tikzpicture}[scale=0.3,baseline={(current bounding box.center)}]
  \draw[gridline] (0,0) grid (5,5);
  \draw[zzf] (1.279,1.861) -- (1.279,2.581);
  \fill[faint] (1.279,1.721) circle (0.09);
  \fill[faint] (1.279,2.721) circle (0.09);
  \draw[zzf] (2.419,3.721) -- (3.139,3.721);
  \fill[faint] (2.279,3.721) circle (0.09);
  \fill[faint] (3.279,3.721) circle (0.09);
  \draw[zzf] (3.721,2.419) -- (3.721,3.139);
  \fill[faint] (3.721,2.279) circle (0.09);
  \fill[faint] (3.721,3.279) circle (0.09);
  \draw[zz] (1.861,1.279) -- (2.581,1.279);
  \fill (1.721,1.279) circle (0.09);
  \fill (2.721,1.279) circle (0.09);
  \node[lab] at (2.5,-0.45) {$\gen I_{1,1}$};
\end{tikzpicture}
\;
\begin{tikzpicture}[scale=0.3,baseline={(current bounding box.center)}]
  \draw[gridline] (0,0) grid (5,5);
  \draw[zzf] (1.279,2.419) -- (1.279,3.139);
  \fill[faint] (1.279,2.279) circle (0.09);
  \fill[faint] (1.279,3.279) circle (0.09);
  \draw[zzf] (1.861,3.721) -- (2.581,3.721);
  \fill[faint] (1.721,3.721) circle (0.09);
  \fill[faint] (2.721,3.721) circle (0.09);
  \draw[zzf] (3.721,1.861) -- (3.721,2.581);
  \fill[faint] (3.721,1.721) circle (0.09);
  \fill[faint] (3.721,2.721) circle (0.09);
  \draw[zz] (2.419,1.279) -- (3.139,1.279);
  \fill (2.279,1.279) circle (0.09);
  \fill (3.279,1.279) circle (0.09);
  \node[lab] at (2.5,-0.45) {$\gen I_{2,1}$};
\end{tikzpicture}
\;
\begin{tikzpicture}[scale=0.3,baseline={(current bounding box.center)}]
  \draw[gridline] (0,0) grid (5,5);
  \draw[zzf] (0.419,3.279) -- (1.139,3.279);
  \fill[faint] (0.279,3.279) circle (0.09);
  \fill[faint] (1.279,3.279) circle (0.09);
  \draw[zzf] (3.279,0.419) -- (3.279,1.139);
  \fill[faint] (3.279,0.279) circle (0.09);
  \fill[faint] (3.279,1.279) circle (0.09);
  \draw[zzf] (1.721,3.861) -- (1.721,4.581);
  \fill[faint] (1.721,3.721) circle (0.09);
  \fill[faint] (1.721,4.721) circle (0.09);
  \draw[zz] (3.861,1.721) -- (4.581,1.721);
  \fill (3.721,1.721) circle (0.09);
  \fill (4.721,1.721) circle (0.09);
  \node[lab] at (2.5,-0.45) {$\gen I_{3,1}$};
\end{tikzpicture}
\;
\begin{tikzpicture}[scale=0.3,baseline={(current bounding box.center)}]
  \draw[gridline] (0,0) grid (5,5);
  \draw[zzf] (2.500,0.640) -- (2.500,1.360);
  \fill[faint] (2.500,0.500) circle (0.09);
  \fill[faint] (2.500,1.500) circle (0.09);
  \draw[zzf] (3.640,2.500) -- (4.360,2.500);
  \fill[faint] (3.500,2.500) circle (0.09);
  \fill[faint] (4.500,2.500) circle (0.09);
  \draw[zzf] (2.500,3.640) -- (2.500,4.360);
  \fill[faint] (2.500,3.500) circle (0.09);
  \fill[faint] (2.500,4.500) circle (0.09);
  \draw[zz] (0.640,2.500) -- (1.360,2.500);
  \fill (0.500,2.500) circle (0.09);
  \fill (1.500,2.500) circle (0.09);
  \node[lab] at (2.5,-0.45) {$\gen I_{0,2}$};
\end{tikzpicture}
\;
\begin{tikzpicture}[scale=0.3,baseline={(current bounding box.center)}]
  \draw[gridline] (0,0) grid (5,5);
  \draw[zzf] (2.500,1.315) -- (2.500,2.035);
  \fill[faint] (2.500,1.175) circle (0.09);
  \fill[faint] (2.500,2.175) circle (0.09);
  \draw[zzf] (2.965,2.500) -- (3.685,2.500);
  \fill[faint] (2.825,2.500) circle (0.09);
  \fill[faint] (3.825,2.500) circle (0.09);
  \draw[zzf] (2.500,2.965) -- (2.500,3.685);
  \fill[faint] (2.500,2.825) circle (0.09);
  \fill[faint] (2.500,3.825) circle (0.09);
  \draw[zz] (1.315,2.500) -- (2.035,2.500);
  \fill (1.175,2.500) circle (0.09);
  \fill (2.175,2.500) circle (0.09);
  \node[lab] at (2.5,-0.45) {$\gen I_{1,2}$};
\end{tikzpicture}}
\newcommand{\arFourK}{%
\begin{tikzpicture}[scale=0.3,baseline={(current bounding box.center)}]
  \draw[gridline] (0,0) grid (5,5);
  \draw[zzf] (3.640,3.500) -- (4.360,3.500);
  \draw[zzf] (3.500,3.640) -- (3.500,4.360);
  \fill[faint] (3.500,3.500) circle (0.09);
  \fill[faint] (3.500,4.500) circle (0.09);
  \fill[faint] (4.500,3.500) circle (0.09);
  \draw[zz] (0.640,1.500) -- (1.360,1.500);
  \draw[zz] (1.500,0.640) -- (1.500,1.360);
  \fill (0.500,1.500) circle (0.09);
  \fill (1.500,0.500) circle (0.09);
  \fill (1.500,1.500) circle (0.09);
  \node[lab] at (2.5,-0.45) {$\gen K_{0,0}$};
\end{tikzpicture}
\;
\begin{tikzpicture}[scale=0.3,baseline={(current bounding box.center)}]
  \draw[gridline] (0,0) grid (5,5);
  \draw[zzf] (2.861,2.721) -- (3.581,2.721);
  \draw[zzf] (2.721,2.861) -- (2.721,3.581);
  \fill[faint] (2.721,2.721) circle (0.09);
  \fill[faint] (2.721,3.721) circle (0.09);
  \fill[faint] (3.721,2.721) circle (0.09);
  \draw[zz] (1.419,2.279) -- (2.139,2.279);
  \draw[zz] (2.279,1.419) -- (2.279,2.139);
  \fill (1.279,2.279) circle (0.09);
  \fill (2.279,1.279) circle (0.09);
  \fill (2.279,2.279) circle (0.09);
  \node[lab] at (2.5,-0.45) {$\gen K_{1,1}$};
\end{tikzpicture}
\;
\begin{tikzpicture}[scale=0.3,baseline={(current bounding box.center)}]
  \draw[gridline] (0,0) grid (5,5);
  \draw[zzf] (1.640,1.500) -- (2.360,1.500);
  \draw[zzf] (1.500,1.640) -- (1.500,2.360);
  \fill[faint] (1.500,1.500) circle (0.09);
  \fill[faint] (1.500,2.500) circle (0.09);
  \fill[faint] (2.500,1.500) circle (0.09);
  \draw[zz] (2.640,3.500) -- (3.360,3.500);
  \draw[zz] (3.500,2.640) -- (3.500,3.360);
  \fill (2.500,3.500) circle (0.09);
  \fill (3.500,2.500) circle (0.09);
  \fill (3.500,3.500) circle (0.09);
  \node[lab] at (2.5,-0.45) {$\gen K_{2,2}$};
\end{tikzpicture}
\;
\begin{tikzpicture}[scale=0.3,baseline={(current bounding box.center)}]
  \draw[gridline] (0,0) grid (5,5);
  \draw[zzf] (1.861,1.279) -- (2.581,1.279);
  \draw[zzf] (2.721,0.419) -- (2.721,1.139);
  \fill[faint] (1.721,1.279) circle (0.09);
  \fill[faint] (2.721,0.279) circle (0.09);
  \fill[faint] (2.721,1.279) circle (0.09);
  \draw[zzf] (3.861,2.279) -- (4.581,2.279);
  \draw[zzf] (3.721,2.419) -- (3.721,3.139);
  \fill[faint] (3.721,2.279) circle (0.09);
  \fill[faint] (3.721,3.279) circle (0.09);
  \fill[faint] (4.721,2.279) circle (0.09);
  \draw[zzf] (2.419,3.721) -- (3.139,3.721);
  \draw[zzf] (2.279,3.861) -- (2.279,4.581);
  \fill[faint] (2.279,3.721) circle (0.09);
  \fill[faint] (2.279,4.721) circle (0.09);
  \fill[faint] (3.279,3.721) circle (0.09);
  \draw[zz] (1.279,1.861) -- (1.279,2.581);
  \draw[zz] (0.419,2.721) -- (1.139,2.721);
  \fill (0.279,2.721) circle (0.09);
  \fill (1.279,1.721) circle (0.09);
  \fill (1.279,2.721) circle (0.09);
  \node[lab] at (2.5,-0.45) {$\gen K_{0,1}$};
\end{tikzpicture}
\;
\begin{tikzpicture}[scale=0.3,baseline={(current bounding box.center)}]
  \draw[gridline] (0,0) grid (5,5);
  \draw[zzf] (1.315,2.500) -- (2.035,2.500);
  \draw[zzf] (1.175,2.640) -- (1.175,3.360);
  \fill[faint] (1.175,2.500) circle (0.09);
  \fill[faint] (1.175,3.500) circle (0.09);
  \fill[faint] (2.175,2.500) circle (0.09);
  \draw[zzf] (2.640,1.175) -- (3.360,1.175);
  \draw[zzf] (2.500,1.315) -- (2.500,2.035);
  \fill[faint] (2.500,1.175) circle (0.09);
  \fill[faint] (2.500,2.175) circle (0.09);
  \fill[faint] (3.500,1.175) circle (0.09);
  \draw[zzf] (3.825,1.640) -- (3.825,2.360);
  \draw[zzf] (2.965,2.500) -- (3.685,2.500);
  \fill[faint] (2.825,2.500) circle (0.09);
  \fill[faint] (3.825,1.500) circle (0.09);
  \fill[faint] (3.825,2.500) circle (0.09);
  \draw[zz] (1.640,3.825) -- (2.360,3.825);
  \draw[zz] (2.500,2.965) -- (2.500,3.685);
  \fill (1.500,3.825) circle (0.09);
  \fill (2.500,2.825) circle (0.09);
  \fill (2.500,3.825) circle (0.09);
  \node[lab] at (2.5,-0.45) {$\gen K_{1,2}$};
\end{tikzpicture}
\;
\begin{tikzpicture}[scale=0.3,baseline={(current bounding box.center)}]
  \draw[gridline] (0,0) grid (5,5);
  \draw[zzf] (0.419,1.721) -- (1.139,1.721);
  \draw[zzf] (0.279,1.861) -- (0.279,2.581);
  \fill[faint] (0.279,1.721) circle (0.09);
  \fill[faint] (0.279,2.721) circle (0.09);
  \fill[faint] (1.279,1.721) circle (0.09);
  \draw[zzf] (1.861,0.279) -- (2.581,0.279);
  \draw[zzf] (1.721,0.419) -- (1.721,1.139);
  \fill[faint] (1.721,0.279) circle (0.09);
  \fill[faint] (1.721,1.279) circle (0.09);
  \fill[faint] (2.721,0.279) circle (0.09);
  \draw[zzf] (3.861,3.279) -- (4.581,3.279);
  \draw[zzf] (4.721,2.419) -- (4.721,3.139);
  \fill[faint] (3.721,3.279) circle (0.09);
  \fill[faint] (4.721,2.279) circle (0.09);
  \fill[faint] (4.721,3.279) circle (0.09);
  \draw[zz] (2.419,4.721) -- (3.139,4.721);
  \draw[zz] (3.279,3.861) -- (3.279,4.581);
  \fill (2.279,4.721) circle (0.09);
  \fill (3.279,3.721) circle (0.09);
  \fill (3.279,4.721) circle (0.09);
  \node[lab] at (2.5,-0.45) {$\gen K_{2,3}$};
\end{tikzpicture}
\;
\begin{tikzpicture}[scale=0.3,baseline={(current bounding box.center)}]
  \draw[gridline] (0,0) grid (5,5);
  \draw[zzf] (2.419,1.279) -- (3.139,1.279);
  \draw[zzf] (3.279,0.419) -- (3.279,1.139);
  \fill[faint] (2.279,1.279) circle (0.09);
  \fill[faint] (3.279,0.279) circle (0.09);
  \fill[faint] (3.279,1.279) circle (0.09);
  \draw[zzf] (3.861,1.721) -- (4.581,1.721);
  \draw[zzf] (3.721,1.861) -- (3.721,2.581);
  \fill[faint] (3.721,1.721) circle (0.09);
  \fill[faint] (3.721,2.721) circle (0.09);
  \fill[faint] (4.721,1.721) circle (0.09);
  \draw[zzf] (1.861,3.721) -- (2.581,3.721);
  \draw[zzf] (1.721,3.861) -- (1.721,4.581);
  \fill[faint] (1.721,3.721) circle (0.09);
  \fill[faint] (1.721,4.721) circle (0.09);
  \fill[faint] (2.721,3.721) circle (0.09);
  \draw[zz] (1.279,2.419) -- (1.279,3.139);
  \draw[zz] (0.419,3.279) -- (1.139,3.279);
  \fill (0.279,3.279) circle (0.09);
  \fill (1.279,2.279) circle (0.09);
  \fill (1.279,3.279) circle (0.09);
  \node[lab] at (2.5,-0.45) {$\gen K_{0,2}$};
\end{tikzpicture}
\;
\begin{tikzpicture}[scale=0.3,baseline={(current bounding box.center)}]
  \draw[gridline] (0,0) grid (5,5);
  \draw[zzf] (0.640,2.500) -- (1.360,2.500);
  \draw[zzf] (0.500,2.640) -- (0.500,3.360);
  \fill[faint] (0.500,2.500) circle (0.09);
  \fill[faint] (0.500,3.500) circle (0.09);
  \fill[faint] (1.500,2.500) circle (0.09);
  \draw[zzf] (2.640,0.500) -- (3.360,0.500);
  \draw[zzf] (2.500,0.640) -- (2.500,1.360);
  \fill[faint] (2.500,0.500) circle (0.09);
  \fill[faint] (2.500,1.500) circle (0.09);
  \fill[faint] (3.500,0.500) circle (0.09);
  \draw[zzf] (3.640,2.500) -- (4.360,2.500);
  \draw[zzf] (4.500,1.640) -- (4.500,2.360);
  \fill[faint] (3.500,2.500) circle (0.09);
  \fill[faint] (4.500,1.500) circle (0.09);
  \fill[faint] (4.500,2.500) circle (0.09);
  \draw[zz] (2.500,3.640) -- (2.500,4.360);
  \draw[zz] (1.640,4.500) -- (2.360,4.500);
  \fill (1.500,4.500) circle (0.09);
  \fill (2.500,3.500) circle (0.09);
  \fill (2.500,4.500) circle (0.09);
  \node[lab] at (2.5,-0.45) {$\gen K_{1,3}$};
\end{tikzpicture}}
\newcommand{\arFourO}{%
\begin{tikzpicture}[scale=0.3,baseline={(current bounding box.center)}]
  \draw[gridline] (0,0) grid (5,5);
  \draw[zzf] (1.279,0.861) -- (1.279,1.581);
  \draw[zzf] (0.419,1.721) -- (1.139,1.721);
  \draw[zzf] (0.279,1.861) -- (0.279,2.581);
  \fill[faint] (0.279,1.721) circle (0.09);
  \fill[faint] (0.279,2.721) circle (0.09);
  \fill[faint] (1.279,0.721) circle (0.09);
  \fill[faint] (1.279,1.721) circle (0.09);
  \draw[zzf] (2.419,4.721) -- (3.139,4.721);
  \draw[zzf] (3.419,3.721) -- (4.139,3.721);
  \draw[zzf] (3.279,3.861) -- (3.279,4.581);
  \fill[faint] (2.279,4.721) circle (0.09);
  \fill[faint] (3.279,3.721) circle (0.09);
  \fill[faint] (3.279,4.721) circle (0.09);
  \fill[faint] (4.279,3.721) circle (0.09);
  \draw[zzf] (3.861,3.279) -- (4.581,3.279);
  \draw[zzf] (3.721,3.419) -- (3.721,4.139);
  \draw[zzf] (4.721,2.419) -- (4.721,3.139);
  \fill[faint] (3.721,3.279) circle (0.09);
  \fill[faint] (3.721,4.279) circle (0.09);
  \fill[faint] (4.721,2.279) circle (0.09);
  \fill[faint] (4.721,3.279) circle (0.09);
  \draw[zz] (0.861,1.279) -- (1.581,1.279);
  \draw[zz] (1.861,0.279) -- (2.581,0.279);
  \draw[zz] (1.721,0.419) -- (1.721,1.139);
  \fill (0.721,1.279) circle (0.09);
  \fill (1.721,0.279) circle (0.09);
  \fill (1.721,1.279) circle (0.09);
  \fill (2.721,0.279) circle (0.09);
  \node[lab] at (2.5,-0.45) {$\gen O_1$};
\end{tikzpicture}
\;
\begin{tikzpicture}[scale=0.3,baseline={(current bounding box.center)}]
  \draw[gridline] (0,0) grid (5,5);
  \draw[zzf] (1.861,1.279) -- (2.581,1.279);
  \draw[zzf] (1.721,1.419) -- (1.721,2.139);
  \draw[zzf] (2.721,0.419) -- (2.721,1.139);
  \fill[faint] (1.721,1.279) circle (0.09);
  \fill[faint] (1.721,2.279) circle (0.09);
  \fill[faint] (2.721,0.279) circle (0.09);
  \fill[faint] (2.721,1.279) circle (0.09);
  \draw[zzf] (2.861,3.279) -- (3.581,3.279);
  \draw[zzf] (3.861,2.279) -- (4.581,2.279);
  \draw[zzf] (3.721,2.419) -- (3.721,3.139);
  \fill[faint] (2.721,3.279) circle (0.09);
  \fill[faint] (3.721,2.279) circle (0.09);
  \fill[faint] (3.721,3.279) circle (0.09);
  \fill[faint] (4.721,2.279) circle (0.09);
  \draw[zzf] (2.419,3.721) -- (3.139,3.721);
  \draw[zzf] (2.279,3.861) -- (2.279,4.581);
  \draw[zzf] (3.279,2.861) -- (3.279,3.581);
  \fill[faint] (2.279,3.721) circle (0.09);
  \fill[faint] (2.279,4.721) circle (0.09);
  \fill[faint] (3.279,2.721) circle (0.09);
  \fill[faint] (3.279,3.721) circle (0.09);
  \draw[zz] (1.419,1.721) -- (2.139,1.721);
  \draw[zz] (1.279,1.861) -- (1.279,2.581);
  \draw[zz] (0.419,2.721) -- (1.139,2.721);
  \fill (0.279,2.721) circle (0.09);
  \fill (1.279,1.721) circle (0.09);
  \fill (1.279,2.721) circle (0.09);
  \fill (2.279,1.721) circle (0.09);
  \node[lab] at (2.5,-0.45) {$\gen O_2$};
\end{tikzpicture}
\;
\begin{tikzpicture}[scale=0.3,baseline={(current bounding box.center)}]
  \draw[gridline] (0,0) grid (5,5);
  \draw[zzf] (2.640,1.175) -- (3.360,1.175);
  \draw[zzf] (2.500,1.315) -- (2.500,2.035);
  \draw[zzf] (3.500,0.315) -- (3.500,1.035);
  \fill[faint] (2.500,1.175) circle (0.09);
  \fill[faint] (2.500,2.175) circle (0.09);
  \fill[faint] (3.500,0.175) circle (0.09);
  \fill[faint] (3.500,1.175) circle (0.09);
  \draw[zzf] (3.965,1.500) -- (4.685,1.500);
  \draw[zzf] (3.825,1.640) -- (3.825,2.360);
  \draw[zzf] (2.965,2.500) -- (3.685,2.500);
  \fill[faint] (2.825,2.500) circle (0.09);
  \fill[faint] (3.825,1.500) circle (0.09);
  \fill[faint] (3.825,2.500) circle (0.09);
  \fill[faint] (4.825,1.500) circle (0.09);
  \draw[zzf] (1.640,3.825) -- (2.360,3.825);
  \draw[zzf] (1.500,3.965) -- (1.500,4.685);
  \draw[zzf] (2.500,2.965) -- (2.500,3.685);
  \fill[faint] (1.500,3.825) circle (0.09);
  \fill[faint] (1.500,4.825) circle (0.09);
  \fill[faint] (2.500,2.825) circle (0.09);
  \fill[faint] (2.500,3.825) circle (0.09);
  \draw[zz] (1.315,2.500) -- (2.035,2.500);
  \draw[zz] (1.175,2.640) -- (1.175,3.360);
  \draw[zz] (0.315,3.500) -- (1.035,3.500);
  \fill (0.175,3.500) circle (0.09);
  \fill (1.175,2.500) circle (0.09);
  \fill (1.175,3.500) circle (0.09);
  \fill (2.175,2.500) circle (0.09);
  \node[lab] at (2.5,-0.45) {$\gen O_3$};
\end{tikzpicture}
\;
\begin{tikzpicture}[scale=0.3,baseline={(current bounding box.center)}]
  \draw[gridline] (0,0) grid (5,5);
  \draw[zzf] (1.279,1.861) -- (1.279,2.581);
  \draw[zzf] (0.419,2.721) -- (1.139,2.721);
  \draw[zzf] (0.279,2.861) -- (0.279,3.581);
  \fill[faint] (0.279,2.721) circle (0.09);
  \fill[faint] (0.279,3.721) circle (0.09);
  \fill[faint] (1.279,1.721) circle (0.09);
  \fill[faint] (1.279,2.721) circle (0.09);
  \draw[zzf] (2.419,3.721) -- (3.139,3.721);
  \draw[zzf] (2.279,3.861) -- (2.279,4.581);
  \draw[zzf] (1.419,4.721) -- (2.139,4.721);
  \fill[faint] (1.279,4.721) circle (0.09);
  \fill[faint] (2.279,3.721) circle (0.09);
  \fill[faint] (2.279,4.721) circle (0.09);
  \fill[faint] (3.279,3.721) circle (0.09);
  \draw[zzf] (3.861,2.279) -- (4.581,2.279);
  \draw[zzf] (3.721,2.419) -- (3.721,3.139);
  \draw[zzf] (4.721,1.419) -- (4.721,2.139);
  \fill[faint] (3.721,2.279) circle (0.09);
  \fill[faint] (3.721,3.279) circle (0.09);
  \fill[faint] (4.721,1.279) circle (0.09);
  \fill[faint] (4.721,2.279) circle (0.09);
  \draw[zz] (1.861,1.279) -- (2.581,1.279);
  \draw[zz] (2.861,0.279) -- (3.581,0.279);
  \draw[zz] (2.721,0.419) -- (2.721,1.139);
  \fill (1.721,1.279) circle (0.09);
  \fill (2.721,0.279) circle (0.09);
  \fill (2.721,1.279) circle (0.09);
  \fill (3.721,0.279) circle (0.09);
  \node[lab] at (2.5,-0.45) {$\gen O_4$};
\end{tikzpicture}
\;
\begin{tikzpicture}[scale=0.3,baseline={(current bounding box.center)}]
  \draw[gridline] (0,0) grid (5,5);
  \draw[zzf] (1.315,2.500) -- (2.035,2.500);
  \draw[zzf] (1.175,2.640) -- (1.175,3.360);
  \draw[zzf] (2.175,1.640) -- (2.175,2.360);
  \fill[faint] (1.175,2.500) circle (0.09);
  \fill[faint] (1.175,3.500) circle (0.09);
  \fill[faint] (2.175,1.500) circle (0.09);
  \fill[faint] (2.175,2.500) circle (0.09);
  \draw[zzf] (1.640,3.825) -- (2.360,3.825);
  \draw[zzf] (2.640,2.825) -- (3.360,2.825);
  \draw[zzf] (2.500,2.965) -- (2.500,3.685);
  \fill[faint] (1.500,3.825) circle (0.09);
  \fill[faint] (2.500,2.825) circle (0.09);
  \fill[faint] (2.500,3.825) circle (0.09);
  \fill[faint] (3.500,2.825) circle (0.09);
  \draw[zzf] (3.825,1.640) -- (3.825,2.360);
  \draw[zzf] (2.965,2.500) -- (3.685,2.500);
  \draw[zzf] (2.825,2.640) -- (2.825,3.360);
  \fill[faint] (2.825,2.500) circle (0.09);
  \fill[faint] (2.825,3.500) circle (0.09);
  \fill[faint] (3.825,1.500) circle (0.09);
  \fill[faint] (3.825,2.500) circle (0.09);
  \draw[zz] (1.640,2.175) -- (2.360,2.175);
  \draw[zz] (2.640,1.175) -- (3.360,1.175);
  \draw[zz] (2.500,1.315) -- (2.500,2.035);
  \fill (1.500,2.175) circle (0.09);
  \fill (2.500,1.175) circle (0.09);
  \fill (2.500,2.175) circle (0.09);
  \fill (3.500,1.175) circle (0.09);
  \node[lab] at (2.5,-0.45) {$\gen O_5$};
\end{tikzpicture}}
\newcommand{\arFourP}{%
\begin{tikzpicture}[scale=0.3,baseline={(current bounding box.center)}]
  \draw[gridline] (0,0) grid (5,5);
  \draw[zzf] (2.640,3.500) -- (3.360,3.500);
  \draw[zzf] (2.500,3.640) -- (2.500,4.360);
  \draw[zzf] (3.640,2.500) -- (4.360,2.500);
  \draw[zzf] (3.500,2.640) -- (3.500,3.360);
  \fill[faint] (2.500,3.500) circle (0.09);
  \fill[faint] (2.500,4.500) circle (0.09);
  \fill[faint] (3.500,2.500) circle (0.09);
  \fill[faint] (3.500,3.500) circle (0.09);
  \fill[faint] (4.500,2.500) circle (0.09);
  \draw[zz] (0.640,2.500) -- (1.360,2.500);
  \draw[zz] (1.640,1.500) -- (2.360,1.500);
  \draw[zz] (1.500,1.640) -- (1.500,2.360);
  \draw[zz] (2.500,0.640) -- (2.500,1.360);
  \fill (0.500,2.500) circle (0.09);
  \fill (1.500,1.500) circle (0.09);
  \fill (1.500,2.500) circle (0.09);
  \fill (2.500,0.500) circle (0.09);
  \fill (2.500,1.500) circle (0.09);
  \node[lab] at (2.5,-0.45) {$\gen P_{0,0}$};
\end{tikzpicture}
\;
\begin{tikzpicture}[scale=0.3,baseline={(current bounding box.center)}]
  \draw[gridline] (0,0) grid (5,5);
  \draw[zzf] (1.419,2.279) -- (2.139,2.279);
  \draw[zzf] (1.279,2.419) -- (1.279,3.139);
  \draw[zzf] (2.419,1.279) -- (3.139,1.279);
  \draw[zzf] (2.279,1.419) -- (2.279,2.139);
  \fill[faint] (1.279,2.279) circle (0.09);
  \fill[faint] (1.279,3.279) circle (0.09);
  \fill[faint] (2.279,1.279) circle (0.09);
  \fill[faint] (2.279,2.279) circle (0.09);
  \fill[faint] (3.279,1.279) circle (0.09);
  \draw[zz] (2.861,2.721) -- (3.581,2.721);
  \draw[zz] (2.721,2.861) -- (2.721,3.581);
  \draw[zz] (3.721,1.861) -- (3.721,2.581);
  \draw[zz] (1.861,3.721) -- (2.581,3.721);
  \fill (1.721,3.721) circle (0.09);
  \fill (2.721,2.721) circle (0.09);
  \fill (2.721,3.721) circle (0.09);
  \fill (3.721,1.721) circle (0.09);
  \fill (3.721,2.721) circle (0.09);
  \node[lab] at (2.5,-0.45) {$\gen P_{1,1}$};
\end{tikzpicture}
\;
\begin{tikzpicture}[scale=0.3,baseline={(current bounding box.center)}]
  \draw[gridline] (0,0) grid (5,5);
  \draw[zzf] (0.640,1.500) -- (1.360,1.500);
  \draw[zzf] (0.500,1.640) -- (0.500,2.360);
  \draw[zzf] (1.640,0.500) -- (2.360,0.500);
  \draw[zzf] (1.500,0.640) -- (1.500,1.360);
  \fill[faint] (0.500,1.500) circle (0.09);
  \fill[faint] (0.500,2.500) circle (0.09);
  \fill[faint] (1.500,0.500) circle (0.09);
  \fill[faint] (1.500,1.500) circle (0.09);
  \fill[faint] (2.500,0.500) circle (0.09);
  \draw[zz] (2.640,4.500) -- (3.360,4.500);
  \draw[zz] (3.640,3.500) -- (4.360,3.500);
  \draw[zz] (3.500,3.640) -- (3.500,4.360);
  \draw[zz] (4.500,2.640) -- (4.500,3.360);
  \fill (2.500,4.500) circle (0.09);
  \fill (3.500,3.500) circle (0.09);
  \fill (3.500,4.500) circle (0.09);
  \fill (4.500,2.500) circle (0.09);
  \fill (4.500,3.500) circle (0.09);
  \node[lab] at (2.5,-0.45) {$\gen P_{2,2}$};
\end{tikzpicture}
\;
\begin{tikzpicture}[scale=0.3,baseline={(current bounding box.center)}]
  \draw[gridline] (0,0) grid (5,5);
  \draw[zzf] (1.640,2.175) -- (2.360,2.175);
  \draw[zzf] (2.640,1.175) -- (3.360,1.175);
  \draw[zzf] (2.500,1.315) -- (2.500,2.035);
  \draw[zzf] (3.500,0.315) -- (3.500,1.035);
  \fill[faint] (1.500,2.175) circle (0.09);
  \fill[faint] (2.500,1.175) circle (0.09);
  \fill[faint] (2.500,2.175) circle (0.09);
  \fill[faint] (3.500,0.175) circle (0.09);
  \fill[faint] (3.500,1.175) circle (0.09);
  \draw[zzf] (2.965,2.500) -- (3.685,2.500);
  \draw[zzf] (2.825,2.640) -- (2.825,3.360);
  \draw[zzf] (3.965,1.500) -- (4.685,1.500);
  \draw[zzf] (3.825,1.640) -- (3.825,2.360);
  \fill[faint] (2.825,2.500) circle (0.09);
  \fill[faint] (2.825,3.500) circle (0.09);
  \fill[faint] (3.825,1.500) circle (0.09);
  \fill[faint] (3.825,2.500) circle (0.09);
  \fill[faint] (4.825,1.500) circle (0.09);
  \draw[zzf] (2.640,2.825) -- (3.360,2.825);
  \draw[zzf] (2.500,2.965) -- (2.500,3.685);
  \draw[zzf] (1.640,3.825) -- (2.360,3.825);
  \draw[zzf] (1.500,3.965) -- (1.500,4.685);
  \fill[faint] (1.500,3.825) circle (0.09);
  \fill[faint] (1.500,4.825) circle (0.09);
  \fill[faint] (2.500,2.825) circle (0.09);
  \fill[faint] (2.500,3.825) circle (0.09);
  \fill[faint] (3.500,2.825) circle (0.09);
  \draw[zz] (1.315,2.500) -- (2.035,2.500);
  \draw[zz] (1.175,2.640) -- (1.175,3.360);
  \draw[zz] (2.175,1.640) -- (2.175,2.360);
  \draw[zz] (0.315,3.500) -- (1.035,3.500);
  \fill (0.175,3.500) circle (0.09);
  \fill (1.175,2.500) circle (0.09);
  \fill (1.175,3.500) circle (0.09);
  \fill (2.175,1.500) circle (0.09);
  \fill (2.175,2.500) circle (0.09);
  \node[lab] at (2.5,-0.45) {$\gen P_{0,1}$};
\end{tikzpicture}
\;
\begin{tikzpicture}[scale=0.3,baseline={(current bounding box.center)}]
  \draw[gridline] (0,0) grid (5,5);
  \draw[zzf] (0.419,2.721) -- (1.139,2.721);
  \draw[zzf] (0.279,2.861) -- (0.279,3.581);
  \draw[zzf] (1.419,1.721) -- (2.139,1.721);
  \draw[zzf] (1.279,1.861) -- (1.279,2.581);
  \fill[faint] (0.279,2.721) circle (0.09);
  \fill[faint] (0.279,3.721) circle (0.09);
  \fill[faint] (1.279,1.721) circle (0.09);
  \fill[faint] (1.279,2.721) circle (0.09);
  \fill[faint] (2.279,1.721) circle (0.09);
  \draw[zzf] (1.861,1.279) -- (2.581,1.279);
  \draw[zzf] (1.721,1.419) -- (1.721,2.139);
  \draw[zzf] (2.861,0.279) -- (3.581,0.279);
  \draw[zzf] (2.721,0.419) -- (2.721,1.139);
  \fill[faint] (1.721,1.279) circle (0.09);
  \fill[faint] (1.721,2.279) circle (0.09);
  \fill[faint] (2.721,0.279) circle (0.09);
  \fill[faint] (2.721,1.279) circle (0.09);
  \fill[faint] (3.721,0.279) circle (0.09);
  \draw[zzf] (2.861,3.279) -- (3.581,3.279);
  \draw[zzf] (3.861,2.279) -- (4.581,2.279);
  \draw[zzf] (3.721,2.419) -- (3.721,3.139);
  \draw[zzf] (4.721,1.419) -- (4.721,2.139);
  \fill[faint] (2.721,3.279) circle (0.09);
  \fill[faint] (3.721,2.279) circle (0.09);
  \fill[faint] (3.721,3.279) circle (0.09);
  \fill[faint] (4.721,1.279) circle (0.09);
  \fill[faint] (4.721,2.279) circle (0.09);
  \draw[zz] (2.419,3.721) -- (3.139,3.721);
  \draw[zz] (2.279,3.861) -- (2.279,4.581);
  \draw[zz] (3.279,2.861) -- (3.279,3.581);
  \draw[zz] (1.419,4.721) -- (2.139,4.721);
  \fill (1.279,4.721) circle (0.09);
  \fill (2.279,3.721) circle (0.09);
  \fill (2.279,4.721) circle (0.09);
  \fill (3.279,2.721) circle (0.09);
  \fill (3.279,3.721) circle (0.09);
  \node[lab] at (2.5,-0.45) {$\gen P_{1,2}$};
\end{tikzpicture}}
\newcommand{\arBoxNotation}{%
\begin{tikzpicture}[scale=0.42,baseline={(current bounding box.center)}]
  \fill[corner] (0,7) rectangle (1,8);
  \fill[corner] (7,0) rectangle (8,1);
  \draw[gridline] (0,0) grid (8,8);
  \draw[zz] (3.640,4.500) -- (4.360,4.500);
  \draw[zz] (3.500,4.640) -- (3.500,5.360);
  \draw[zz] (1.640,6.500) -- (2.360,6.500);
  \draw[zz] (2.640,5.500) -- (3.360,5.500);
  \draw[zz] (2.500,5.640) -- (2.500,6.360);
  \fill (1.500,6.500) circle (0.09);
  \fill (2.500,5.500) circle (0.09);
  \fill (2.500,6.500) circle (0.09);
  \fill (3.500,4.500) circle (0.09);
  \fill (3.500,5.500) circle (0.09);
  \fill (4.500,4.500) circle (0.09);
  \draw[gray, dashed, line width=0.4pt] (1,4) rectangle (5,7);
  \node[lab] at (1.5,5.5) {$T$};
  \node[lab] at (4.5,5.5) {$E$};
  \draw[|<->|, line width=0.3pt] (1.5,7.45) -- node[lab, above] {$w$} (4.5,7.45);
  \draw[|<->|, line width=0.3pt] (5.6,4.5) -- node[lab, right] {$h$} (5.6,6.5);
  \draw[alt, densely dotted] (0.5,7.5) -- (0.5,6.5) -- (1.34,6.5);
  \node[lab, anchor=south, text=blue!70!black] at (0.5,7.95) {$\delta_T$};
  \draw[alt, densely dotted] (7.5,0.5) -- (4.5,0.5) -- (4.5,4.34);
  \node[lab, anchor=west, text=blue!70!black] at (4.6,2.5) {$\delta_E$};
  \node[axis] at (0.5,-0.35) {$0$}; \node[axis] at (7.5,-0.35) {$n$};
  \node[axis] at (-0.35,0.5) {$0$}; \node[axis] at (-0.35,7.5) {$n$};
\end{tikzpicture}}
\newcommand{\arEnSingle}{%
\begin{tikzpicture}[scale=0.3,baseline={(current bounding box.center)}]
  \schemgrid
  \draw[zz] (0.640,7.500) -- (1.360,7.500);
  \draw[zz] (1.500,7.360) -- (1.500,6.640);
  \draw[zz] (1.640,6.500) -- (2.360,6.500);
  \draw[zz] (2.500,6.360) -- (2.500,5.640);
  \draw[zz] (2.640,5.500) -- (3.360,5.500);
  \draw[zz] (3.500,5.360) -- (3.500,5.000);
  \draw[zz, dotted] (3.500,5.000) -- (3.500,4.500);
  \draw[zz, dotted] (3.500,4.500) -- (4.500,4.500);
  \draw[zz, dotted] (4.500,4.500) -- (4.500,3.500);
  \draw[zz, dotted] (4.500,3.500) -- (5.000,3.500);
  \draw[zz] (5.000,3.500) -- (5.360,3.500);
  \draw[zz] (5.500,3.360) -- (5.500,2.640);
  \draw[zz] (5.640,2.500) -- (6.360,2.500);
  \draw[zz] (6.500,2.360) -- (6.500,1.640);
  \draw[zz] (6.640,1.500) -- (7.360,1.500);
  \fill (0.500,7.500) circle (0.09);
  \fill (1.500,7.500) circle (0.09);
  \fill (1.500,6.500) circle (0.09);
  \fill (2.500,6.500) circle (0.09);
  \fill (2.500,5.500) circle (0.09);
  \fill (3.500,5.500) circle (0.09);
  \fill (5.500,3.500) circle (0.09);
  \fill (5.500,2.500) circle (0.09);
  \fill (6.500,2.500) circle (0.09);
  \fill (6.500,1.500) circle (0.09);
  \fill (7.500,1.500) circle (0.09);
\end{tikzpicture}}
\newcommand{\arEpnSingle}{%
\begin{tikzpicture}[scale=0.3,baseline={(current bounding box.center)}]
  \schemgrid
  \draw[zz] (0.640,6.500) -- (1.360,6.500);
  \draw[zz] (1.500,6.360) -- (1.500,5.640);
  \draw[zz] (1.640,5.500) -- (2.360,5.500);
  \draw[zz] (2.500,5.360) -- (2.500,5.000);
  \draw[zz, dotted] (2.500,5.000) -- (2.500,4.500);
  \draw[zz, dotted] (2.500,4.500) -- (4.500,4.500);
  \draw[zz, dotted] (4.500,4.500) -- (4.500,2.500);
  \draw[zz, dotted] (4.500,2.500) -- (5.000,2.500);
  \draw[zz] (5.000,2.500) -- (5.360,2.500);
  \draw[zz] (5.500,2.360) -- (5.500,1.640);
  \draw[zz] (5.640,1.500) -- (6.360,1.500);
  \draw[zz] (6.500,1.360) -- (6.500,0.640);
  \draw[zz] (6.640,0.500) -- (7.360,0.500);
  \fill (0.500,6.500) circle (0.09);
  \fill (1.500,6.500) circle (0.09);
  \fill (1.500,5.500) circle (0.09);
  \fill (2.500,5.500) circle (0.09);
  \fill (5.500,2.500) circle (0.09);
  \fill (5.500,1.500) circle (0.09);
  \fill (6.500,1.500) circle (0.09);
  \fill (6.500,0.500) circle (0.09);
  \fill (7.500,0.500) circle (0.09);
\end{tikzpicture}}
\newcommand{\arMnSingle}{%
\begin{tikzpicture}[scale=0.3,baseline={(current bounding box.center)}]
  \schemgrid
  \draw[zz] (0.500,7.360) -- (0.500,6.640);
  \draw[zz] (0.640,6.500) -- (1.360,6.500);
  \draw[zz] (1.500,6.360) -- (1.500,5.640);
  \draw[zz] (1.640,5.500) -- (2.360,5.500);
  \draw[zz] (2.500,5.360) -- (2.500,5.000);
  \draw[zz, dotted] (2.500,5.000) -- (2.500,4.500);
  \draw[zz, dotted] (2.500,4.500) -- (4.500,4.500);
  \draw[zz, dotted] (4.500,4.500) -- (4.500,2.500);
  \draw[zz, dotted] (4.500,2.500) -- (5.000,2.500);
  \draw[zz] (5.000,2.500) -- (5.360,2.500);
  \draw[zz] (5.500,2.360) -- (5.500,1.640);
  \draw[zz] (5.640,1.500) -- (6.360,1.500);
  \draw[zz] (6.500,1.360) -- (6.500,0.640);
  \draw[zz] (6.640,0.500) -- (7.360,0.500);
  \fill (0.500,7.500) circle (0.09);
  \fill (0.500,6.500) circle (0.09);
  \fill (1.500,6.500) circle (0.09);
  \fill (1.500,5.500) circle (0.09);
  \fill (2.500,5.500) circle (0.09);
  \fill (5.500,2.500) circle (0.09);
  \fill (5.500,1.500) circle (0.09);
  \fill (6.500,1.500) circle (0.09);
  \fill (6.500,0.500) circle (0.09);
  \fill (7.500,0.500) circle (0.09);
\end{tikzpicture}}

\newcommand{\zbA}{\begin{tikzpicture}[scale=0.4,baseline={(current bounding box.center)}]
  \draw[gridline] (0,0) grid (2,2);
  \fill[faint] (1.500,1.500) circle (0.09);
  \fill (0.500,0.500) circle (0.09);
\end{tikzpicture}}
\newcommand{\zbB}{\begin{tikzpicture}[scale=0.4,baseline={(current bounding box.center)}]
  \draw[gridline] (0,0) grid (2,2);
  \fill[faint] (0.500,1.500) circle (0.09);
  \fill (1.500,0.500) circle (0.09);
\end{tikzpicture}}
\newcommand{\zbC}{\begin{tikzpicture}[scale=0.4,baseline={(current bounding box.center)}]
  \draw[gridline] (0,0) grid (3,3);
  \fill (1.500,1.500) circle (0.09);
\end{tikzpicture}}
\newcommand{\zbL}{\begin{tikzpicture}[scale=0.4,baseline={(current bounding box.center)}]
  \draw[gridline] (0,0) grid (3,3);
  \draw[zzf] (1.861,1.721) -- (2.581,1.721);
  \draw[zzf] (1.721,1.861) -- (1.721,2.581);
  \fill[faint] (1.721,1.721) circle (0.09);
  \fill[faint] (1.721,2.721) circle (0.09);
  \fill[faint] (2.721,1.721) circle (0.09);
  \draw[zz] (0.419,1.279) -- (1.139,1.279);
  \draw[zz] (1.279,0.419) -- (1.279,1.139);
  \fill (0.279,1.279) circle (0.09);
  \fill (1.279,0.279) circle (0.09);
  \fill (1.279,1.279) circle (0.09);
\end{tikzpicture}}

\newcommand{\zbExW}{\begin{tikzpicture}[scale=0.4,baseline={(current bounding box.center)}]
  \draw[gridline] (0,0) grid (4,4);
  \draw[zzf] (1.279,0.861) -- (1.279,1.581);
  \draw[zzf] (0.419,1.721) -- (1.139,1.721);
  \draw[zzf] (0.279,1.861) -- (0.279,2.581);
  \fill[faint] (0.279,1.721) circle (0.09);
  \fill[faint] (0.279,2.721) circle (0.09);
  \fill[faint] (1.279,0.721) circle (0.09);
  \fill[faint] (1.279,1.721) circle (0.09);
  \draw[zzf] (1.419,3.721) -- (2.139,3.721);
  \draw[zzf] (2.419,2.721) -- (3.139,2.721);
  \draw[zzf] (2.279,2.861) -- (2.279,3.581);
  \fill[faint] (1.279,3.721) circle (0.09);
  \fill[faint] (2.279,2.721) circle (0.09);
  \fill[faint] (2.279,3.721) circle (0.09);
  \fill[faint] (3.279,2.721) circle (0.09);
  \draw[zzf] (3.721,1.419) -- (3.721,2.139);
  \draw[zzf] (2.861,2.279) -- (3.581,2.279);
  \draw[zzf] (2.721,2.419) -- (2.721,3.139);
  \fill[faint] (2.721,2.279) circle (0.09);
  \fill[faint] (2.721,3.279) circle (0.09);
  \fill[faint] (3.721,1.279) circle (0.09);
  \fill[faint] (3.721,2.279) circle (0.09);
  \draw[zz] (0.861,1.279) -- (1.581,1.279);
  \draw[zz] (1.861,0.279) -- (2.581,0.279);
  \draw[zz] (1.721,0.419) -- (1.721,1.139);
  \fill (0.721,1.279) circle (0.09);
  \fill (1.721,0.279) circle (0.09);
  \fill (1.721,1.279) circle (0.09);
  \fill (2.721,0.279) circle (0.09);
\end{tikzpicture}}
\newcommand{\zbExWn}{\begin{tikzpicture}[scale=0.4,baseline={(current bounding box.center)}]
  \draw[gridline] (0,0) grid (5,5);
  \draw[zzf] (1.279,0.861) -- (1.279,1.581);
  \draw[zzf] (0.419,1.721) -- (1.139,1.721);
  \draw[zzf] (0.279,1.861) -- (0.279,2.581);
  \fill[faint] (0.279,1.721) circle (0.09);
  \fill[faint] (0.279,2.721) circle (0.09);
  \fill[faint] (1.279,0.721) circle (0.09);
  \fill[faint] (1.279,1.721) circle (0.09);
  \draw[zzf] (2.419,4.721) -- (3.139,4.721);
  \draw[zzf] (3.419,3.721) -- (4.139,3.721);
  \draw[zzf] (3.279,3.861) -- (3.279,4.581);
  \fill[faint] (2.279,4.721) circle (0.09);
  \fill[faint] (3.279,3.721) circle (0.09);
  \fill[faint] (3.279,4.721) circle (0.09);
  \fill[faint] (4.279,3.721) circle (0.09);
  \draw[zzf] (3.861,3.279) -- (4.581,3.279);
  \draw[zzf] (3.721,3.419) -- (3.721,4.139);
  \draw[zzf] (4.721,2.419) -- (4.721,3.139);
  \fill[faint] (3.721,3.279) circle (0.09);
  \fill[faint] (3.721,4.279) circle (0.09);
  \fill[faint] (4.721,2.279) circle (0.09);
  \fill[faint] (4.721,3.279) circle (0.09);
  \draw[zz] (0.861,1.279) -- (1.581,1.279);
  \draw[zz] (1.861,0.279) -- (2.581,0.279);
  \draw[zz] (1.721,0.419) -- (1.721,1.139);
  \fill (0.721,1.279) circle (0.09);
  \fill (1.721,0.279) circle (0.09);
  \fill (1.721,1.279) circle (0.09);
  \fill (2.721,0.279) circle (0.09);
\end{tikzpicture}}
\newcommand{\zbExWshift}{\begin{tikzpicture}[scale=0.4,baseline={(current bounding box.center)}]
  \draw[gridline] (0,0) grid (5,5);
  \draw[zzf] (1.315,2.500) -- (2.035,2.500);
  \draw[zzf] (1.175,2.640) -- (1.175,3.360);
  \draw[zzf] (2.175,1.640) -- (2.175,2.360);
  \fill[faint] (1.175,2.500) circle (0.09);
  \fill[faint] (1.175,3.500) circle (0.09);
  \fill[faint] (2.175,1.500) circle (0.09);
  \fill[faint] (2.175,2.500) circle (0.09);
  \draw[zzf] (1.640,3.825) -- (2.360,3.825);
  \draw[zzf] (2.640,2.825) -- (3.360,2.825);
  \draw[zzf] (2.500,2.965) -- (2.500,3.685);
  \fill[faint] (1.500,3.825) circle (0.09);
  \fill[faint] (2.500,2.825) circle (0.09);
  \fill[faint] (2.500,3.825) circle (0.09);
  \fill[faint] (3.500,2.825) circle (0.09);
  \draw[zzf] (3.825,1.640) -- (3.825,2.360);
  \draw[zzf] (2.965,2.500) -- (3.685,2.500);
  \draw[zzf] (2.825,2.640) -- (2.825,3.360);
  \fill[faint] (2.825,2.500) circle (0.09);
  \fill[faint] (2.825,3.500) circle (0.09);
  \fill[faint] (3.825,1.500) circle (0.09);
  \fill[faint] (3.825,2.500) circle (0.09);
  \draw[zz] (1.640,2.175) -- (2.360,2.175);
  \draw[zz] (2.640,1.175) -- (3.360,1.175);
  \draw[zz] (2.500,1.315) -- (2.500,2.035);
  \fill (1.500,2.175) circle (0.09);
  \fill (2.500,1.175) circle (0.09);
  \fill (2.500,2.175) circle (0.09);
  \fill (3.500,1.175) circle (0.09);
\end{tikzpicture}}
\newcommand{\zbExWBa}{\begin{tikzpicture}[scale=0.4,baseline={(current bounding box.center)}]
  \draw[gridline] (0,0) grid (5,5);
  \draw[zzf] (1.279,1.861) -- (1.279,2.581);
  \draw[zzf] (0.419,2.721) -- (1.139,2.721);
  \draw[zzf] (0.279,2.861) -- (0.279,3.581);
  \fill[faint] (0.279,2.721) circle (0.09);
  \fill[faint] (0.279,3.721) circle (0.09);
  \fill[faint] (1.279,1.721) circle (0.09);
  \fill[faint] (1.279,2.721) circle (0.09);
  \draw[zzf] (2.419,3.721) -- (3.139,3.721);
  \draw[zzf] (2.279,3.861) -- (2.279,4.581);
  \draw[zzf] (1.419,4.721) -- (2.139,4.721);
  \fill[faint] (1.279,4.721) circle (0.09);
  \fill[faint] (2.279,3.721) circle (0.09);
  \fill[faint] (2.279,4.721) circle (0.09);
  \fill[faint] (3.279,3.721) circle (0.09);
  \draw[zzf] (3.861,2.279) -- (4.581,2.279);
  \draw[zzf] (3.721,2.419) -- (3.721,3.139);
  \draw[zzf] (4.721,1.419) -- (4.721,2.139);
  \fill[faint] (3.721,2.279) circle (0.09);
  \fill[faint] (3.721,3.279) circle (0.09);
  \fill[faint] (4.721,1.279) circle (0.09);
  \fill[faint] (4.721,2.279) circle (0.09);
  \draw[zz] (1.861,1.279) -- (2.581,1.279);
  \draw[zz] (2.861,0.279) -- (3.581,0.279);
  \draw[zz] (2.721,0.419) -- (2.721,1.139);
  \fill (1.721,1.279) circle (0.09);
  \fill (2.721,0.279) circle (0.09);
  \fill (2.721,1.279) circle (0.09);
  \fill (3.721,0.279) circle (0.09);
\end{tikzpicture}}
\newcommand{\zbExWBb}{\begin{tikzpicture}[scale=0.4,baseline={(current bounding box.center)}]
  \draw[gridline] (0,0) grid (5,5);
  \draw[zzf] (1.861,1.279) -- (2.581,1.279);
  \draw[zzf] (1.721,1.419) -- (1.721,2.139);
  \draw[zzf] (2.721,0.419) -- (2.721,1.139);
  \fill[faint] (1.721,1.279) circle (0.09);
  \fill[faint] (1.721,2.279) circle (0.09);
  \fill[faint] (2.721,0.279) circle (0.09);
  \fill[faint] (2.721,1.279) circle (0.09);
  \draw[zzf] (2.861,3.279) -- (3.581,3.279);
  \draw[zzf] (3.861,2.279) -- (4.581,2.279);
  \draw[zzf] (3.721,2.419) -- (3.721,3.139);
  \fill[faint] (2.721,3.279) circle (0.09);
  \fill[faint] (3.721,2.279) circle (0.09);
  \fill[faint] (3.721,3.279) circle (0.09);
  \fill[faint] (4.721,2.279) circle (0.09);
  \draw[zzf] (2.419,3.721) -- (3.139,3.721);
  \draw[zzf] (2.279,3.861) -- (2.279,4.581);
  \draw[zzf] (3.279,2.861) -- (3.279,3.581);
  \fill[faint] (2.279,3.721) circle (0.09);
  \fill[faint] (2.279,4.721) circle (0.09);
  \fill[faint] (3.279,2.721) circle (0.09);
  \fill[faint] (3.279,3.721) circle (0.09);
  \draw[zz] (1.419,1.721) -- (2.139,1.721);
  \draw[zz] (1.279,1.861) -- (1.279,2.581);
  \draw[zz] (0.419,2.721) -- (1.139,2.721);
  \fill (0.279,2.721) circle (0.09);
  \fill (1.279,1.721) circle (0.09);
  \fill (1.279,2.721) circle (0.09);
  \fill (2.279,1.721) circle (0.09);
\end{tikzpicture}}
\newcommand{\zbExWC}{\begin{tikzpicture}[scale=0.4,baseline={(current bounding box.center)}]
  \draw[gridline] (0,0) grid (6,6);
  \draw[zzf] (1.419,2.721) -- (2.139,2.721);
  \draw[zzf] (1.279,2.861) -- (1.279,3.581);
  \draw[zzf] (2.279,1.861) -- (2.279,2.581);
  \fill[faint] (1.279,2.721) circle (0.09);
  \fill[faint] (1.279,3.721) circle (0.09);
  \fill[faint] (2.279,1.721) circle (0.09);
  \fill[faint] (2.279,2.721) circle (0.09);
  \draw[zzf] (2.419,4.721) -- (3.139,4.721);
  \draw[zzf] (3.419,3.721) -- (4.139,3.721);
  \draw[zzf] (3.279,3.861) -- (3.279,4.581);
  \fill[faint] (2.279,4.721) circle (0.09);
  \fill[faint] (3.279,3.721) circle (0.09);
  \fill[faint] (3.279,4.721) circle (0.09);
  \fill[faint] (4.279,3.721) circle (0.09);
  \draw[zzf] (3.861,3.279) -- (4.581,3.279);
  \draw[zzf] (3.721,3.419) -- (3.721,4.139);
  \draw[zzf] (4.721,2.419) -- (4.721,3.139);
  \fill[faint] (3.721,3.279) circle (0.09);
  \fill[faint] (3.721,4.279) circle (0.09);
  \fill[faint] (4.721,2.279) circle (0.09);
  \fill[faint] (4.721,3.279) circle (0.09);
  \draw[zz] (1.861,2.279) -- (2.581,2.279);
  \draw[zz] (2.861,1.279) -- (3.581,1.279);
  \draw[zz] (2.721,1.419) -- (2.721,2.139);
  \fill (1.721,2.279) circle (0.09);
  \fill (2.721,1.279) circle (0.09);
  \fill (2.721,2.279) circle (0.09);
  \fill (3.721,1.279) circle (0.09);
\end{tikzpicture}}

\newcommand{\zbSlideAa}{\begin{tikzpicture}[scale=0.4,baseline={(current bounding box.center)}]
  \draw[gridline] (0,0) grid (7,7);
  \draw[zzf] (4.721,0.419) -- (4.721,1.139);
  \draw[zzf] (2.861,2.279) -- (3.581,2.279);
  \draw[zzf] (3.861,1.279) -- (4.581,1.279);
  \draw[zzf] (3.721,1.419) -- (3.721,2.139);
  \fill[faint] (2.721,2.279) circle (0.09);
  \fill[faint] (3.721,1.279) circle (0.09);
  \fill[faint] (3.721,2.279) circle (0.09);
  \fill[faint] (4.721,0.279) circle (0.09);
  \fill[faint] (4.721,1.279) circle (0.09);
  \draw[zzf] (4.861,3.279) -- (5.581,3.279);
  \draw[zzf] (4.721,3.419) -- (4.721,4.139);
  \draw[zzf] (5.861,2.279) -- (6.581,2.279);
  \draw[zzf] (5.721,2.419) -- (5.721,3.139);
  \fill[faint] (4.721,3.279) circle (0.09);
  \fill[faint] (4.721,4.279) circle (0.09);
  \fill[faint] (5.721,2.279) circle (0.09);
  \fill[faint] (5.721,3.279) circle (0.09);
  \fill[faint] (6.721,2.279) circle (0.09);
  \draw[zzf] (3.419,4.721) -- (4.139,4.721);
  \draw[zzf] (3.279,4.861) -- (3.279,5.581);
  \draw[zzf] (2.419,5.721) -- (3.139,5.721);
  \draw[zzf] (2.279,5.861) -- (2.279,6.581);
  \fill[faint] (2.279,5.721) circle (0.09);
  \fill[faint] (2.279,6.721) circle (0.09);
  \fill[faint] (3.279,4.721) circle (0.09);
  \fill[faint] (3.279,5.721) circle (0.09);
  \fill[faint] (4.279,4.721) circle (0.09);
  \draw[zz] (0.419,4.721) -- (1.139,4.721);
  \draw[zz] (2.279,2.861) -- (2.279,3.581);
  \draw[zz] (1.419,3.721) -- (2.139,3.721);
  \draw[zz] (1.279,3.861) -- (1.279,4.581);
  \fill (0.279,4.721) circle (0.09);
  \fill (1.279,3.721) circle (0.09);
  \fill (1.279,4.721) circle (0.09);
  \fill (2.279,2.721) circle (0.09);
  \fill (2.279,3.721) circle (0.09);
\end{tikzpicture}}
\newcommand{\zbSlideAb}{\begin{tikzpicture}[scale=0.4,baseline={(current bounding box.center)}]
  \draw[gridline] (0,0) grid (7,7);
  \draw[zzf] (2.315,3.500) -- (3.035,3.500);
  \draw[zzf] (2.175,3.640) -- (2.175,4.360);
  \draw[zzf] (1.315,4.500) -- (2.035,4.500);
  \draw[zzf] (1.175,4.640) -- (1.175,5.360);
  \fill[faint] (1.175,4.500) circle (0.09);
  \fill[faint] (1.175,5.500) circle (0.09);
  \fill[faint] (2.175,3.500) circle (0.09);
  \fill[faint] (2.175,4.500) circle (0.09);
  \fill[faint] (3.175,3.500) circle (0.09);
  \draw[zzf] (3.640,2.175) -- (4.360,2.175);
  \draw[zzf] (3.500,2.315) -- (3.500,3.035);
  \draw[zzf] (4.640,1.175) -- (5.360,1.175);
  \draw[zzf] (4.500,1.315) -- (4.500,2.035);
  \fill[faint] (3.500,2.175) circle (0.09);
  \fill[faint] (3.500,3.175) circle (0.09);
  \fill[faint] (4.500,1.175) circle (0.09);
  \fill[faint] (4.500,2.175) circle (0.09);
  \fill[faint] (5.500,1.175) circle (0.09);
  \draw[zzf] (3.965,3.500) -- (4.685,3.500);
  \draw[zzf] (5.825,1.640) -- (5.825,2.360);
  \draw[zzf] (4.965,2.500) -- (5.685,2.500);
  \draw[zzf] (4.825,2.640) -- (4.825,3.360);
  \fill[faint] (3.825,3.500) circle (0.09);
  \fill[faint] (4.825,2.500) circle (0.09);
  \fill[faint] (4.825,3.500) circle (0.09);
  \fill[faint] (5.825,1.500) circle (0.09);
  \fill[faint] (5.825,2.500) circle (0.09);
  \draw[zz] (2.640,4.825) -- (3.360,4.825);
  \draw[zz] (2.500,4.965) -- (2.500,5.685);
  \draw[zz] (3.500,3.965) -- (3.500,4.685);
  \draw[zz] (1.640,5.825) -- (2.360,5.825);
  \fill (1.500,5.825) circle (0.09);
  \fill (2.500,4.825) circle (0.09);
  \fill (2.500,5.825) circle (0.09);
  \fill (3.500,3.825) circle (0.09);
  \fill (3.500,4.825) circle (0.09);
\end{tikzpicture}}
\newcommand{\zbSlideBa}{\begin{tikzpicture}[scale=0.4,baseline={(current bounding box.center)}]
  \draw[gridline] (0,0) grid (7,7);
  \draw[zzf] (2.640,3.175) -- (3.360,3.175);
  \draw[zzf] (3.640,2.175) -- (4.360,2.175);
  \draw[zzf] (3.500,2.315) -- (3.500,3.035);
  \draw[zzf] (4.500,1.315) -- (4.500,2.035);
  \fill[faint] (2.500,3.175) circle (0.09);
  \fill[faint] (3.500,2.175) circle (0.09);
  \fill[faint] (3.500,3.175) circle (0.09);
  \fill[faint] (4.500,1.175) circle (0.09);
  \fill[faint] (4.500,2.175) circle (0.09);
  \draw[zzf] (3.965,3.500) -- (4.685,3.500);
  \draw[zzf] (3.825,3.640) -- (3.825,4.360);
  \draw[zzf] (4.965,2.500) -- (5.685,2.500);
  \draw[zzf] (4.825,2.640) -- (4.825,3.360);
  \fill[faint] (3.825,3.500) circle (0.09);
  \fill[faint] (3.825,4.500) circle (0.09);
  \fill[faint] (4.825,2.500) circle (0.09);
  \fill[faint] (4.825,3.500) circle (0.09);
  \fill[faint] (5.825,2.500) circle (0.09);
  \draw[zzf] (2.640,4.825) -- (3.360,4.825);
  \draw[zzf] (2.500,4.965) -- (2.500,5.685);
  \draw[zzf] (3.640,3.825) -- (4.360,3.825);
  \draw[zzf] (3.500,3.965) -- (3.500,4.685);
  \fill[faint] (2.500,4.825) circle (0.09);
  \fill[faint] (2.500,5.825) circle (0.09);
  \fill[faint] (3.500,3.825) circle (0.09);
  \fill[faint] (3.500,4.825) circle (0.09);
  \fill[faint] (4.500,3.825) circle (0.09);
  \draw[zz] (2.315,3.500) -- (3.035,3.500);
  \draw[zz] (2.175,3.640) -- (2.175,4.360);
  \draw[zz] (3.175,2.640) -- (3.175,3.360);
  \draw[zz] (1.315,4.500) -- (2.035,4.500);
  \fill (1.175,4.500) circle (0.09);
  \fill (2.175,3.500) circle (0.09);
  \fill (2.175,4.500) circle (0.09);
  \fill (3.175,2.500) circle (0.09);
  \fill (3.175,3.500) circle (0.09);
\end{tikzpicture}}
\newcommand{\zbSlideBb}{\begin{tikzpicture}[scale=0.4,baseline={(current bounding box.center)}]
  \draw[gridline] (0,0) grid (7,7);
  \draw[zzf] (5.279,0.419) -- (5.279,1.139);
  \draw[zzf] (3.419,2.279) -- (4.139,2.279);
  \draw[zzf] (4.419,1.279) -- (5.139,1.279);
  \draw[zzf] (4.279,1.419) -- (4.279,2.139);
  \fill[faint] (3.279,2.279) circle (0.09);
  \fill[faint] (4.279,1.279) circle (0.09);
  \fill[faint] (4.279,2.279) circle (0.09);
  \fill[faint] (5.279,0.279) circle (0.09);
  \fill[faint] (5.279,1.279) circle (0.09);
  \draw[zzf] (5.861,1.721) -- (6.581,1.721);
  \draw[zzf] (5.721,1.861) -- (5.721,2.581);
  \draw[zzf] (4.861,2.721) -- (5.581,2.721);
  \draw[zzf] (4.721,2.861) -- (4.721,3.581);
  \fill[faint] (4.721,2.721) circle (0.09);
  \fill[faint] (4.721,3.721) circle (0.09);
  \fill[faint] (5.721,1.721) circle (0.09);
  \fill[faint] (5.721,2.721) circle (0.09);
  \fill[faint] (6.721,1.721) circle (0.09);
  \draw[zzf] (2.861,4.721) -- (3.581,4.721);
  \draw[zzf] (2.721,4.861) -- (2.721,5.581);
  \draw[zzf] (1.861,5.721) -- (2.581,5.721);
  \draw[zzf] (1.721,5.861) -- (1.721,6.581);
  \fill[faint] (1.721,5.721) circle (0.09);
  \fill[faint] (1.721,6.721) circle (0.09);
  \fill[faint] (2.721,4.721) circle (0.09);
  \fill[faint] (2.721,5.721) circle (0.09);
  \fill[faint] (3.721,4.721) circle (0.09);
  \draw[zz] (2.279,3.419) -- (2.279,4.139);
  \draw[zz] (0.419,5.279) -- (1.139,5.279);
  \draw[zz] (1.419,4.279) -- (2.139,4.279);
  \draw[zz] (1.279,4.419) -- (1.279,5.139);
  \fill (0.279,5.279) circle (0.09);
  \fill (1.279,4.279) circle (0.09);
  \fill (1.279,5.279) circle (0.09);
  \fill (2.279,3.279) circle (0.09);
  \fill (2.279,4.279) circle (0.09);
\end{tikzpicture}}
\newcommand{\zbLthree}{\begin{tikzpicture}[scale=0.4,baseline={(current bounding box.center)}]
  \draw[gridline] (0,0) grid (4,4);
  \draw[zzf] (1.861,2.721) -- (2.581,2.721);
  \draw[zzf] (1.721,2.861) -- (1.721,3.581);
  \draw[zzf] (2.861,1.721) -- (3.581,1.721);
  \draw[zzf] (2.721,1.861) -- (2.721,2.581);
  \fill[faint] (1.721,2.721) circle (0.09);
  \fill[faint] (1.721,3.721) circle (0.09);
  \fill[faint] (2.721,1.721) circle (0.09);
  \fill[faint] (2.721,2.721) circle (0.09);
  \fill[faint] (3.721,1.721) circle (0.09);
  \draw[zz] (0.419,2.279) -- (1.139,2.279);
  \draw[zz] (1.419,1.279) -- (2.139,1.279);
  \draw[zz] (1.279,1.419) -- (1.279,2.139);
  \draw[zz] (2.279,0.419) -- (2.279,1.139);
  \fill (0.279,2.279) circle (0.09);
  \fill (1.279,1.279) circle (0.09);
  \fill (1.279,2.279) circle (0.09);
  \fill (2.279,0.279) circle (0.09);
  \fill (2.279,1.279) circle (0.09);
\end{tikzpicture}}
\newcommand{\zbLprodA}{\begin{tikzpicture}[scale=0.4,baseline={(current bounding box.center)}]
  \draw[gridline] (0,0) grid (6,6);
  \draw[zzf] (2.640,4.500) -- (3.360,4.500);
  \draw[zzf] (2.500,4.640) -- (2.500,5.360);
  \draw[zzf] (3.640,3.500) -- (4.360,3.500);
  \draw[zzf] (3.500,3.640) -- (3.500,4.360);
  \draw[zzf] (4.640,2.500) -- (5.360,2.500);
  \draw[zzf] (4.500,2.640) -- (4.500,3.360);
  \fill[faint] (2.500,4.500) circle (0.09);
  \fill[faint] (2.500,5.500) circle (0.09);
  \fill[faint] (3.500,3.500) circle (0.09);
  \fill[faint] (3.500,4.500) circle (0.09);
  \fill[faint] (4.500,2.500) circle (0.09);
  \fill[faint] (4.500,3.500) circle (0.09);
  \fill[faint] (5.500,2.500) circle (0.09);
  \draw[zz] (1.640,2.500) -- (2.360,2.500);
  \draw[zz] (1.500,2.640) -- (1.500,3.360);
  \draw[zz] (2.640,1.500) -- (3.360,1.500);
  \draw[zz] (2.500,1.640) -- (2.500,2.360);
  \draw[zz] (0.640,3.500) -- (1.360,3.500);
  \draw[zz] (3.500,0.640) -- (3.500,1.360);
  \fill (0.500,3.500) circle (0.09);
  \fill (1.500,2.500) circle (0.09);
  \fill (1.500,3.500) circle (0.09);
  \fill (2.500,1.500) circle (0.09);
  \fill (2.500,2.500) circle (0.09);
  \fill (3.500,0.500) circle (0.09);
  \fill (3.500,1.500) circle (0.09);
\end{tikzpicture}}
\newcommand{\zbLprodB}{\begin{tikzpicture}[scale=0.4,baseline={(current bounding box.center)}]
  \draw[gridline] (0,0) grid (6,6);
  \draw[zzf] (2.419,2.279) -- (3.139,2.279);
  \draw[zzf] (2.279,2.419) -- (2.279,3.139);
  \fill[faint] (2.279,2.279) circle (0.09);
  \fill[faint] (2.279,3.279) circle (0.09);
  \fill[faint] (3.279,2.279) circle (0.09);
  \draw[zz] (2.861,3.721) -- (3.581,3.721);
  \draw[zz] (3.721,2.861) -- (3.721,3.581);
  \fill (2.721,3.721) circle (0.09);
  \fill (3.721,2.721) circle (0.09);
  \fill (3.721,3.721) circle (0.09);
\end{tikzpicture}}

\newcommand{\zsDiagA}{\begin{tikzpicture}[scale=0.32,baseline={(current bounding box.center)}]
  \schemgrid
  \draw[zzf] (2.500,8.360) -- (2.500,7.640);
  \draw[zzf] (2.640,7.500) -- (3.360,7.500);
  \draw[zzf] (3.500,7.360) -- (3.500,6.640);
  \draw[zzf] (3.640,6.500) -- (4.000,6.500);
  \draw[zzf, dotted] (4.000,6.500) -- (4.500,6.500);
  \draw[zzf, dotted] (4.500,6.500) -- (4.500,4.500);
  \draw[zzf, dotted] (4.500,4.500) -- (6.500,4.500);
  \draw[zzf, dotted] (6.500,4.500) -- (6.500,4.000);
  \draw[zzf] (6.500,4.000) -- (6.500,3.640);
  \draw[zzf] (6.640,3.500) -- (7.360,3.500);
  \draw[zzf] (7.500,3.360) -- (7.500,2.640);
  \draw[zzf] (7.640,2.500) -- (8.360,2.500);
  \fill[faint] (2.500,8.500) circle (0.09);
  \fill[faint] (2.500,7.500) circle (0.09);
  \fill[faint] (3.500,7.500) circle (0.09);
  \fill[faint] (3.500,6.500) circle (0.09);
  \fill[faint] (6.500,3.500) circle (0.09);
  \fill[faint] (7.500,3.500) circle (0.09);
  \fill[faint] (7.500,2.500) circle (0.09);
  \fill[faint] (8.500,2.500) circle (0.09);
  \draw[zz] (0.640,6.500) -- (1.360,6.500);
  \draw[zz] (1.500,6.360) -- (1.500,5.640);
  \draw[zz] (1.640,5.500) -- (2.360,5.500);
  \draw[zz] (2.500,5.360) -- (2.500,5.000);
  \draw[zz, dotted] (2.500,5.000) -- (2.500,4.500);
  \draw[zz, dotted] (2.500,4.500) -- (4.500,4.500);
  \draw[zz, dotted] (4.500,4.500) -- (4.500,2.500);
  \draw[zz, dotted] (4.500,2.500) -- (5.000,2.500);
  \draw[zz] (5.000,2.500) -- (5.360,2.500);
  \draw[zz] (5.500,2.360) -- (5.500,1.640);
  \draw[zz] (5.640,1.500) -- (6.360,1.500);
  \draw[zz] (6.500,1.360) -- (6.500,0.640);
  \fill (0.500,6.500) circle (0.09);
  \fill (1.500,6.500) circle (0.09);
  \fill (1.500,5.500) circle (0.09);
  \fill (2.500,5.500) circle (0.09);
  \fill (5.500,2.500) circle (0.09);
  \fill (5.500,1.500) circle (0.09);
  \fill (6.500,1.500) circle (0.09);
  \fill (6.500,0.500) circle (0.09);
\end{tikzpicture}}
\newcommand{\zsDiagB}{\begin{tikzpicture}[scale=0.32,baseline={(current bounding box.center)}]
  \schemgrid
  \draw[zzf] (1.279,7.139) -- (1.279,6.419);
  \draw[zzf] (1.419,6.279) -- (2.139,6.279);
  \draw[zzf] (2.279,6.139) -- (2.279,5.419);
  \draw[zzf] (2.419,5.279) -- (3.139,5.279);
  \draw[zzf] (3.279,5.139) -- (3.279,5.000);
  \draw[zzf, dotted] (3.279,5.000) -- (3.279,4.279);
  \draw[zzf, dotted] (3.279,4.279) -- (4.279,4.279);
  \draw[zzf, dotted] (4.279,4.279) -- (4.279,3.279);
  \draw[zzf, dotted] (4.279,3.279) -- (5.000,3.279);
  \draw[zzf] (5.000,3.279) -- (5.139,3.279);
  \draw[zzf] (5.279,3.139) -- (5.279,2.419);
  \draw[zzf] (5.419,2.279) -- (6.139,2.279);
  \draw[zzf] (6.279,2.139) -- (6.279,1.419);
  \draw[zzf] (6.419,1.279) -- (7.139,1.279);
  \fill[faint] (1.279,7.279) circle (0.09);
  \fill[faint] (1.279,6.279) circle (0.09);
  \fill[faint] (2.279,6.279) circle (0.09);
  \fill[faint] (2.279,5.279) circle (0.09);
  \fill[faint] (3.279,5.279) circle (0.09);
  \fill[faint] (5.279,3.279) circle (0.09);
  \fill[faint] (5.279,2.279) circle (0.09);
  \fill[faint] (6.279,2.279) circle (0.09);
  \fill[faint] (6.279,1.279) circle (0.09);
  \fill[faint] (7.279,1.279) circle (0.09);
  \draw[zz] (1.861,7.721) -- (2.581,7.721);
  \draw[zz] (2.721,7.581) -- (2.721,6.861);
  \draw[zz] (2.861,6.721) -- (3.581,6.721);
  \draw[zz] (3.721,6.581) -- (3.721,5.861);
  \draw[zz] (3.861,5.721) -- (4.000,5.721);
  \draw[zz, dotted] (4.000,5.721) -- (4.721,5.721);
  \draw[zz, dotted] (4.721,5.721) -- (4.721,4.721);
  \draw[zz, dotted] (4.721,4.721) -- (5.721,4.721);
  \draw[zz, dotted] (5.721,4.721) -- (5.721,4.000);
  \draw[zz] (5.721,4.000) -- (5.721,3.861);
  \draw[zz] (5.861,3.721) -- (6.581,3.721);
  \draw[zz] (6.721,3.581) -- (6.721,2.861);
  \draw[zz] (6.861,2.721) -- (7.581,2.721);
  \draw[zz] (7.721,2.581) -- (7.721,1.861);
  \fill (1.721,7.721) circle (0.09);
  \fill (2.721,7.721) circle (0.09);
  \fill (2.721,6.721) circle (0.09);
  \fill (3.721,6.721) circle (0.09);
  \fill (3.721,5.721) circle (0.09);
  \fill (5.721,3.721) circle (0.09);
  \fill (6.721,3.721) circle (0.09);
  \fill (6.721,2.721) circle (0.09);
  \fill (7.721,2.721) circle (0.09);
  \fill (7.721,1.721) circle (0.09);
\end{tikzpicture}}
\newcommand{\zsDiagD}{\begin{tikzpicture}[scale=0.32,baseline={(current bounding box.center)}]
  \schemgrid
  \draw[zzf] (2.640,8.500) -- (3.360,8.500);
  \draw[zzf] (3.500,8.360) -- (3.500,7.640);
  \draw[zzf] (3.640,7.500) -- (4.000,7.500);
  \draw[zzf, dotted] (4.000,7.500) -- (4.500,7.500);
  \draw[zzf, dotted] (4.500,7.500) -- (4.500,4.500);
  \draw[zzf, dotted] (4.500,4.500) -- (7.500,4.500);
  \draw[zzf, dotted] (7.500,4.500) -- (7.500,4.000);
  \draw[zzf] (7.500,4.000) -- (7.500,3.640);
  \draw[zzf] (7.640,3.500) -- (8.360,3.500);
  \draw[zzf] (8.500,3.360) -- (8.500,2.640);
  \fill[faint] (2.500,8.500) circle (0.09);
  \fill[faint] (3.500,8.500) circle (0.09);
  \fill[faint] (3.500,7.500) circle (0.09);
  \fill[faint] (7.500,3.500) circle (0.09);
  \fill[faint] (8.500,3.500) circle (0.09);
  \fill[faint] (8.500,2.500) circle (0.09);
  \draw[zz] (0.500,6.360) -- (0.500,5.640);
  \draw[zz] (0.640,5.500) -- (1.360,5.500);
  \draw[zz] (1.500,5.360) -- (1.500,5.000);
  \draw[zz, dotted] (1.500,5.000) -- (1.500,4.500);
  \draw[zz, dotted] (1.500,4.500) -- (4.500,4.500);
  \draw[zz, dotted] (4.500,4.500) -- (4.500,1.500);
  \draw[zz, dotted] (4.500,1.500) -- (5.000,1.500);
  \draw[zz] (5.000,1.500) -- (5.360,1.500);
  \draw[zz] (5.500,1.360) -- (5.500,0.640);
  \draw[zz] (5.640,0.500) -- (6.360,0.500);
  \fill (0.500,6.500) circle (0.09);
  \fill (0.500,5.500) circle (0.09);
  \fill (1.500,5.500) circle (0.09);
  \fill (5.500,1.500) circle (0.09);
  \fill (5.500,0.500) circle (0.09);
  \fill (6.500,0.500) circle (0.09);
\end{tikzpicture}}
\newcommand{\zsPinA}{\begin{tikzpicture}[scale=0.32,baseline={(current bounding box.center)}]
  \schemgrid
  \draw[zzf] (1.640,6.175) -- (2.360,6.175);
  \draw[zzf] (2.500,6.035) -- (2.500,5.315);
  \draw[zzf] (2.640,5.175) -- (3.360,5.175);
  \draw[zzf] (3.500,5.035) -- (3.500,5.000);
  \draw[zzf, dotted] (3.500,5.000) -- (3.500,4.175);
  \draw[zzf, dotted] (3.500,4.175) -- (4.500,4.175);
  \draw[zzf, dotted] (4.500,4.175) -- (4.500,3.175);
  \draw[zzf, dotted] (4.500,3.175) -- (5.000,3.175);
  \draw[zzf] (5.000,3.175) -- (5.360,3.175);
  \draw[zzf] (5.500,3.035) -- (5.500,2.315);
  \draw[zzf] (5.640,2.175) -- (6.360,2.175);
  \draw[zzf] (6.500,2.035) -- (6.500,1.315);
  \draw[zzf] (6.640,1.175) -- (7.360,1.175);
  \draw[zzf] (7.500,1.035) -- (7.500,0.315);
  \fill[faint] (1.500,6.175) circle (0.09);
  \fill[faint] (2.500,6.175) circle (0.09);
  \fill[faint] (2.500,5.175) circle (0.09);
  \fill[faint] (3.500,5.175) circle (0.09);
  \fill[faint] (5.500,3.175) circle (0.09);
  \fill[faint] (5.500,2.175) circle (0.09);
  \fill[faint] (6.500,2.175) circle (0.09);
  \fill[faint] (6.500,1.175) circle (0.09);
  \fill[faint] (7.500,1.175) circle (0.09);
  \fill[faint] (7.500,0.175) circle (0.09);
  \draw[zzf] (2.825,7.360) -- (2.825,6.640);
  \draw[zzf] (2.965,6.500) -- (3.685,6.500);
  \draw[zzf] (3.825,6.360) -- (3.825,5.640);
  \draw[zzf] (3.965,5.500) -- (4.000,5.500);
  \draw[zzf, dotted] (4.000,5.500) -- (4.825,5.500);
  \draw[zzf, dotted] (4.825,5.500) -- (4.825,4.500);
  \draw[zzf, dotted] (4.825,4.500) -- (5.825,4.500);
  \draw[zzf, dotted] (5.825,4.500) -- (5.825,4.000);
  \draw[zzf] (5.825,4.000) -- (5.825,3.640);
  \draw[zzf] (5.965,3.500) -- (6.685,3.500);
  \draw[zzf] (6.825,3.360) -- (6.825,2.640);
  \draw[zzf] (6.965,2.500) -- (7.685,2.500);
  \draw[zzf] (7.825,2.360) -- (7.825,1.640);
  \draw[zzf] (7.965,1.500) -- (8.685,1.500);
  \fill[faint] (2.825,7.500) circle (0.09);
  \fill[faint] (2.825,6.500) circle (0.09);
  \fill[faint] (3.825,6.500) circle (0.09);
  \fill[faint] (3.825,5.500) circle (0.09);
  \fill[faint] (5.825,3.500) circle (0.09);
  \fill[faint] (6.825,3.500) circle (0.09);
  \fill[faint] (6.825,2.500) circle (0.09);
  \fill[faint] (7.825,2.500) circle (0.09);
  \fill[faint] (7.825,1.500) circle (0.09);
  \fill[faint] (8.825,1.500) circle (0.09);
  \draw[zzf] (1.500,8.685) -- (1.500,7.965);
  \draw[zzf] (1.640,7.825) -- (2.360,7.825);
  \draw[zzf] (2.500,7.685) -- (2.500,6.965);
  \draw[zzf] (2.640,6.825) -- (3.360,6.825);
  \draw[zzf] (3.500,6.685) -- (3.500,5.965);
  \draw[zzf] (3.640,5.825) -- (4.000,5.825);
  \draw[zzf, dotted] (4.000,5.825) -- (4.500,5.825);
  \draw[zzf, dotted] (4.500,5.825) -- (4.500,4.825);
  \draw[zzf, dotted] (4.500,4.825) -- (5.500,4.825);
  \draw[zzf, dotted] (5.500,4.825) -- (5.500,4.000);
  \draw[zzf] (5.500,4.000) -- (5.500,3.965);
  \draw[zzf] (5.640,3.825) -- (6.360,3.825);
  \draw[zzf] (6.500,3.685) -- (6.500,2.965);
  \draw[zzf] (6.640,2.825) -- (7.360,2.825);
  \fill[faint] (1.500,8.825) circle (0.09);
  \fill[faint] (1.500,7.825) circle (0.09);
  \fill[faint] (2.500,7.825) circle (0.09);
  \fill[faint] (2.500,6.825) circle (0.09);
  \fill[faint] (3.500,6.825) circle (0.09);
  \fill[faint] (3.500,5.825) circle (0.09);
  \fill[faint] (5.500,3.825) circle (0.09);
  \fill[faint] (6.500,3.825) circle (0.09);
  \fill[faint] (6.500,2.825) circle (0.09);
  \fill[faint] (7.500,2.825) circle (0.09);
  \draw[zz] (0.315,7.500) -- (1.035,7.500);
  \draw[zz] (1.175,7.360) -- (1.175,6.640);
  \draw[zz] (1.315,6.500) -- (2.035,6.500);
  \draw[zz] (2.175,6.360) -- (2.175,5.640);
  \draw[zz] (2.315,5.500) -- (3.035,5.500);
  \draw[zz] (3.175,5.360) -- (3.175,5.000);
  \draw[zz, dotted] (3.175,5.000) -- (3.175,4.500);
  \draw[zz, dotted] (3.175,4.500) -- (4.175,4.500);
  \draw[zz, dotted] (4.175,4.500) -- (4.175,3.500);
  \draw[zz, dotted] (4.175,3.500) -- (5.000,3.500);
  \draw[zz] (5.000,3.500) -- (5.035,3.500);
  \draw[zz] (5.175,3.360) -- (5.175,2.640);
  \draw[zz] (5.315,2.500) -- (6.035,2.500);
  \draw[zz] (6.175,2.360) -- (6.175,1.640);
  \fill (0.175,7.500) circle (0.09);
  \fill (1.175,7.500) circle (0.09);
  \fill (1.175,6.500) circle (0.09);
  \fill (2.175,6.500) circle (0.09);
  \fill (2.175,5.500) circle (0.09);
  \fill (3.175,5.500) circle (0.09);
  \fill (5.175,3.500) circle (0.09);
  \fill (5.175,2.500) circle (0.09);
  \fill (6.175,2.500) circle (0.09);
  \fill (6.175,1.500) circle (0.09);
\end{tikzpicture}}
\newcommand{\zsPinB}{\begin{tikzpicture}[scale=0.32,baseline={(current bounding box.center)}]
  \schemgrid
  \draw[zzf] (0.279,7.581) -- (0.279,6.861);
  \draw[zzf] (0.419,6.721) -- (1.139,6.721);
  \draw[zzf] (1.279,6.581) -- (1.279,5.861);
  \draw[zzf] (1.419,5.721) -- (2.139,5.721);
  \draw[zzf] (2.279,5.581) -- (2.279,5.000);
  \draw[zzf, dotted] (2.279,5.000) -- (2.279,4.721);
  \draw[zzf, dotted] (2.279,4.721) -- (4.279,4.721);
  \draw[zzf, dotted] (4.279,4.721) -- (4.279,2.721);
  \draw[zzf, dotted] (4.279,2.721) -- (5.000,2.721);
  \draw[zzf] (5.000,2.721) -- (5.139,2.721);
  \draw[zzf] (5.279,2.581) -- (5.279,1.861);
  \draw[zzf] (5.419,1.721) -- (6.139,1.721);
  \fill[faint] (0.279,7.721) circle (0.09);
  \fill[faint] (0.279,6.721) circle (0.09);
  \fill[faint] (1.279,6.721) circle (0.09);
  \fill[faint] (1.279,5.721) circle (0.09);
  \fill[faint] (2.279,5.721) circle (0.09);
  \fill[faint] (5.279,2.721) circle (0.09);
  \fill[faint] (5.279,1.721) circle (0.09);
  \fill[faint] (6.279,1.721) circle (0.09);
  \draw[zzf] (2.861,7.279) -- (3.581,7.279);
  \draw[zzf] (3.721,7.139) -- (3.721,6.419);
  \draw[zzf] (3.861,6.279) -- (4.000,6.279);
  \draw[zzf, dotted] (4.000,6.279) -- (4.721,6.279);
  \draw[zzf, dotted] (4.721,6.279) -- (4.721,4.279);
  \draw[zzf, dotted] (4.721,4.279) -- (6.721,4.279);
  \draw[zzf, dotted] (6.721,4.279) -- (6.721,4.000);
  \draw[zzf] (6.721,4.000) -- (6.721,3.419);
  \draw[zzf] (6.861,3.279) -- (7.581,3.279);
  \draw[zzf] (7.721,3.139) -- (7.721,2.419);
  \draw[zzf] (7.861,2.279) -- (8.581,2.279);
  \draw[zzf] (8.721,2.139) -- (8.721,1.419);
  \fill[faint] (2.721,7.279) circle (0.09);
  \fill[faint] (3.721,7.279) circle (0.09);
  \fill[faint] (3.721,6.279) circle (0.09);
  \fill[faint] (6.721,3.279) circle (0.09);
  \fill[faint] (7.721,3.279) circle (0.09);
  \fill[faint] (7.721,2.279) circle (0.09);
  \fill[faint] (8.721,2.279) circle (0.09);
  \fill[faint] (8.721,1.279) circle (0.09);
  \draw[zzf] (1.419,8.721) -- (2.139,8.721);
  \draw[zzf] (2.279,8.581) -- (2.279,7.861);
  \draw[zzf] (2.419,7.721) -- (3.139,7.721);
  \draw[zzf] (3.279,7.581) -- (3.279,6.861);
  \draw[zzf] (3.419,6.721) -- (4.000,6.721);
  \draw[zzf, dotted] (4.000,6.721) -- (4.279,6.721);
  \draw[zzf, dotted] (4.279,6.721) -- (4.279,4.721);
  \draw[zzf, dotted] (4.279,4.721) -- (6.279,4.721);
  \draw[zzf, dotted] (6.279,4.721) -- (6.279,4.000);
  \draw[zzf] (6.279,4.000) -- (6.279,3.861);
  \draw[zzf] (6.419,3.721) -- (7.139,3.721);
  \draw[zzf] (7.279,3.581) -- (7.279,2.861);
  \fill[faint] (1.279,8.721) circle (0.09);
  \fill[faint] (2.279,8.721) circle (0.09);
  \fill[faint] (2.279,7.721) circle (0.09);
  \fill[faint] (3.279,7.721) circle (0.09);
  \fill[faint] (3.279,6.721) circle (0.09);
  \fill[faint] (6.279,3.721) circle (0.09);
  \fill[faint] (7.279,3.721) circle (0.09);
  \fill[faint] (7.279,2.721) circle (0.09);
  \draw[zz] (1.721,6.139) -- (1.721,5.419);
  \draw[zz] (1.861,5.279) -- (2.581,5.279);
  \draw[zz] (2.721,5.139) -- (2.721,5.000);
  \draw[zz, dotted] (2.721,5.000) -- (2.721,4.279);
  \draw[zz, dotted] (2.721,4.279) -- (4.721,4.279);
  \draw[zz, dotted] (4.721,4.279) -- (4.721,2.279);
  \draw[zz, dotted] (4.721,2.279) -- (5.000,2.279);
  \draw[zz] (5.000,2.279) -- (5.581,2.279);
  \draw[zz] (5.721,2.139) -- (5.721,1.419);
  \draw[zz] (5.861,1.279) -- (6.581,1.279);
  \draw[zz] (6.721,1.139) -- (6.721,0.419);
  \draw[zz] (6.861,0.279) -- (7.581,0.279);
  \fill (1.721,6.279) circle (0.09);
  \fill (1.721,5.279) circle (0.09);
  \fill (2.721,5.279) circle (0.09);
  \fill (5.721,2.279) circle (0.09);
  \fill (5.721,1.279) circle (0.09);
  \fill (6.721,1.279) circle (0.09);
  \fill (6.721,0.279) circle (0.09);
  \fill (7.721,0.279) circle (0.09);
\end{tikzpicture}}

\title[Hirzebruch's problem for zigzag multiplicities and characteristic numbers]{Hirzebruch's problem on topological invariants of compact complex manifolds for zigzag multiplicities and characteristic numbers}
\author{Jonas Stelzig}
\date{\today\ -- draft}

\begin{document}

\begin{abstract}
We determine all linear relations and congruences between zigzag multiplicities and Chern numbers of compact complex manifolds. Modulo these relations, we determine all linear combinations and congruences of zigzag multiplicities and Chern numbers which are invariant under homeomorphism or diffeomorphism (orientation preserving or not). This can be seen as a full solution to a generalized version of Hirzebruch's 1954 Problem 31. The solutions involve constructions of `maximally non-K\"ahler' manifolds (e.g.\ admitting very long Fr\"olicher differentials) in minimal dimension, which may be of independent interest. The characteristic number part of the solution also improves earlier results by Kotschick and Schreieder in the projective setting, by allowing congruences with modulus divisible by $2$ and $3$.
\end{abstract}

\maketitle

\setcounter{section}{-1}
\section{Introduction}\label{sec:intro}

In 1954, Hirzebruch posed the following problem \cite[Problem 31, paraphrased]{Hir54}:
\begin{quote}
\textsc{Problem} \textit{Determine all those linear combinations of the $h^{p,q}$ and the Chern characteristic numbers which are topological invariants of algebraic varieties, K\"ahler manifolds or general compact complex manifolds of a given dimension $n$.}

\end{quote}

Here, topological invariants can be interpreted to have several meanings: invariant under homeomorphism, or diffeomorphism, and preserving orientation or not. For example, the alternating sum $\sum_{p,q}(-1)^{p+q}h^{p,q}$ equals the topological Euler characteristic and is therefore a topological invariant, or certain linear combinations of Chern numbers equal the Pontryagin numbers, which are oriented topological invariants by Novikov \cite{Nov65}.

A preliminary problem is the determination of all universally valid linear relations between the considered numbers in a given dimension. E.g.\ Serre duality implies the point symmetry $h^{p,q}=h^{n-p,n-q}$, or the Hirzebruch--Riemann--Roch theorem yields the linear relations $\chi^p=\td^p$ between certain linear combinations of Hodge and Chern numbers, namely $\chi^p:=\sum_q(-1)^qh^{p,q}$ and $\td^p:=\int_X\ch(\Omega^p_X)\td(X)$. In Hirzebruch's problem one should always consider expressions of Hodge and Chern numbers modulo such universally valid relations.

For Chern numbers only, the answer to Hirzebruch's problem was given by Kotschick in \cite{Ko09,Ko12}, and it is the same in the K\"ahler and the general case. For Hodge and Chern numbers of compact K\"ahler manifolds, the answer was given by Kotschick and Schreieder in \cite{KS13}. Extending their techniques, the author solved the case of general compact complex manifolds in \cite{Ste22}. In that same article, it was also pointed out that beyond the K\"ahler realm, there is a more general problem to consider, namely taking into account `all' cohomological information and not just Hodge numbers, and some partial progress towards that more general problem was made.

In this article, we solve the generalised form of both problems (universal relations and topological invariants for Chern numbers and `all cohomology dimensions'). Before stating the precise results, let us recall the background.

On a general complex manifold, Dolbeault cohomology and de Rham cohomology are just the tip of an iceberg of cohomology theories that arise in different geometric contexts and can be computed from differential forms. The most famous additional ones are the Bott--Chern cohomology $H_{BC}=\ker\del\cap\ker\dbar/\im\del\dbar$ \cite{BC65}, the Aeppli cohomology $H_A=\ker\del\dbar/(\im\del+\im\dbar)$ \cite{Aep65}, and the higher pages of the Fr\"olicher spectral sequence \cite{Fro55}, but complex geometers have been considering many more variants \cite{Ang14,Big69,Fro55,PSU21,Sch07,Var86}. All of these are finite-dimensional on compact complex manifolds, but in general their values do not determine each other \cite{Ang14,Chen}, a priori giving rise to many non-equivalent variants of the problems of relations and topological invariants.

To consider all the numerical information in these cohomology groups at once, it is useful to shift perspective and consider the bicomplex of forms $A(X):=(A^{\bullet,\bullet}(X),\del,\dbar)$ on a complex manifold, rather than the cohomology groups derived from it. Any bounded bicomplex $A$ over a field (e.g.\ $A(X)$, whose support lies in $\{0,\dots,n\}^2$) decomposes into indecomposable summands with uniquely determined multiplicities, $A=\bigoplus_II^{\oplus m_I(A)}$ \cite{KQ,Ste21}. Each indecomposable is isomorphic to either a square or a zigzag:
\begin{center}
\arIndecIntro
\end{center}

Considered as functors from the category of bicomplexes, all cohomology groups mentioned above commute with arbitrary direct sums and vanish on squares. Hence, their dimension on $A(X)$ can be expressed as a linear combination of the zigzag multiplicities $m_Z(X):=m_Z(A(X))$ for zigzags $Z$. E.g., the numbers $m_Z(X)$ generalize Hodge and Betti numbers in the sense that
\begin{equation}\label{eq:bh}
b(X)=\sum_{Z\text{ odd zigzag}}m_Z(X),\qquad\qquad
h(X)=\sum_{Z\text{ zigzag}}m_Z(X),
\end{equation}

where a zigzag is called even or odd if it is of even or odd dimension and  $b(X)=\sum_k b_k(X)$ and $h(X)=\sum h^{p,q}(X)$ denote the total Betti and Hodge numbers (a similar formula holds true for the individual numbers).

Thus, the following variants of the initial problems take into account all cohomology dimensions at once:

\begin{problemx}[Universal relations]
Determine all linear relations between zigzag multiplicities and Chern numbers that hold universally on compact complex $n$-folds.
\end{problemx}

\begin{problemx}[Topological invariants]
Determine all linear combinations of zigzag multiplicities and Chern numbers which are topological invariants of compact complex $n$-folds.
\end{problemx}

There are four known universal relations \cite[\S4]{Ste21}. In the pictures, which show the board $\board n$ of bidegrees of a compact complex $n$-fold ($p$ to the right, $q$ upwards; dots and arrows as above), $Z$ is drawn in black and $\tau Z$, resp.\ $\sigma Z$, in blue, where $\tau$ is the reflection in the diagonal and $\sigma$ the point reflection in the centre of the board, reversing all arrows:
\begin{center}
\begin{tabular}{@{}c@{\qquad}c@{}}
\arRone & \arRtwo\\[2pt]
(R1) \emph{Real structure}: $m_Z=m_{\tau Z}$ & (R2) \emph{Serre duality}: $m_Z=m_{\sigma Z}$\\[8pt]
\arRthree & \arRfour\\[2pt]
(R3) \emph{Only dots in the corners}: $m_Z=0$ & (R4) \emph{No lines in dimension $2$}: $m_Z=0$\\
if $Z$ is not a dot and meets a corner & if $n=2$ and $Z$ has length two
\end{tabular}
\end{center}

Then our main results are:

\begin{thmx}\label{thmA}
All universal $\QQ$-linear \vgreen{\textup(resp.\ $\ZZ/N\ZZ$-linear\textup)} relations between zigzag multiplicities and Chern numbers in a given dimension arise from \textup{\crefrange{rel:R1}{rel:R4}} and the Hirzebruch--Riemann--Roch theorem \vgreen{\textup(resp.\ and the Hattori--Stong congruences\textup)}.
\end{thmx}

The Hattori--Stong congruences are the universal congruences among the Chern numbers alone \cite{AH61,Sto65,Hat66}. They are the integrality conditions imposed by the index theorem applied to all bundles associated with the tangent bundle. The theorem is true both without and with the text in green; see \Cref{sec:thmA-chern} for the precise statement.

\begin{thmx}\label{thmB}
Given $n\ge3$, for a $\QQ$-linear \vgreen{\textup(resp.\ $\ZZ/N\ZZ$-linear\textup)} combination $L$ of zigzag multiplicities and Chern numbers the following are equivalent:
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item $L$ is invariant under \vblue{orientation-preserving} homeomorphisms of compact complex $n$-folds;
\item $L$ is invariant under \vblue{orientation-preserving} diffeomorphisms of compact complex $n$-folds;
\item modulo the universal relations, $L$ is a linear combination of Betti \vblue{and Pontryagin} numbers \vgreen{\textup(resp.\ the value of $L$ only depends on the Betti\vblue{, Pontryagin} and Stiefel--Whitney numbers\textup)}.
\end{enumerate}
\end{thmx}

In \Cref{thmB}, one may read only the text in black, or include the text in blue, the text in green, or both: each of the four readings is a true theorem. The blue text gives the version for maps which preserve the orientation and the green text, as in \Cref{thmA}, the version for congruences. In the latter, `only depends on' cannot be replaced by `is a linear combination of': for odd $n$, the middle Betti number $b_n$ is even, and $b_n/2$ modulo $2$ is an invariant which is not a linear combination of Betti numbers modulo $2$. For odd $N$ the Stiefel--Whitney numbers can be omitted; for even $N$ they are needed in general, in the unoriented case precisely for $n\ge4$ and in the oriented case precisely for $n=5$, $n=7$ and $n\ge9$. For example, the Chern number $c_2c_3$ of a compact complex $5$-fold is a homotopy invariant modulo $2$ which is not determined by the Betti numbers. See \Cref{sec:thmB-chern} for the precise statements, which include the corresponding results for Hodge and Chern numbers of smooth projective varieties.

\Cref{thmA} answers \cite[Question~8.14]{Ste22}, and \Cref{thmB} confirms \cite[Conj.~2.13]{Ste25}. The restriction $n\ge3$ in \Cref{thmB} cannot be relaxed to $n\ge2$: on a compact complex surface, the multiplicity of the three-dimensional zigzag with bidegrees $(1,0)$, $(1,1)$, $(0,1)$ (the third zigzag pictured above; it is $S^{0,0}_1$, see \Cref{not:zigzag-labels}) is $h^{0,1}-h^{1,0}\in\{0,1\}$, which equals $b_1$ modulo $2$ \cite[Ch.~IV, \S2]{BHPV} and is therefore a homeomorphism invariant without being a linear combination of Betti numbers (nor of Betti numbers and the signature); see \Cref{rem:dimtwo}.

For the proof of \Cref{thmA}, one needs to systematically construct counterexamples violating any other possible linear relation. Using disjoint unions and products, one can reduce to five construction problems in any given dimension $\ge5$ (and a few more sporadic ones in low dimensions), that ask for compact complex manifolds which are cohomologically very far from being K\"ahler (or satisfying the $\del\dbar$-lemma), while having at the same time minimal dimension. The solutions of these are interesting by themselves. For example, we show:

\begin{thmx}\label{thmC}
For any $n\ge3$ and each of the following properties, there exists a compact complex $n$-fold satisfying it:
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item\label{thmC:upper} There is a non-zero Fr\"olicher differential $d_{n-1}\colon E_{n-1}^{0,n-1}\to E_{n-1}^{n-1,1}$.
\item\label{thmC:lower} There is a non-zero Fr\"olicher differential $d_{n-1}\colon E_{n-1}^{0,n-2}\to E_{n-1}^{n-1,0}$.
\item\label{thmC:real} There is a non-zero de Rham class $0\ne c\in H^{n-1}$ which is represented by a holomorphic form and by its conjugate.
\end{enumerate}
\end{thmx}

Each of these properties means that the multiplicity of the corresponding zigzag in the following pictures is non-zero:
\begin{center}
\begin{tabular}{@{}c@{\qquad}c@{\qquad}c@{}}
\arEnSingle & \arEpnSingle & \arMnSingle\\[2pt]
\ref{thmC:upper} & \ref{thmC:lower} & \ref{thmC:real}
\end{tabular}
\end{center}
In all three cases the dimension is the minimal possible one, that is, $n-1$ cannot be replaced by $n$: a non-zero differential $d_n$ would give a zigzag which meets a corner of the board, and for a class in $H^n$ as in \ref{thmC:real} the ends of the zigzag would lie in the corners $(n,0)$ and $(0,n)$. Both are excluded by \Cref{rel:R3}.

Concerning \ref{thmC:upper} and \ref{thmC:lower}: It was known before that the Fr\"olicher spectral sequence can degenerate arbitrarily late \cite{BR14} (correcting \cite{Rol08}), but for general $r$ the minimal known dimension of an example with a non-zero differential $d_r$ was roughly $4r$: the examples of Bigalke and Rollenske have $d_r\ne0$ in complex dimension $4r-2$. Smaller dimensional examples were known only for small $r$: For instance, the literature so far contained examples of 3-folds with $d_2^{0,2}\neq 0$ \cite[proof of Thm.~4.1]{COUV16}, but not of 3-folds with $d_2^{0,1}\neq 0$ (in fact, they provably cannot exist on nilmanifolds) \cite[Prop.~9.9]{Ste22}, based on \cite[Thm.~4.1]{COUV16}; see also \cite[Rem.~2.6]{LUV24}, or of 4-folds with $d_3\ne0$ \cite[paragraph after Rem.~2.6]{LUV24}; see also \cite{CFG91} for a 4-fold with $d_2\neq0$ and a 6-fold with $d_3\neq0$.
Up to the symmetries \Cref{rel:R1} and \Cref{rel:R2}, a differential $d_{n-1}$ can only start in the bidegrees $(0,n-1)$ and $(0,n-2)$, and in fact we realize both of them in every dimension $n\geq 3$, as asked in \cite[Problem~11.2]{Ste22}.
Our examples arise as holomorphic principal elliptic bundles and towers of such bundles over products of curves with complex multiplication, and as free quotients of these; their Fr\"olicher spectral sequences are computed by means of finite models.

Concerning \ref{thmC:real}: For odd $n$, such examples had been found before on nilmanifolds by Daniele Angella, recorded in \cite[\S9.4]{Ste22}, but the method of construction did not  extend to even dimensions in any obvious way (cf.~\cite[Problem~11.1]{Ste22}).

For \Cref{thmB}, one again needs to systematically produce counterexamples in any dimension: this time of pairs $(X,X')$ of homeomorphic or diffeomorphic compact complex $n$-folds with different values of the zigzag multiplicities or Chern numbers. To realise different zigzag multiplicities, we use pairs of complex structures on the same manifold, many of them deformations of each other and most of them with vanishing Chern numbers: left-invariant structures on nilmanifolds and solvmanifolds, the twistor space of a flat torus together with the product of the torus and the projective line, principal elliptic bundles over a base whose complex structure is changed, and, in dimension three, a deformation of twistor spaces \cite{ES93}; in addition, products of the homeomorphic surfaces of \cite{Ko92,KS13} with curves and projective planes. Examples with different Chern numbers are Kotschick's products of homeomorphic surfaces with the projective line \cite{Ko92,Ko09} and with the projective plane \cite{KS13}, and pairs of projective bundles over products of projective spaces.

For the part of \Cref{thmB} involving congruences of characteristic numbers, the main improvement over the state of the art concerns congruences with even modulus, which were already left open in \cite{KS13} in the projective case. In this regard the main technical advance is:

\begin{thmx}\label{thmD}
For every $n=2^k-1$ with $k\ge2$, there are oriented diffeomorphic connected smooth complex projective varieties $X_+$, $X_-$ of dimension $n$ such that $s_n[X_+]-s_n[X_-]\equiv2$ modulo $4$.
\end{thmx}

Here $s_n$ denotes the Chern number which corresponds to the $n$-th power sum of the Chern roots. The varieties $X_\pm$ are complete intersections in the product of the projective line with a projective space. That they are diffeomorphic follows from Jupp's classification \cite{Jup73} for $n=3$ and from modified surgery \cite{Kre99,CN25} for $n\ge7$; see \Cref{prop:complete-intersections} and \Cref{sec:complete-intersections}. In the other dimensions, the corresponding pairs are projective bundles over products of projective spaces (\Cref{lem:chern-pairs}), and for congruences with odd modulus \Cref{thmD} is not needed (\Cref{rem:without-ci}).

\vfill

\noindent\textbf{Acknowledgments.} The results were obtained with a collaborator, who prefers to stay anonymous for the moment.

\medskip\noindent\textbf{AI declaration.} The results were obtained with heavy use of various versions of commercial AI models over many sessions over the course of the last 5 months. We are in an ongoing process of digesting, contextualizing and streamlining the arguments (again using AI heavily). This draft mixes human and AI written text, with the size of the AI-component (roughly) an increasing function of the page number. All sections have been reviewed by humans (with varying depth in the last part of the article) and AI.

\medskip\noindent\textbf{Context for posting.} On 10 December 2026, we became aware of the preprint \cite{Goe26}, which independently makes progress towards \Cref{thmA,thmC}. We then decided to make available the results in the present preliminary form. We have not yet had the time to properly read \cite{Goe26}, and plan to include a more detailed comparison in a future version.

\clearpage
\tableofcontents
\clearpage

\section{Reminder on zigzag multiplicities}\label{sec:prelim}

\subsection{Bicomplexes}\label{sec:bicomplexes}

\begin{definition}\label{def:bicomplex}
A \emph{bicomplex} (or double complex) is a bigraded $\CC$-vector space $A=\bigoplus_{p,q\in\ZZ}A^{p,q}$ together with two linear endomorphisms $\del$, $\dbar$ of bidegree $(1,0)$ and $(0,1)$ such that $\del^2=\dbar^2=\del\dbar+\dbar\del=0$. A morphism of bicomplexes is a linear map preserving the bigrading and commuting with $\del$ and $\dbar$. The \emph{support} of $A$ is the set $\supp A:=\{(p,q)\in\ZZ^2\mid A^{p,q}\neq0\}$, and $A$ is called \emph{bounded} if $\supp A$ is finite.
\end{definition}

All bicomplexes occurring in this article will be bounded.

\begin{example}\label{ex:bicomplexes}\leavevmode
\begin{enumerate}[label=\textup{(\roman*)}]
\item\label{ex:bicomplexes:forms} For a complex manifold $X$ of dimension $n$, the $\CC$-valued differential forms, decomposed according to type, form the bicomplex $A(X):=(A^{\bullet,\bullet}(X),\del,\dbar)$. Its support is contained in $\board n$.
\item\label{ex:bicomplexes:squares} A \emph{square} is a bicomplex of the form
\[
\begin{tikzcd}[column sep=small,row sep=normal]
A^{p,q+1}\arrow[r,"\del"] & A^{p+1,q+1}\\
A^{p,q}\arrow[u,"\dbar"]\arrow[r,"\del"'] & A^{p+1,q}\arrow[u,"\dbar"']
\end{tikzcd}
\quad=\quad
\begin{tikzcd}[column sep=small,row sep=normal]
\CC\arrow[r,"\mathrm{Id}"] & \CC\\
\CC\arrow[u,"\mathrm{Id}"]\arrow[r,"\mathrm{Id}"'] & \CC\arrow[u,"-\mathrm{Id}"']
\end{tikzcd}
\]
for some $(p,q)\in\ZZ^2$, all other components being zero.
\item\label{ex:bicomplexes:zigzags} A \emph{zigzag} is a bicomplex $Z$ all of whose non-zero components are copies of the one-dimensional vector space $\CC$, whose support is a finite sequence of bidegrees $c_1,\dots,c_\ell$ in which consecutive elements differ alternately by $(1,0)$ and $(0,-1)$ \textup(in particular, $\supp Z$ lies on two adjacent antidiagonals $p+q\in\{k,k+1\}$\textup), and such that every component of $\del$ or $\dbar$ between two non-zero components is the identity:
\[
\begin{tikzpicture}[>=latex,x=1.2cm,y=1.1cm,baseline={(current bounding box.center)},idlab/.style={font=\scriptsize,inner sep=1.5pt}]
  \node (a) at (0,2) {$\CC$};
  \node (b) at (1,2) {$\CC$};
  \node (c) at (1,1) {$\CC$};
  \node (d) at (2,1) {$\CC$};
  \node (e) at (2,0) {$\CC$};
  \node at (-0.45,2.5) {$\ddots$};
  \node at (2.45,-0.5) {$\ddots$};
  \draw[->] (a) -- node[idlab,above] {$\mathrm{Id}$} (b);
  \draw[->] (c) -- node[idlab,right] {$\mathrm{Id}$} (b);
  \draw[->] (c) -- node[idlab,above] {$\mathrm{Id}$} (d);
  \draw[->] (e) -- node[idlab,right] {$\mathrm{Id}$} (d);
\end{tikzpicture}
\]
The \emph{length} of $Z$ is the number $\ell=\ell(Z)=\dim Z$ of its non-zero components. A zigzag of length one is called a \emph{dot}, and a zigzag is called \emph{even} or \emph{odd} according to the parity of its length.
\end{enumerate}
\end{example}

\begin{theorem}[Folklore, {\cite[Thm.~2.3]{KQ}}, {\cite[Thm.~3]{Ste21}}]\label{thm:decomposition}\leavevmode
\begin{enumerate}[label=\textup{(\roman*)}]
\item\label{thm:decomposition:indec} Any bounded indecomposable bicomplex is isomorphic to either a square or a zigzag.
\item\label{thm:decomposition:mult} Any bounded bicomplex $A$ is isomorphic to a direct sum
\[
A\cong\bigoplus_{I\in\{\text{squares, zigzags}\}}I^{\oplus m_I(A)},
\]
with uniquely determined \textup(cardinal\textup) numbers $m_I(A)$.
\end{enumerate}
\end{theorem}

The squares in such a decomposition should be considered `contractible' and the zigzags as carrying the cohomological information. For $X$ a complex manifold, we will write $m_Z(X):=m_Z(A(X))$ for zigzags $Z$.

\begin{definition}\label{def:essfin}
A bicomplex $A$ is called \emph{essentially finite dimensional} if $m_Z(A)<\infty$ for all zigzags $Z$.
\end{definition}

\begin{remark}\label{rem:essfin-manifolds}
For $X$ a compact complex manifold, $A(X)$ is essentially finite dimensional. This follows from \Cref{rem:sum-multiplicities} below.
\end{remark}

We may thus associate to any compact complex manifold $X$ of dimension $n$ a `zigzag diagram': the formal $\ZZ$-linear combination of zigzags with support in $\board n$, weighted by their multiplicities $m_Z(X)$. E.g.
\begin{equation}\label{diag: CP1 and Hopf}
\begin{aligned}
\PP^1\colon&\quad\pic{\arPoneA}+\pic{\arPoneB}=\pic{\arPone}\\[2pt]
\text{Hopf surface}\colon&\quad\pic{\arHopfA}+\pic{\arHopfB}+\pic{\arHopfC}+\pic{\arHopfD}=\pic{\arHopf}
\end{aligned}
\end{equation}
The precise meaning of these diagrams is explained in \Cref{rem:Zn-diagrams}.

\begin{notation}\label{not:zigzag-labels}
We label zigzags as in \cite[\S2]{Ste21}:
\begin{itemize}
\item For $d\in\ZZ$ and $(p,q)\in\ZZ^2$, $S^{p,q}_d$ denotes the odd zigzag with ends in the bidegrees $(p,d-p)$ and $(d-q,q)$ which is concentrated in the total degrees $d$ and $d+1$ if $p+q<d$, resp.\ $d$ and $d-1$ if $p+q>d$ \textup(equivalently, its de Rham class, cf.\ \Cref{prop:cohomology-zigzags}, has degree $d$ and lies in $F^p\cap\bar F^q$, but neither in $F^{p+1}$ nor in $\bar F^{q+1}$\textup). Its length is $2|d-p-q|+1$; for $p+q=d$ it is the dot in bidegree $(p,q)$.
\item For $l\ge1$, $S^{p,q}_{1,l}$ denotes the even zigzag of length $2l$ with ends $(p,q)$ and $(p+l,q-l+1)$ whose first and last maps are components of $\del$, and $S^{p,q}_{2,l}$ the even zigzag of length $2l$ with ends $(p,q)$ and $(p-l+1,q+l)$ whose first and last maps are components of $\dbar$.
\end{itemize}
For instance, the two zigzags of length three in \Cref{diag: CP1 and Hopf}, which carry the classes in $H^1_{dR}$ and $H^3_{dR}$ of the Hopf surface \cite[Rem.~19]{Ste21}, are $S^{0,0}_1$ and $S^{2,2}_3$, and the even zigzag in the third row of \Cref{fig:cohomology-zigzags} is $S^{0,2}_{1,2}$.
\end{notation}

\subsection{Cohomologies}\label{sec:cohomologies}

To any bicomplex $A$, one can associate various cohomology groups. We will only recall the most used ones:

\begin{itemize}
\item The \emph{total} (or de Rham) \emph{cohomology}
\[
H_{dR}(A):=H(\Tot A,d),\qquad\text{where}\quad\Tot^kA:=\bigoplus_{p+q=k}A^{p,q},\quad d:=\del+\dbar.
\]
It is a graded vector space with two decreasing filtrations by graded subspaces, the \emph{column filtration} $F$ and the \emph{row filtration} $\bar F$, induced by
\[
F^p\Tot A:=\bigoplus_{r\ge p}A^{r,\bullet}\qquad\text{and}\qquad\bar F^q\Tot A:=\bigoplus_{s\ge q}A^{\bullet,s}.
\]
For $A=A(X)$, this is the de Rham cohomology $H_{dR}(X;\CC)$ with the Hodge filtration and its complex conjugate.
\item The \emph{Dolbeault cohomology} and the \emph{conjugate Dolbeault cohomology}
\[
H_{\dbar}(A):=\frac{\ker\dbar}{\im\dbar}\qquad\text{and}\qquad H_\del(A):=\frac{\ker\del}{\im\del},
\]
which are bigraded vector spaces. They are the first pages of the spectral sequences of the column, resp.\ row filtration. The former is the \emph{Fr\"olicher spectral sequence} \cite{Fro55}
\[
E_1^{p,q}=H^{p,q}_{\dbar}(A)\Longrightarrow H^{p+q}_{dR}(A),\qquad\text{with differentials}\quad d_r\colon E_r^{p,q}\to E_r^{p+r,q-r+1}.
\]
\item The \emph{Bott--Chern cohomology} \cite{BC65} and the \emph{Aeppli cohomology} \cite{Aep65}
\[
H_{BC}(A):=\frac{\ker\del\cap\ker\dbar}{\im\del\dbar}\qquad\text{and}\qquad H_A(A):=\frac{\ker\del\dbar}{\im\del+\im\dbar}.
\]
\end{itemize}

The following diagram summarises the maps and spectral sequences relating these invariants:
\begin{equation}\label{diag:diamond}
\begin{tikzcd}[column sep=4.5em,row sep=1.6em]
& H_{BC}(A)\arrow[dl]\arrow[d]\arrow[dr] & \\
H_\del(A)\arrow[dr]\arrow[r,Rightarrow] & H_{dR}(A)\arrow[d] & H_{\dbar}(A)\arrow[dl]\arrow[l,Rightarrow]\\
& H_A(A) &
\end{tikzcd}
\end{equation}
Here, the arrows are  maps induced by the identity on representatives, and the double arrows stand for the `Fr\"olicher' spectral sequences of the row and column filtrations.\\

All these cohomologies (and the other ones in the introduction) are functors $H$ on the category of bicomplexes which share two properties:
\begin{enumerate}[label=\textup{(\roman*)}]
\item\label{coh:squares} They vanish on squares: $H(\text{square})=0$.
\item\label{coh:sums} They commute with arbitrary direct sums: $H\bigl(\bigoplus_{i\in I}A_i\bigr)\cong\bigoplus_{i\in I}H(A_i)$.
\end{enumerate}
Consequently, their value on a bounded bicomplex is determined by their values on zigzags.

Each cohomology group measures different information. For a zigzag $Z$, we call a non-zero component a \emph{sink} if no non-zero map starts in it, and a \emph{source} if no non-zero map ends in it.

\begin{proposition}[{\cite[Prop.~6, Lemma~8]{Ste21}}]\label{prop:cohomology-zigzags}
Let $Z$ be a zigzag. 
\begin{enumerate}[label=\textup{(\roman*)}]
\item\label{prop:cohomology-zigzags:ABC} $H_{BC}(Z)$ is spanned by the sinks and $H_A(Z)$ by the sources of $Z$, i.e.\ $H^{p,q}_{BC}(Z)$ \textup(resp.\ $H^{p,q}_A(Z)$\textup) is one-dimensional if $Z^{p,q}$ is a sink \textup(resp.\ a source\textup) and zero otherwise.
\item\label{prop:cohomology-zigzags:odd} If $Z=S^{p,q}_d$ is odd \textup(including the case $p+q=d$ of a dot\textup), then $H_{dR}(Z)$ is one-dimensional, concentrated in degree $d$, and $\gr^{p'}_F\gr^{q'}_{\bar F}H_{dR}(Z)\neq0$ if and only if $(p',q')=(p,q)$. Moreover, $H_{\dbar}(Z)$ is one-dimensional, concentrated in bidegree $(p,d-p)$, $H_\del(Z)$ is one-dimensional, concentrated in bidegree $(d-q,q)$, and all differentials $d_r$, $r\ge1$, of both spectral sequences vanish.
\item\label{prop:cohomology-zigzags:even} If $Z=S^{p,q}_{1,l}$ is even, then $H_{dR}(Z)=0$ and $H_\del(Z)=0$, while $H_{\dbar}(Z)$ is two-dimensional, concentrated in the bidegrees $(p,q)$ and $(p+l,q-l+1)$. In the Fr\"olicher spectral sequence, $d_l\colon E_l^{p,q}\to E_l^{p+l,q-l+1}$ is an isomorphism and $d_r=0$ for $r\ne l$. If $Z=S^{p,q}_{2,l}$, then $H_{dR}(Z)=0$ and $H_{\dbar}(Z)=0$, while $H_\del(Z)$ is two-dimensional, concentrated in the bidegrees $(p,q)$ and $(p-l+1,q+l)$, and in the spectral sequence $(\bar E_r,\bar d_r)$ of the row filtration, $\bar d_l\colon\bar E_l^{p,q}\to\bar E_l^{p-l+1,q+l}$ is an isomorphism and $\bar d_r=0$ for $r\ne l$.
\end{enumerate}
Consequently, for any bicomplex $A$,
\begin{gather*}
h^{p,q}_{BC}(A)=\sum_{Z\colon(p,q)\textup{ sink of }Z}m_Z(A),\qquad h^{p,q}_{A}(A)=\sum_{Z\colon(p,q)\textup{ source of }Z}m_Z(A),\\
m_{S^{p,q}_k}(A)=\dim\gr^p_F\gr^q_{\bar F}H^k_{dR}(A),\qquad b_k(A)=\sum_{p,q}m_{S^{p,q}_k}(A),\\
m_{S^{p,q}_{1,l}}(A)=\rk\bigl(d_l\colon E_l^{p,q}\to E_l^{p+l,q-l+1}\bigr),\qquad m_{S^{p,q}_{2,l}}(A)=\rk\bigl(\bar d_l\colon\bar E_l^{p,q}\to\bar E_l^{p-l+1,q+l}\bigr),\\
h^{p,q}_{\dbar}(A)=\sum_{q'}m_{S^{p,q'}_{p+q}}(A)+\sum_{l\ge1}\bigl(m_{S^{p,q}_{1,l}}(A)+m_{S^{p-l,q+l-1}_{1,l}}(A)\bigr),
\end{gather*}
where $b_k:=\dim H^k_{dR}$, $h^{p,q}_{\dbar}:=\dim H^{p,q}_{\dbar}$ etc., and $(\bar E_r,\bar d_r)$ denotes the spectral sequence of the row filtration, indexed by bidegree.
\end{proposition}
\begin{proof}
Since all these cohomologies vanish on squares and commute with direct sums, it suffices to check the statements on a single zigzag, where they follow by inspection, see \cite{Ste21}.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tabular}{cc@{\qquad}ccccc}
\toprule
\multicolumn{2}{c@{\qquad}}{zigzag} & \multicolumn{5}{c}{cohomology}\\
\cmidrule{3-7}
& & $H_{\dbar}$ & $H_\del$ & $H_{BC}$ & $H_A$ & $H_{dR}$\\
\midrule
$S^{0,0}_1$ & \arCohGammaZ & \arCohGammaDol & \arCohGammaDel & \arCohGammaBC & \arCohGammaA & \arCohGammadR\\
\addlinespace[4pt]
$S^{2,2}_3$ & \arCohElbowZ & \arCohElbowDol & \arCohElbowDel & \arCohElbowBC & \arCohElbowA & \arCohElbowdR\\
\addlinespace[4pt]
$S^{0,2}_{1,2}$ & \arCohEvenZ & \arCohEvenDol & \arCohEvenDel & \arCohEvenBC & \arCohEvenA & \arCohEvendR\\
\bottomrule
\end{tabular}
\caption{
  The cohomologies of three zigzags. Shaded cells mark the (bi)degrees in which the cohomology is non-zero. $H_{\dbar}$ detects the ends at which the zigzag has a horizontal arrow, $H_\del$ those at which it has a vertical arrow, and both detect dots; Bott--Chern and Aeppli cohomology count sinks, resp.\ sources. Even zigzags contribute spectral sequence differentials, odd zigzags de Rham classes.}\label{fig:cohomology-zigzags}
\end{figure}

\begin{corollary}\label{cor:extremal}
Let $A$ be a bicomplex supported in the first quadrant $(p,q\ge0)$. The multiplicities of the two odd zigzags of maximal length $2k+1$ carrying classes in degree $k$, i.e.\ of $S^{k,k}_k$ and of $S^{0,0}_k$ \textup(see \Cref{fig:extremal}\textup), are
\begin{gather*}
m_{S^{k,k}_k}(A)=\dim\bigl(F^kH^k_{dR}(A)\cap\bar F^kH^k_{dR}(A)\bigr),\\
m_{S^{0,0}_k}(A)=\dim H^k_{dR}(A)\big/\bigl(F^1H^k_{dR}(A)+\bar F^1H^k_{dR}(A)\bigr).
\end{gather*}
\end{corollary}
\begin{proof}
By \Cref{prop:cohomology-zigzags}, $m_{S^{p,q}_k}(A)=\dim\gr^p_F\gr^q_{\bar F}H^k_{dR}(A)$, and
\[
\gr^p_F\gr^q_{\bar F}H^k_{dR}(A)=\frac{F^p\cap\bar F^q}{F^{p+1}\cap\bar F^q+F^p\cap\bar F^{q+1}},
\]
where all filtration steps are taken in $H^k_{dR}(A)$. If $A$ is supported in the first quadrant, then $F^0=\bar F^0=H^k_{dR}(A)$ and $F^{k+1}=\bar F^{k+1}=0$, so the two formulas are the cases $(p,q)=(k,k)$ and $(p,q)=(0,0)$.
\end{proof}

\begin{figure}[ht]
\centering
\arExtremalZero\qquad\qquad\arExtremalK
\caption{The zigzags $S^{0,0}_k$ and $S^{k,k}_k$ for $k=2$.}\label{fig:extremal}
\end{figure}

\begin{remark}\label{rem:sum-multiplicities}
In particular, on compact complex manifolds, one has
\[
\sum_Zm_Z(X)=\tfrac12\bigl(h_{\dbar}(X)+h_\del(X)\bigr)=h_{\dbar}(X)<\infty,
\]
where $h_{\dbar}:=\sum_{p,q}h^{p,q}_{\dbar}$ etc. Indeed, by \Cref{prop:cohomology-zigzags} one has $(h_{\dbar}+h_\del)(Z)=2$ on every zigzag and complex conjugation gives $h_\del(X)=h_{\dbar}(X)$. Finally, $h_{\dbar}(X)<\infty$ by elliptic theory.
\end{remark}

\begin{propdef}[{\cite[(5.15)--(5.17)]{DGMS75}}, see also {\cite[\S2]{Ste21}}]\label{propdef:ddbar}
For a bicomplex $A$ the following properties are equivalent:
\begin{enumerate}[label=\textup{(\roman*)}]
\item\label{propdef:ddbar:inj} the natural map $H_{BC}(A)\to H_A(A)$ is injective;
\item\label{propdef:ddbar:iso} all maps \textup(i.e.\ simple arrows\textup) in \Cref{diag:diamond} are isomorphisms;
\item\label{propdef:ddbar:dots} $m_Z(A)=0$ for all zigzags $Z$ of length $>1$, i.e.\ $A$ is a direct sum of squares and dots.
\end{enumerate}
If $A$ \textup(resp.\ $A(X)$ for a complex manifold $X$\textup) satisfies these conditions, then $A$ \textup(resp.\ $X$\textup) is said to have the \emph{$\del\dbar$-property}, or to satisfy the $\del\dbar$-lemma. In this case, every element which is $\del$-closed and $\dbar$-exact, or $\dbar$-closed and $\del$-exact, is $\del\dbar$-exact, by \ref{propdef:ddbar:inj}.
\end{propdef}

\subsection{Quasi-isomorphisms}\label{sec:quasi-isomorphisms}

We will need two refined notions of quasi-isomorphisms that preserve all, or at least some, information on zigzag multiplicities.

\begin{defprop}[{\cite[Lemma~1.5, Thm.~1.21, Def.~1.22]{PHT}}]\label{defprop:pp-qiso}
For a map of bicomplexes $f\colon A\to B$, the following assertions are equivalent:
\begin{enumerate}[label=\textup{(\roman*)}]
\item\label{defprop:pp-qiso:htpy} \emph{pluripotential chain homotopy equivalence}: There is a map $g\colon B\to A$ such that $g\circ f-\mathrm{Id}_A$ and $f\circ g-\mathrm{Id}_B$ are of the form $\del\dbar h-\del h\dbar+\dbar h\del-h\dbar\del$ for linear maps $h$ of bidegree $(-1,-1)$.
\item\label{defprop:pp-qiso:ABC} \emph{ABC quasi-isomorphism}: $H_{BC}(f)$ and $H_A(f)$ are isomorphisms.
\item\label{defprop:pp-qiso:zig} \emph{isomorphism on zigzags}: For any decomposition $A=A^{zig}\oplus A^{sq}$ and $B=B^{zig}\oplus B^{sq}$ into a direct sum of zigzags and a direct sum of squares, the induced map $A^{zig}\to B^{zig}$ is an isomorphism.
\end{enumerate}
If these are satisfied, $f$ is called a \emph{pluripotential quasi-isomorphism}.
\end{defprop}

The word `pluripotential' alludes to the equation $x=\del\dbar y$. $H_{BC}$ and $H_A$ measure existence and (essential) uniqueness of solutions to this equation.

\begin{remark}\label{rem:E1}
Since all our bicomplexes are bounded, the conditions in \Cref{defprop:pp-qiso} are further equivalent to $H_\del(f)$ and $H_{\dbar}(f)$ being isomorphisms, i.e.\ to $f$ being an \emph{$E_1$-isomorphism} in the sense of \cite[Def.~10]{Ste21}, see \cite[Thm.~1.21]{PHT} and \cite[Cor.~13]{Ste21}. If $A$ and $B$ carry real structures, i.e.~antilinear involutions which map $A^{p,q}$ to $A^{q,p}$ and exchange $\del$ and $\dbar$, as complex conjugation does on $A(X)$, and if $f$ commutes with them, then it suffices that $H_{\dbar}(f)$ is an isomorphism.
\end{remark}

\begin{remark}[Caution]\label{rem:row-column-caution}
In \Cref{rem:E1}, it is essential that one and the same map induces isomorphisms in $H_\del$ and in $H_{\dbar}$. To illustrate this, consider
\[
A:=S^{0,0}_1\oplus S^{1,1}_1\qquad\text{and}\qquad B:=S^{0,1}_1\oplus S^{1,0}_1,
\]
i.e.\ the sum of the two zigzags of length three with ends in the bidegrees $(0,1)$ and $(1,0)$, resp.\ the sum of the two dots in these bidegrees. The ends of $S^{0,0}_1$ are sources and those of $S^{1,1}_1$ are sinks, so the projection of $S^{0,0}_1$ onto either of its ends and the inclusion of either end into $S^{1,1}_1$ are morphisms of bicomplexes. Applying them to one summand each, we obtain
\begin{align*}
A=\pic{\arCautL}\oplus\pic{\arCautRevL}&\longrightarrow\pic{\arCautDotA}\oplus\pic{\arCautRevL}\longleftarrow\pic{\arCautDotA}\oplus\pic{\arCautDotB}=B,\\
A=\pic{\arCautL}\oplus\pic{\arCautRevL}&\longrightarrow\pic{\arCautDotB}\oplus\pic{\arCautRevL}\longleftarrow\pic{\arCautDotB}\oplus\pic{\arCautDotA}=B.
\end{align*}
By \Cref{prop:cohomology-zigzags}\ref{prop:cohomology-zigzags:odd}, the maps in the first line induce isomorphisms in $H_{\dbar}$ and those in the second line induce isomorphisms in $H_\del$. Nevertheless, there is no pluripotential quasi-isomorphism between $A$ and $B$ in either direction: both consist of zigzags only and they are not isomorphic, cf.\ \Cref{defprop:pp-qiso}\ref{defprop:pp-qiso:zig}.

\end{remark}

\begin{lemma}[{cf.~\cite[Prop.~11]{Ste21}}]\label{lem:pp-qiso-multiplicities}
For bicomplexes $A,B$, there exists a pluripotential quasi-isomorphism $f\colon A\to B$ if and only if $m_Z(A)=m_Z(B)$ for all zigzags $Z$.
\end{lemma}
\begin{proof}
If $f$ exists, then $A^{zig}\cong B^{zig}$ by \Cref{defprop:pp-qiso}\ref{defprop:pp-qiso:zig}, so the multiplicities agree by \Cref{thm:decomposition}. Conversely, choose decompositions as in \Cref{defprop:pp-qiso}\ref{defprop:pp-qiso:zig} and an isomorphism $\varphi\colon A^{zig}\to B^{zig}$. Then the composition $A\to A^{zig}\xrightarrow{\varphi}B^{zig}\to B$ of the projection, $\varphi$ and the inclusion induces isomorphisms in $H_{BC}$ and $H_A$, since these vanish on squares.
\end{proof}

\begin{notation}\label{not:simeq}
Write $A\simeq B$ if there exists a pluripotential quasi-isomorphism $f\colon A\to B$. By \Cref{lem:pp-qiso-multiplicities}, $\simeq$ is an equivalence relation.
\end{notation}

\medskip\noindent\emph{Filtered quasi-isomorphisms.} The second notion only uses the total complex of a bicomplex together with its column filtration.

\begin{definition}\label{def:filtered-qiso}\leavevmode
\begin{enumerate}[label=\textup{(\roman*)}]
\item A \emph{filtered complex} is a complex $(M,d)$ of $\CC$-vector spaces with a decreasing filtration by subcomplexes $F^pM$, $p\in\ZZ$, which is finite in every degree, i.e.\ for every $k$ one has $F^pM^k=M^k$ for $p\ll0$ and $F^pM^k=0$ for $p\gg0$. A \emph{filtered cdga} is a commutative differential graded algebra $M$ over $\CC$ which is a filtered complex such that $F^0M=M$ and $F^pM\cdot F^{p'}M\subseteq F^{p+p'}M$.
\item A morphism of filtered complexes $f\colon M\to N$, i.e.\ a morphism of complexes with $f(F^pM)\subseteq F^pN$ for all $p$, is a \emph{filtered quasi-isomorphism} if it induces an isomorphism $H(\gr_FM)\to H(\gr_FN)$.
\item A \emph{filtered model} of a filtered cdga $A$ is a filtered cdga $M$ together with a chain
\[
A=M_0\longleftrightarrow M_1\longleftrightarrow\cdots\longleftrightarrow M_r=M
\]
of filtered quasi-isomorphisms of filtered cdga's, each pointing in either direction.
\end{enumerate}
\end{definition}

For a bounded bicomplex $A$, the total complex $\Tot A$ with the column filtration $F$ is a filtered complex with $H(\gr^p_F\Tot A)=H^{p,\bullet}_{\dbar}(A)$, and its spectral sequence is the Fr\"olicher spectral sequence. So a morphism of bounded bicomplexes induces a filtered quasi-isomorphism of total complexes if and only if it induces an isomorphism in Dolbeault cohomology; in particular, every pluripotential quasi-isomorphism does, by \Cref{rem:E1}. If $A$ is a bigraded algebra with $A^{p,q}=0$ for $p<0$, graded commutative with respect to the total degree, on which $\del$ and $\dbar$ act as derivations, then $\Tot A$ is a filtered cdga. For a complex manifold $X$, we always consider $A(X)$ as a filtered cdga in this way, i.e.\ with $d=\del+\dbar$ and the Hodge filtration $F^pA(X)=\bigoplus_{r\ge p}A^{r,\bullet}(X)$, and by a \emph{filtered model of $X$} we mean a filtered model of $A(X)$.

\begin{lemma}\label{lem:filtered-qiso}
A filtered quasi-isomorphism $f\colon M\to N$ induces isomorphisms $H(F^pM)\to H(F^pN)$ for all $p$, in particular a filtered isomorphism $(H(M),F)\cong(H(N),F)$, and isomorphisms between all pages $E_r$, $r\ge1$, of the spectral sequences of the filtrations. Consequently, if the total complexes of two bounded bicomplexes $A$ and $B$ are connected by a chain of filtered quasi-isomorphisms, then the Fr\"olicher spectral sequences of $A$ and $B$ are isomorphic from $E_1$ on, and $m_Z(A)=m_Z(B)$ for all even zigzags $Z=S^{p,q}_{1,l}$ of the first kind.
\end{lemma}
\begin{proof}
The map $f$ induces an isomorphism on $E_1=H(\gr_F)$, hence on all later pages, and likewise for the filtered subcomplexes $F^pM\to F^pN$. As the filtrations are finite in every degree, these spectral sequences converge, so $f$ induces isomorphisms $H(F^pM)\cong H(F^pN)$. The last statement follows from the formula for $m_{S^{p,q}_{1,l}}$ in \Cref{prop:cohomology-zigzags}.
\end{proof}

\begin{remark}\label{rem:filtered-qiso-odd}
Filtered quasi-isomorphisms do not preserve the multiplicities of odd zigzags in general: the map $S^{0,0}_1\to S^{0,1}_1$ \textup(the target being the dot in bidegree $(0,1)$\textup) which is the identity in bidegree $(0,1)$ and zero elsewhere induces a filtered quasi-isomorphism of total complexes. For a complex manifold $X$, however, a filtered model determines the multiplicities of all even zigzags, since $m_{S^{p,q}_{2,l}}(X)=m_{S^{q,p}_{1,l}}(X)$ by complex conjugation.
\end{remark}

We will construct filtered models by adjoining generators of degree one. For a filtered cdga $M$ and closed elements $\xi\in F^1M^2$ and $\eta\in M^2$, let $M\langle x,y\rangle$ denote the cdga $M\otimes\Lambda(x,y)$ with generators $x,y$ of degree one, $dx=\xi$ and $dy=\eta$, filtered multiplicatively with $x$ in $F^1$ and $y$ in $F^0$, i.e.
\[
F^p\bigl(M\langle x,y\rangle\bigr):=F^pM\oplus F^{p-1}M\cdot x\oplus F^pM\cdot y\oplus F^{p-1}M\cdot xy.
\]

\begin{lemma}\label{lem:filtered-hirsch}
Let $f\colon M\to N$ be a filtered quasi-isomorphism of filtered cdga's, and let $\xi\in F^1M^2$, $\eta\in M^2$, $\xi'\in F^1N^2$ and $\eta'\in N^2$ be closed elements such that $f(\xi)=\xi'+d\lambda$ and $f(\eta)=\eta'+d\nu$ for some $\lambda\in F^1N^1$ and $\nu\in N^1$. Then $f$, $x\mapsto x+\lambda$ and $y\mapsto y+\nu$ define a filtered quasi-isomorphism $M\langle x,y\rangle\to N\langle x,y\rangle$, where $dx=\xi$, $dy=\eta$ in the source and $dx=\xi'$, $dy=\eta'$ in the target.
\end{lemma}
\begin{proof}
The map is a morphism of filtered cdga's. On $\gr_F$, source and target are filtered by the subcomplexes spanned by the products containing at most $i$ of the generators $x,y$, for $i=0,1,2$. The map respects these subcomplexes, and on their successive quotients it is $\gr_Ff\otimes\mathrm{Id}$ on $\gr_FM\otimes\Lambda^i(x,y)$ with the differential $d\otimes\mathrm{Id}$, up to signs and shifts of the filtration, hence a quasi-isomorphism.
\end{proof}

\subsection{Products}
We define a graded ring that encodes the behaviour of bicomplexes under tensor product and whose graded pieces are the universal domains of additive cohomological invariants of bicomplexes of a given size.
The tensor product of bicomplexes $A,B$ is the bicomplex $A\otimes B$ with $(A\otimes B)^{p,q}:=\bigoplus A^{p',q'}\otimes B^{p'',q''}$, the sum running over $p'+p''=p$ and $q'+q''=q$, and with
\[
\del(a\otimes b):=\del a\otimes b+(-1)^{|a|}a\otimes\del b,\qquad\dbar(a\otimes b):=\dbar a\otimes b+(-1)^{|a|}a\otimes\dbar b,
\]
where $|a|$ denotes the total degree of $a$. The map $a\otimes b\mapsto(-1)^{|a||b|}b\otimes a$ is an isomorphism $A\otimes B\cong B\otimes A$.

\begin{definition}\label{def:Z}\leavevmode
\begin{enumerate}[label=\textup{(\roman*)}]
\item\label{def:Z:bico} For $n\ge0$, denote by $\Bico^f(n)$ the category of essentially finite dimensional bicomplexes with support in $\board n$.
\item\label{def:Z:n} Define $\cZ_n$ as the group completion of the monoid of pluripotential quasi-isomorphism classes of objects of $\Bico^f(n)$, with addition induced by the direct sum.
\end{enumerate}
\end{definition}

\begin{remark}\label{rem:Zn-diagrams}
Concretely, by \Cref{thm:decomposition} and \Cref{lem:pp-qiso-multiplicities}, $\cZ_n$ is the free abelian group on the zigzags with support in $\board n$. In particular, it has finite rank. The group $\cZ_n$ is where the diagrams in \Cref{diag: CP1 and Hopf} above live: 
We graphically represent an element in $\cZ_n$ as a formal linear combination of zigzag boards, with size depending on $n$. To save space, we will moreover often group summands on one board.
For any compact complex $n$-fold $X$, the bicomplex $A(X)$ defines an element $[X]_\cZ=\sum_Zm_Z(X)\,Z\in\cZ_n$.
\end{remark}

The following rings will be key bookkeeping tools in the proof of \Cref{thmA} and \Cref{thmB}:
Let $\CM_n$ denote the group of $\ZZ$-linear combinations of biholomorphism classes of connected compact complex manifolds of dimension $n$, and set
\[
\CM_*:=\bigoplus_{n\ge0}\CM_n\qquad\text{and}\qquad\cZ_*:=\bigoplus_{n\ge0}\cZ_n.
\]

\begin{proposition}\label{prop:Z-ring}
The tensor product turns $\cZ_*$ into a commutative graded ring, the cartesian product turns $\CM_*$ into a commutative graded ring, and sending a manifold to its bicomplex defines a homomorphism of graded rings
\[
\CM_*\longrightarrow\cZ_*,\qquad X\longmapsto[X]_\cZ\in\cZ_{\dim X}.
\]
\end{proposition}
\begin{proof}
By the K\"unneth formula for $H_\del$ and $H_{\dbar}$, one has $h_{\dbar}(A\otimes B)=h_{\dbar}(A)\,h_{\dbar}(B)$ and likewise for $h_\del$. Since $h_{\dbar}(Z)+h_\del(Z)=2$ for every zigzag $Z$ by \Cref{prop:cohomology-zigzags}, the number of zigzags in a decomposition of a bounded bicomplex $A$ is $\tfrac12(h_{\dbar}(A)+h_\del(A))$. Hence the tensor product maps $\Bico^f(m)\times\Bico^f(n)$ to $\Bico^f(m+n)$. If $f$ and $g$ are $E_1$-isomorphisms, then so is $f\otimes g$, which is therefore a pluripotential quasi-isomorphism by \Cref{rem:E1}. Since the tensor product distributes over direct sums and is commutative and associative up to isomorphism, it induces a commutative and associative bilinear product on $\cZ_*$.
The K\"unneth map $A(X)\otimes A(Y)\to A(X\times Y)$ is a pluripotential quasi-isomorphism \cite[Lemma~1.27]{PHT}.
\end{proof}

   \begin{remark}
      We stress that the direct sum defining $\cZ_*$ is external: a zigzag with support in $\board n$ defines different elements of $\cZ_n$ and of $\cZ_{n+1}$, in accordance with our convention of representing elements of $\cZ_n$ as combinations of boards with size $\board n$. 
  
      In \cite[\S3]{Ste21} and \cite[\S8]{Ste22}, the ring generated by all zigzags, without restriction on the support, is denoted $R_1$, resp.\ $R$, and $\cZ_*$ corresponds to the subring $\bigoplus_n\cZ_nz^n\subseteq R[z]$.
\end{remark}

\begin{definition}\label{def:U}
We denote by $\cU_*=\bigoplus_{n\ge0}\cU_n\subseteq\cZ_*$ the image of the homomorphism $\CM_*\to\cZ_*$ of \Cref{prop:Z-ring}. It is called the \emph{universal ring of cohomological invariants} of compact complex manifolds.
\end{definition}

The product of $\cZ_*$ can be described explicitly in terms of zigzags. 

\begin{notation}\label{not:shift}
For a bicomplex $A$ and $(r,s)\in\ZZ^2$, we denote by $A[r,s]$ the \emph{shifted} bicomplex with the same differentials and
\[
A[r,s]^{p,q}:=A^{p-r,q-s},\qquad\text{so that}\qquad\supp A[r,s]=\supp A+(r,s).
\]
In terms of the labels of \Cref{not:zigzag-labels},
\[
S^{p,q}_d[r,s]=S^{p+r,q+s}_{d+r+s}\qquad\text{and}\qquad S^{p,q}_{i,l}[r,s]=S^{p+r,q+s}_{i,l}\quad(i=1,2).
\]
\end{notation}

\begin{lemma}[{\cite[Prop.~16]{Ste21}}]\label{lem:products}
In $\cZ_*$, the following equalities hold (compare \Cref{fig:products}).
\begin{enumerate}[label=\textup{(\roman*)}]
\item\label{lem:products:odd} \textup{(odd $\times$ odd $=$ odd)} $S^{p,q}_d\cdot S^{p',q'}_{d'}=S^{p+p',q+q'}_{d+d'}$.
\item\label{lem:products:mixed} \textup{(odd $\times$ even $=$ even)} An odd zigzag acts on the even zigzags of the first, resp.\ second kind by the shift by the bidegree of its Dolbeault, resp.\ conjugate Dolbeault cohomology:
\[
S^{p,q}_d\cdot S^{p',q'}_{1,l}=S^{p',q'}_{1,l}[p,d-p]=S^{p+p',\,q'+d-p}_{1,l},\qquad
S^{p,q}_d\cdot S^{p',q'}_{2,l}=S^{p',q'}_{2,l}[d-q,q]=S^{p'+d-q,\,q+q'}_{2,l}.
\]
\item\label{lem:products:even} \textup{(even $\times$ even $=$ even)} For $l\le l'$,
\begin{align*}
S^{p,q}_{1,l}\cdot S^{p',q'}_{1,l'}&=S^{p+p',\,q+q'}_{1,l}+S^{p+p'+l',\,q+q'-l'+1}_{1,l},\\
S^{p,q}_{2,l}\cdot S^{p',q'}_{2,l'}&=S^{p+p',\,q+q'}_{2,l}+S^{p+p'-l'+1,\,q+q'+l'}_{2,l},
\end{align*}
and $S^{p,q}_{1,l}\cdot S^{p',q'}_{2,l'}=0$ for all $l,l'\ge1$.
\end{enumerate}
In particular, multiplication by the dot $S^{a,b}_{a+b}$ is the shift $Z\mapsto Z[a,b]$; the product of two odd zigzags of lengths $\ell,\ell'$ is an odd zigzag of length $\le\ell+\ell'-1$; the product of an odd and an even zigzag is an even zigzag of the same length as the even factor; and the product of two even zigzags is zero or a sum of two even zigzags whose length is the minimum of the lengths of the factors.
\end{lemma}

\begin{figure}[ht]
\centering
\begin{tabular}{@{}l@{\qquad}c@{\qquad\qquad}c@{}}
\ref{lem:products:odd} & $\arProdOddAPic$ & $\arProdOddBPic$\\[4pt]
 & \scriptsize$\arProdOddAEq$ & \scriptsize$\arProdOddBEq$\\[10pt]
\ref{lem:products:mixed} & $\arProdMixedAPic$ & $\arProdMixedBPic$\\[4pt]
 & \scriptsize$\arProdMixedAEq$ & \scriptsize$\arProdMixedBEq$\\[10pt]
\ref{lem:products:even} & $\arProdEvenAPic$ & $\arProdEvenBPic$\\[4pt]
 & \scriptsize$\arProdEvenAEq$ & \scriptsize$\arProdEvenBEq$
\end{tabular}
\caption{Examples for the three cases of \Cref{lem:products}.}\label{fig:products}
\end{figure}

\section{Smooth torus fibrations and models for the bicomplex of forms}\label{sec:models}
All manifolds needed as new geometric input for \Cref{sec:thmA}  and \Cref{thmB} can be taken as total spaces of holomorphic submersions $X\to B$ to a lower dimensional base, with all fibres being tori (not necessarily with the same complex structure). Hence, in this section we collect methods to compute some, or all, zigzag multiplicities of $X$ in such a situation.

\subsection{Setup and an averaging criterion}\label{sec:averaging}

We fix the terminology for holomorphic submersions with tori as fibres, and show that the forms which are invariant along the fibres are a model for all forms.

\begin{definition}\label{def:torus-fibration}
A \emph{smooth torus fibration} is a proper surjective holomorphic submersion $\pi\colon X\to B$ of complex manifolds all of whose fibres $X_b:=\pi^{-1}(b)$ are complex tori.
\end{definition}

Neither $X$ nor $B$ is assumed to be compact, and $\pi$ need not be a holomorphic fibre bundle.

\subsubsection{Monodromy and period map}

Let $\pi\colon X\to B$ be a smooth torus fibration with fibres of dimension $g$. We recall its basic invariants, following \cite[\S2]{Cla18} (see also \cite[\S3]{Cat04}, and for the case of elliptic surfaces, \cite{Kod63}). 
The groups $H_b:=H_1(X_b;\ZZ)\cong\ZZ^{2g}$ form a local system $H$ on $B$, the \emph{monodromy} of $\pi$. For connected $B$ and $b\in B$, this amounts to a representation of $\pi_1(B,b)$ on $H_b$. We say that $\pi$ has \emph{trivial monodromy} if $H$ is a constant local system. 

The complex structure of $X_b$ is recorded by the subspace $\cF_b\subseteq H_b\otimes\CC$ of those classes over which all holomorphic $1$-forms on $X_b$ integrate to zero: one has $H_b\otimes\CC=\cF_b\oplus\overline{\cF_b}$, and $X_b$ is, canonically up to translations, the torus
\[
(H_b\otimes\CC)/(\cF_b+H_b),
\]
i.e.\ the real torus $(H_b\otimes\RR)/H_b$ with the complex structure $I_b$ on $H_b\otimes\RR$ whose $(-i)$-eigenspace is $\cF_b$. 

The $\cF_b$ form a holomorphic subbundle $\cF$ of $H\otimes\mathcal O_B$, so that $(H,\cF)$ is a variation of Hodge structure of weight $-1$, which need not be polarisable. Over an open subset of $B$ on which $H$ is identified with a constant local system $\Lambda$, we may view $\cF$ as a holomorphic map $b\mapsto\cF_b$ to the open subset $\mathcal D_\Lambda$ of the Grassmannian of $g$-dimensional subspaces of $\Lambda\otimes\CC$ consisting of the subspaces which meet their conjugate trivially, i.e.\ to the space of complex structures on $\Lambda\otimes\RR$. This is the \emph{period map} of $\pi$; we call it \emph{locally constant} if all these maps are locally constant. If $H$ is constant, with group of global sections $\Lambda$, the period map is a single map $B\to\mathcal D_\Lambda$, and we call it \emph{constant} if this map is constant; for connected $B$ this is the same as being locally constant. 

Finally, the \emph{Jacobian fibration} 
\[
J(H,\cF):=(H\otimes\mathcal O_B/\cF)/H\longrightarrow B
\]
is a smooth torus fibration with a holomorphic section and a group structure on every fibre; it depends on the variation of Hodge structure $(H,\cF)$ only. We denote by $\cJ=\cJ(H,\cF)$ its sheaf of holomorphic sections, a sheaf of abelian groups on $B$. The fibre of $J(H,\cF)$ over $b$ is the group of translations of $X_b$, and $\pi$ is a torsor under it: translation defines a holomorphic map $J(H,\cF)\times_BX\to X$ which restricts to a simply transitive action on every fibre \cite[\S2.2]{Cla18}. Conversely, the smooth torus fibrations over $B$ together with an identification of their variation of Hodge structure with a given one $(H,\cF)$ are classified, up to isomorphism, by the classes of these torsors in $H^1(B,\cJ)$, with $J(H,\cF)$ corresponding to $0$ \cite[Prop.~2.1]{Cla18}. The exact sequence $0\to H\to H\otimes\mathcal O_B/\cF\to\cJ\to0$ of sheaves on $B$ yields an exact sequence
\begin{equation}\label{eq:jacobian-sequence}
  H^1(B,H\otimes\mathcal O_B/\cF)\longrightarrow H^1(B,\cJ)\xrightarrow{\ c\ }H^2(B;H)\longrightarrow H^2(B,H\otimes\mathcal O_B/\cF),
\end{equation}
and the image under $c$ of the class of $\pi$ is a topological invariant of $\pi$ \cite[\S2.2]{Cla18}.

\subsubsection{Differential geometric characterization of triviality of $H$ and $\cF$}
\begin{definition}\label{def:torus-actions}
Let $\pi\colon X\to B$ be a surjective holomorphic submersion of complex manifolds.
\begin{enumerate}[label=\textup{(\roman*)}]
\item\label{def:torus-actions:action} A \emph{fibrewise torus action} on $\pi$ is a free smooth action of a compact torus $T$ on $X$ by biholomorphisms whose orbits are the fibres of $\pi$.
\item\label{def:torus-actions:normalise} A group $\Delta$ acting on $X$ by biholomorphisms \emph{normalises} a fibrewise torus action of $T$ if there is a homomorphism $\rho\colon\Delta\to\operatorname{Aut}(T)$ to the automorphisms of the Lie group $T$ such that the actions of $T$ and $\Delta$ combine to an action of the semidirect product $T\rtimes_\rho\Delta$ on $X$, i.e.\ such that $\delta(t\cdot x)=\rho(\delta)(t)\cdot\delta(x)$ for all $\delta\in\Delta$, $t\in T$ and $x\in X$. In this case, $\Delta$ permutes the fibres of $\pi$ and thus acts on $B$, by biholomorphisms.
\end{enumerate}
\end{definition}

If $\pi$ admits a fibrewise torus action of $T$, then it is a smooth torus fibration: $\pi$ is proper, since it induces a homeomorphism $X/T\cong B$, and every fibre is a compact complex manifold on which $T$ acts simply transitively by biholomorphisms, hence a complex torus. For instance, the action of the structure group on a holomorphic principal torus bundle is a fibrewise torus action. In general, we have:

\begin{proposition}\label{prop:torus-fibrations}
Let $\pi\colon X\to B$ be a smooth torus fibration over a connected base $B$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item\label{prop:torus-fibrations:monodromy} The fibration $\pi$ has trivial monodromy if and only if there is a fibrewise torus action on $\pi$. In this case, the torus is $T=(\Lambda\otimes\RR)/\Lambda$ for the group $\Lambda$ of global sections of $H$, it acts on every fibre by translations, and the action is unique up to automorphisms of $T$.
 \item\label{prop:torus-fibrations:bundle} The period map of $\pi$ is locally constant if and only if $\pi$ is a holomorphic fibre bundle.
\item\label{prop:torus-fibrations:principal} The period map of $\pi$ is constant \textup(in particular, the monodromy is trivial\textup) if and only if $\pi$ is a holomorphic principal bundle, i.e.\ if and only if there is a fibrewise torus action on $\pi$ which is holomorphic with respect to some complex structure on the torus.
\item\label{prop:torus-fibrations:normalise} Every group of biholomorphisms of $X$ which permute the fibres of $\pi$ normalises every fibrewise torus action on $\pi$.
\end{enumerate}
\end{proposition}
All four statements follow from the fact that $\pi$ is a torsor under $J(H,\cF)$; we omit the proof.

\begin{example}\label{ex: triviality}Assume that $B$ is compact and connected, that the monodromy is trivial, and that $\pi$ carries a real polarisation in the sense of \cite[\S2.1]{Cla18}, e.g.\ that $X$ is K\"ahler or the fibres of $\pi$ are one-dimensional. Then the period map takes values in a Siegel upper half space, which is biholomorphic to a bounded domain; hence it is constant, and $\pi$ is a holomorphic principal bundle by \Cref{prop:torus-fibrations}. Without polarisation, this fails, e.g.\ the twistor spaces of \Cref{sec:twistor} have trivial monodromy, a compact base and a non-constant period map.
\end{example}

A smooth torus fibration with non-trivial monodromy over a connected base $B$ is reduced to one with trivial monodromy by pulling it back along a connected Galois covering $\tilde B\to B$ on which $H$ becomes constant, e.g.\ the universal covering: by \Cref{prop:torus-fibrations}, the pullback $\tilde X:=\tilde B\times_BX\to\tilde B$ carries a fibrewise torus action, and this action is normalised by the group $\Delta$ of deck transformations, which acts on $\tilde X$ with quotient $X$. \Cref{tab:torus-fibrations} shows where the fibrations used in this article fall in this picture.

\begin{table}[ht]
\centering\small
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.50\textwidth}>{\raggedright\arraybackslash}p{0.21\textwidth}>{\raggedright\arraybackslash}p{0.20\textwidth}@{}}
\toprule
smooth torus fibration & monodromy & period map\\
\midrule
holomorphic principal torus bundles:  \Cref{sec:torus-bundles}, e.g. nilmanifolds with nilpotent and rational complex structure \Cref{sec:nilmanifolds} & trivial & constant\\
\addlinespace
twistor spaces $Z\to\PP^1$ of flat tori, \Cref{sec:twistor} & trivial & not constant\\
\addlinespace
solvmanifolds $\Gamma\backslash(\CC^k\ltimes_\varphi V)\to\CC^k/\Gamma_B$ with $\varphi$ $\CC$-linear, see \Cref{rem:solvmanifolds-kasuya} & action of $\Gamma_B$ on $\Gamma_V$ via $\varphi$ & locally constant\\
\addlinespace
the same for general $\varphi$, see \Cref{sec:solvmanifolds} and  $\Sigma$ in \Cref{lem:solvmanifold} & action of $\Gamma_B$ on $\Gamma_V$ via $\varphi$ & in general not locally constant\\
\bottomrule
\end{tabular}
\caption{The smooth torus fibrations considered in this article, with their monodromy and period map in the sense of \Cref{sec:averaging}.}\label{tab:torus-fibrations}
\end{table}

\subsubsection{An averaging criterion} For a smooth torus fibration with trivial monodromy, the forms which are invariant under the torus are a model for the bicomplex of all forms. When the period map is constant and $X$ is compact, this is well-known, see \cite[Cor.~4.3, Cor.~4.10]{IK19}. In the generality of \Cref{thm:averaging} below, we did not find this in the literature.

For a group $\Delta$ acting on a complex manifold $X$ by biholomorphisms, we denote by $A(X)^\Delta\subseteq A(X)$ the sub-bicomplex of $\Delta$-invariant forms.

\begin{theorem}[Averaging]\label{thm:averaging}
Let $\pi\colon X\to B$ be a smooth torus fibration with trivial monodromy. Let a torus $T$ act on $X$ by a fibrewise torus action on $\pi$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item\label{thm:averaging:model} The $T$-invariant forms are a sub-bicomplex $A(X)^T\subseteq A(X)$ which is stable under complex conjugation, and the inclusion $A(X)^T\hookrightarrow A(X)$ is a pluripotential quasi-isomorphism.
\item\label{thm:averaging:quotient} Let $\Delta$ be a group acting on $X$ by biholomorphisms which normalises the action of $T$, and assume that the induced action on $B$ is proper \textup(equivalently, as $\pi$ is a proper map, that the action on $X$ is proper\textup). Then $A(X)^T$ is stable under $\Delta$, and the inclusion $(A(X)^T)^\Delta\hookrightarrow A(X)^\Delta$ is a pluripotential quasi-isomorphism. In particular, if $\Delta$ acts freely on $X$, then $(A(X)^T)^\Delta\hookrightarrow A(X)^\Delta\cong A(X/\Delta)$ is a pluripotential quasi-isomorphism.
\end{enumerate}
\end{theorem}

\begin{proof}
Part \ref{thm:averaging:model} is the special case of \ref{thm:averaging:quotient} for the trivial group, so let $\Delta$ and $\rho$ be as in \ref{thm:averaging:quotient}.

\emph{Step 1: averaging.} For a form $\alpha$ on $X$ put $\mathrm{av}(\alpha):=\int_Tt^*\alpha\,dt$, the integral being taken with respect to the Haar measure of total mass one. This defines a projection $\mathrm{av}$ of $A(X)$ onto the space $A(X)^T$ of invariant forms. As $T$ acts by biholomorphisms, $\mathrm{av}$ preserves the bigrading and commutes with $\del$, $\dbar$ and complex conjugation. It also commutes with the action of $\Delta$ on forms, since $t\circ\delta=\delta\circ\rho(\delta)^{-1}(t)$ as maps of $X$ and since automorphisms of $T$ preserve the Haar measure. Hence
\[
A(X)=A(X)^T\oplus\ker\mathrm{av}\qquad\text{and}\qquad A(X)^\Delta=(A(X)^T)^\Delta\oplus(\ker\mathrm{av})^\Delta
\]
are decompositions into sub-bicomplexes which are stable under conjugation. By \Cref{rem:E1} and conjugation, it remains to show that the complex $((\ker\mathrm{av})^\Delta,\dbar)$ is acyclic.

\emph{Step 2: the Leray filtration.} Let $L^pA(X)\subseteq A(X)$ be the space of forms which are, locally over $B$, sums of forms $\pi^*\beta\wedge\gamma$ with $\beta$ a form of degree at least $p$ on $B$. This is the Leray filtration of $\pi$: a decreasing filtration by bigraded subspaces with $L^pA(X)=0$ for $p>\dim_\RR B$, which is preserved by $\dbar$, by $T$ and $\Delta$, by $\mathrm{av}$, and by multiplication with functions. Let $A_{X/B}$ be the space of relative forms, i.e.\ of smooth sections of the exterior algebra of the complexified dual of the bundle $\ker d\pi$ of vectors tangent to the fibres, with its bigrading, the action of $T$, the projection $\mathrm{av}$ and the Dolbeault operator $\dbar_{X/B}$ of the fibres. Sending $\pi^*\beta\wedge\gamma$ to $\beta\otimes\gamma|_{\ker d\pi}$ defines isomorphisms
\[
\gr^p_LA(X)\cong A^p(B)\otimes_{C^\infty(B)}A_{X/B},
\]
under which the maps induced by $\dbar$ and $\mathrm{av}$ correspond to $(-1)^p\otimes\dbar_{X/B}$ and $1\otimes\mathrm{av}$.

Choose a $T$-invariant Hermitian metric on the bundle $\ker d\pi$. It restricts to a flat K\"ahler metric on every fibre $X_b$, for which the harmonic forms are the $T$-invariant forms and $\mathrm{av}$ is the harmonic projection. Let $G_b$ be the Green operator of the $\dbar$-Laplacian of $X_b$. Since the spaces of harmonic forms of the fibres have constant dimension, $G_b$ depends smoothly on $b$ by \cite[Thm.~5]{KS60}, i.e.\ the $G_b$ define an operator $G$ on $A_{X/B}$. Let $\dbar_{X/B}^*$ be the adjoint of $\dbar_{X/B}$ along the fibres. Then $k:=\dbar_{X/B}^*G$ is a $C^\infty(B)$-linear operator of bidegree $(0,-1)$ on $A_{X/B}$ which commutes with $T$, and by Hodge theory on the fibres
\[
\dbar_{X/B}\,k+k\,\dbar_{X/B}=\mathrm{Id}-\mathrm{av}.
\]
As $\mathrm{av}$ is a projection which preserves the filtration, $\gr^p_L(\ker\mathrm{av})$ is the kernel of $1\otimes\mathrm{av}$, and $(-1)^p\otimes k$ is a contracting homotopy of it. In other words, the inclusion $A(X)^T\subseteq A(X)$ induces an isomorphism on the $E_1$-pages of the spectral sequences of the Leray filtration; for trivial $\Delta$, this finishes the proof.

\emph{Step 3: invariance under $\Delta$.} Let $\alpha\in L^p\cap(\ker\mathrm{av})^\Delta$ be $\dbar$-closed. By the above, there is a form $\eta\in L^p\cap\ker\mathrm{av}$ with $\alpha-\dbar\eta\in L^{p+1}$. As $\Delta$ acts properly on $B$, there is a smooth function $\psi\ge0$ on $B$ such that the supports of the functions $\psi\circ\delta$, $\delta\in\Delta$, form a locally finite family and $\sum_{\delta\in\Delta}\psi\circ\delta=1$, see e.g.\ \cite[Ch.~VII, \S2, no.~4, Prop.~8]{Bou63}.\footnote{Indeed, $B/\Delta$ is Hausdorff, locally compact and second countable, so there are relatively compact open sets $U_i\subseteq B$ whose images form a locally finite cover of $B/\Delta$, and smooth functions $\psi_i\ge0$ with compact support in $U_i$ such that the images of the sets $\{\psi_i>0\}$ cover $B/\Delta$. Then $\psi_0:=\sum_i\psi_i$ is positive at some point of every orbit, the supports of the functions $\psi_0\circ\delta$ form a locally finite family, and we can take $\psi:=\psi_0/\sum_{\delta\in\Delta}\psi_0\circ\delta$.} Now $\tilde\eta:=\sum_{\delta\in\Delta}\delta^*(\pi^*\psi\cdot\eta)$ lies in $L^p\cap(\ker\mathrm{av})^\Delta$, and as $\alpha$ is $\Delta$-invariant,
\[
\alpha-\dbar\tilde\eta=\sum_{\delta\in\Delta}\delta^*\bigl(\pi^*\psi\cdot(\alpha-\dbar\eta)-\pi^*\dbar\psi\wedge\eta\bigr)\in L^{p+1}\cap(\ker\mathrm{av})^\Delta.
\]
This form is again $\dbar$-closed. So by descending induction on $p$, starting with $p>\dim_\RR B$, every $\dbar$-closed form in $L^p\cap(\ker\mathrm{av})^\Delta$ is $\dbar$-exact in $(\ker\mathrm{av})^\Delta$.
\end{proof}

The bicomplex $A(X)^T$ can be described in terms of the base. Let a torus $T$ with Lie algebra $\mathfrak t$ act on $\pi\colon X\to B$ by a fibrewise torus action, and put $\Lambda:=\pi_1(T)\subseteq\mathfrak t$, so that $\mathfrak t^*_\CC=\Hom(\Lambda,\CC)$ and $H$ is the constant local system with fibre $\Lambda$. Let $\mathcal E\subseteq\mathfrak t^*_\CC\otimes\mathcal O_B$ be the annihilator of $\cF$, a holomorphic subbundle with $\mathfrak t^*_\CC=\mathcal E_b\oplus\overline{\mathcal E_b}$ for all $b\in B$, and let $\mathcal Q:=(\mathfrak t^*_\CC\otimes\mathcal O_B)/\mathcal E$, the dual of $\cF$; the projection induces an isomorphism $\overline{\mathcal E}\cong\mathcal Q$ of smooth vector bundles. Let $\vartheta\in A^1(X)\otimes\mathfrak t$ be a connection on the smooth principal $T$-bundle $\pi$ whose kernel is invariant under the complex structure of $X$, e.g.\ the orthogonal complement of the fibres with respect to a $T$-invariant Hermitian metric on $X$. Let $\vartheta^1,\dots,\vartheta^{2g}$ be its components with respect to a basis of $\mathfrak t$, and $\Gamma\in A^2(B)\otimes\mathfrak t$ its curvature, i.e.\ $d\vartheta=\pi^*\Gamma$. For a form $\beta$ on $B$ with values in $\mathfrak t^*_\CC$, with components $\beta_a$ with respect to the dual basis, put $\langle\beta,\vartheta\rangle:=\sum_a\pi^*\beta_a\wedge\vartheta^a$.

\begin{lemma}[The shape of the invariant forms]\label{lem:torus-invariant-forms}
In this situation:
\begin{enumerate}[label=\textup{(\roman*)}]
\item\label{lem:torus-invariant-forms:algebra} As commutative differential graded algebras (cdga's),
\begin{equation}\label{eq:torus-invariant-forms}
A(X)^T=\pi^*A(B)\otimes\Lambda(\vartheta^1,\dots,\vartheta^{2g})\cong A(B)\otimes\Lambda^\bullet\mathfrak t^*_\CC,\qquad d\vartheta^a=\pi^*\Gamma^a.
\end{equation}
\item\label{lem:torus-invariant-forms:bigrading} For a smooth map $\ell\colon B\to\mathfrak t^*_\CC$, the form $\langle\ell,\vartheta\rangle$ is of type $(1,0)$, resp.\ $(0,1)$, if and only if $\ell$ is a section of $\mathcal E$, resp.\ of $\overline{\mathcal E}$. Hence
\begin{equation}\label{eq:torus-invariant-bigrading}
A^{p,q}(X)^T\cong\bigoplus_{r,s}A^{r,s}\bigl(B;\Lambda^{p-r}\mathcal E\otimes\Lambda^{q-s}\overline{\mathcal E}\bigr).
\end{equation}
\item\label{lem:torus-invariant-forms:dbar} For sections $\ell$ of $\mathcal E$ and $m$ of $\overline{\mathcal E}$,
\begin{equation}\label{eq:torus-invariant-dbar}
\dbar\langle\ell,\vartheta\rangle=\langle\dbar\ell,\vartheta\rangle+\langle\sigma(\ell),\vartheta\rangle+\pi^*\langle\ell,\Gamma^{1,1}\rangle,\qquad
\dbar\langle m,\vartheta\rangle=\langle\dbar_{\mathcal Q}m,\vartheta\rangle+\pi^*\langle m,\Gamma^{0,2}\rangle,
\end{equation}
where $\sigma(\ell)$ is the component in $A^{1,0}(B;\overline{\mathcal E})$ of $\del\ell$, and $\dbar_{\mathcal Q}$ is the $\dbar$-operator of $\mathcal Q\cong\overline{\mathcal E}$.
\end{enumerate}
\end{lemma}
\begin{proof}
The cotangent bundle of $X$ is spanned by the pullbacks of $1$-forms on $B$ and by $\vartheta^1,\dots,\vartheta^{2g}$. These forms are $T$-invariant, and the $T$-invariant functions on $X$ are the pullbacks of functions on $B$. This shows \ref{lem:torus-invariant-forms:algebra}. For \ref{lem:torus-invariant-forms:bigrading}, let $\xi_v$ be the vector field on $X$ generating the action of $v\in\mathfrak t$, and denote by $J$ the complex structure of $X$. The form $\langle\ell,\vartheta\rangle$ vanishes on the kernel of $\vartheta$ and takes the value $\ell(v)$ on $\xi_v$, and $J\xi_v=\xi_{I_bv}$ along $X_b$. As the kernel of $\vartheta$ is $J$-invariant, $\langle\ell,\vartheta\rangle$ is of type $(1,0)$ if and only if $\ell(b)\circ I_b=i\,\ell(b)$ for all $b$, i.e.\ if and only if $\ell(b)$ vanishes on the $(-i)$-eigenspace $\cF_b$ of $I_b$; the case of type $(0,1)$ follows by conjugation, and \eqref{eq:torus-invariant-bigrading} follows from \eqref{eq:torus-invariant-forms}, where the right hand side of \eqref{eq:torus-invariant-bigrading} denotes forms on $B$ with values in smooth subbundles of the trivial bundle with fibre $\Lambda^\bullet\mathfrak t^*_\CC$. For \ref{lem:torus-invariant-forms:dbar}, note that $d\langle\ell,\vartheta\rangle=\langle d\ell,\vartheta\rangle+\pi^*\langle\ell,\Gamma\rangle$ for every smooth map $\ell\colon B\to\mathfrak t^*_\CC$. By \ref{lem:torus-invariant-forms:bigrading}, the components of $d\ell$ in $A^{1,0}(B;\mathcal E)$, $A^{1,0}(B;\overline{\mathcal E})$, $A^{0,1}(B;\mathcal E)$ and $A^{0,1}(B;\overline{\mathcal E})$ contribute forms of type $(2,0)$, $(1,1)$, $(1,1)$ and $(0,2)$ to $\langle d\ell,\vartheta\rangle$. If $\ell$ is a section of $\mathcal E$, then $\dbar\ell\in A^{0,1}(B;\mathcal E)$, as $\mathcal E$ is a holomorphic subbundle, and the first formula is the component of type $(1,1)$ of $d\langle\ell,\vartheta\rangle$. The second formula is the component of type $(0,2)$ of $d\langle m,\vartheta\rangle$, since the component of $\dbar m$ in $A^{0,1}(B;\overline{\mathcal E})$ corresponds to $\dbar_{\mathcal Q}m$ under $\overline{\mathcal E}\cong\mathcal Q$.
\end{proof}

\begin{remark}\label{rem:torus-invariant-forms}
By \Cref{lem:torus-invariant-forms}\ref{lem:torus-invariant-forms:algebra}, $d$ is the derivation of $A(X)^T$ with $d\pi^*\beta=\pi^*d\beta$ for forms $\beta$ on $B$ and $d\vartheta^a=\pi^*\Gamma^a$, and similarly \eqref{eq:torus-invariant-dbar} determines $\dbar$. The map $\sigma$ is $C^\infty(B)$-linear; it is the derivative of the period map, and it vanishes if and only if the period map is locally constant. The class of $\Gamma$ in $H^2(B;\mathfrak t)$ is, up to sign conventions, the image under $H^2(B;\Lambda)\to H^2(B;\mathfrak t)$ of the image of the class of $\pi$ under the map $c$ of \eqref{eq:jacobian-sequence}. Finally, $A(X)^T$ is $A(B)\otimes\Lambda^{\bullet,\bullet}\mathfrak t^*_\CC$ for a fixed bigrading of $\Lambda^\bullet\mathfrak t^*_\CC$ if and only if the period map is constant, e.g.\ for the holomorphic principal bundles of \Cref{sec:torus-bundles}.
\end{remark}

For an arbitrary smooth torus fibration $\pi\colon X\to B$, call a form on $X$ \emph{fibrewise invariant} if, for every connected open subset $U\subseteq B$ over which $H$ is constant, its restriction to $\pi^{-1}(U)$ is invariant under the fibrewise torus action on $\pi^{-1}(U)\to U$ given by \Cref{prop:torus-fibrations}\ref{prop:torus-fibrations:monodromy}; this does not depend on the choice of the action, which is unique up to automorphisms of the torus.
By pulling back to a covering over which the monodromy is trivial and applying \Cref{thm:averaging}\ref{thm:averaging:quotient}, one obtains:
\begin{corollary}\label{cor:averaging-monodromy}
Let $\pi\colon X\to B$ be a smooth torus fibration with arbitrary monodromy. The fibrewise invariant forms are a sub-bicomplex of $A(X)$ which is stable under complex conjugation, and the inclusion is a pluripotential quasi-isomorphism.
\end{corollary}

\subsection{Principal elliptic bundles}\label{sec:torus-bundles} A standard reference for the case of holomorphic principal torus bundles is \cite{Hoe93}.

Let $\Lambda\subseteq\CC$ be a lattice and $E:=\CC/\Lambda$. By \Cref{prop:torus-fibrations}, the holomorphic principal bundles $\pi\colon X\to Y$ over a connected complex manifold $Y$ with an elliptic curve as structure group are precisely the smooth torus fibrations with one-dimensional fibres, trivial monodromy and constant period map.%
Thus, the Jacobian fibration is holomorphically trivial, $\cJ=\mathcal O_Y/\Lambda$ is the sheaf $\mathcal O_Y(E)$ of germs of holomorphic maps to $E$, the holomorphic principal $E$-bundles over $Y$ are classified by $H^1(Y,\mathcal O_Y(E))$, and \eqref{eq:jacobian-sequence} becomes the following analogue of the exponential sequence
\[
H^1(Y,\mathcal O_Y)\longrightarrow H^1(Y,\mathcal O_Y(E))\xrightarrow{\ c\ }H^2(Y;\Lambda)\longrightarrow H^2(Y,\mathcal O_Y),
\]
where the last map sends a class to the Dolbeault class of the component of type $(0,2)$ of a closed form representing it.
The composition of the map $c$ with $H^2(Y;\Lambda)\to H^2_{dR}(Y;\CC)$ can be described explicitly as follows. Let $\pi\colon X\to Y$ be a holomorphic principal $E$-bundle, and for $v\in\CC$ let $\xi_v$ be the vector field on $X$ generating the action of the one-parameter group $t\mapsto tv+\Lambda$. A \emph{connection form} on $X$ is an $E$-invariant form $\theta\in A^{1,0}(X)$ with $\theta(\xi_v)=v$ for all $v\in\CC$. In \Cref{lem:torus-invariant-forms}, we now have $T=E$ and $\mathfrak t=\CC$, the bundle $\mathcal E$ is spanned by the identity $\ell_0$ of $\CC$, and the connection forms are the forms $\langle\ell_0,\vartheta\rangle$. So connection forms exist, any two differ by the pullback of a $(1,0)$-form on $Y$, and
\begin{equation}\label{eq:bundle-invariant-forms}
A(X)^E=\pi^*A(Y)\otimes\Lambda(\theta,\bar\theta)\qquad\text{and}\qquad d\theta=\pi^*\Gamma
\end{equation}
for a closed complex $2$-form $\Gamma$ on $Y$, the \emph{curvature} of $\theta$, which has no component of type $(0,2)$, as $\theta$ is of type $(1,0)$. The class $c(X):=[\Gamma]\in H^2_{dR}(Y;\CC)$ does not depend on $\theta$. Up to sign conventions, it is the image of the class of $X$ under the above composition; we call it the \emph{characteristic class} of $X$, cf.~\cite[1.3, 6.1--6.3]{Hoe93}. By the exactness of the above sequence, a class in $H^2(Y;\Lambda)$ belongs to a holomorphic principal $E$-bundle if and only if its image in $H^2_{dR}(Y;\CC)$ is represented by a closed form without component of type $(0,2)$, cf.~\cite[Prop.~6.6]{Hoe93}. We will use this in the following more precise form:

\begin{proposition}\label{prop:bundle-existence}
Let $Y$ be a complex manifold and let $\Gamma$ be a closed complex $2$-form on $Y$ without component of type $(0,2)$, whose class lies in the image of $H^2(Y;\Lambda)\to H^2(Y;\CC)$. Then there is a holomorphic principal $E$-bundle $\pi\colon X\to Y$ with a connection form $\theta$ such that $d\theta=\pi^*\Gamma$.
\end{proposition}
\begin{proof}[Sketch of proof]
This is the analogue of the Lefschetz theorem on $(1,1)$-classes. As $\Gamma$ has no component of type $(0,2)$, the exactness of the above sequence yields a holomorphic principal $E$-bundle $\pi\colon X'\to Y$ whose class in $H^2(Y;\Lambda)$ maps to $[\Gamma]$. Let $\theta'$ be a connection form on $X'$, with curvature $\Gamma'$. Then $\Gamma-\Gamma'=d\nu$ for a complex $1$-form $\nu$ on $Y$, and $\theta:=\theta'+\pi^*\nu$ satisfies $d\theta=\pi^*\Gamma$. If $\nu$ is of type $(1,0)$, then $\theta$ is a connection form on $X'$ and we are done. In general, however, $\nu$ cannot be chosen of type $(1,0)$: its component $\nu^{0,1}$ is $\dbar$-closed, since $\Gamma-\Gamma'$ has no component of type $(0,2)$, but its class in $H^{0,1}_{\dbar}(Y)\cong H^1(Y,\mathcal O_Y)$ need not be the class of the component of type $(0,1)$ of a $d$-closed form. Instead, one changes the holomorphic structure of $X'$: the forms in $\pi^*A^{1,0}(Y)$ together with $\theta$ span the forms of type $(1,0)$ of an $E$-invariant almost complex structure on the manifold $X'$, which is integrable by \cite{NN57}, because $d\theta=\pi^*\Gamma$ has no component of type $(0,2)$. With this structure, $X'$ becomes a holomorphic principal $E$-bundle $X\to Y$ with connection form $\theta$. In terms of the above sequence, $X$ is obtained from $X'$ by twisting with the image of $[\nu^{0,1}]$ under $H^1(Y,\mathcal O_Y)\to H^1(Y,\mathcal O_Y(E))$, up to sign.
\end{proof}

\begin{lemma}[cf.\ {\cite[Cor.~4.10]{IK19}}]\label{lem:bundle-averaging}
Let $\pi\colon X\to Y$ be a holomorphic principal $E$-bundle over a complex manifold, and let $v\in\pi^*A^{1,0}(Y)+\theta$ and $w\in\pi^*A^{0,1}(Y)+\bar\theta$ for a connection form $\theta$. Then the subalgebra $\pi^*A(Y)\otimes\Lambda(v,w)\subseteq A(X)$ generated by $\pi^*A(Y)$, $v$ and $w$ is a sub-bicomplex, and the inclusion is a pluripotential quasi-isomorphism.
\end{lemma}
\begin{proof}
The subalgebra is generated by $\pi^*A(Y)$, $\theta$ and $\bar\theta$, so it is the bicomplex $A(X)^E$ of invariant forms by \eqref{eq:bundle-invariant-forms}, and the claim is \Cref{thm:averaging}\ref{thm:averaging:model}.
\end{proof}

\medskip\noindent\emph{Filtered models.} We now describe filtered models, in the sense of \Cref{def:filtered-qiso}, of the total spaces of principal elliptic bundles. Let $\pi\colon X\to Y$ be a holomorphic principal $E$-bundle over a complex manifold. If $\theta$ is a connection form with curvature $\Gamma$, then $\Gamma$ is a closed element of $F^1A^2(Y)$, and its class
\[
\hat c(X):=[\Gamma]\in H^2(F^1A(Y))
\]
does not depend on $\theta$, since two connection forms differ by an element of $A^{1,0}(Y)=F^1A^1(Y)$. It is mapped to the characteristic class $c(X)$ under the natural map $H^2(F^1A(Y))\to H^2_{dR}(Y)$, which is injective if the Fr\"olicher spectral sequence of $Y$ degenerates at $E_1$, but not in general.

\begin{theorem}[Filtered models of principal elliptic bundles]\label{thm:bundle-model}
Let $\pi\colon X\to Y$ be a holomorphic principal $E$-bundle over a complex manifold, let $M$ be a filtered model of $Y$, and let $\xi\in F^1M^2$ and $\eta\in M^2$ be closed elements whose classes correspond to $\hat c(X)\in H^2(F^1A(Y))$ and to $\overline{c(X)}\in H^2_{dR}(Y)$, respectively. Then $M\langle x,y\rangle$ with $dx=\xi$ and $dy=\eta$ is a filtered model of $X$.
\end{theorem}
Here we use that the chain of filtered quasi-isomorphisms belonging to $M$ identifies $H(F^pM)$ with $H(F^pA(Y))$ for all $p$, by \Cref{lem:filtered-qiso}.
\begin{proof}
Let $\theta$ be a connection form with curvature $\Gamma$. By \eqref{eq:bundle-invariant-forms}, the assignment $x\mapsto\theta$, $y\mapsto\bar\theta$ defines an isomorphism of filtered cdga's from $A(Y)\langle x,y\rangle$, with $dx=\Gamma$ and $dy=\bar\Gamma$, onto $A(X)^E$, and the inclusion $A(X)^E\subseteq A(X)$ is a filtered quasi-isomorphism by \Cref{lem:bundle-averaging} and \Cref{rem:E1}. Let $A(Y)=M_0\leftrightarrow\dots\leftrightarrow M_r=M$ be the given chain, and choose closed elements $\xi_i\in F^1M_i^2$ and $\eta_i\in M_i^2$ whose classes correspond to $\hat c(X)$ and $\overline{c(X)}$, with $\xi_0=\Gamma$, $\eta_0=\bar\Gamma$, $\xi_r=\xi$ and $\eta_r=\eta$. Then \Cref{lem:filtered-hirsch} applies to every map of the chain, and we obtain a chain of filtered quasi-isomorphisms between $A(X)$ and $M\langle x,y\rangle$.
\end{proof}

We now consider \emph{towers}
\[
X=X_m\xrightarrow{\ \pi_m\ }X_{m-1}\longrightarrow\cdots\longrightarrow X_1\xrightarrow{\ \pi_1\ }X_0=B
\]
of holomorphic principal bundles $\pi_k$ with elliptic curves $E_k$ as fibres, over a compact complex manifold $B$ satisfying the $\del\dbar$-lemma. We suppress pullbacks along the $\pi_k$ from the notation. Let $H(B)$ denote the de Rham cohomology algebra of $B$ with Hodge bigrading, $H^{p,q}(B)\cong H_{BC}^{p,q}(B)\cong H^{p,q}_\del(B)\cong H^{p,q}_{\dbar}(B)$, considered as a filtered cdga with zero differential and $F^pH(B):=\bigoplus_{r\ge p}H^{r,\bullet}(B)$, and let $Z_\del(B):=\ker\del\subseteq A(B)$.

\begin{theorem}[Towers]\label{thm:tower-model}
In this situation, $K_0:=H(B)$ is a filtered model of $B$ via the chain $A(B)\supseteq Z_\del(B)\to H(B)$, and filtered models $K_k$ of $X_k$ are obtained inductively as
\[
K_k:=K_{k-1}\langle x_k,y_k\rangle\qquad\text{for }k=1,\dots,m,
\]
where $dx_k\in F^1K_{k-1}^2$ and $dy_k\in K_{k-1}^2$ are closed elements whose classes correspond to $\hat c(X_k)\in H^2(F^1A(X_{k-1}))$ and to $\overline{c(X_k)}\in H^2_{dR}(X_{k-1})$. In particular, the Fr\"olicher spectral sequence of $X$ is isomorphic, from $E_1$ on, to the spectral sequence of the filtered cdga
\[
K:=K_m=H(B)\otimes\Lambda(x_1,y_1,\dots,x_m,y_m),
\]
which therefore determines the multiplicities $m_Z(X)$ of all even zigzags $Z$.
\end{theorem}
\begin{proof}
By \Cref{propdef:ddbar}, $A(B)$ is a direct sum of squares and dots. In a square generated by an element $a$, both $\ker\del$ and $\im\del$ are spanned by $\del a$ and $\del\dbar a$, while a dot lies in $\ker\del$ and meets $\im\del$ trivially. Hence $Z_\del(B)$ is a filtered sub-cdga of $A(B)$, on which $d=\dbar$, the subspace $\im\del$ is an ideal in it with $d(Z_\del(B))\subseteq\im\del$ and quotient $H(B)$, and both the inclusion into $A(B)$ and the projection to $H(B)$ are filtered quasi-isomorphisms. The models $K_k$ are obtained by applying \Cref{thm:bundle-model} $m$ times, and the last statement is \Cref{lem:filtered-qiso} together with \Cref{rem:filtered-qiso-odd}.
\end{proof}

If we place $x_k$ in bidegree $(1,0)$ and $y_k$ in bidegree $(0,1)$, then $F$ is the filtration of $K$ by the first degree, and $dx_k$ has components of bidegree $(2,0)$ and $(1,1)$ only. If in addition no $dy_k$ has a component of bidegree $(2,0)$, then $K$ is a bicomplex and $F$ is its column filtration. In general, $K$ is only a filtered cdga.

For one fibre, call a connection form on a holomorphic principal $E$-bundle $X\to B$ \emph{normalised} if its curvature is a sum of $d$-closed forms of pure type. Normalised connection forms exist: if $\Gamma=\Gamma^{2,0}+\Gamma^{1,1}$ is the curvature of a connection form $\theta$, then $\dbar\Gamma^{2,0}=-\del\Gamma^{1,1}$ is $\del$-closed and $\dbar$-exact, hence equal to $\del\dbar\mu$ for some $\mu\in A^{1,0}(B)$ by the $\del\dbar$-lemma, and $\theta+\mu$ is normalised.

\begin{corollary}[One fibre]\label{cor:one-fibre-model}
Let $B$ be a compact complex manifold satisfying the $\del\dbar$-lemma, and let $c=a+b$ with $a\in H^{2,0}(B)$ and $b\in H^{1,1}(B)$ be a class in the image of $H^2(B;\Lambda)\to H^2(B;\CC)$. Then there is a holomorphic principal $E$-bundle $X\to B$ with characteristic class $c$, and for every such bundle a filtered model of $X$ is given by the bicomplex
\[
K:=H(B)\otimes\Lambda(x,\bar x),\qquad\del x=a,\quad\dbar x=b,\quad\del\bar x=\bar b,\quad\dbar\bar x=\bar a,
\]
with $x$ in bidegree $(1,0)$, considered as a filtered cdga with $d=\del+\dbar$ and its column filtration, i.e.\ by $K=H(B)\langle x,\bar x\rangle$ with $dx=a+b$ and $d\bar x=\bar a+\bar b$. More precisely, for every normalised connection form $\theta$ on $X$ there are filtered quasi-isomorphisms of filtered cdga's
\begin{equation}\label{eq:one-fibre-chain}
A(X)\supseteq Z_\del(B)\otimes\Lambda(\theta,\bar\theta)\longrightarrow K,\qquad\theta\mapsto x,\quad\bar\theta\mapsto\bar x.
\end{equation}
In particular, the Fr\"olicher spectral sequences of $X$ and of $K$ are isomorphic from $E_1$ on, and $m_Z(X)=m_Z(K)$ for all even zigzags $Z$.
\end{corollary}
\begin{proof}
The class $c$ is represented by a closed form without component of type $(0,2)$, so a bundle with characteristic class $c$ exists by \Cref{prop:bundle-existence}. Let $\theta$ be a normalised connection form on such a bundle, with curvature $\Gamma$. Then $\Gamma$ and $\bar\Gamma$ lie in $Z_\del(B)$, and their images in $H(B)$ are $a+b$ and $\bar a+\bar b$. So $Z_\del(B)\otimes\Lambda(\theta,\bar\theta)$ is a filtered sub-cdga of $A(X)$, and by \Cref{lem:filtered-hirsch}, with $\lambda=\nu=0$, the filtered quasi-isomorphisms $A(B)\supseteq Z_\del(B)\to H(B)$ of \Cref{thm:tower-model} extend to $A(B)\otimes\Lambda(\theta,\bar\theta)\supseteq Z_\del(B)\otimes\Lambda(\theta,\bar\theta)\to K$. Finally, $A(B)\otimes\Lambda(\theta,\bar\theta)=A(X)^E\subseteq A(X)$ is a filtered quasi-isomorphism as in the proof of \Cref{thm:bundle-model}. The multiplicities of the even zigzags of the first kind agree by \Cref{lem:filtered-qiso}, and those of the second kind then agree by conjugation, as $K$ carries the real structure exchanging $x$ and $\bar x$.
\end{proof}

\begin{corollary}[Two stages]\label{cor:two-stage-model}
Let $B$ be as before, let $\pi_1\colon X_1\to B$ be a holomorphic principal $E_1$-bundle with characteristic class $a_1+b_1\in H^{2,0}(B)\oplus H^{1,1}(B)$, and let $K_1=H(B)\langle x_1,\bar x_1\rangle$ be its filtered model \eqref{eq:one-fibre-chain}, for a normalised connection form $\theta_1$ with curvature $\hat a_1+\hat b_1$. We denote the conjugation of $K_1$ by $\kappa\mapsto\bar\kappa$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item\label{cor:two-stage-model:real} The identification $H^2(K_1)\cong H^2_{dR}(X_1)$ is compatible with the conjugations.
\item\label{cor:two-stage-model:model} Let $\pi_2\colon X_2\to X_1$ be a holomorphic principal elliptic bundle, and let $\xi\in F^1K_1^2$ be a closed element whose class corresponds to $\hat c(X_2)$. Then a filtered model of $X_2$ is given by
\[
K:=K_1\langle x_2,\bar x_2\rangle=H(B)\otimes\Lambda(x_1,\bar x_1,x_2,\bar x_2),\qquad dx_2=\xi,\quad d\bar x_2=\bar\xi,
\]
a bicomplex with real structure and its column filtration, where $x_2$ has bidegree $(1,0)$. In particular, $m_Z(X_2)=m_Z(K)$ for all even zigzags $Z$.
\item\label{cor:two-stage-model:existence} Let $\xi\in F^1K_1^2$ be closed, and let $\Lambda_2\subseteq\CC$ be a lattice. There is a holomorphic principal bundle $\pi_2\colon X_2\to X_1$ with fibre $\CC/\Lambda_2$ such that $\hat c(X_2)$ corresponds to $[\xi]$ if and only if the class in $H^2_{dR}(X_1)$ corresponding to $[\xi]$ lies in the image of $H^2(X_1;\Lambda_2)$. For
\[
\xi=a_2+b_2+\alpha\,x_1\qquad\text{with }a_2\in H^{2,0}(B),\ b_2\in H^{1,1}(B),\ \alpha\in H^{1,0}(B),\ \alpha a_1=0=\alpha b_1,
\]
this class is represented by the closed form $\Gamma_2:=\hat a_2+\hat b_2+\hat\alpha\,\theta_1+\dbar u$, where $\hat a_2,\hat b_2,\hat\alpha$ are $d$-closed forms of pure type representing $a_2,b_2,\alpha$, and $u\in A^{1,0}(B)$ is a form with $\del\dbar u=\hat\alpha\hat b_1$.
\end{enumerate}
\end{corollary}
\begin{proof}
\ref{cor:two-stage-model:real} A closed element of $K_1^2$ is of the form $\kappa=h+\alpha x_1+\beta\bar x_1+t\,x_1\bar x_1$ with $h\in H^2(B)$, $\alpha,\beta\in H^1(B)$ and $t\in\CC$, where $\alpha(a_1+b_1)+\beta(\bar a_1+\bar b_1)=0$, and $t=0$ unless $a_1+b_1=0$. Let first $t=0$, and let $\hat h,\hat\alpha,\hat\beta$ be sums of $d$-closed forms of pure type representing $h,\alpha,\beta$. Then $\rho:=\hat\alpha(\hat a_1+\hat b_1)+\hat\beta(\overline{\hat a_1}+\overline{\hat b_1})$ is an exact sum of $d$-closed forms of pure type, so $\rho=\del\dbar\tau$ for a $1$-form $\tau$ on $B$. The forms
\[
\omega:=\hat h+\hat\alpha\,\theta_1+\hat\beta\,\bar\theta_1-\del\tau\qquad\text{and}\qquad\omega':=\overline{\hat h}+\overline{\hat\alpha}\,\bar\theta_1+\overline{\hat\beta}\,\theta_1+\del\bar\tau
\]
are closed elements of $Z_\del(B)\otimes\Lambda(\theta_1,\bar\theta_1)$ which are mapped to $\kappa$ and to $\bar\kappa$ by \eqref{eq:one-fibre-chain}, and $\bar\omega-\omega'=-d\bar\tau$. For the remaining class, that of $x_1\bar x_1$ in case $a_1+b_1=0$, the curvature of $\theta_1$ is $\del\dbar f$ for a function $f$ on $B$, and one argues in the same way with the product $\omega:=(\theta_1+\del f)(\bar\theta_1-\del\bar f)$ of two closed forms: it lies in $Z_\del(B)\otimes\Lambda(\theta_1,\bar\theta_1)$, is mapped to $x_1\bar x_1$, and $\bar\omega+\omega$ is exact.

\ref{cor:two-stage-model:model} By \ref{cor:two-stage-model:real}, the class of $\bar\xi$ corresponds to $\overline{c(X_2)}$, so $K$ is a filtered model by \Cref{thm:bundle-model}. As $\xi$ has no component of bidegree $(0,2)$, the differential of $K$ has components of bidegree $(1,0)$ and $(0,1)$ only, and we conclude as in the proof of \Cref{cor:one-fibre-model}.

\ref{cor:two-stage-model:existence} The class in $H^2(F^1A(X_1))$ corresponding to $[\xi]$ is represented by a closed $2$-form $\Gamma$ on $X_1$ without component of type $(0,2)$. If its de Rham class lies in the image of $H^2(X_1;\Lambda_2)$, then by \Cref{prop:bundle-existence} there is a bundle $X_2$ with a connection form of curvature $\Gamma$, so that $\hat c(X_2)=[\Gamma]$. The converse holds, since characteristic classes lie in the image of $H^2(X_1;\Lambda_2)$. For the last statement, note that $\hat\alpha\hat a_1$ is a holomorphic form representing $\alpha a_1=0$, hence zero, and that $\hat\alpha\hat b_1$ is $d$-closed, of pure type and exact, which gives $u$. Then $\Gamma_2$ is closed, as $d(\hat\alpha\theta_1)=-\hat\alpha\hat b_1$, and $\Gamma_2-du=(\hat a_2-\del u)+\hat b_2+\hat\alpha\,\theta_1$ is a closed element of $F^1\bigl(Z_\del(B)\otimes\Lambda(\theta_1,\bar\theta_1)\bigr)$ which is mapped to $\xi$ by \eqref{eq:one-fibre-chain}. As $u\in F^1A^1(X_1)$, the forms $\Gamma_2$ and $\Gamma_2-du$ have the same class in $H^2(F^1A(X_1))$.
\end{proof}

\begin{remark}\label{rem:tower-model}
In \Cref{thm:tower-model}, the element $dx_k$ is determined by the bundle $\pi_k$ up to the differential of an element of $F^1K_{k-1}^1$. The class of $dy_k$ has to be determined separately, since a filtered model of $X_{k-1}$ does not know the complex conjugation of $H^2_{dR}(X_{k-1})$. For $k\le2$, it is given by the conjugation of $K_{k-1}$, by \Cref{cor:one-fibre-model,cor:two-stage-model}; we do not know whether this remains true for $k\ge3$.

More generally, the chains of filtered quasi-isomorphisms above are not compatible with complex conjugation, even when $K$ carries a real structure. So they identify the de Rham cohomologies of $X$ and $K$ together with the filtrations $F$, but in general not with the conjugate filtrations $\bar F$, and $K$ need not compute the multiplicities of the odd zigzags of $A(X)$. This will be enough for our purposes, but we mention a few refinements without proof.
\begin{enumerate}[label=\textup{(\roman*)}]
\item\label{rem:tower-model:one} \emph{One elliptic fibre.} In the situation of \Cref{cor:one-fibre-model}, there is a pluripotential quasi-isomorphism of bicomplexes $K\to A(X)$, which is not multiplicative in general. So $K$ computes all zigzag multiplicities of a holomorphic principal elliptic bundle over a compact $\del\dbar$-manifold.
\item\label{rem:tower-model:formal} \emph{Strongly formal base.} Assume that $A(B)$ is connected to $H(B)$ by a chain of pluripotential quasi-isomorphisms of bigraded algebras with real structure; in particular, $B$ is strongly formal in the sense of \cite[Def.~4.1]{MS24}. This holds e.g.\ if $B$ is a point, a complex torus, a compact Hermitian symmetric space or a product of such manifolds, where the invariant forms are a subalgebra which maps isomorphically onto $H(B)$. Then for every tower over $B$ there is a filtered model $K=H(B)\otimes\Lambda(x_1,\bar x_1,\dots,x_m,\bar x_m)$ as in \Cref{thm:tower-model} which is a bicomplex with real structure, with $x_k$ in bidegree $(1,0)$ and $y_k=\bar x_k$, and which is connected to $A(X)$ by a chain of pluripotential quasi-isomorphisms of bigraded algebras. In particular, $K$ computes all zigzag multiplicities of $X$. For $B$ a point, i.e.\ for the nilmanifolds with nilpotent and rational complex structure of \Cref{sec:nilmanifolds}, the bicomplex $K$ is that of left-invariant forms, and one recovers \Cref{thm:nilmanifolds-invariant-forms} in all cases in which we will use it.
\item\label{rem:tower-model:counterexample} \emph{A counterexample.} In general, $K$ does not compute the multiplicities of the odd zigzags, already for two stages. Let $C$ be the curve of genus two with affine equation $y^2=(x^2-1)(x^2+2)(2x^2+1)$, let $E=\CC/\ZZ[i]$ with the holomorphic $1$-form $\gamma$, and $B=C\times E$. There are holomorphic $1$-forms $\alpha,\beta$ on $C$ with $\int_C\alpha\wedge\bar\beta=0$ and a tower $X=X_2\to X_1\to B$ of holomorphic principal $E$-bundles with connection forms $\theta_1,\theta_2$ such that
\[
d\theta_1=\alpha\wedge\gamma,\qquad d\theta_2=\beta\wedge\theta_1.
\]
The filtered model $K$ of \Cref{cor:two-stage-model}, with $dx_1=\alpha\gamma$ and $dx_2=\beta x_1$, is a bicomplex with real structure, but the Aeppli numbers of bidegree $(2,1)$ are $26$ for $K$ and $25$ for $X$. In particular, the identification of $H(K)$ with $H_{dR}(X)$ is not compatible with the conjugations, since otherwise $K$ and $X$ would have the same odd zigzag multiplicities by \Cref{prop:cohomology-zigzags}, and hence the same Aeppli numbers. The difference is caused by a non-trivial Aeppli--Bott--Chern--Massey product on $C$, cf.\ \cite{AT15,MS24}: the form $\alpha\wedge\bar\beta$ is $\del\dbar$-exact but not zero, while its class in $H(B)$ vanishes.
\end{enumerate}
\end{remark}

\subsection{Twistor spaces}\label{sec:twistor}

For any Hyperk\"ahler manifold $(M,g,I,J,K)$, the twistor space $Z(M)$ is the smooth manifold $M\times S^2$, equipped with a twisted complex structure that turns the projection to the second factor into a holomorphically non-trivial fibration over $\PP^1$: Splitting $T_{(m,\zeta)}Z=T_mM\oplus T_\zeta S^2$, the complex structure is given by $I_{\zeta}\oplus I_{\PP^1}$ where one identifies $\PP^1\cong S^2$ in the usual way and for $\zeta=(s_1,s_2,s_3)\in S^2$ the complex structure on the fibre is given by $I_\zeta=s_1I+s_2J+s_3K$.
This is a generalization of (a special case of) a similar construction that produces complex $3$-folds starting from anti-self dual Riemannian $4$-folds. In the Hyperk\"ahler case, the construction  seems to go back (at least) to Calabi \cite{Cal80}, and more detailed accounts can be found in \cite{HKLR87}, \cite{Sal82,Sal86}, or the textbooks \cite[Ch.~14]{Bes87}, \cite{Joy00}.
In this section, we first recall the details of the construction for $M$ a flat torus. We then compute the zigzag multiplicities in the torus case, which seems to be a new result.

\medskip\noindent\emph{The twistor space of a flat torus.} Let $m\ge1$, let $\HH=\RR\langle1,i,j,k\rangle$ be the quaternions, and let $\Gamma\subseteq V:=\HH^m$ be a lattice, with quotient torus $T:=\Gamma\backslash\HH^m$ of real dimension $4m$. We write the elements of $V$ as $x=z+wj$ with $z,w\in\CC^m$, where $\CC=\RR\langle1,i\rangle$, so that $z_1,\dots,z_m,w_1,\dots,w_m$ are complex valued $\RR$-linear coordinates on $V$. Write $\PP^1=\CC\cup\{\infty\}$. For every $\zeta\in\CC$, the $1$-forms
\begin{equation}\label{eq:twistor-forms}
\varphi_\nu:=dz_\nu-\zeta\,d\bar w_\nu,\qquad\psi_\nu:=dw_\nu+\zeta\,d\bar z_\nu\qquad(\nu=1,\dots,m)
\end{equation}
and their conjugates form a basis of the space $V^*_\CC$ of complex valued $\RR$-linear forms on $V$. Hence they span the forms of type $(1,0)$ of a translation invariant complex structure $I_\zeta$ on $V$, which descends to $T$. The same holds for $\zeta=\infty$ with the forms $d\bar w_\nu$, $d\bar z_\nu$, the limits of $-\zeta^{-1}\varphi_\nu$ and $\zeta^{-1}\psi_\nu$. These are precisely the complex structures given by left multiplication with the imaginary unit quaternions: for $s=s_1i+s_2j+s_3k$ with $s_1^2+s_2^2+s_3^2=1$, left multiplication by $s$ is $I_\zeta$ for $\zeta=(s_3-is_2)/(1+s_1)$, and $I_\infty$ for $s=-i$. Here a form $\alpha\in V^*_\CC$ is of type $(1,0)$ for a complex structure $I$ if $\alpha\circ I=i\alpha$.

\begin{definition}\label{def:twistor-space}
The \emph{twistor space} of the flat torus $T$ \textup(cf.\ \cite{HKLR87}\textup) is the manifold
\[
Z:=T\times\PP^1
\]
with the complex structure for which the forms of type $(1,0)$ are spanned by $d\zeta,\varphi_\nu,\psi_\nu$ over $\CC\subseteq\PP^1$, and by $d(\zeta^{-1})$, $\zeta^{-1}\varphi_\nu$, $\zeta^{-1}\psi_\nu$ over $\PP^1\setminus\{0\}$.
\end{definition} 

Note that this really defines an integrable almost complex structure: On $V\times\CC$, the functions
\[
u_\nu:=z_\nu-\zeta\bar w_\nu,\qquad v_\nu:=w_\nu+\zeta\bar z_\nu\qquad\text{and}\qquad\zeta
\]
have the differentials $du_\nu=\varphi_\nu-\bar w_\nu\,d\zeta$, $dv_\nu=\psi_\nu+\bar z_\nu\,d\zeta$ and $d\zeta$, which span the forms of type $(1,0)$, so these functions are holomorphic coordinates; similarly for $\zeta^{-1}u_\nu$, $\zeta^{-1}v_\nu$ and $\zeta^{-1}$ on $V\times(\PP^1\setminus\{0\})$. Thus $Z$ is a compact complex manifold of dimension $2m+1$. By construction, the projection $\pi\colon Z\to\PP^1$ is holomorphic, its fibre over $\zeta$ is the complex torus $(T,I_\zeta)$, and the translations by elements of $T$ are biholomorphisms of $Z$, since the forms $d\zeta,\varphi_\nu,\psi_\nu$ are invariant under them. So the action of $T$ on $Z$ is a fibrewise torus action on $\pi$ in the sense of \Cref{def:torus-actions}, with constant monodromy $H=\underline{\Gamma}$ and the period map of $\pi$ is injective, given by $\zeta\mapsto I_\zeta$, viewed as a map from $\PP^1$ to the space of complex structures on $V=\Gamma\otimes_\ZZ\RR$. 
  The corresponding bundle is $\cF\cong\mathcal O_{\PP^1}(-1)^{\oplus2m}\subseteq\Gamma\otimes_\ZZ\mathcal{O}_{\PP^1}$.

\medskip\noindent\emph{The action of unit quaternions on torus invariant forms.}
We identify $\Lambda^\bullet V^*_\CC$ with the algebra of translation invariant forms on $T$. For $\zeta\in\PP^1$ let
\[
\Lambda^kV^*_\CC=\bigoplus_{p+q=k}\Lambda^{p,q}_\zeta
\]
be the decomposition into types with respect to $I_\zeta$. To describe its dependence on $\zeta$, let $\mathbb U:=\CC^2$ with basis $X,Y$, let $\mathbb E:=\CC^{2m}$ with basis $e_1,\dots,e_m,f_1,\dots,f_m$, and consider the isomorphism $\mathbb U\otimes_\CC\mathbb E\cong V^*_\CC$ given by
\[
X\otimes e_\nu\mapsto dz_\nu,\qquad X\otimes f_\nu\mapsto dw_\nu,\qquad Y\otimes e_\nu\mapsto-d\bar w_\nu,\qquad Y\otimes f_\nu\mapsto d\bar z_\nu.
\]
Complex conjugation on $V^*_\CC$ corresponds to $\sigma_{\mathbb U}\otimes\sigma_{\mathbb E}$ for the antilinear maps with $\sigma_{\mathbb U}(X)=Y$, $\sigma_{\mathbb U}(Y)=-X$ and $\sigma_{\mathbb E}(e_\nu)=f_\nu$, $\sigma_{\mathbb E}(f_\nu)=-e_\nu$. By \Cref{eq:twistor-forms},
\[
\Lambda^{1,0}_\zeta=\ell_\zeta\otimes\mathbb E\qquad\text{and}\qquad\Lambda^{0,1}_\zeta=\ell_\zeta^\perp\otimes\mathbb E,\qquad\text{where}\quad\ell_\zeta:=X+\zeta Y,\quad\ell_\zeta^\perp:=\sigma_{\mathbb U}(\ell_\zeta)=Y-\bar\zeta X,
\]
and $\ell_\infty:=Y$, $\ell_\infty^\perp:=-X$. Thus $\PP^1$ is identified with the projective line of $\mathbb U$, and $\CC\ell_\zeta$ is the fibre of the tautological line bundle $\mathcal O_{\PP^1}(-1)\subseteq\PP^1\times\mathbb U$.
The Lie algebra $\mathfrak{sl}(\mathbb U)$ acts on $\mathbb U\otimes\mathbb E$ through the first factor, and hence on $\Lambda^kV^*_\CC$. This is the complexification of the action of the Lie algebra of the group $Sp(1)$ of unit quaternions, which acts on $V$ by left multiplication. Let
\begin{equation}\label{eq:twistor-isotypic}
\Lambda^kV^*_\CC=\bigoplus_rW_{k,r},\qquad W_{k,r}\cong\operatorname{Sym}^r\mathbb U\otimes_\CC M_{k,r},
\end{equation}
be the decomposition into isotypic components, where $M_{k,r}$ is a multiplicity space of dimension $\mu_{k,r}$. The element of $\mathfrak{sl}(\mathbb U)$ with eigenvalues $1$ on $X$ and $-1$ on $Y$ has the eigenvalue $p-q$ on $\Lambda^p(X\otimes\mathbb E)\otimes\Lambda^q(Y\otimes\mathbb E)$, a space of dimension $\binom{2m}p\binom{2m}q$. Comparing the dimensions of the weight spaces for the weights $r$ and $r+2$, we find that $W_{k,r}\neq0$ only if $r\equiv k$ modulo $2$ and $0\le r\le\min(k,4m-k)$, and that in this case, with $a:=(k-r)/2$,
\begin{equation}\label{eq:twistor-mu}
\mu_{k,r}=\binom{2m}{a+r}\binom{2m}{a}-\binom{2m}{a+r+1}\binom{2m}{a-1}.
\end{equation}

\begin{theorem}\label{thm:twistor}
Let $Z$ be the twistor space of the torus $T=\Gamma\backslash\HH^m$, of dimension $n:=2m+1$, and let $G$ be a finite group acting freely on $Z$ by biholomorphisms of the form $g(x,\zeta)=(A_gx+t_g,\bar g(\zeta))$ with $A_g\in GL_\RR(V)$, $A_g\Gamma=\Gamma$, $t_g\in T$ and $\bar g$ an automorphism of $\PP^1$. Let $g\in G$ act on $\Lambda^\bullet V^*_\CC$ by $(A_g^{-1})^*$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item\label{thm:twistor:invariant} The inclusion $(A(Z)^T)^G\subseteq A(Z)^G\cong A(Z/G)$ is a pluripotential quasi-isomorphism. As a cdga, $A(Z)^T=A(\PP^1)\otimes_\CC\Lambda^\bullet V^*_\CC$ with the differential $d_{\PP^1}\otimes\mathrm{Id}$, and its component of bidegree $(p,q)$ consists of the sums of forms $\alpha\otimes\omega$, where $\alpha$ is a form of type $(b,c)$ on $\PP^1$ and $\omega\colon\PP^1\to\Lambda^\bullet V^*_\CC$ is a smooth map with $\omega(\zeta)\in\Lambda^{p-b,q-c}_\zeta$ for all $\zeta$.
\item\label{thm:twistor:odd} The group $G$ preserves the spaces $W_{k,r}$, and in $\cZ_n$ we have
\begin{equation}\label{eq:twistor-class}
[Z/G]_\cZ=\sum_{k=0}^{4m}\ \sum_{\substack{0\le r\le\min(k,4m-k)\\r\equiv k\ (2)}}\dim W_{k,r}^G\cdot\Bigl(S^{a,a}_k+S^{a+r+1,a+r+1}_{k+2}\Bigr),\qquad a:=\frac{k-r}2.
\end{equation}
For trivial $G$, the coefficients are $\dim W_{k,r}=(r+1)\,\mu_{k,r}$, with $\mu_{k,r}$ as in \Cref{eq:twistor-mu}.
\end{enumerate}
In particular, $Z/G$ has degenerate Fr\"olicher spectral sequence. For trivial $G$, the manifold $Z$ does not have the $\del\dbar$-property, $b_k(Z)=\binom{4m}k+\binom{4m}{k-2}$, $h^{p,0}_{\dbar}(Z)=0$ for $p\ge1$, and
\[
m_{S^{0,0}_{n-1}}(Z)=n,\qquad m_{S^{n-1,n-1}_{n-1}}(Z)=0.
\]
\end{theorem}

\begin{example}\label{ex:twistor-threefold}
For $m=1$ and trivial $G$, i.e.\ for the twistor space of a flat four-dimensional torus, \Cref{eq:twistor-class} reads
\[
[Z]_\cZ=S^{0,0}_0+4\,S^{0,0}_1+3\,S^{0,0}_2+4\,S^{1,1}_2+4\,S^{1,1}_3+4\,S^{2,2}_3+4\,S^{2,2}_4+3\,S^{3,3}_4+4\,S^{3,3}_5+S^{3,3}_6,
\]
or, with one board for each pair $(k,r)$ in \Cref{eq:twistor-class},
\[
[Z]_\cZ=\arTwThreeClass.
\]
From this one can read off all cohomological invariants by \Cref{prop:cohomology-zigzags}, for example the Dolbeault, Bott--Chern and Aeppli numbers, written in the cell $(p,q)$ of the board: 
\[
\arTwThreeDol\qquad\qquad\arTwThreeBC\qquad\qquad\arTwThreeA
\]
The Hodge numbers agree with \cite[Thm.~13]{FGTTV26}. The Bott--Chern and Aeppli numbers strengthen \cite[Prop.~15]{FGTTV26}, where the lower bounds $h^{1,1}_{BC}\ge4$, $h^{1,2}_{BC}\ge4$ and $h^{2,2}_{BC}\ge5$ were obtained, and dually for the Aeppli numbers.
\end{example}

\begin{proof}[Proof of \Cref{thm:twistor}]
The group $G$ normalises the action of $T$, with $\rho(g)$ the automorphism of $T$ induced by $A_g$, and it acts properly on $\PP^1$, being finite. So the first statement of \ref{thm:twistor:invariant} is \Cref{thm:averaging}\ref{thm:averaging:quotient}. In the following three steps, we prove \ref{thm:twistor:odd} for trivial $G$.

\emph{Splitting.} For $\zeta\in\PP^1$ let $\tau_\zeta\in\mathfrak{sl}(\mathbb U)$ be the element with eigenvalue $1$ on $\ell_\zeta$ and $-1$ on $\ell_\zeta^\perp$. It acts on $\Lambda^{p,q}_\zeta=\Lambda^p(\ell_\zeta\otimes\mathbb E)\otimes\Lambda^q(\ell_\zeta^\perp\otimes\mathbb E)$ by $p-q$. As the isotypic components $W_{k,r}$ are stable under $\mathfrak{sl}(\mathbb U)$, each of them is the direct sum of its intersections with the spaces $\Lambda^{p,q}_\zeta$, for every $\zeta$. Moreover, $\sigma_{\mathbb U}$ commutes with the action of the subgroup $SU(\mathbb U)\subseteq SL(\mathbb U)$, so complex conjugation on $\Lambda^kV^*_\CC$ commutes with $SU(\mathbb U)$ and therefore preserves the isotypic components. Consequently,
\[
A(Z)^T=\bigoplus_{k,r}A(\PP^1)\otimes W_{k,r}
\]
is a decomposition into sub-bicomplexes which are stable under conjugation. We fix $(k,r)$, put $a:=(k-r)/2$, and determine the bicomplex $P:=A(\PP^1)\otimes W_{k,r}$. By \Cref{eq:twistor-isotypic}, it is a direct sum of $\mu_{k,r}$ copies of the following bicomplex $P_0$: the underlying complex is the de Rham complex $A(\PP^1;\operatorname{Sym}^r\mathbb U)$ of forms on $\PP^1$ with values in the space $\operatorname{Sym}^r\mathbb U$ of homogeneous polynomials of degree $r$ in $X,Y$. For $0\le j\le r$ let $\mathcal L_j\subseteq\PP^1\times\operatorname{Sym}^r\mathbb U$ be the smooth line bundle spanned by $\ell_\zeta^j(\ell_\zeta^\perp)^{r-j}$, on which $\tau_\zeta$ acts by $2j-r$. Then the forms of type $(b,c)$ with values in $\mathcal L_j$ have bidegree $(a+j+b,\,a+r-j+c)$ in $P_0$.

\emph{Dolbeault cohomology.} Let $\mathcal D^j\subseteq\PP^1\times\operatorname{Sym}^r\mathbb U$ be the subbundle of the polynomials divisible by $\ell_\zeta^j$, and $\bar{\mathcal D}^j$ that of the polynomials divisible by $(\ell_\zeta^\perp)^j$, so that
\[
\mathcal D^j=\mathcal L_j\oplus\dots\oplus\mathcal L_r,\qquad\bar{\mathcal D}^j=\mathcal L_0\oplus\dots\oplus\mathcal L_{r-j},\qquad\mathcal L_j=\mathcal D^j\cap\bar{\mathcal D}^{r-j}.
\]
Let $d=d'+d''$ be the decomposition of the exterior derivative of $\operatorname{Sym}^r\mathbb U$-valued functions into the parts of type $(1,0)$ and $(0,1)$ on $\PP^1$. A section of $\mathcal D^j$ over $\CC$ is of the form $\ell_\zeta^jQ$ for a function $Q$ with values in $\operatorname{Sym}^{r-j}\mathbb U$, and
\begin{equation}\label{eq:twistor-derivative}
d(\ell_\zeta^jQ)=j\,\ell_\zeta^{j-1}YQ\,d\zeta+\ell_\zeta^j\,dQ.
\end{equation}
Hence $\mathcal D^j$ is a holomorphic subbundle, $d''$ preserves the sections of $\mathcal D^j$, and $d'$ maps them to forms with values in $\mathcal D^{j-1}$; by symmetry, this also holds near $\zeta=\infty$. In the same way, as $d\ell_\zeta^\perp=-X\,d\bar\zeta$, the operator $d'$ preserves the sections of $\bar{\mathcal D}^j$ and $d''$ maps them to forms with values in $\bar{\mathcal D}^{j-1}$. Therefore, for a section $u$ of $\mathcal L_j$, the form $d''u$ takes values in $\mathcal L_j\oplus\mathcal L_{j+1}$ and $d'u$ takes values in $\mathcal L_{j-1}\oplus\mathcal L_j$. Comparing bidegrees in $P_0$, we find
\[
\dbar u=\dbar_ju+\theta_ju,
\]
where $\dbar_ju$ is the component of $d''u$ in $\mathcal L_j$ and $\theta_ju$ is the component of $d'u$ in $\mathcal L_{j-1}$; the two remaining components constitute $\del u$. The operator $\dbar_j$ is the $\dbar$-operator of the holomorphic line bundle $\mathcal D^j/\mathcal D^{j+1}\cong\mathcal L_j$, and $\theta_j\colon\mathcal L_j\to\Lambda^{1,0}\otimes\mathcal L_{j-1}$ is a homomorphism of smooth vector bundles. By \eqref{eq:twistor-derivative}, $d'\ell_\zeta^\perp=0$ and the identity $(1+|\zeta|^2)\,Y=\ell_\zeta^\perp+\bar\zeta\ell_\zeta$,
\[
\theta_j\bigl(\ell_\zeta^j(\ell_\zeta^\perp)^{r-j}\bigr)=\frac{j}{1+|\zeta|^2}\,\ell_\zeta^{j-1}(\ell_\zeta^\perp)^{r-j+1}\,d\zeta,
\]
so $\theta_j$ is an isomorphism for $1\le j\le r$ over $\CC$, and by symmetry also at $\zeta=\infty$.

Now fix $j\in\{0,\dots,r+1\}$. The elements of $P_0$ whose first degree is $a+j$ are the sums of forms of type $(0,c)$ with values in $\mathcal L_j$ and of forms of type $(1,c)$ with values in $\mathcal L_{j-1}$, where $\mathcal L_{-1}:=\mathcal L_{r+1}:=0$, and on them $\dbar$ is given by $\dbar_j$, $\theta_j$ and $\dbar_{j-1}$. For $1\le j\le r$, this complex is the mapping cone of the isomorphism of complexes induced by $\theta_j$, up to signs, hence acyclic. For $j=0$, it is the Dolbeault complex of the holomorphic line bundle $\mathcal L_0\cong(\PP^1\times\operatorname{Sym}^r\mathbb U)/\mathcal D^1$, the $r$-th power of the quotient of the trivial bundle with fibre $\mathbb U$ by the tautological bundle, i.e.\ $\mathcal O(r)$. For $j=r+1$, it is the Dolbeault complex of the canonical bundle twisted by $\mathcal L_r=\mathcal D^r$, the $r$-th power of the tautological bundle, i.e.\ of $\mathcal O(-r-2)$. Since $H^1(\PP^1,\mathcal O(r))=0=H^0(\PP^1,\mathcal O(-r-2))$ and $\dim H^0(\PP^1,\mathcal O(r))=r+1=\dim H^1(\PP^1,\mathcal O(-r-2))$, we conclude that $H_{\dbar}(P_0)$ is concentrated in the bidegrees $(a,a+r)$ and $(a+r+1,a+1)$, of total degrees $k$ and $k+2$, and has dimension $r+1$ in each of them; see \Cref{fig:twistor-summand} for an example.

\begin{figure}[ht]
\centering
$\displaystyle\pic{\arTwSummandDol}\qquad\qquad\arTwSummandClass$
\caption{The summand $P_0$ for $n=5$ and $(k,r)=(4,2)$, hence $a=1$. Left: the bidegrees in which $P_0$ is non-zero \textup(shaded\textup) and its Dolbeault cohomology, of dimension $r+1=3$ in each of the bidegrees $(a,a+r)$ and $(a+r+1,a+1)$. Right: the zigzags of $P_0$, namely $S^{1,1}_4$ and $S^{4,4}_6$, each with multiplicity $r+1=3$.}\label{fig:twistor-summand}
\end{figure}

\emph{Zigzags.} The de Rham cohomology of $P_0$ is $H_{dR}(\PP^1)\otimes\operatorname{Sym}^r\mathbb U$, which has dimension $r+1$ in each of the degrees $k$ and $k+2$ and vanishes in all other degrees. So $\dim H_{\dbar}(P_0)=\dim H_{dR}(P_0)$, the Fr\"olicher spectral sequence of $P_0$, and hence that of $P$, degenerates at $E_1$, and $F^aH^k_{dR}(P)=H^k_{dR}(P)$, $F^{a+1}H^k_{dR}(P)=0$, while $F^{a+r+1}H^{k+2}_{dR}(P)=H^{k+2}_{dR}(P)$ and $F^{a+r+2}H^{k+2}_{dR}(P)=0$. As $P$ is stable under conjugation, the same holds for the filtration $\bar F$, and the spectral sequence of the row filtration degenerates as well. By \Cref{prop:cohomology-zigzags}, $P$ has no even zigzags, and its only odd zigzags are $S^{a,a}_k$ and $S^{a+r+1,a+r+1}_{k+2}$, with multiplicities $\dim H^k_{dR}(P)=\dim H^{k+2}_{dR}(P)=(r+1)\mu_{k,r}$. Summing over $(k,r)$ and using \ref{thm:twistor:invariant}, we obtain \ref{thm:twistor:odd} for trivial $G$, as $\dim W_{k,r}=(r+1)\mu_{k,r}$; the ends and lengths of the zigzags are as stated by \Cref{not:zigzag-labels}.

\emph{Quotients.} As taking invariants under a finite group is exact, the cohomologies of $(A(Z)^T)^G$ with their filtrations are the invariants of those of $A(Z)^T$. The map $A_g$ is holomorphic from $(V,I_\zeta)$ to $(V,I_{\bar g(\zeta)})$, so conjugation by $A_g$ permutes the complex structures $I_\zeta$. Therefore it preserves the span of the $I_\zeta$, which is the Lie algebra of the group $Sp(1)$ of unit quaternions acting on $V$ by left multiplication and whose complexification acts on $V^*_\CC$ as $\mathfrak{sl}(\mathbb U)$. Hence $(A_g^{-1})^*$ normalises the image of $\mathfrak{sl}(\mathbb U)$ in the endomorphisms of $\Lambda^\bullet V^*_\CC$, so it commutes with the Casimir operator, whose eigenspaces in $\Lambda^kV^*_\CC$ are the isotypic components $W_{k,r}$. Finally, $G$ acts trivially on $H_{dR}(\PP^1)$, as the maps $\bar g$ preserve the orientation. Hence the summands $P=A(\PP^1)\otimes W_{k,r}$ are stable under $G$, and the multiplicities for $Z/G$ are obtained from the above by passing to the $G$-invariants in the cohomology $H_{dR}(\PP^1)\otimes W_{k,r}$ of each summand, which have dimension $\dim W_{k,r}^G$ in each of the degrees $k$ and $k+2$. This proves \ref{thm:twistor:odd}.

\end{proof}

\begin{remark}\label{rem:twistor-literature}
For $m=1$, the zigzag decomposition of $Z$ can also be extracted from the results in \cite{ES93}, see \cite[\S4.2]{SW24} for related statements. The Hodge numbers for $m=1$ are stated explicitly in \cite[Thm.~13]{FGTTV26}, together with bounds for some of the Bott--Chern and Aeppli numbers. For general $m$, the numbers $h^{0,q}_{\dbar}(Z)=(q+1)\binom{2m}q$ were computed in \cite[\S3.1]{GPP08} and can also be obtained from \cite[Prop.~6.3]{Ver08} and the Leray spectral sequence of $\pi$. In \cite[after Prop.~5.9]{Fuj87}, it is stated that the Hodge numbers of $Z$ are yet to be determined.
\end{remark}

\subsection{Lie groups modulo lattices}\label{sec:lie-groups}

Many (but by no means all) of our construction problems will be solved by manifolds of the form $X=\Gamma\backslash G$, where $G$ is a connected, simply connected real Lie group with a left-invariant complex structure and $\Gamma\subseteq G$ is a cocompact lattice. In this case, the left-invariant forms on $G$ descend to $X$ and form a finite dimensional direct summand of $A(X)$, which is sometimes a model for the whole bicomplex. We recall some of the basics. This subsection, up to and including \Cref{sec:nilmanifolds}, is a reminder of known results. In \Cref{sec:solvmanifolds}, we then apply \Cref{thm:averaging} to a class of solvmanifolds, extending earlier criteria by Kasuya \cite{Kas13}, Console--Fino--Kasuya \cite{CFK16} and Angella--Kasuya \cite{AK17}, see \Cref{rem:solvmanifolds-kasuya}.

\medskip\noindent\emph{Lie groups via structure equations.} Let $G$ be a connected, simply connected real Lie group with Lie algebra $\g$. We identify the exterior algebra $\Lambda^\bullet\g^*$ with the algebra of left-invariant forms on $G$. It is stable under the exterior derivative, which on $\g^*$ is the negative of the dual of the Lie bracket,
\[
d\omega(A,B)=-\omega([A,B])\qquad\text{for }\omega\in\g^*,\ A,B\in\g,
\]
and which is determined by this formula and the Leibniz rule.

\begin{lemma}\label{lem:lie-cdga}
The assignment $G\mapsto(\Lambda^\bullet\g^*,d)$ is a contravariant equivalence between the category of connected, simply connected real Lie groups and the category of commutative differential graded algebras of the form $(\Lambda^\bullet V,d)$, where $V$ is a finite dimensional real vector space placed in degree one. In particular, it induces a bijection on isomorphism classes.
\end{lemma}
\begin{proof}
A derivation $d$ of degree one of $\Lambda^\bullet V$ is the same as a linear map $V\to\Lambda^2V$, i.e.\ as an alternating bilinear map $[\cdot,\cdot]$ on $V^*$ via the displayed formula, and $d^2=0$ holds if and only if $[\cdot,\cdot]$ satisfies the Jacobi identity. A morphism $(\Lambda^\bullet V,d)\to(\Lambda^\bullet W,d)$ is determined by its restriction $V\to W$, and a linear map $V\to W$ extends to a morphism if and only if its dual is a homomorphism of Lie algebras. Hence the category of the algebras $(\Lambda^\bullet V,d)$ is anti-equivalent to that of finite dimensional real Lie algebras, which in turn is equivalent to the category of connected, simply connected Lie groups by Lie's theorems.
\end{proof}

Thus, to prescribe a connected, simply connected Lie group $G$ of dimension $n$, it suffices to give symbols $\omega^1,\dots,\omega^n$ and \emph{structure equations} $d\omega^k=\sum_{i<j}a^k_{ij}\,\omega^{ij}$ with $a^k_{ij}\in\RR$, where $\omega^{ij}:=\omega^i\wedge\omega^j$, such that the extension of $d$ to a derivation of $\Lambda^\bullet\langle\omega^1,\dots,\omega^n\rangle$ satisfies $d^2=0$. Only nilpotent and solvable groups will concern us. These are recognised as follows: $G$ is nilpotent, resp.\ solvable, if and only if there is a basis $\omega^1,\dots,\omega^n$ of $\g^*$ such that for all $k$
\begin{equation}\label{eq:nilpotent-solvable}
d\omega^k\in\Lambda^2\langle\omega^1,\dots,\omega^{k-1}\rangle,\qquad\text{resp.}\qquad d\omega^k\in\langle\omega^1,\dots,\omega^{k-1}\rangle\wedge\g^*.
\end{equation}
Indeed, for the common kernels $\g_k\subseteq\g$ of $\omega^1,\dots,\omega^k$, the first condition says that $[\g,\g_{k-1}]\subseteq\g_k$ for all $k$, and the second that every $\g_k$ is a subalgebra and an ideal in $\g_{k-1}$; chains $\g=\g_0\supseteq\g_1\supseteq\dots\supseteq\g_n=0$ of subspaces with one-dimensional quotients and these properties exist precisely for nilpotent, resp.\ solvable Lie algebras. The same criteria hold for bases of the complexification $\g^*_\CC:=\g^*\otimes\CC$.

\medskip\noindent\emph{Left-invariant complex structures.} Now let $G$ be of even dimension $2n$. A complex structure on $G$ is called \emph{left-invariant} if all left translations are holomorphic.

\begin{lemma}\label{lem:lie-complex-structures}
The left-invariant complex structures on $G$ are in bijection with each of the following:
\begin{enumerate}[label=\textup{(\roman*)}]
\item\label{lem:lie-complex-structures:vectors} decompositions $\g_\CC=\g_{1,0}\oplus\g_{0,1}$ such that $\g_{0,1}=\overline{\g_{1,0}}$ and $\g_{1,0}$ is a Lie subalgebra;
\item\label{lem:lie-complex-structures:forms} decompositions $\g^*_\CC=\g^{1,0}\oplus\g^{0,1}$ such that $\g^{0,1}=\overline{\g^{1,0}}$ and
\[
d\g^{1,0}\subseteq\Lambda^2\g^{1,0}\oplus(\g^{1,0}\wedge\g^{0,1}).
\]
\end{enumerate}
Here $\g_{1,0}$ and $\g^{1,0}$ are the spaces of left-invariant vector fields, resp.\ forms, of type $(1,0)$, and each of them is the annihilator of the conjugate of the other.
\end{lemma}
\begin{proof}
A left-invariant almost complex structure is an endomorphism $J$ of $\g$ with $J^2=-\mathrm{Id}$, which is equivalent to a decomposition of $\g_\CC$ into the eigenspaces $\g_{1,0}$ and $\g_{0,1}=\overline{\g_{1,0}}$ of $J$ for the eigenvalues $i$ and $-i$, and to the dual decomposition of $\g^*_\CC$. By the Newlander--Nirenberg theorem \cite{NN57}, $J$ is integrable if and only if the vector fields of type $(0,1)$ are closed under the Lie bracket. As these are spanned by $\g_{0,1}$ over the smooth functions, this holds if and only if $\g_{0,1}$, or equivalently $\g_{1,0}$, is a subalgebra. Since $d\omega(\bar A,\bar B)=-\omega([\bar A,\bar B])$ for $\omega\in\g^{1,0}$ and $A,B\in\g_{1,0}$, this is the case if and only if $d\omega$ has no component in $\Lambda^2\g^{0,1}$ for all $\omega\in\g^{1,0}$.
\end{proof}

In the situation of \Cref{lem:lie-complex-structures}, we put $\Lambda^{p,q}\g^*_\CC:=\Lambda^p\g^{1,0}\otimes\Lambda^q\g^{0,1}$. The condition in \ref{lem:lie-complex-structures:forms} means that $d$ has only components $\del$ and $\dbar$ of bidegrees $(1,0)$ and $(0,1)$ on $\Lambda^{\bullet,\bullet}\g^*_\CC$, and $(\Lambda^{\bullet,\bullet}\g^*_\CC,\del,\dbar)$ is the bicomplex of left-invariant forms on $G$, a finite dimensional sub-bicomplex of $A(G)$ which is stable under complex conjugation.

Combining \Cref{lem:lie-cdga,lem:lie-complex-structures}, we see: to define a connected, simply connected Lie group $G$ of real dimension $2n$ with a left-invariant complex structure, we may give symbols $\omega^1,\dots,\omega^n$ and \emph{complex structure equations}
\begin{equation}\label{eq:structure-equations}
d\omega^k=\sum_{i<j}a^k_{ij}\,\omega^{ij}+\sum_{i,j}b^k_{ij}\,\omega^{i\bar j},\qquad a^k_{ij},b^k_{ij}\in\CC,
\end{equation}
where $\omega^{i\bar j}:=\omega^i\wedge\bar\omega^j$ and $\omega^{\bar i\bar j}:=\bar\omega^i\wedge\bar\omega^j$, such that the derivation $d$ of $\Lambda^\bullet\langle\omega^1,\dots,\omega^n,\bar\omega^1,\dots,\bar\omega^n\rangle$ defined by \Cref{eq:structure-equations} and the conjugate equations for $d\bar\omega^k$ satisfies $d^2=0$. Then $d$ commutes with the conjugation exchanging $\omega^k$ and $\bar\omega^k$, the forms of degree one which are fixed by it form the dual $\g^*$ of a real Lie algebra $\g$, and $\g^{1,0}=\langle\omega^1,\dots,\omega^n\rangle$. When writing down structure equations, we omit the differentials which vanish.

\medskip\noindent\emph{Quotients by lattices.} A \emph{lattice} in $G$ is a discrete subgroup $\Gamma\subseteq G$ such that the quotient $\Gamma\backslash G$ carries a finite $G$-invariant measure. The existence of lattices is a subtle issue in general; a necessary condition is that $G$ is unimodular, i.e.\ $\tr\ad_A=0$ for all $A\in\g$, see \cite[Lemma~6.2]{Mil76} for cocompact $\Gamma$. Let $\Gamma\subseteq G$ be a cocompact lattice, acting on $G$ by left translations. Left-invariant forms and complex structures on $G$ are $\Gamma$-invariant and hence descend to $X:=\Gamma\backslash G$. The complex structures on $X$ arising in this way are again called \emph{left-invariant}, and for each of them we obtain an inclusion of bicomplexes
\begin{equation}\label{eq:invariant-forms}
(\Lambda^{\bullet,\bullet}\g^*_\CC,\del,\dbar)\hookrightarrow A(X).
\end{equation}

\begin{lemma}[Symmetrisation, {\cite[Thm.~7]{Bel00}}, see also {\cite[Lemma~1.2]{Ang14}}]\label{lem:symmetrisation}
Let $X=\Gamma\backslash G$ be the quotient of a connected, simply connected Lie group with left-invariant complex structure by a cocompact lattice. Then the inclusion \eqref{eq:invariant-forms} has a left inverse which is a morphism of bicomplexes. In particular, $\Lambda^{\bullet,\bullet}\g^*_\CC$ is a direct summand of $A(X)$, and $m_Z(\Lambda^{\bullet,\bullet}\g^*_\CC)\le m_Z(A(X))$ for all zigzags $Z$.
\end{lemma}
The left inverse is given by averaging the coefficients of a form with respect to a left-invariant frame over $X$, using a bi-invariant volume form, see \cite[Thm.~7]{Bel00}; the last statement then follows from \Cref{thm:decomposition}.

\begin{lemma}\label{lem:invariant-open}
Let $G$ be a connected, simply connected Lie group with a cocompact lattice $\Gamma$, and let $J_s$, $s\in(-\varepsilon,\varepsilon)$, be a smooth family of left-invariant complex structures on $G$. If the inclusion \eqref{eq:invariant-forms} is a pluripotential quasi-isomorphism for $J_0$, then it is one for $J_s$ for all sufficiently small $|s|$.
\end{lemma}
\begin{proof}
This is the argument of \cite[\S7]{CF01}, given there for nilmanifolds. The averaging map $\mu$ of \Cref{lem:symmetrisation} is defined on the complex valued forms on $X=\Gamma\backslash G$ without reference to a complex structure; it commutes with $d$ and with conjugation and preserves the bidegree for every $J_s$. Hence $A(X,J_s)=\Lambda^{\bullet,\bullet}\g^*_\CC\oplus\ker\mu$ as bicomplexes, with the same subspace $\ker\mu$ for all $s$, and by \Cref{rem:E1} we have to show that $H_{\dbar_s}(\ker\mu)=0$ for small $|s|$. Choose left-invariant metrics $h_s$ on $G$, Hermitian for $J_s$ and depending smoothly on $s$. For a left-invariant form $\beta$ and an arbitrary form $\alpha$, the $L^2$-product of $\alpha$ and $\beta$ is that of $\mu(\alpha)$ and $\beta$; so $\ker\mu$ is the $L^2$-orthogonal complement of the left-invariant forms, for every $s$. As $\dbar_s$ preserves both summands, so do its adjoint and the Laplacian $\Box_s=\dbar_s\dbar_s^*+\dbar_s^*\dbar_s$, and $H_{\dbar_s}(\ker\mu)\cong\ker\Box_s\cap\ker\mu$. The operators $\Box_s$ form a smooth family of formally self-adjoint elliptic operators on the bundle of complex valued forms on $X$. Let $c>0$ be smaller than all non-zero eigenvalues of $\Box_0$. By \cite{KS60}, for small $|s|$ the number $c$ is not an eigenvalue of $\Box_s$, and the orthogonal projection $F_s$ onto the span of the eigenforms of $\Box_s$ with eigenvalues smaller than $c$ depends continuously on $s$. It commutes with $\mu$. Thus $F_s(1-\mu)$ is a continuous family of projections of finite rank, and its rank, which is constant, is $\dim(\ker\Box_0\cap\ker\mu)=0$. Hence $\ker\Box_s\cap\ker\mu=0$ for small $|s|$.
\end{proof}

In good cases, the inclusion \eqref{eq:invariant-forms} is even a pluripotential quasi-isomorphism, so that $A(X)$ and the bicomplex of left-invariant forms have the same zigzag multiplicities. For nilpotent $G$ this is always the case, as we recall now; a class of solvable groups is treated in \Cref{sec:solvmanifolds}.

\subsubsection{Nilmanifolds}\label{sec:nilmanifolds}

\begin{definition}\label{def:nilmanifold}
A \emph{nilmanifold} is a compact quotient $X=\Gamma\backslash G$ of a connected, simply connected nilpotent real Lie group $G$ by a lattice $\Gamma$.
\end{definition}

For nilpotent Lie groups, the existence of lattices is easy to decide:

\begin{theorem}[Mal'cev \cite{Mal49}, see also {\cite[Thm.~2.1 and Thm.~2.12]{Rag72}}]\label{thm:malcev}
A simply connected nilpotent Lie group $G$ has a lattice $\Gamma\subseteq G$ if and only if it is defined over $\QQ$, i.e.~its Lie algebra $\g$ has a basis with respect to which the structure constants are rational. Every such $\Gamma$ is cocompact.
\end{theorem}

\begin{remark}In terms of complex structure equations \eqref{eq:structure-equations}, this yields the following hands-on way of prescribing a nilmanifold with left-invariant complex structure: If the $\omega^k$ can be ordered such that $d\omega^k$ only involves $\omega^i$ and $\bar\omega^i$ with $i<k$, then $G$ is nilpotent by \eqref{eq:nilpotent-solvable}. If in addition all coefficients $a^k_{ij},b^k_{ij}$ lie in an imaginary quadratic number field $\QQ(\sqrt{-D})$, where $D$ is a positive integer, then the forms $\operatorname{Re}\omega^k$ and $D^{-1/2}\operatorname{Im}\omega^k$ form a basis of $\g^*$ with rational structure constants, so $G$ has a lattice by \Cref{thm:malcev}. If we have such structure equations, we say that the left invariant complex structure they define is \textit{rational} and \textit{nilpotent}. If $D$ is not a square, the complex structure does not preserve the rational structure spanned by the dual basis, so this is weaker than rationality in the sense of \cite{CF01}.
\end{remark}

In fact, for nilpotent and rational complex structures on nilmanifolds, there are lattices $\Gamma$ for which the rational span of $\log\Gamma$ is the rational span $\g_\QQ$ of the dual basis of $\g$, cf.~\cite{Rag72}. For such $\Gamma$, the nilmanifold $X=\Gamma\backslash G$ is the total space of a tower of holomorphic principal elliptic bundles over a point as in \Cref{sec:torus-bundles}: the common kernel of $\omega^1,\dots,\omega^{n-1}$ and their conjugates is a central ideal of $\g$ which is defined over $\QQ$ and stable under the complex structure. So the corresponding subgroup $A\cong\CC$ of $G$ meets $\Gamma$ in a lattice. As $A$ is central, the right translations by its elements are left translations, hence holomorphic, and they induce a free holomorphic action of the elliptic curve $A/(A\cap\Gamma)$ on $X$ whose orbits are the fibres of $X\to(\Gamma A)\backslash G$, cf.~\cite[Lemma~1.7]{Rol09a}. So this map is a holomorphic principal bundle over the nilmanifold defined by the equations for $\omega^1,\dots,\omega^{n-1}$ and the image of $\Gamma$ in $G/A$, which is a lattice of the same kind, and we may iterate. Iteratively applying \Cref{thm:averaging} to the torus bundles in this tower, and comparing the resulting extensions by two generators as in the proof of \Cref{lem:filtered-hirsch}, separately for $\dbar$ and for $\del$, this proves the  following theorem for nilpotent and rational complex structures with such lattices:
\begin{theorem}[{\cite[Thm.~1.1, Thm.~7.4]{HST}}]\label{thm:nilmanifolds-invariant-forms}
Let $X=\Gamma\backslash G$ be a nilmanifold with left-invariant complex structure, and let $\g$ denote the Lie algebra of $G$. The inclusion of left-invariant forms $(\Lambda^{\bullet,\bullet}\g^*_\CC,\del,\dbar)\hookrightarrow A(X)$ is a pluripotential quasi-isomorphism.
\end{theorem}

\begin{remark}\label{rem:nilmanifolds-literature}
For de Rham cohomology, the analogous statement is Nomizu's theorem \cite{Nom54}. For Dolbeault cohomology, it was known before for complex parallelisable \cite{Sak76}, nilpotent \cite{CFGU00,RTW20}, abelian and rational \cite{CF01} complex structures, and in real dimension six \cite{Rol09a}, \cite{FRR19}, \cite[Cor.~2.3]{RTW20}.
It was also known that one can transport the Dolbeault result to Bott--Chern cohomology \cite{Ang13,AK17}
  and pluripotential quasi-isomorphisms \cite{Ste21}, that
 injectivity holds in general, and that the set of complex structures for which the inclusion induces an isomorphism is open \cite{CF01}; see \cite{Rol09,Rol11} for further results and a survey. 
\end{remark}

\subsubsection{Solvmanifolds}\label{sec:solvmanifolds}

\begin{definition}\label{def:solvmanifold}
A \emph{solvmanifold} is a compact quotient $X=\Gamma\backslash G$ of a connected, simply connected solvable real Lie group $G$ by a lattice $\Gamma$. 
\end{definition}
Of course, any nilmanifold is a solvmanifold. However, in contrast to \Cref{thm:nilmanifolds-invariant-forms}, when $G$ is not nilpotent and we are given a left-invariant complex structure on $G$, the inclusion \eqref{eq:invariant-forms} does not induce an isomorphism in Dolbeault cohomology in general. In fact, the Dolbeault cohomology of $X$ may depend on $\Gamma$ \cite[\S5]{Kas13}. 
We will derive a finite-dimensional pluripotential model for a restricted class of solvmanifolds with left-invariant complex structure.

Let $V$ be a real vector space of dimension $2m$, let $\varphi\colon\CC^k\to GL(V)$ be a continuous homomorphism, and let
\[
G:=\CC^k\ltimes_\varphi V,\qquad(w,v)\cdot(w',v'):=\bigl(w+w',\,v+\varphi(w)v'\bigr),
\]
with Lie algebra $\g$. Equip $G$ with a left-invariant complex structure for which the projection $p\colon G\to\CC^k$ is holomorphic with respect to the standard complex structure of $\CC^k$. Let $\Gamma_B\subseteq\CC^k$ and $\Gamma_V\subseteq V$ be lattices with $\varphi(w)\Gamma_V=\Gamma_V$ for all $w\in\Gamma_B$. Then $\Gamma:=\Gamma_B\ltimes\Gamma_V$ is a lattice in $G$, the quotient $X:=\Gamma\backslash G$ is a compact complex manifold, and $p$ induces a holomorphic submersion $\pi\colon X\to B:=\CC^k/\Gamma_B$ whose fibres are tori $V/\Gamma_V$. We do \emph{not} assume that the maps $\varphi(w)$ are compatible with the complex structure of $V$ induced from $G$; thus, the complex structure of the fibres of $\pi$ may vary. In the terminology of \Cref{sec:averaging}, $\pi$ is a smooth torus fibration whose monodromy is the action of $\Gamma_B=\pi_1(B)$ on $\Gamma_V$ through $\varphi$, and whose period map, pulled back to $\CC^k$, is $w\mapsto\varphi(w)I_0\varphi(w)^{-1}$, where $I_0$ denotes the complex structure which $V$ inherits from $G$ as the fibre of $p$ over $0$.

In terms of complex structure equations \eqref{eq:structure-equations}, this reads as follows. The forms $\beta^i:=p^*dw_i$, $i=1,\dots,k$, are closed left-invariant forms of type $(1,0)$, and we complete them to a basis $\beta^1,\dots,\beta^k,\omega^1,\dots,\omega^m$ of $\g^{1,0}$. The $\beta^i,\bar\beta^i$ span the annihilator of the Lie algebra $\mathfrak v$ of the normal subgroup $\{0\}\times V$. As $V$ is abelian, $d\omega^j$ vanishes on pairs of elements of $\mathfrak v$, i.e.\ it lies in the ideal generated by the $\beta^i,\bar\beta^i$, and it has no component of type $(0,2)$. Hence there are $a^j_{il},b^j_{il},c^j_{il}\in\CC$ with
\begin{equation}\label{eq:solv-structure-equations}
d\beta^i=0,\qquad d\omega^j\equiv\sum_{i,l}a^j_{il}\,\bar\beta^i\wedge\omega^l+\sum_{i,l}\beta^i\wedge\bigl(c^j_{il}\,\omega^l+b^j_{il}\,\bar\omega^l\bigr)
\end{equation}
modulo products of two of the forms $\beta^i,\bar\beta^i$. The coefficients $b^j_{il}$ record the variation of the complex structure of the fibres: they all vanish if and only if every $\varphi(w)$ is $\CC$-linear with respect to $I_0$, i.e.\ if and only if the period map is locally constant, cf.~\Cref{rem:solvmanifolds-kasuya}. Conversely, complex structure equations \eqref{eq:solv-structure-equations} in which no products of two of the forms $\beta^i,\bar\beta^i$ occur define a group $G=\CC^k\ltimes_\varphi V$ with a left-invariant complex structure as above: the common kernel of the $\beta^i,\bar\beta^i$ is an abelian ideal of $\g$, and the common kernel of the $\omega^j,\bar\omega^j$ is an abelian subalgebra complementary to it. 

The characters of $B$ are the functions
\[
e_\chi:=\exp(2\pi i\chi)\qquad\text{for }\chi\in\Gamma_B^\vee:=\{\chi\colon\CC^k\to\RR\mid\text{$\chi$ $\RR$-linear and }\chi(\Gamma_B)\subseteq\ZZ\}.
\]
We consider them as functions on $X$, so that $\dbar e_\chi=e_\chi\cdot\bar\theta_\chi$, where $\bar\theta_\chi\in\Lambda^{0,1}\g^*_\CC$ is the $(0,1)$-part of $2\pi i\,d(\chi\circ p)$. Furthermore, $\varphi(w)=\exp(d\varphi(w))$ for commuting endomorphisms $d\varphi(w)$ of $V$, which depend $\RR$-linearly on $w$ and can be triangularised simultaneously over $\CC$. So there are $\RR$-linear maps $\mu_1,\dots,\mu_{2m}\colon\CC^k\to\CC$, unique up to order, such that with respect to a suitable basis of $V\otimes\CC$ all $\varphi(w)$ are upper triangular with diagonal entries $\exp(-\mu_1(w)),\dots,\exp(-\mu_{2m}(w))$. For $I\subseteq\{1,\dots,2m\}$ put $\mu_I:=\sum_{l\in I}\mu_l$, and denote by $\mu''$ the $\CC$-antilinear part of an $\RR$-linear map $\mu=\mu'+\mu''\colon\CC^k\to\CC$. If $p$ is holomorphic only with respect to another linear complex structure on the real vector space $\CC^k$, with complex coordinates $w'=L(w)$ for an $\RR$-linear automorphism $L$ of $\CC^k$, then $(w,v)\mapsto(L(w),v)$ is an isomorphism of $G$ onto $\CC^k\ltimes_{\varphi\circ L^{-1}}V$ which maps $\Gamma$ to $L(\Gamma_B)\ltimes\Gamma_V$, and everything below applies to this group; in terms of $G$, linear and antilinear parts are then taken with respect to $w'$.

\begin{theorem}\label{thm:solvmanifolds}
In the above situation:
\begin{enumerate}[label=\textup{(\roman*)}]
\item\label{thm:solvmanifolds:average} The bicomplex $C^\infty(B)\otimes\Lambda^{\bullet,\bullet}\g^*_\CC\subseteq A(X)$ of those forms whose coefficients with respect to a left-invariant frame are constant along the fibres of $\pi$ is a pluripotential model, i.e.\ the inclusion is a pluripotential quasi-isomorphism.
\item\label{thm:solvmanifolds:finite} The set $\Xi$ of all $\chi\in\Gamma_B^\vee$ for which the complex $(\Lambda^{\bullet,\bullet}\g^*_\CC,\dbar+\bar\theta_\chi\wedge{})$ is not acyclic is finite. If $S\subseteq\Gamma_B^\vee$ is finite with $\Xi\subseteq S=-S$, then
\[
A_S:=\bigoplus_{\chi\in S}e_\chi\cdot\Lambda^{\bullet,\bullet}\g^*_\CC\subseteq A(X)
\]
is a finite dimensional sub-bicomplex and the inclusion is a pluripotential quasi-isomorphism. In particular, $H_{\dbar}(X)\cong\bigoplus_{\chi\in \Xi}H(\Lambda^{\bullet,\bullet}\g^*_\CC,\dbar+\bar\theta_\chi\wedge{})$.
\item\label{thm:solvmanifolds:weights} If $\chi\in \Xi$, then $\mu_I+2\pi i\chi$ is $\CC$-linear for some $I\subseteq\{1,\dots,2m\}$, i.e.\ $\chi=-\tfrac1\pi\operatorname{Im}\mu_I''$.
\item\label{thm:solvmanifolds:invariant} Assume that there is no $I\subseteq\{1,\dots,2m\}$ such that $\mu_I''\neq0$ and $\operatorname{Im}\mu_I''(\Gamma_B)\subseteq\pi\ZZ$. Then the inclusion of left-invariant forms $(\Lambda^{\bullet,\bullet}\g^*_\CC,\del,\dbar)\hookrightarrow A(X)$ is a pluripotential quasi-isomorphism.
\end{enumerate}
\end{theorem}

\begin{proof}
All subspaces of $A(X)$ in the statement are sub-bicomplexes which are stable under complex conjugation. Thus, by \Cref{rem:E1}, it suffices to show that the inclusions induce isomorphisms in Dolbeault cohomology.

\emph{Step 1: averaging along the fibres.} We show that \ref{thm:solvmanifolds:average} is a special case of \Cref{thm:averaging}. Identify $\Gamma_V$ with the subgroup $\{0\}\times\Gamma_V\subseteq\Gamma$, and consider the complex manifold $\tilde X:=\Gamma_V\backslash G$ with the holomorphic submersion $\tilde p\colon\tilde X\to\CC^k$ induced by $p$. The left translation by $(0,y)\in G$, for $y\in V$, is the map $(w,v)\mapsto(w,v+y)$; it is holomorphic, since the complex structure of $G$ is left-invariant. As $V$ is abelian, these translations induce a free action of the torus $V/\Gamma_V$ on $\tilde X$ by biholomorphisms whose orbits are the fibres of $\tilde p$, i.e.\ a fibrewise torus action in the sense of \Cref{def:torus-actions}. The group $\Gamma_B$ acts on $\tilde X$ by the left translations by the elements $(a,0)$, $a\in\Gamma_B$; note that $a\mapsto(a,0)$ is a homomorphism. As $(a,0)\cdot(0,y)=(0,\varphi(a)y)\cdot(a,0)$ and $\varphi(a)\Gamma_V=\Gamma_V$, these are well defined, and they normalise the action of $V/\Gamma_V$, with $\rho(a)$ the automorphism induced by $\varphi(a)$. The action of $\Gamma_B$ on $\tilde X$ is free and proper with quotient $\tilde X/\Gamma_B=X$, and it induces the action of $\Gamma_B$ on $\CC^k$ by translations, which is proper. Finally, as left-invariant forms are invariant under left translations, a form $\sum_Af_A\eta_A$ on $X$, where the $\eta_A$ form a basis of $\Lambda^{\bullet,\bullet}\g^*_\CC$ and $f_A\in C^\infty(X)$, pulls back to a $V/\Gamma_V$-invariant form on $\tilde X$ if and only if all $f_A$ are constant along the fibres of $\pi$. So $C^\infty(B)\otimes\Lambda^{\bullet,\bullet}\g^*_\CC$ corresponds to $(A(\tilde X)^{V/\Gamma_V})^{\Gamma_B}$ under the identification $A(X)\cong A(\tilde X)^{\Gamma_B}$, and \ref{thm:solvmanifolds:average} follows from \Cref{thm:averaging}\ref{thm:averaging:quotient}.

\emph{Notation.} Let $\beta^1,\dots,\beta^k,\omega^1,\dots,\omega^m$ be the basis of $\g^{1,0}=\Lambda^{1,0}\g^*_\CC$ from \eqref{eq:solv-structure-equations}, and let $\bar W_1,\dots,\bar W_k\in\g_\CC$ be the elements of the dual basis corresponding to $\bar\beta^1,\dots,\bar\beta^k$; they are mapped to $\del/\del\bar w_1,\dots,\del/\del\bar w_k$ by the differential of $p$. Recall that $d\omega^j$ and $d\bar\omega^j$ lie in the ideal generated by the $\beta^i,\bar\beta^i$, the annihilator of $\mathfrak v$.

\emph{Step 2: Fourier decomposition on the base.} For $\chi\in\Gamma_B^\vee$ and $\eta\in\Lambda^{\bullet,\bullet}\g^*_\CC$ we have $\dbar(e_\chi\eta)=e_\chi(\dbar+\bar\theta_\chi\wedge{})\eta$, and similarly for $\del$ with the $(1,0)$-part of $2\pi i\,d(\chi\circ p)$, which is the conjugate of $\bar\theta_{-\chi}$. In particular, $A_S$ is a sub-bicomplex, stable under conjugation if $S=-S$. Write $\bar\theta_\chi=\sum_ic_i\bar\beta^i$ with $c=c(\chi)\in\CC^k$; then $|c(\chi)|$ is a norm of $\chi$. For $\chi\neq0$ put $\iota_\chi:=|c|^{-2}\sum_i\bar c_i\,\iota_{\bar W_i}$. Then $\bar\theta_\chi\wedge\iota_\chi+\iota_\chi\,\bar\theta_\chi\wedge{}=\mathrm{Id}$, so on $\Lambda^{\bullet,\bullet}\g^*_\CC$
\[
(\dbar+\bar\theta_\chi\wedge{})\,\iota_\chi+\iota_\chi\,(\dbar+\bar\theta_\chi\wedge{})=\mathrm{Id}+K_\chi,\qquad K_\chi:=|c|^{-2}\sum_i\bar c_i\,(\dbar\iota_{\bar W_i}+\iota_{\bar W_i}\dbar),
\]
and the operator norm of $K_\chi$ is at most a constant multiple of $|c(\chi)|^{-1}$. Thus, for all but finitely many $\chi$, the map $\mathrm{Id}+K_\chi$ is invertible with inverse of norm at most $2$, and $h_\chi:=(\mathrm{Id}+K_\chi)^{-1}\iota_\chi$ is a contracting homotopy of $(\Lambda^{\bullet,\bullet}\g^*_\CC,\dbar+\bar\theta_\chi\wedge{})$. This shows that $\Xi$ is finite; note that $0\in\Xi$, as $H^{0,0}_{\dbar}(\Lambda^{\bullet,\bullet}\g^*_\CC)\neq0$. For $S$ as in \ref{thm:solvmanifolds:finite}, choose arbitrary contracting homotopies $h_\chi$ for the remaining $\chi\notin S$. The norms of all $h_\chi$, $\chi\notin S$, are then bounded. Since smooth functions on $B$ correspond to rapidly decreasing families of Fourier coefficients, the maps $e_\chi\eta\mapsto e_\chi h_\chi\eta$ assemble to a contracting homotopy of the subcomplex of $C^\infty(B)\otimes\Lambda^{\bullet,\bullet}\g^*_\CC$ consisting of the forms whose coefficients have vanishing Fourier coefficients for all $\chi\in S$. This subcomplex is a complement of $A_S$ in $C^\infty(B)\otimes\Lambda^{\bullet,\bullet}\g^*_\CC$, so \ref{thm:solvmanifolds:finite} follows from \ref{thm:solvmanifolds:average}; for the last statement, note that the summands $e_\chi\cdot\Lambda^{\bullet,\bullet}\g^*_\CC$ with $\chi\in S\setminus \Xi$ are acyclic.

\emph{Step 3: weights.} On $\Lambda^{\bullet,\bullet}\g^*_\CC$, the operator $\dbar$ is the derivation which vanishes on the $\beta^i,\bar\beta^i$ and is given on the remaining generators by
\[
\dbar\omega^j\equiv\sum_{i,l}a^j_{il}\,\bar\beta^i\wedge\omega^l,\qquad\dbar\bar\omega^j\equiv\sum_{i,l}\tilde a^j_{il}\,\bar\beta^i\wedge\bar\omega^l
\]
with $a^j_{il}$ as in \eqref{eq:solv-structure-equations} and $\tilde a^j_{il}:=\overline{c^j_{il}}$, modulo the span of the forms $\beta^i\wedge\bar\omega^l$, $\beta^i\wedge\bar\beta^{i'}$ and $\bar\beta^i\wedge\bar\beta^{i'}$. Let $D_i$ be the derivation of $\Lambda^{\bullet,\bullet}\g^*_\CC$ with $D_i\omega^j=\sum_la^j_{il}\omega^l$ and $D_i\bar\omega^j=\sum_l\tilde a^j_{il}\bar\omega^l$ which vanishes on the $\beta^{i'},\bar\beta^{i'}$. Then
\[
\dbar+\bar\theta_\chi\wedge{}=d_0+\nu,\qquad d_0:=\sum_{i=1}^k\bar\beta^i\wedge(D_i+c_i),
\]
where $\nu$ is a derivation which raises the number of factors $\beta^i$ minus the number of factors $\omega^j,\bar\omega^j$ of a monomial, a quantity preserved by $d_0$, by the $D_i$ and by the contractions $\iota_{\bar W_i}$. To determine the eigenvalues of the $D_i$, recall that the abelian Lie algebra $\CC^k=\g/\mathfrak v$ acts on $\mathfrak v^*_\CC$ by $(\rho^*(Z)\xi)(Y):=-\xi([Z,Y])$, that $[Z,Y]=d\varphi(Z)Y$, and that $(\iota_Zd\omega)|_{\mathfrak v}=\rho^*(Z)(\omega|_{\mathfrak v})$ for $\omega\in\g^*_\CC$. We apply this to $Z=\bar W_i$, which acts through its image $\del/\del\bar w_i$ in $\CC^k\otimes_\RR\CC$. Since $d\omega^j$ has no component of type $(0,2)$, we see that in the basis $\omega^j|_{\mathfrak v},\bar\omega^j|_{\mathfrak v}$ of $\mathfrak v^*_\CC$ the commuting maps $\rho^*(\bar W_i)$ are block triangular, with diagonal blocks given by $D_i$. Hence the $D_i$ commute, and their joint generalised eigenvalues on the span of the $\omega^j,\bar\omega^j$ are those of the $\rho^*(\bar W_i)$, namely $(\mu_l(\bar W_i))_{i=1,\dots,k}$ for $l=1,\dots,2m$, where $\mu_l(\bar W_i)$ denotes the value of the $\CC$-linear extension of $\mu_l$ on $\del/\del\bar w_i$, i.e.\ the coefficient of $\bar w_i$ in $\mu_l$. So $\Lambda^{\bullet,\bullet}\g^*_\CC$ is the direct sum of the joint generalised eigenspaces of the $D_i$, with eigenvalues $(\mu_I(\bar W_i))_i$. The operators $\bar\beta^{i'}\wedge{}$ and $\iota_{\bar W_{i'}}$ commute with all $D_i$, hence so does $d_0$, and all these operators preserve the eigenspaces. Moreover, $d_0\iota_{\bar W_i}+\iota_{\bar W_i}d_0=D_i+c_i$. So if, on such an eigenspace, $D_i+c_i$ is invertible for some $i$, then $\iota_{\bar W_i}(D_i+c_i)^{-1}$ is a contracting homotopy for $d_0$ there. Therefore, if $(\mu_I(\bar W_i)+c_i)_i\neq0$ for all $I$, these maps define a contracting homotopy $h_0$ of $(\Lambda^{\bullet,\bullet}\g^*_\CC,d_0)$. It preserves the quantity considered above, because the projections onto the eigenspaces are polynomials in the $D_i$. As $\nu$ raises this quantity, $\nu h_0+h_0\nu$ is nilpotent. Then $(d_0+\nu)h_0+h_0(d_0+\nu)=\mathrm{Id}+\nu h_0+h_0\nu$ is invertible and commutes with $d_0+\nu$, so $\dbar+\bar\theta_\chi\wedge{}=d_0+\nu$ is acyclic, i.e.\ $\chi\notin \Xi$. Finally, $\mu_I(\bar W_i)$ and $c_i$ are the coefficients of $\bar w_i$ in $\mu_I$ and $2\pi i\chi$. So $(\mu_I(\bar W_i)+c_i)_i=0$ if and only if $\mu_I+2\pi i\chi$ is $\CC$-linear, and since $2\pi i\chi=\ell-\bar\ell$ for the $\CC$-linear map $\ell$ with $\operatorname{Im}\ell=\pi\chi$, this is the case if and only if $\mu_I''=\bar\ell$, i.e.\ $\chi=-\tfrac1\pi\operatorname{Im}\mu_I''$. This proves \ref{thm:solvmanifolds:weights}.

Under the assumption of \ref{thm:solvmanifolds:invariant}, any $I$ with $-\tfrac1\pi\operatorname{Im}\mu_I''\in\Gamma_B^\vee$ satisfies $\mu_I''=0$, so $\Xi\subseteq\{0\}$ by \ref{thm:solvmanifolds:weights}, and \ref{thm:solvmanifolds:invariant} is the case $S=\{0\}$ of \ref{thm:solvmanifolds:finite}.
\end{proof}

\begin{remark}\label{rem:solvmanifolds-kasuya}
Suppose that the complex structure of $G$ is the product of the standard one on $\CC^k$ and a complex structure on $V$ for which every $\varphi(w)$ is $\CC$-linear. Then the period map of $\pi$ is locally constant, so $\pi$ is a holomorphic fibre bundle by \Cref{prop:torus-fibrations}\ref{prop:torus-fibrations:bundle}, and the isomorphism in Dolbeault cohomology underlying \Cref{thm:solvmanifolds}\ref{thm:solvmanifolds:invariant} is due to Kasuya \cite[Cor.~4.2, Rem.~4]{Kas13} for semisimple $\varphi$, cf.\ \cite[Thm.~5.5]{CFK16} for general $\CC$-linear $\varphi$ and \cite[Thm.~2.16]{AK17} for Bott--Chern cohomology; these results also allow for nilmanifolds as fibres. In terms of the unitary characters used there, the condition in \ref{thm:solvmanifolds:invariant} reads as follows: if $u_I$ denotes the unique unitary character of $\CC^k$ such that $\exp(-\mu_I)u_I^{-1}$ is holomorphic, then $u_I$ is trivial as soon as its restriction to $\Gamma_B$ is trivial. The condition depends on the lattice; cf.\ the proof of \Cref{lem:solvmanifold} for an example.
\end{remark}

\section{Proof of Theorem A: Universal Relations}\label{sec:thmA}

\subsection{Precise formulation of Theorem A and strategy of the proof}\label{sec:thmA-formulation}

We first discuss the proof for zigzag multiplicities only. This is where the main new input lies. The extension to include also Chern numbers will be done in \Cref{sec:thmA-chern}.

Recall that $\CM_n$ denotes the group of $\ZZ$-linear combinations of biholomorphism classes of connected compact complex manifolds of dimension $n$, and that the group $\cZ_n$ is (isomorphic to) the free abelian group on zigzags with support in $\board n$. It has finite rank. By \Cref{prop:Z-ring}, there is a group homomorphism (sending a compact complex $n$-fold to its zigzag diagram)
\[
u\colon\CM_n\longrightarrow\cZ_n,\qquad X\longmapsto[X]_\cZ=\sum_Zm_Z(X)Z.
\]
Recall from \Cref{def:U} that $\cU_n$ denotes the image of this map. I.e.\ $\cU_n$ consists of formal linear combinations of connected compact complex manifolds, where we identify two members if their double complexes have the same zigzag multiplicities.

Zigzag multiplicities of arbitrary double complexes can be considered as basis elements in the dual space of $\cZ_n$, i.e.\ $m_Z\in\Hom(\cZ_n,\ZZ)$ via $m_Z\bigl(\sum_Wa_WW\bigr)=a_Z$. The universal $\ZZ$-linear relations ask about the kernel of the restriction map
\[
\Hom(\cZ_n,\ZZ)\longrightarrow\Hom(\cU_n,\ZZ).
\]

Several relations are known \cite[\S4]{Ste21}:

\begin{relations}
\item\label{rel:R1} \emph{\textup(Real structure\textup)} Denote by $\tau$ the involution on $\cZ_n$ which sends a zigzag $Z$ to its reflection $\tau Z$ in the diagonal, i.e.\ the zigzag with $\supp\tau Z=\{(q,p)\mid(p,q)\in\supp Z\}$. Then $m_Z(X)=m_{\tau Z}(X)$ for all compact complex $n$-folds $X$ and all zigzags $Z$.
\item\label{rel:R2} \emph{\textup(Serre duality\textup)} Denote by $\sigma$ the involution on $\cZ_n$ which sends a zigzag $Z$ to its point reflection $\sigma Z$ in the centre of the board $\board n$, i.e.\ the zigzag with $\supp\sigma Z=\{(n-p,n-q)\mid(p,q)\in\supp Z\}$ \textup(this reverses all arrows\textup). Then $m_Z(X)=m_{\sigma Z}(X)$ for all compact complex $n$-folds $X$ and all zigzags $Z$.
\item\label{rel:R3} \emph{\textup(Only dots in the corners\textup)} For all zigzags $Z$ which are not dots and meet one of the corners $(0,0)$, $(n,0)$, $(0,n)$, $(n,n)$ of the board, $m_Z(X)=0$ for all compact complex $n$-folds $X$.
\item\label{rel:R4} \emph{\textup(No lines in dimension $2$\textup)} If $n=2$, then $m_Z(X)=0$ for all compact complex surfaces $X$ and all zigzags $Z$ of length two.
\end{relations}

\begin{center}
\begin{tabular}{@{}c@{\qquad}c@{\qquad}c@{\qquad}c@{}}
\arRone & \arRtwo & \arRthree & \arRfour\\[2pt]
\Cref{rel:R1} & \Cref{rel:R2} & \Cref{rel:R3} & \Cref{rel:R4}
\end{tabular}
\end{center}

\begin{definition}\label{def:Uf}We denote by $\Uf_n\subseteq\cZ_n$ the subgroup cut out by the linear relations \crefrange{rel:R1}{rel:R4} \cite[Def.~8.10]{Ste22}, i.e.
\[
\Uf_n:=\left\{\gen x\in\cZ_n\;\middle|\;
\begin{array}{ll}
m_Z(\gen x)=m_{\tau Z}(\gen x)=m_{\sigma Z}(\gen x)&\text{for all }Z,\\[2pt]
m_Z(\gen x)=0&\text{if }\ell(Z)\ge2\text{ and }\supp Z\cap\{0,n\}^2\ne\emptyset,\\[2pt]
m_Z(\gen x)=0&\text{if }n=2\text{ and }\ell(Z)=2
\end{array}\right\},
\]
where $Z$ runs through the zigzags with support in $\board n$.
\end{definition}

Evidently, $\cU_n\subseteq\Uf_n$ and consequently, for any abelian group $A$, the restriction map factors as
\[
\Hom(\cZ_n,A)\twoheadrightarrow\Hom(\Uf_n,A)\longrightarrow\Hom(\cU_n,A), 
\]
where the first map is onto, since $\Uf_n$ is a direct summand of $\cZ_n$, as follows, e.g.\ from the explicit description of a basis for $\Uf_n$ in \Cref{sec:Uform-generators} below, and the kernel of the first map is spanned by the relations \crefrange{rel:R1}{rel:R4}. Hence, to prove that every universal relation or congruence between zigzag multiplicities is a consequence of \crefrange{rel:R1}{rel:R4}, it suffices to prove the following theorem:

\begin{thmAzig}[precise version, zigzag multiplicities only]\label{thm:A-zigzags}
For all $n$, there is an equality $\cU_n=\Uf_n$.
\end{thmAzig}
This answers \cite[Question~8.14]{Ste22} in the affirmative. For reference, we state the consequence of \Cref{thm:A-zigzags} and the preceding discussion again as a corollary:
\begin{corollary}
    For all abelian groups $A$, the restriction map $\Hom(\cZ_n,A)\to\Hom(\cU_n,A)$ is surjective, and its kernel is spanned by the relations \crefrange{rel:R1}{rel:R4}. In particular, taking $A\in\{\ZZ,\ZZ/N\ZZ\}$, any universal $\ZZ$-linear relation or congruence between zigzag multiplicities is a consequence of \crefrange{rel:R1}{rel:R4}.
\end{corollary}

The proof will be given in the next two subsections. The strategy rests on the following observation. Recall that the direct sums $\CM_*=\bigoplus_n\CM_n$, $\cZ_*=\bigoplus_n\cZ_n$ and $\cU_*=\bigoplus_n\cU_n$ form graded rings \textup(\Cref{prop:Z-ring} and \Cref{def:U}\textup), and let $\Uf_*:=\bigoplus_n\Uf_n$.
Using the product formulas of \Cref{lem:products}, one checks:
\begin{observation}\label{obs:graded-rings}
$\Uf_*$ is a graded subring of $\cZ_*$.
\end{observation}

Hence, to prove \Cref{thm:A-zigzags} one needs to show surjectivity of the homomorphism of graded rings $\CM_*\to\Uf_*$. To do this, we will compute generators for $\Uf_*$ and show they are contained in $\cU_*$.

\subsection{Calculation of generators for \texorpdfstring{$\Uf_*$}{U\_*\^{}form}}\label{sec:Uform-generators}

\subsubsection{Orbit sums}\label{sec:orbit-sums}
Fix $n$. The involutions $\tau$ and $\sigma=\sigma_n$ of \Cref{rel:R1} and \Cref{rel:R2} commute and generate a group $G\cong(\ZZ/2)^2$ acting on the set of zigzags with support in $\board n$; we identify these groups for different $n$ and write $g_nZ$ when the degree has to be specified. We call a zigzag $Z$ \emph{admissible in degree $n$} if $\supp Z\subseteq\board n$ and $Z$ is not excluded by \Cref{rel:R3} or \Cref{rel:R4}, i.e.\ $Z$ is a dot, or $\supp Z$ contains no corner of the board and $(n,\ell(Z))\neq(2,2)$. This notion is $G$-invariant, and by definition $\Uf_n$ is the free abelian group on the \emph{orbit sums}
\[
\os Zn:=\sum_{W\in G\cdot Z}W\ \in\cZ_n,\qquad Z\text{ admissible in degree }n.
\]
We depict $\os Zn$ by drawing the whole orbit on the board, $Z$ in black and the other members in grey. For instance, writing dots as $S^{p,q}_{p+q}$, we will use the elements
\[
\gen A:=\os{S^{0,0}_0}1=\pic{\zbA},\quad \gen B:=\os{S^{1,0}_1}1=\pic{\zbB},\quad \gen C:=\os{S^{1,1}_2}2=\pic{\zbC},\quad \gen L:=\os{S^{0,0}_1}2=\pic{\zbL}.
\]

We will frequently translate zigzags within a board, using the shift notation $Z[r,s]$ of \Cref{not:shift}. 

\begin{lemma}\label{lem:stabilisers}
Let $Z$ be a zigzag of length $\ge2$ with support in $\board n$. Its stabiliser $G_Z\subseteq G$ is $\{1,\tau\}$ if $Z=S^{p,p}_d$ for some $p,d$, and trivial otherwise. In particular, $|G_Z|$ does not depend on $n$ and is invariant under diagonal shifts $Z\mapsto Z[k,k]$.
\end{lemma}
\begin{proof}
If $Z$ is odd, $\sigma$ and $\sigma\tau$ reverse all arrows, hence exchange zigzags whose ends are sources with those whose ends are sinks, while $\tau S^{p,q}_d=S^{q,p}_d$. If $Z$ is even, $\tau$ and $\sigma\tau$ exchange zigzags of the form $S^{p,q}_{1,l}$ with those of the form $S^{p,q}_{2,l}$, and $\sigma S^{p,q}_{1,l}=S^{n-p-l,\,n-q+l-1}_{1,l}\neq S^{p,q}_{1,l}$, since $2(p+q)\neq2n-1$; similarly for $S^{p,q}_{2,l}$, see \Cref{fig:orbits}.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tabular}{ccccc}
\toprule
 & $Z$ & $\tau Z$ & $\sigma Z$ & $\sigma\tau Z$\\
\midrule
$Z=S^{0,1}_2$ & \arStabOddZ & \arStabOddT & \arStabOddS & \arStabOddST\\
\addlinespace[4pt]
$Z=S^{1,1}_3$ & \arStabSymZ & \arStabSymT & \arStabSymS & \arStabSymST\\
\addlinespace[4pt]
$Z=S^{0,2}_{1,2}$ & \arStabEvenZ & \arStabEvenT & \arStabEvenS & \arStabEvenST\\
\bottomrule
\end{tabular}
\caption{The orbits of two odd zigzags and of an even zigzag under $G$, for $n=3$.}\label{fig:orbits}
\end{figure}

The product of $\cZ_*$ is $G$-equivariant, $g_{a+b}(Z\cdot Z')=g_aZ\cdot g_bZ'$, since transposition and duality of bicomplexes are compatible with tensor products. Hence, for $Z$ admissible in degree $a$ and $Z'$ admissible in degree $b$,
\begin{equation}\label{eq:orbit-product}
|G_Z|\cdot\os Za\cdot\os{Z'}b=\sum_{W'\in G\cdot Z'}\ \sum_{g\in G}g_{a+b}(Z\cdot W').
\end{equation}
The products $Z\cdot W'$ on the right hand side can be described explicitly by \Cref{lem:products}.

\begin{lemma}\label{lem:shifts}
Let $W$ be a zigzag of length $\ge2$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item\label{lem:shifts:AB} If $W$ is admissible in degree $n-1$, then
\begin{align*}
\os W{n-1}\cdot\gen A&=\os Wn+\os{W[1,1]}n,\\
\os W{n-1}\cdot\gen B&=\begin{cases}\os{W[1,0]}n&\text{if }\tau W=W,\\ |G_{W[1,0]}|\cdot\os{W[1,0]}n+|G_{W[0,1]}|\cdot\os{W[0,1]}n&\text{otherwise.}\end{cases}
\end{align*}
\item\label{lem:shifts:CL} If $W$ is admissible in degree $n-2$, then $\os W{n-2}\cdot\gen C=\os{W[1,1]}n$. If moreover $W=S^{p,q}_d$ is odd of length $\ge5$, then
$\os W{n-2}\cdot\gen L=\os{S^{p,q}_{d+1}}n+\os{S^{p+2,q+2}_{d+3}}n$.
\end{enumerate}
All zigzags on the right hand sides are admissible in degree $n$.
\end{lemma}
\begin{figure}[ht]
\centering
$\displaystyle\pic{\zbExW}\cdot\gen A=\pic{\zbExWn}+\pic{\zbExWshift},\qquad\pic{\zbExW}\cdot\gen B=\pic{\zbExWBa}+\pic{\zbExWBb}$\par\medskip
$\displaystyle\pic{\zbExW}\cdot\gen C=\pic{\zbExWC},\qquad\pic{\zbLthree}\cdot\gen L=\pic{\zbLprodA}+\pic{\zbLprodB}$
\caption{\Cref{lem:shifts} for $W=S^{0,1}_{1,2}$, which is admissible in degree $3$ \textup(first three formulas, with $n=4,4,5$\textup), and for $W=S^{0,0}_2$ \textup(last formula, with $n=5$\textup).}\label{fig:shifts}
\end{figure}
\begin{proof}
Apply \Cref{eq:orbit-product} with $Z=W$ and $Z'$ one of $S^{0,0}_0$, $S^{1,0}_1$, $S^{1,1}_2$, $S^{0,0}_1$, whose orbits in degree $1$, resp.\ $2$, are $\{S^{0,0}_0,S^{1,1}_2\}$, $\{S^{1,0}_1,S^{0,1}_1\}$, $\{S^{1,1}_2\}$, $\{S^{0,0}_1,S^{2,2}_3\}$, and note that $\sum_{g\in G}g_nV=|G_V|\cdot\os Vn$ for every zigzag $V$. By \Cref{lem:stabilisers}, the stabilisers of $W$, of $W[1,1]$ and, in the last formula, of the odd zigzags $S^{p,q}_{d+1}$ and $S^{p+2,q+2}_{d+3}$ of length $\ge3$ have the same order; this gives the formulas for $\gen A$, $\gen C$ and $\gen L$. For $\gen B$ we obtain $|G_W|\cdot\os W{n-1}\gen B=|G_{W[1,0]}|\cdot\os{W[1,0]}n+|G_{W[0,1]}|\cdot\os{W[0,1]}n$. If $\tau W=W$, then $W[0,1]=\tau(W[1,0])$ lies in the orbit of $W[1,0]$, and both have trivial stabiliser. The last assertion holds because $\Uf_*$ is a ring.
\end{proof}

Let $D_n:=\sum_{a+b=n,\ a,b\ge1}\Uf_a\cdot\Uf_b\subseteq\Uf_n$ denote the subgroup of \emph{decomposable} elements and write $\gen x\equiv\gen y$ if $\gen x-\gen y\in D_n$.

\begin{corollary}\label{cor:mod-decomposables}
Let $n\ge3$ and let $W$ be a zigzag of length $\ge2$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item\label{cor:mod-decomposables:small} If $W$ is admissible in degree $n-2$, then $\os{W[k,k]}n\in D_n$ for $k=0,1,2$.
\item\label{cor:mod-decomposables:slide} If $W$ is admissible in degree $n-1$, then $\os Wn\equiv-\os{W[1,1]}n$. Moreover, for $Z:=W[0,1]$ and $Z':=W[1,0]$: if $\tau W=W$, then $\os Zn=\os{Z'}n\in D_n$; if $\tau Z\neq Z$, then $\os Zn\equiv-|G_{Z'}|\cdot\os{Z'}n$.
\end{enumerate}
\end{corollary}
\begin{figure}[ht]
\centering
$\displaystyle\pic{\arThreeBoards}\qquad\qquad\pic{\arSmallA},\quad\pic{\arSmallB},\quad\pic{\arSmallC}\ \in D_6$\par\medskip
$\displaystyle\pic{\zbSlideAa}\equiv-\,\pic{\zbSlideAb},\qquad\pic{\zbSlideBb}\equiv-\,\pic{\zbSlideBa}$
\caption{\Cref{cor:mod-decomposables}. First line: part \ref{cor:mod-decomposables:small}. On the left, the three boards $(k,k)+\board{n-2}$ inside $\board n$, for $k=0$ (solid), $k=1$ (dashed) and $k=2$ (dash-dotted): the orbit sum of a zigzag which, translated back by $(k,k)$, is admissible in degree $n-2$ lies in $D_n$. On the right, the case $n=6$ and $W=S^{1,2}_4$, which is admissible in degree $4$; shown are $\os{W[k,k]}6$ for $k=0,1,2$, each with the board containing $W[k,k]$. Second line: part \ref{cor:mod-decomposables:slide} for $n=6$ and $W=S^{0,2}_4$, which is admissible in degree $5$; shown are $\os W6\equiv-\os{W[1,1]}6$ and $\os{W[0,1]}6\equiv-\os{W[1,0]}6$.}\label{fig:mod-decomposables}
\end{figure}
\begin{proof}
\ref{cor:mod-decomposables:slide} is immediate from \Cref{lem:shifts}\ref{lem:shifts:AB}. For \ref{cor:mod-decomposables:small}, the case $k=1$ is the formula for $\gen C$. Since $W$ is also admissible in degree $n-1$, we get $\os Wn=\os W{n-1}\gen A-\os{W[1,1]}n\in D_n$. Finally, $W[2,2]=\sigma_n(\sigma_{n-2}W)$, so $\os{W[2,2]}n=\os{\sigma_{n-2}W}n\in D_n$ by the case $k=0$.
\end{proof}

\subsubsection{The generators}\label{sec:generators-statement}

For $n\ge3$ consider the orbit sums of the odd admissible zigzags of maximal length $2n-1$ \textup(two orbits\textup), of the even ones of maximal length $2n-2$ \textup(two orbits\textup), and of one even zigzag of length $2n-4$:
\begin{gather*}
\gen L_n:=\os{S^{0,0}_{n-1}}n,\qquad \gen L_n':=\os{S^{n-1,n-1}_{n-1}}n,\\
\gen E_n:=\os{S^{0,n-1}_{1,n-1}}n,\qquad \gen E_n':=\os{S^{0,n-2}_{1,n-1}}n,\qquad \gen E_n'':=\os{S^{0,n-3}_{1,n-2}}n\quad(n\ge4).
\end{gather*}
Pictorially, these are
\begin{gather*}
\begin{array}{c@{\qquad}c}
\arGenL & \arGenM\\[2pt]
\gen L_n & \gen L_n'
\end{array}\\[4pt]
\begin{array}{c@{\qquad}c@{\qquad}c}
\arGenE & \arGenEp & \arGenF\\[2pt]
\gen E_n & \gen E_n' & \gen E_n''
\end{array}
\end{gather*}
Here and below, boards of unspecified size $n$ show the rows and columns $0,\dots,3$ and $n-3,\dots,n$. Recall the linear forms $m_Z\colon\cZ_n\to\ZZ$ and define $\lambda_n\colon\Uf_n\to\ZZ^5$ by
\begin{gather*}
\lambda_n:=\bigl(m_{S^{0,0}_{n-1}},\ m_{S^{n-1,n-1}_{n-1}},\ m_{S^{0,n-1}_{1,n-1}},\ m_{S^{0,n-2}_{1,n-1}},\ \varphi_n\bigr),\\
\varphi_n:=m_{S^{0,n-3}_{1,n-2}}+m_{S^{0,n-2}_{1,n-2}}+m_{S^{0,n-1}_{1,n-2}}-m_{S^{1,n-3}_{1,n-2}}-m_{S^{1,n-2}_{1,n-2}}.
\end{gather*}

\begin{theorem}[Generators for $\Uf_*$]\label{thm:Uform-generators}\leavevmode
\begin{enumerate}[label=\textup{(\roman*)}]
    \item\label{thm:Uform-generators:low} For $n=1,2,3,4$, the group $\Uf_n/D_n$ is free of rank $2,2,10,6$, and the classes of the orbit sums in \Cref{fig:low-degree-generators} form a basis.
    \item\label{thm:Uform-generators:stable} For $n\ge5$, one has $\Uf_n=D_n\oplus\ZZ \gen L_n\oplus\ZZ \gen L_n'\oplus\ZZ \gen E_n\oplus\ZZ \gen E_n'\oplus\ZZ \gen E_n''$. More precisely, $\lambda_n$ is surjective with kernel $D_n$ and maps $\gen L_n,\gen L_n',\gen E_n,\gen E_n',\gen E_n''$ to the standard basis of $\ZZ^5$.
\end{enumerate}
Consequently, the ring $\Uf_*$ is generated by the $20$ elements of \Cref{fig:low-degree-generators} together with $\gen L_n,\gen L_n',\gen E_n,\gen E_n',\gen E_n''$ for $n\ge5$, and every set of homogeneous generators has at least as many elements in each degree.
\end{theorem}
\begin{figure}[ht]
\centering
\begin{tabular}{c@{\qquad}c}
\toprule
$n$ & orbit sums representing a basis of $\Uf_n/D_n$\\
\midrule
$1$ & \arLowA\\
\addlinespace[4pt]
$2$ & \arLowB\\
\addlinespace[4pt]
$3$ & \begin{tabular}{@{}c@{}}\arLowCa\\[6pt]\arLowCb\end{tabular}\\
\addlinespace[4pt]
$4$ & \arLowD\\
\bottomrule
\end{tabular}
\caption{Orbit sums representing a basis of $\Uf_n/D_n$ for $n\le4$.}\label{fig:low-degree-generators}
\end{figure}

\begin{remark}\label{rem:lambda-meaning}
By \Cref{prop:cohomology-zigzags} and \Cref{cor:extremal}, for a compact complex $n$-fold $X$ the first two components of $\lambda_n([X]_\cZ)$ are $\dim H^{n-1}_{dR}(X)/(F^1+\bar F^1)$ and $\dim F^{n-1}H^{n-1}_{dR}(X)\cap\bar F^{n-1}H^{n-1}_{dR}(X)$, the next two are the ranks of the Fr\"olicher differentials $d_{n-1}$ on $E_{n-1}^{0,n-1}$ and $E_{n-1}^{0,n-2}$, and the last one is a signed sum of the ranks of $d_{n-2}$ on $E_{n-2}^{p,q}$ for $(p,q)=(0,n-3),(0,n-2),(0,n-1),(1,n-3),(1,n-2)$. Thus $\gen E_n$, $\gen E_n'$ and $\gen L_n'$ correspond to the parts \ref{thmC:upper}, \ref{thmC:lower} and \ref{thmC:real} of \Cref{thmC}.
\end{remark}

\begin{corollary}\label{cor:realisation-criterion}
The equality $\cU_*=\Uf_*$ holds if and only if the classes $[X]_\cZ$ of compact complex $n$-folds generate $\Uf_n/D_n$ for $n\le4$, and the vectors $\lambda_n([X]_\cZ)$ generate $\ZZ^5$ for all $n\ge5$.
\end{corollary}

\subsubsection{Proof of \texorpdfstring{\Cref{thm:Uform-generators}}{the theorem on generators}}\label{sec:generators-proof}
We begin with the low-degree cases, i.e.\ part \ref{thm:Uform-generators:low}.
For $n\le2$ the statement is immediate: $\Uf_1=\ZZ\gen A\oplus\ZZ\gen B$, and $\Uf_2$ has the basis $\os{S^{0,0}_0}2=\gen A^2-2\gen C$, $\os{S^{1,0}_1}2=\gen A\gen B$, $\os{S^{2,0}_2}2=\gen B^2-2\gen C$, $\gen C$, $\gen L$. Note that in every degree $m\ge1$, odd admissible zigzags have length $\le2m-1$ and even ones length $\le2m-2$, since longer ones contain a corner of the board.

\medskip\noindent\emph{Computing modulo dots.} Write $\Uf_n=\mathcal H_n\oplus\mathcal N_n$, where $\mathcal H_n$ is spanned by the orbit sums of dots and $\mathcal N_n$ by the orbit sums of the admissible zigzags of length $\ge2$. The subring $\mathcal H_*=\bigoplus_n\mathcal H_n$ is the Hodge ring of K\"ahler manifolds, which equals $\ZZ[\gen A,\gen B,\gen C]$ \cite[Thm.~6]{KS13}, \cite[Lemma~8.13]{Ste22}. As $\gen A,\gen B,\gen C$ have degree $\le2$, we get $\mathcal H_n\subseteq D_n$ for $n\ge3$, and therefore
\[
\Uf_n/D_n\cong\mathcal N_n/\bar D_n\qquad(n\ge3),
\]
where $\bar D_n$ denotes the image of $D_n$ under the projection $\Uf_n\to\mathcal N_n$. Since products of dots are dots, $\bar D_n$ is spanned by the images of the products $\gen x\cdot\gen y$ with $\gen x\in\mathcal N_a$ and $\gen y\in\Uf_b$, where $a+b=n$ and $a,b\ge1$. In the lowest degrees, $\mathcal N_1=0$ and $\mathcal N_2=\ZZ\gen L$, by \Cref{rel:R3} and \Cref{rel:R4}.

\medskip\noindent\emph{The case $n=3$.} Here $\bar D_3$ is spanned by $\gen L\cdot\gen A$ and $\gen L\cdot\gen B$. By \Cref{lem:shifts}\ref{lem:shifts:AB} for the $\tau$-invariant zigzag $W=S^{0,0}_1$,
\[
\gen L\cdot\gen A=\os{S^{0,0}_1}3+\os{S^{1,1}_3}3=\pic{\arThreeLA}+\pic{\arThreeLAs},\qquad \gen L\cdot\gen B=\os{S^{1,0}_2}3=\pic{\arThreeLB}.
\]
On the other hand, listing the zigzags of length $\ge2$ in $\board3$ which contain no corner, one finds that $\mathcal N_3$ has rank $12$: a basis is given by the ten orbit sums in the third row of \Cref{fig:low-degree-generators} together with $\os{S^{0,0}_1}3$ and $\os{S^{1,0}_2}3$. By the two formulas, the latter two are congruent to $-\os{S^{1,1}_3}3$ and to $0$ modulo $\bar D_3$, and $\mathcal N_3/\bar D_3$ is free on the classes of the former ten.

\medskip\noindent\emph{The case $n=4$.} As $\Uf_1=\ZZ\gen A\oplus\ZZ\gen B$ and $\Uf_2$ is spanned by $\gen A^2$, $\gen A\gen B$, $\gen B^2$, $\gen C$ and $\gen L$, the group $\bar D_4$ is spanned by the images of $\gen x\cdot\gen A$ and $\gen x\cdot\gen B$, for $\gen x$ in a basis of $\mathcal N_3$, and of $\gen L\cdot\gen C$ and $\gen L\cdot\gen L$. By \Cref{lem:products}, multiplication by $\gen A$, $\gen B$ and $\gen C$ preserves the length of zigzags, and
\[
\gen L\cdot\gen L=\bigl(S^{0,0}_1+S^{2,2}_3\bigr)^2=S^{0,0}_2+2\,S^{2,2}_4+S^{4,4}_6=\os{S^{0,0}_2}4+2\os{S^{2,2}_4}4,
\]
where the last summand is a dot. Hence $\mathcal N_4$ and $\bar D_4$ decompose according to the length $\ell$ of the zigzags, and we may treat each $\ell$ separately. The orbit sums for $2\le\ell\le5$ are shown in \Cref{fig:degree-four}; those for $\ell=6$ and $\ell=7$ are $\gen E_4$, $\gen E_4'$ and $\gen L_4$, $\gen L_4'$. All relations below follow from \Cref{lem:shifts}.

\smallskip\noindent\emph{$\ell=2$.} Put $\gen I_{p,q}:=\os{S^{p,q}_{1,1}}4$, so that $\gen I_{p,q}=\gen I_{3-p,4-q}$; there are eight such orbit sums. In degree $3$ there are four, represented by $S^{p,q}_{1,1}$ with $(p,q)=(1,0),(0,1),(1,1),(2,1)$. All stabilisers are trivial, hence $\os{S^{p,q}_{1,1}}3\cdot\gen A=\gen I_{p,q}+\gen I_{p+1,q+1}$ and $\os{S^{p,q}_{1,1}}3\cdot\gen B=\gen I_{p+1,q}+\gen I_{p,q+1}$, i.e.\ $\bar D_4$ contains
\begin{gather*}
\gen I_{1,0}+\gen I_{2,1},\qquad \gen I_{0,1}+\gen I_{1,2},\qquad \gen I_{1,1}+\gen I_{1,2},\qquad \gen I_{2,1}+\gen I_{0,2},\\
\gen I_{2,0}+\gen I_{1,1},\qquad \gen I_{1,1}+\gen I_{0,2},\qquad \gen I_{2,1}+\gen I_{1,2},\qquad \gen I_{3,1}+\gen I_{1,2}.
\end{gather*}
Thus $\gen I_{p,q}\equiv(-1)^q\gen I_{1,2}$ for all $(p,q)$. Conversely, the homomorphism $\gen I_{p,q}\mapsto(-1)^q$ is well defined and vanishes on these eight elements, so this part of $\mathcal N_4/\bar D_4$ is free of rank one, generated by the class of any $\gen I_{p,q}$.

\smallskip\noindent\emph{$\ell=3$.} Put $\gen K_{p,q}:=\os{S^{p,q}_{p+q+1}}4$, so that $\gen K_{p,q}=\gen K_{q,p}$; there are eight such orbit sums, and the stabiliser of $S^{p,q}_{p+q+1}$ has order two if and only if $p=q$. In degree $3$ there are four, represented by $S^{p,q}_{p+q+1}$ with $(p,q)=(0,0),(1,1),(0,1),(1,2)$. Their products with $\gen A$, resp.\ $\gen B$, are
\begin{gather*}
\gen K_{0,0}+\gen K_{1,1},\qquad \gen K_{1,1}+\gen K_{2,2},\qquad \gen K_{0,1}+\gen K_{1,2},\qquad \gen K_{1,2}+\gen K_{2,3},\\
\gen K_{0,1},\qquad \gen K_{1,2},\qquad 2\gen K_{1,1}+\gen K_{0,2},\qquad 2\gen K_{2,2}+\gen K_{1,3},
\end{gather*}
and $\gen L\cdot\gen C=\gen K_{1,1}$. Hence all eight $\gen K_{p,q}$ lie in $\bar D_4$.

\smallskip\noindent\emph{$\ell=4$.} Let $\gen O_1,\dots,\gen O_5$ denote the orbit sums in degree $4$ of the zigzags $S^{p,q}_{1,2}$ with $(p,q)$ equal to $(0,1)$, $(0,2)$, $(0,3)$, $(1,1)$, $(1,2)$, in this order. Then
\[
\gen E_3\cdot\gen A=\gen O_2+\gen O_5,\qquad \gen E_3\cdot\gen B=\gen O_5+\gen O_3,\qquad \gen E_3'\cdot\gen A=\gen O_1+\gen O_5,\qquad \gen E_3'\cdot\gen B=\gen O_4+\gen O_2.
\]
Thus $\gen O_1\equiv \gen O_2\equiv \gen O_3\equiv-\gen O_4\equiv-\gen O_5$, and the homomorphism taking the values $1,1,1,-1,-1$ on $\gen O_1,\dots,\gen O_5$ vanishes on these four elements. So this part is free of rank one, generated by the class of $\gen E_4''=\gen O_1$.

\smallskip\noindent\emph{$\ell=5$.} Put $\gen P_{p,q}:=\os{S^{p,q}_{p+q+2}}4$, so that $\gen P_{p,q}=\gen P_{q,p}$; there are five such orbit sums. As $\gen L_3=\os{S^{0,0}_2}3$ and $\gen L_3'=\os{S^{1,1}_4}3$ are orbit sums of $\tau$-invariant zigzags,
\[
\gen L_3\cdot\gen A=\gen P_{0,0}+\gen P_{1,1},\qquad \gen L_3\cdot\gen B=\gen P_{0,1},\qquad \gen L_3'\cdot\gen A=\gen P_{1,1}+\gen P_{2,2},\qquad \gen L_3'\cdot\gen B=\gen P_{1,2},
\]
and the image of $\gen L\cdot\gen L$ is $\gen P_{0,0}$. Hence all five $\gen P_{p,q}$ lie in $\bar D_4$.

\smallskip\noindent\emph{$\ell=6,7$.} By \Cref{lem:products}, a product of zigzags which are admissible in positive degrees $a,b$ with $a+b=4$ has length at most $5$. So $\bar D_4$ has no component in these lengths.

\smallskip
Altogether, $\mathcal N_4/\bar D_4$ is free of rank six, generated by the classes of $\gen I_{0,1}$, $\gen E_4''$, $\gen E_4$, $\gen E_4'$, $\gen L_4$ and $\gen L_4'$, as claimed.

We also confirmed part \ref{thm:Uform-generators:low} by computer.

\begin{figure}[ht]
\centering
\begin{tabular}{c@{\qquad}c}
\toprule
$\ell$ & orbit sums of the admissible zigzags of length $\ell$ in degree $4$\\
\midrule
$2$ & \arFourI\\
\addlinespace[4pt]
$3$ & \arFourK\\
\addlinespace[4pt]
$4$ & \arFourO\\
\addlinespace[4pt]
$5$ & \arFourP\\
\bottomrule
\end{tabular}
\caption{The orbit sums of the admissible zigzags of length $2\le\ell\le5$ in degree $4$.}\label{fig:degree-four}
\end{figure}

Next, we prove part \ref{thm:Uform-generators:stable}. Assume $n\ge5$ from now on. Then a zigzag with support in $\board n$ is admissible if and only if it is a dot or contains no corner of the board.

\medskip\noindent\emph{Step 1: $\lambda_n$ vanishes on $D_n$.} Let $Z$, $Z'$ be admissible in degrees $a,b\ge1$ with $a+b=n$. By the above, the zigzags occurring in $Z\cdot Z'$ are odd of length $\le(2a-1)+(2b-1)-1=2n-3$ or even of length $\le\max(2a-2,2b-2)\le2n-4$, and an even zigzag of length $2n-4$ occurs only if $\{a,b\}=\{1,n-1\}$ and the factor of degree $n-1$ is even of length $2n-4$. So the first four components of $\lambda_n$ vanish on $D_n$, and $\varphi_n$ vanishes on all products of orbit sums except possibly on $\os Y{n-1}\gen A$ and $\os Y{n-1}\gen B$ for $Y$ even of length $2n-4$, admissible in degree $n-1$. There are two orbits of such $Y$, represented by $\gen Y_1=S^{0,n-2}_{1,n-2}$ and $\gen Y_2=S^{0,n-3}_{1,n-2}$, while in degree $n$ the even admissible zigzags of length $2n-4$ form five orbits, with orbit sums
\[
\gen O_1=\os{S^{0,n-3}_{1,n-2}}n,\quad \gen O_2=\os{S^{0,n-2}_{1,n-2}}n,\quad \gen O_3=\os{S^{0,n-1}_{1,n-2}}n,\quad \gen O_4=\os{S^{1,n-3}_{1,n-2}}n,\quad \gen O_5=\os{S^{1,n-2}_{1,n-2}}n,
\]
\[
\arPageA\,\arPageB\,\arPageC\,\arPageD\,\arPageE
\]
\textup(note $\sigma S^{p,q}_{1,n-2}=S^{2-p,\,2n-3-q}_{1,n-2}$\textup). By \Cref{lem:shifts}\ref{lem:shifts:AB},
\begin{equation}\label{eq:length-2n-4}
\os{\gen Y_1}{n-1}\gen A=\gen O_2+\gen O_5,\quad\os{\gen Y_1}{n-1}\gen B=\gen O_5+\gen O_3,\quad\os{\gen Y_2}{n-1}\gen A=\gen O_1+\gen O_5,\quad\os{\gen Y_2}{n-1}\gen B=\gen O_4+\gen O_2.
\end{equation}
As $\varphi_n$ takes the values $1,1,1,-1,-1$ on $\gen O_1,\dots,\gen O_5$, it vanishes on these four elements. Hence $\lambda_n(D_n)=0$, and clearly $\lambda_n$ maps $\gen L_n,\gen L_n',\gen E_n,\gen E_n',\gen E_n''=\gen O_1$ to the standard basis. It remains to show that $\os Zn\in D_n+\ZZ \gen L_n+\ZZ \gen L_n'+\ZZ \gen E_n+\ZZ \gen E_n'+\ZZ \gen E_n''$ for every admissible $Z$.

\medskip\noindent\emph{Step 2: dots.} As recalled above, with our assumption $n\geq 5$ we have $\mathcal H_n\subseteq D_n$, i.e.\ all orbit sums of dots lie in $D_n$.

\medskip\noindent\emph{Step 3: odd zigzags of length $3\le\ell\le2n-5$ and even zigzags of length $\le2n-6$.} For a zigzag $Z$ of length $\ge2$ let $T=(p_T,q_T)$ and $E=(p_E,q_E)$ denote its top left and bottom right end, and put
\[
\begin{aligned}
w&:=p_E-p_T, & \delta_T&:=p_T+(n-q_T),\\
h&:=q_T-q_E, & \delta_E&:=(n-p_E)+q_E,
\end{aligned}
\qquad\qquad\pic{\arBoxNotation}
\]
Thus $\supp Z$ lies in the box $[p_T,p_E]\times[q_E,q_T]$, and $\delta_T$, $\delta_E$ are the distances of $T$, $E$ from the corners $(0,n)$, $(n,0)$. Both $\tau$ and $\sigma$ preserve $\{w,h\}$ and exchange $\delta_T$ and $\delta_E$. The zigzags of this step are those with $w,h\le n-3$; for them $\delta_T+\delta_E=2n-w-h\ge6$.

\emph{Case $\delta_T,\delta_E\ge3$.} We claim that $Z[-k,-k]$ is admissible in degree $n-2$ for some $k\in\{0,1,2\}$, so that $\os Zn\in D_n$ by \Cref{cor:mod-decomposables}\ref{cor:mod-decomposables:small}. Indeed, $\supp(Z[-k,-k])\subseteq\board{n-2}$ if and only if $\max(0,p_E-n+2,q_T-n+2)\le k\le\min(2,p_T,q_E)$, and such $k$ exist because $w,h\le n-3$ and $\delta_T,\delta_E\ge2$. Fix one. A corner of the board $(k,k)+\board{n-2}$ which lies in $\supp Z$ is a corner of the box of $Z$. It is not the top left corner $(k,k+n-2)$ of that board, since this would be $T$ and give $\delta_T=2$, and likewise it is not the bottom right one. If it is the bottom left corner $(k,k)$, then $\supp Z\subseteq\{k,k+1\}^2$, and $k\ge1$ since $Z$ is admissible; then $k-1$ also lies in the above range, and no corner of $(k-1,k-1)+\board{n-2}$ lies in $\supp Z$, as $n\ge5$. Symmetrically, if it is the top right corner, one replaces $k$ by $k+1$.

\emph{Case $\delta_T\le2$.} Then $W:=Z[0,-1]$ is admissible in degree $n-1$: its support lies in $\board{n-1}$ because $p_E=p_T+w\le n-1$ and $q_E=q_T-h\ge1$, and $Z$ contains none of the cells $(0,n)$, $(0,1)$, $(n-1,n)$, $(n-1,1)$: the first is a corner of $\board n$; the cells of $Z$ in the column of $T$ have $q\ge q_T-1\ge2$ and those in the row of $T$ have $p\le p_T+1<n-1$; and $(n-1,1)\in\supp Z$ would force $p_T\ge2$ and $q_T\le n-2$. Now $Z=W[0,1]$; put $Z':=W[1,0]=Z[1,-1]$. If $\tau W=W$, then $\os Zn\in D_n$ by \Cref{cor:mod-decomposables}\ref{cor:mod-decomposables:slide}. Otherwise, as $\tau Z=Z$ would imply $\delta_T=\delta_E\ge3$, we have $\os Zn\equiv-|G_{Z'}|\cdot\os{Z'}n$, where $\delta_T(Z')=\delta_T+2\ge3$ and $\delta_E(Z')=\delta_E-2=2n-w-h-\delta_T-2\ge2$. Equality in the latter holds only if $\delta_T=2$ and $w=h=n-3$; but then $Z$ is odd with ends $(a,n-2+a)$, $(n-3+a,a+1)$ for some $a$, so $W$ is odd with ends $(a,n-3+a)$, $(n-3+a,a)$, whence $\tau W=W$. So $\delta_T(Z'),\delta_E(Z')\ge3$, and $\os{Z'}n\in D_n$ by the previous case.

\emph{Case $\delta_E\le2$.} Apply the previous case to $\sigma Z$.

\medskip\noindent\emph{Step 4: odd zigzags of length $2n-3$.} Here $w=h=n-2$, so $T=(i,n-j)$ and $E=(i+n-2,2-j)$ with $i,j\in\{0,1,2\}$ and $(i,j)\ne(0,0),(2,2)$. These $14$ zigzags form five orbits, represented by
\[
\begin{array}{ccccc}
\zsDiagA&\zsDiagB&\zsDiagD&\zsPinA&\zsPinB\\[2pt]
\gen Z_1=S^{0,0}_{n-2} & \gen Z_2=S^{1,1}_{n} & \gen Z_3=S^{n-2,n-2}_{n-2} & \gen Z_4=S^{0,1}_{n-1} & \gen Z_5=S^{n-1,n-2}_{n-1}
\end{array}
\]
The zigzags $\gen Z_1$, $\gen Z_2$, $\gen Z_3$ are $\tau$-invariant and admissible in degree $n-1$. Since $\gen Z_4=\gen Z_1[0,1]$ and $\gen Z_5=\gen Z_3[1,0]$, we get $\os{\gen Z_4}n,\os{\gen Z_5}n\in D_n$, and since $\gen Z_2=\gen Z_1[1,1]$ and $\gen Z_2[1,1]=\sigma\gen Z_3$, we get $\os{\gen Z_1}n\equiv-\os{\gen Z_2}n\equiv\os{\gen Z_3}n$, all by \Cref{cor:mod-decomposables}\ref{cor:mod-decomposables:slide}. Finally, $S^{0,0}_{n-3}$ is odd of length $2n-5\ge5$ and admissible in degree $n-2$, so by \Cref{lem:shifts}\ref{lem:shifts:CL}
\[
\gen L_{n-2}\cdot\gen L=\os{S^{0,0}_{n-3}}{n-2}\cdot\gen L=\os{\gen Z_1}n+\os{S^{2,2}_n}n,
\]
and $\os{S^{2,2}_n}n\in D_n$ by Step 3, as $S^{2,2}_n$ has ends $(2,n-2)$ and $(n-2,2)$. Hence $\os{\gen Z_1}n,\os{\gen Z_2}n,\os{\gen Z_3}n\in D_n$.

\medskip\noindent\emph{Step 5: even zigzags of length $2n-4$.} By \Cref{eq:length-2n-4}, $\gen O_1\equiv \gen O_2\equiv \gen O_3\equiv-\gen O_4\equiv-\gen O_5$, and $\gen O_1=\gen E_n''$.

\medskip\noindent\emph{Step 6: odd zigzags of length $2n-1$ and even zigzags of length $2n-2$.} An odd admissible zigzag of length $2n-1$ has ends $(0,n-1)$, $(n-1,0)$ or $(1,n)$, $(n,1)$; these four zigzags form the orbits of $S^{0,0}_{n-1}$ and $S^{n-1,n-1}_{n-1}$. The even admissible zigzags of length $2n-2$ of the form $S^{p,q}_{1,n-1}$ are those with $(p,q)\in\{(0,n-1),(0,n-2),(1,n-1),(1,n)\}$, and $\sigma$ exchanges the first with the third and the second with the fourth; the remaining ones are their images under $\tau$. So the orbit sums in question are $\gen L_n,\gen L_n',\gen E_n,\gen E_n'$.

\medskip
This shows that $\lambda_n$ induces an isomorphism $\Uf_n/D_n\cong\ZZ^5$ and proves \ref{thm:Uform-generators:stable}. The last assertion of the theorem follows from \ref{thm:Uform-generators:low}, \ref{thm:Uform-generators:stable} and the fact that the degree $n$ part of a set of homogeneous ring generators has to generate $\Uf_n/D_n$.\qed

\subsection{Geometric realisation of generators}\label{sec:thmA-realisation}

\subsubsection{Low degrees}\label{sec:low-degrees}

By \Cref{cor:realisation-criterion}, the part of \Cref{thm:A-zigzags} concerning the dimensions $n\le4$ amounts to the following statement.

\begin{proposition}\label{prop:low-degrees}
For $1\le n\le4$, the group $\Uf_n/D_n$ is generated by the classes $[X]_\cZ$ of the compact complex $n$-folds $X$ listed in \Cref{tab:low-degrees}. Consequently, $\cU_n=\Uf_n$ for $n\le4$.
\end{proposition}

\begin{table}[ht]
\centering
\small
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{@{}cll@{\quad}l@{}}
\toprule
$n$ & $X$ & description & class of $[X]_\cZ$ in $\Uf_n/D_n$\\
\midrule
$1$ & $\PP^1$ & projective line & $\gen A$\\
 & $E$ & elliptic curve & $\gen A+\gen B$\\
\addlinespace
$2$ & $\PP^2$ & projective plane & $-\gen C$\\
 & $H$ & Hopf surface & $\gen L-2\gen C$\\
\addlinespace
$3$ & $N_1$ & $d\omega^3=\omega^{1\bar1}+\omega^{2\bar2}$ & $-\os{S^{1,1}_3}3$\\
 & $N_2$ & $d\omega^2=\omega^{1\bar1}$,\ \ $d\omega^3=\omega^{1\bar2}+\omega^{2\bar1}$ & $\gen L_3-\os{S^{1,1}_3}3$\\
 & $N_3$ & $d\omega^3=\omega^{12}+\omega^{1\bar1}-\tfrac38\omega^{2\bar2}$ & $\gen L_3'$\\
 & $N_4$ & $d\omega^3=\omega^{12}+\omega^{1\bar1}+\omega^{1\bar2}+(2+i)\omega^{2\bar2}$ & $\os{S^{2,1}_2}3$\\
 & $N_5$ & $d\omega^3=\omega^{1\bar1}+(1+i)\omega^{2\bar2}$ & $\os{S^{0,1}_{1,1}}3$\\
 & $N_6$ & $d\omega^2=\omega^{1\bar1}$,\ \ $d\omega^3=\omega^{1\bar2}+\tfrac14\omega^{2\bar1}$ & $\gen E_3-\os{S^{1,1}_3}3+\os{S^{0,1}_{1,1}}3$\\
 & $N_7$ & $d\omega^3=\omega^{12}+\omega^{1\bar1}$ & $\gen L_3'+\os{S^{1,1}_{1,1}}3$\\
 & $N_8$ & $d\omega^3=\omega^{1\bar1}+\omega^{1\bar2}$ & $\os{S^{0,1}_{1,1}}3+\os{S^{0,2}_{1,1}}3+\os{S^{1,1}_{1,1}}3$\\
 & $N_9$ & $d\omega^3=\omega^{12}$ & $\os{S^{1,0}_{1,1}}3+2\os{S^{1,1}_{1,1}}3$\\
 & $\Sigma$ & $d\omega^1=-\omega^{1\bar3}$,\ \ $d\omega^2=\omega^{23}-\omega^{3\bar1}$ & $\gen E_3+\gen E_3'$\\
\addlinespace
$4$ & $T$ & Oeljeklaus--Toma manifold of type $(3,1)$ & $\gen L_4$\\
 & $N_{10}$ & $d\omega^3=\omega^{12}+\omega^{1\bar2}$,\ \ $d\omega^4=\omega^{13}+\omega^{1\bar1}$ & $\gen L_4'+2\os{S^{0,1}_{1,1}}4$\\
 & $N_{11}$ & $d\omega^2=\omega^{1\bar1}$,\ \ $d\omega^3=\omega^{1\bar2}$,\ \ $d\omega^4=\omega^{13}+\omega^{1\bar3}+\omega^{2\bar2}+\omega^{3\bar1}$ & $\gen E_4$\\
 & $N_{12}$ & $d\omega^3=\omega^{12}+\omega^{1\bar2}$,\ \ $d\omega^4=-\omega^{2\bar1}$ & $-\gen E_4''$\\
 & $N_{13}$ & $d\omega^2=\omega^{1\bar1}$,\ \ $d\omega^3=\omega^{12}$,\ \ $d\omega^4=\omega^{13}$ & $\os{S^{0,1}_{1,1}}4$\\
 & $X_4$ & principal elliptic bundle over $C\times E\times E$ & $\gen E_4'+\gen E_4''+\os{S^{0,1}_{1,1}}4+r\gen L_4+s\gen L_4'$\\
\bottomrule
\end{tabular}
\caption{The compact complex manifolds used in the proof of \Cref{prop:low-degrees}. Here $N_1,\dots,N_{13}$ are nilmanifolds and $\Sigma$ is a solvmanifold, with the left-invariant complex structures defined by the displayed structure equations; $C$ is the Bolza curve, and $r,s$ are integers which we do not determine.}\label{tab:low-degrees}
\end{table}

For $n\le2$, the classes in the last column of \Cref{tab:low-degrees} refer to $\Uf_1=\ZZ\gen A\oplus\ZZ\gen B$ \textup(where $D_1=0$\textup) and to the basis $\gen C$, $\gen L$ of $\Uf_2/D_2$, see the beginning of \Cref{sec:generators-proof}. For $n=3,4$ we read them off by means of the following coordinates, which are implicit in the proof of \Cref{thm:Uform-generators}\ref{thm:Uform-generators:low}.

\begin{lemma}\label{lem:low-coordinates}
Let $\kappa_3\colon\Uf_3\to\ZZ^{10}$ be the homomorphism whose components are indexed by the ten zigzags $Z$ in the third row of \Cref{fig:low-degree-generators}, the component of $Z\neq S^{1,1}_3$ being $m_Z$ and that of $S^{1,1}_3$ being $m_{S^{1,1}_3}-m_{S^{0,0}_1}$, and let
\[
\kappa_4:=\bigl(m_{S^{0,0}_3},\ m_{S^{3,3}_3},\ m_{S^{0,3}_{1,3}},\ m_{S^{0,2}_{1,3}},\ \varphi_4,\ \iota_4\bigr)\colon\Uf_4\longrightarrow\ZZ^6,\qquad\iota_4:=\sum_{(p,q)}(-1)^{q+1}m_{S^{p,q}_{1,1}},
\]
where $\varphi_4$ is given by the formula of \Cref{sec:generators-statement} and $(p,q)$ runs through $(1,0)$, $(2,0)$, $(0,1)$, $(1,1)$, $(2,1)$, $(3,1)$, $(0,2)$, $(1,2)$. Then, for $n=3,4$, the map $\kappa_n$ is surjective with kernel $D_n$, and it maps the orbit sums in the corresponding row of \Cref{fig:low-degree-generators} to the standard basis.
\end{lemma}
\begin{proof}
The last assertion is checked directly. In view of \Cref{thm:Uform-generators}\ref{thm:Uform-generators:low}, it remains to see that $\kappa_n$ vanishes on $D_n$, which is spanned by the orbit sums of dots and by $\bar D_n$. Both maps vanish on dots. By the proof of that theorem, $\bar D_3$ is spanned by $\os{S^{0,0}_1}3+\os{S^{1,1}_3}3$ and $\os{S^{1,0}_2}3$, on which $\kappa_3$ vanishes. In degree $4$, the restrictions of $-\iota_4$ and $\varphi_4$ to the orbit sums of zigzags of length $2$, resp.\ $4$, are the homomorphisms $\gen I_{p,q}\mapsto(-1)^q$ and $\gen O_1,\dots,\gen O_5\mapsto1,1,1,-1,-1$ which were shown there to vanish on $\bar D_4$; recall that $\bar D_4$ is spanned by elements involving zigzags of a single length, and that it has no component in the lengths $6$ and $7$.
\end{proof}

We now describe the manifolds of \Cref{tab:low-degrees} and the computation of their classes.

\medskip\noindent\emph{Curves and surfaces.} Compact complex curves and $\PP^2$ are K\"ahler, so their classes consist of dots weighted by the Hodge numbers: $[\PP^1]_\cZ=\gen A$, $[E]_\cZ=\gen A+\gen B$ for any elliptic curve $E$, and $[\PP^2]_\cZ=\os{S^{0,0}_0}2+\gen C=\gen A^2-\gen C$. For a Hopf surface $H$, the diagram in \Cref{diag: CP1 and Hopf} reads $[H]_\cZ=\os{S^{0,0}_0}2+\gen L=\gen A^2-2\gen C+\gen L$.

\medskip\noindent\emph{The nilmanifolds $N_1,\dots,N_{13}$.} Each of the thirteen systems of complex structure equations in \Cref{tab:low-degrees} defines a connected, simply connected Lie group $G$ of real dimension $2n$ with a left-invariant complex structure, see \Cref{eq:structure-equations}. In each case $d\omega^k$ only involves the $\omega^i,\bar\omega^i$ with $i<k$, and the coefficients lie in $\QQ(i)$. As explained in \Cref{sec:nilmanifolds}, $G$ is therefore nilpotent and contains a lattice $\Gamma$ by \Cref{thm:malcev}, and $N_i$ denotes the nilmanifold $\Gamma\backslash G$ with the induced complex structure. By \Cref{thm:nilmanifolds-invariant-forms}, $[N_i]_\cZ$ is the class of the finite-dimensional bicomplex $\Lambda^{\bullet,\bullet}\g^*_\CC$; in particular, it does not depend on $\Gamma$. Its zigzag multiplicities are obtained by linear algebra from the formulas of \Cref{prop:cohomology-zigzags}, as dimensions of the bigraded pieces of the de Rham cohomology and ranks of the differentials of the two spectral sequences. We carried out this computation by computer, with exact arithmetic over $\QQ(i)$; applying $\kappa_3$, resp.\ $\kappa_4$, gives the last column of \Cref{tab:low-degrees}.

\medskip\noindent\emph{The solvmanifold $\Sigma$.} Let $R:=\CC\ltimes\CC^2$ be the solvable Lie group with underlying manifold $\CC^3\ni(w,z,u)$ and multiplication
\[
(w,z,u)\cdot(w',z',u'):=\bigl(w+w',\ z+e^{-\bar w}z',\ u+e^{w}u'\bigr).
\]
The forms
\[
\omega^1:=e^{\bar w}dz,\qquad\omega^2:=e^{-w}du-\tfrac12e^{w}d\bar z,\qquad\omega^3:=dw
\]
are left-invariant, together with their conjugates they form a coframe, and
\begin{equation}\label{eq:Sigma-structure}
d\omega^1=-\omega^{1\bar3},\qquad d\omega^2=\omega^{23}-\omega^{3\bar1},\qquad d\omega^3=0.
\end{equation}
As no $(0,2)$-forms occur on the right hand sides, $\omega^1,\omega^2,\omega^3$ span the $(1,0)$-forms of a left-invariant complex structure on $R$. To define a lattice, let $\varrho:=\tfrac12(3+\sqrt5)$, a unit of the ring $\mathcal O:=\ZZ[\varrho,i]\subseteq\CC$, and let $a\mapsto a'$ denote the automorphism of $\mathcal O$ with $\varrho'=\varrho^{-1}$ and $i'=i$. Then
\[
\Gamma_1:=\ZZ\log\varrho+\ZZ\tfrac{\pi i}2\subseteq\CC\qquad\text{and}\qquad\Gamma_2:=\{(a',a)\mid a\in\mathcal O\}\subseteq\CC^2
\]
are lattices, and for $w\in\Gamma_1$ the map $(z,u)\mapsto(e^{-\bar w}z,e^{w}u)$ preserves $\Gamma_2$: for $w=\log\varrho$ and $w=\tfrac{\pi i}2$ it sends $(a',a)$ to $((\varrho a)',\varrho a)$, resp.\ $((ia)',ia)$. Hence $\Gamma:=\Gamma_1\ltimes\Gamma_2$ is a discrete subgroup of $R$, and
\[
\Sigma:=\Gamma\backslash R
\]
is a compact complex threefold: the coordinate $w$ induces a holomorphic submersion $\pi\colon\Sigma\to\CC/\Gamma_1$ onto an elliptic curve, whose fibres are complex tori with underlying real torus $\CC^2/\Gamma_2$ \textup(the functions $w$, $z$ and $u-\tfrac12e^{2w}\bar z$ are holomorphic coordinates on $R$, so the complex structure of the fibres varies with $w$\textup).

\begin{lemma}\label{lem:solvmanifold}
Let $\mathfrak r$ denote the Lie algebra of $R$. The inclusion of left-invariant forms $(\Lambda^{\bullet,\bullet}\mathfrak r^*_\CC,\del,\dbar)\hookrightarrow A(\Sigma)$ is a pluripotential quasi-isomorphism.
\end{lemma}
\begin{proof}
We apply \Cref{thm:solvmanifolds}\ref{thm:solvmanifolds:invariant} with $k=1$, $V=\CC^2$, $\varphi(w)(z,u)=(e^{-\bar w}z,e^{w}u)$, $\Gamma_B=\Gamma_1$ and $\Gamma_V=\Gamma_2$; the projection $R\to\CC$ is holomorphic, since $\omega^3=dw$ is of type $(1,0)$. The eigenvalues of $\varphi(w)$ on $V\otimes_\RR\CC$ are $e^{-\bar w},e^{-w},e^{w},e^{\bar w}$, so the maps $\mu_1,\dots,\mu_4$ are $w\mapsto\bar w,w,-w,-\bar w$, with $\CC$-antilinear parts $\bar w,0,0,-\bar w$. Hence $\mu_I''\in\{0,\pm\bar w\}$ for all $I\subseteq\{1,\dots,4\}$. For $w=\tfrac{\pi i}2\in\Gamma_1$ we have $\operatorname{Im}(\pm\bar w)=\mp\tfrac\pi2\notin\pi\ZZ$, so the assumption of \Cref{thm:solvmanifolds}\ref{thm:solvmanifolds:invariant} is satisfied. \textup(This is where the generator $\tfrac{\pi i}2$ of $\Gamma_1$ is used. The lattice $\ZZ\log\varrho+\ZZ\pi i$ also preserves $\Gamma_2$, but for it the conclusion fails: then $\chi:=-\tfrac1\pi\operatorname{Im}w$ takes integral values on the lattice and $\bar\theta_\chi=\bar\omega^3$, so $e_\chi\bar\omega^2$ is a $\dbar$-closed form, and by \Cref{thm:solvmanifolds}\ref{thm:solvmanifolds:finite} its Dolbeault class is non-zero and not represented by a left-invariant form.\textup)
\end{proof}

Consequently, $[\Sigma]_\cZ$ is the class of $\Lambda^{\bullet,\bullet}\mathfrak r^*_\CC$, which we computed as for the nilmanifolds. The zigzag $S^{0,1}_{1,2}$ underlying $\gen E_3'$ is spanned by $\bar\omega^1$, $\omega^{3\bar1}$, $\omega^2$ and $\omega^{23}$: indeed $\dbar\bar\omega^1=0$, $\del\bar\omega^1=\omega^{3\bar1}=-\dbar\omega^2$ and $\del\omega^2=\omega^{23}$, i.e.\ $d_2[\bar\omega^1]=[\omega^{23}]$ in the Fr\"olicher spectral sequence, and this class is non-zero in $E_2^{2,0}$, because the $\dbar$-closed left-invariant $(1,0)$-forms are the multiples of the $\del$-closed form $\omega^3$.

\medskip\noindent\emph{The Oeljeklaus--Toma manifold $T$.} Let $T$ be an Oeljeklaus--Toma manifold of type $(3,1)$, a compact complex fourfold associated with a number field with three real and two complex embeddings \cite{OT05}. By \cite[Cor.~9.4, Rem.~9.5]{Ste22},
\[
[T]_\cZ=\sum_{k=0}^3\binom3k\os{S^{0,0}_k}4,\qquad\text{hence}\qquad\kappa_4([T]_\cZ)=(1,0,0,0,0,0).
\]

\medskip\noindent\emph{The elliptic bundle $X_4$.} Let $E:=\CC/(\ZZ+\sqrt{-2}\,\ZZ)$, let $\varepsilon\in H^{1,0}(E)$ be the class of $dz$, and let $C$ be the Bolza curve, i.e.\ the compact Riemann surface of genus two given by $y^2=x^5-x$. The involution $(x,y)\mapsto(i/x,cy/x^3)$ of $C$, where $c^2=-i$, and its composition with the hyperelliptic involution have quotients of genus one with $j$-invariant $8000$, i.e.\ isomorphic to $E$; cf.\ \cite[\S4]{KRR21} for the resulting splitting of the Jacobian of $C$. The pullbacks $\alpha,\beta\in H^{1,0}(C)$ of $\varepsilon$ along the two quotient maps lie in different eigenspaces of the first involution, so they are orthogonal for the Hermitian form $(\alpha,\beta)\mapsto\int_C\alpha\wedge\bar\beta$, and both quotient maps have degree two. Hence
\[
\alpha\bar\beta=0\qquad\text{and}\qquad\alpha\bar\alpha=\beta\bar\beta=:v\neq0\qquad\text{in }H^{1,1}(C).
\]
On $B:=C\times E\times E$ denote by $\varepsilon_1,\varepsilon_2$ the pullbacks of $\varepsilon$ from the two elliptic factors and consider
\[
a:=\alpha\varepsilon_2+\beta\varepsilon_1\in H^{2,0}(B),\qquad b:=v-\varepsilon_1\bar\varepsilon_1+\bar\alpha\varepsilon_1\in H^{1,1}(B).
\]
The periods of $\varepsilon$ and $\bar\varepsilon$, hence those of $\alpha$, $\beta$ and their conjugates, lie in the ring $\ZZ+\sqrt{-2}\,\ZZ$, so all classes above, and in particular $a+b$, lie in the cohomology of $B$ with coefficients in $\ZZ+\sqrt{-2}\,\ZZ$. As the class $a+b$ has no component of type $(0,2)$, \Cref{cor:one-fibre-model} applies: there is a holomorphic principal $E$-bundle with characteristic class $a+b$,
\[
X_4\longrightarrow B=C\times E\times E
\]
and the Fr\"olicher spectral sequence of $X_4$, hence all multiplicities $m_Z(X_4)$ for even zigzags $Z$, can be computed from the finite-dimensional bicomplex
\[
K:=H^{\bullet,\bullet}(B)\otimes\Lambda(x,\bar x),\qquad\del x=a,\quad\dbar x=b,\quad\del\bar x=\bar b,\quad\dbar\bar x=\bar a,
\]
where $x$ has bidegree $(1,0)$ and the differentials vanish on $H^{\bullet,\bullet}(B)$. Since we do not use $K$ to compute multiplicities of odd zigzags \textup(\Cref{rem:tower-model}\textup), we leave the coefficients $r,s$ of $\gen L_4$, $\gen L_4'$ in \Cref{tab:low-degrees} open; they are not needed. In $K$, the relations above give
\[
\dbar(\bar\beta\bar x)=0,\qquad\del(\bar\beta\bar x)+\dbar(\bar\beta x)=0,\qquad\del(\bar\beta x)+\dbar(\varepsilon_1x)=0,\qquad\del(\varepsilon_1x)=\alpha\varepsilon_1\varepsilon_2,
\]
so that $d_3[\bar\beta\bar x]=[\alpha\varepsilon_1\varepsilon_2]$ on $E_3^{0,2}$. A computation of all even multiplicities of $K$ by computer shows that this differential is non-zero and that
\[
\kappa_4([X_4]_\cZ)=(r,s,0,1,1,1)\qquad\text{for some }r,s\in\ZZ.
\]

\begin{proof}[Proof of \Cref{prop:low-degrees}]
For $n=1$, the classes $\gen A$ and $\gen A+\gen B$ generate $\Uf_1$, and for $n=2$, the classes of $-\gen C$ and $\gen L-2\gen C$ generate $\Uf_2/D_2$. For $n=3$, each of the classes of $N_1,\dots,N_9,\Sigma$ in \Cref{tab:low-degrees}, in this order, contains with coefficient $\pm1$ exactly one orbit sum of \Cref{fig:low-degree-generators} which does not occur in the previous ones, namely
\[
\os{S^{1,1}_3}3,\quad\gen L_3,\quad\gen L_3',\quad\os{S^{2,1}_2}3,\quad\os{S^{0,1}_{1,1}}3,\quad\gen E_3,\quad\os{S^{1,1}_{1,1}}3,\quad\os{S^{0,2}_{1,1}}3,\quad\os{S^{1,0}_{1,1}}3,\quad\gen E_3'.
\]
Hence these ten classes form a basis of $\Uf_3/D_3$. Similarly, for $n=4$, the classes of $T$, $N_{11}$, $N_{12}$, $N_{13}$ and $N_{10}$ form a basis of the subgroup of $\Uf_4/D_4$ generated by the classes of $\gen L_4$, $\gen E_4$, $\gen E_4''$, $\os{S^{0,1}_{1,1}}4$ and $\gen L_4'$, and the class of $X_4$ contains the remaining basis element $\gen E_4'$ with coefficient one. The last assertion follows by induction on $n$: since $\cU_*$ is a subring of $\Uf_*$, the equalities $\cU_m=\Uf_m$ for $m<n$ imply $D_n\subseteq\cU_n$.
\end{proof}

\begin{remark}\label{rem:low-degrees}\leavevmode
\begin{enumerate}[label=\textup{(\roman*)}]
\item\label{rem:low-degrees:CD} By \Cref{rem:lambda-meaning}, which applies verbatim for $n=3,4$, the manifolds of \Cref{tab:low-degrees} prove \Cref{thmC} in dimension three and four: the differential $d_{n-1}$ is non-zero on $E_{n-1}^{0,n-1}$ for $N_6$ and $N_{11}$ and on $E_{n-1}^{0,n-2}$ for $\Sigma$ and $X_4$, and $N_3$, $N_7$ and $N_{10}$ carry a non-zero de Rham class of degree $n-1$ which is represented by a holomorphic form and by its conjugate \textup(the space $F^{n-1}H^{n-1}_{dR}\cap\bar F^{n-1}H^{n-1}_{dR}$ is invariant under conjugation, hence contains a non-zero real class as soon as it is non-zero\textup).
\item\label{rem:low-degrees:literature} The complex structures of $N_1,\dots,N_9$ occur in the classification \cite{COUV16}; the underlying Lie algebras are, in the notation used there, $\mathfrak h_3$, $\mathfrak h_9$, $\mathfrak h_2$, $\mathfrak h_2$, $\mathfrak h_2$, $\mathfrak h_{15}$, $\mathfrak h_5$, $\mathfrak h_5$, $\mathfrak h_5$, and $N_9$ is the Iwasawa manifold. That $\cU_3$ contains all generators of $\Uf_3$ except possibly $\gen E_3'$ was shown, with partly different examples, in \cite[Prop.~8.15 and \S9]{Ste22}. The generator $\gen E_3'$ cannot be realised by nilmanifolds with left-invariant complex structures \cite[Prop.~9.9]{Ste22}.
\end{enumerate}
\end{remark}

\subsubsection{Stable generators}\label{sec:stable-generators}

Let $n\ge5$. By \Cref{cor:realisation-criterion} and \Cref{prop:low-degrees}, \Cref{thm:A-zigzags} follows once we show, for every $n\ge5$, that the vectors $\lambda_n(\gen x)$, $\gen x\in\cU_n$, generate $\ZZ^5$. For a compact complex $n$-fold $X$ we write $\lambda_n(X):=\lambda_n([X]_\cZ)$, and we denote by $r_k^{p,q}(X)$ the rank of the differential $d_k\colon E_k^{p,q}\to E_k^{p+k,q-k+1}$ of the Fr\"olicher spectral sequence of $X$. By \Cref{rem:lambda-meaning},
\begin{equation}\label{eq:lambda-geometric}
\begin{gathered}
\lambda_n(X)=\Bigl(\dim\frac{H^{n-1}_{dR}(X)}{F^1+\bar F^1},\ \dim\bigl(F^{n-1}H^{n-1}_{dR}(X)\cap\bar F^{n-1}H^{n-1}_{dR}(X)\bigr),\ r_{n-1}^{0,n-1},\ r_{n-1}^{0,n-2},\ \varphi_n\Bigr),\\
\varphi_n:=r_{n-2}^{0,n-3}+r_{n-2}^{0,n-2}+r_{n-2}^{0,n-1}-r_{n-2}^{1,n-3}-r_{n-2}^{1,n-2},
\end{gathered}
\end{equation}
where all ranks are those of $X$.
In particular, the last three components of $\lambda_n(X)$ only depend on the Fr\"olicher spectral sequence of $X$, i.e.\ on the total complex of $A(X)$ with its column filtration.

\begin{proposition}\label{prop:stable-degrees}
For every $n\ge5$ there are elements $\gen x_1,\dots,\gen x_5\in\cU_n$, each of which is the class of a compact complex $n$-fold or the difference of two such classes, such that
\begin{gather*}
\lambda_n(\gen x_1)=(1,0,0,0,0),\qquad\lambda_n(\gen x_2)=(*,1,0,0,0),\qquad\lambda_n(\gen x_3)=(*,*,0,0,\pm1),\\
\lambda_n(\gen x_4)=(*,*,0,1,*),\qquad\lambda_n(\gen x_5)=(*,*,1,*,*),
\end{gather*}
where the entries $*$ are integers which we do not determine. Consequently, $\lambda_n(\cU_n)=\ZZ^5$.
\end{proposition}

The elements we use are listed in \Cref{tab:stable-degrees}; the manifolds occurring there are constructed in the remainder of this subsection. The last statement is clear: after reversing the order of the last three components, the vectors $\lambda_n(\gen x_1),\dots,\lambda_n(\gen x_5)$ form a lower triangular matrix with diagonal entries $\pm1$.

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}llll@{}}
\toprule
element & $n$ & manifolds & $\lambda_n$\\
\midrule
$\gen x_1$ & $n\ge5$ & $T_n$, an Oeljeklaus--Toma manifold of type $(n-1,1)$ & $(1,0,0,0,0)$\\
\addlinespace
$\gen x_2$ & $n\ge5$ odd & $H_n$, a nilmanifold, \Cref{eq:Hn} & $(*,1,0,0,0)$\\
 & $n\ge6$ even & $Q_n$, a nilmanifold, \Cref{eq:Qn} & $(*,1,0,0,0)$\\
\addlinespace
$\gen x_3$ & $n=5$ & $N_{14}$, a nilmanifold, \Cref{eq:N14-16} & $(0,0,0,0,-1)$\\
 & $n=6$ & $N_{16}$, a nilmanifold, \Cref{eq:N14-16} & $(1,0,0,0,1)$\\
 & $n\ge7$ & $Y_n$, a principal elliptic bundle, \Cref{prop:stable-fifth} & $(*,*,0,0,1)$\\
\addlinespace
$\gen x_4$ & $n\ge5$ & $X_n$, a principal elliptic bundle, \Cref{prop:lower-selector} & $(*,*,0,1,*)$\\
\addlinespace
$\gen x_5$ & $n=5$ & $N_{15}$, a nilmanifold, \Cref{eq:N14-16} & $(0,0,1,0,1)$\\
 & $n\ge6$ & $\widetilde W_n$ and $W_n$, two-stage elliptic towers, \Cref{prop:stable-upper} & $(*,*,1,0,*)$\\
\bottomrule
\end{tabular}
\caption{The elements $\gen x_1,\dots,\gen x_5\in\cU_n$ of \Cref{prop:stable-degrees}. In the last row, $\gen x_5=[\widetilde W_n]_\cZ-[W_n]_\cZ$; in all other rows, the element is the class of the indicated manifold.}\label{tab:stable-degrees}
\end{table}

\medskip\noindent\emph{The Oeljeklaus--Toma manifolds $T_n$.} Let $T_n$ be an Oeljeklaus--Toma manifold of type $(n-1,1)$ \cite{OT05}. By \cite[Cor.~9.4, Rem.~9.5]{Ste22},
\[
[T_n]_\cZ=\sum_{k=0}^{n-1}\binom{n-1}k\os{S^{0,0}_k}n.
\]
The orbit of $S^{0,0}_k$ consists of $S^{0,0}_k$ and $S^{n,n}_{2n-k}$. Hence $[T_n]_\cZ$ contains no even zigzags, it contains $S^{0,0}_{n-1}$ with multiplicity one, and it does not contain $S^{n-1,n-1}_{n-1}$, i.e.\ $\lambda_n(T_n)=(1,0,0,0,0)$.

\medskip\noindent\emph{Three nilmanifolds of dimension five and six.} Consider the complex structure equations
\begin{equation}\label{eq:N14-16}
\begin{aligned}
N_{14}\ (n=5)\colon&\quad d\omega^3=\omega^{12}+\omega^{1\bar1}-\omega^{2\bar2},\quad d\omega^4=-2\,\omega^{2\bar1},\quad d\omega^5=\omega^{2\bar3}+\omega^{3\bar1},\\
N_{15}\ (n=5)\colon&\quad d\omega^2=\omega^{1\bar1},\quad d\omega^4=\omega^{2\bar1}-\omega^{13}-\omega^{1\bar3}+\omega^{3\bar1},\quad d\omega^5=\omega^{1\bar2}+\omega^{3\bar3},\\
N_{16}\ (n=6)\colon&\quad d\omega^3=\omega^{1\bar1},\quad d\omega^4=\omega^{3\bar1},\quad d\omega^5=-2\omega^{2\bar1}+\omega^{2\bar2},\\
&\quad d\omega^6=-2\omega^{15}+4\omega^{23}-\omega^{2\bar5}-2\omega^{5\bar1}+\omega^{5\bar2}.
\end{aligned}
\end{equation}
As for the nilmanifolds of \Cref{tab:low-degrees}, each system satisfies $d^2=0$ and defines a nilpotent Lie group with left-invariant complex structure which contains a lattice. We denote the resulting nilmanifolds by $N_{14}$, $N_{15}$ and $N_{16}$; their classes are those of the bicomplexes of left-invariant forms by \Cref{thm:nilmanifolds-invariant-forms}. A computation by computer gives the values of $\lambda_n$ in \Cref{tab:stable-degrees}.

\medskip\noindent\emph{A vanishing criterion for late differentials.} For the two infinite families of nilmanifolds below, we need to know that the differentials $d_{n-2}$ and $d_{n-1}$ of the Fr\"olicher spectral sequence vanish. This will follow from the following observation.

\begin{lemma}\label{lem:late-differentials}
Let $\g$ be a Lie algebra of dimension $2n$ with a complex structure, and let $\theta^1,\dots,\theta^{2n}$ be a basis of $\g^*_\CC$ such that $\theta^1,\dots,\theta^n$ form a basis of $\g^{1,0}$. Assume that there are integers $w_1,\dots,w_{2n}$ such that every $d\theta^j$ is a linear combination of those products $\theta^i\wedge\theta^k$ for which $w_i+w_k=w_j$. For integers $p,k$ denote by $W(p,k)\subseteq\ZZ$ the set of all sums $w_{j_1}+\dots+w_{j_k}$ with $j_1<\dots<j_k$ and exactly $p$ of the indices at most $n$. Then, in the Fr\"olicher spectral sequence of $\Lambda^{\bullet,\bullet}\g^*_\CC$, the differential $d_r\colon E_r^{p,q}\to E_r^{p+r,q-r+1}$ vanishes whenever $W(p,p+q)\cap W(p+r,p+q+1)=\emptyset$.
\end{lemma}
Note that $\theta^{n+1},\dots,\theta^{2n}$ are \emph{not} required to be of type $(0,1)$.
\begin{proof}
Call the sum of the $w_j$ over the factors of a monomial in the $\theta^j$ its weight. By assumption, $d$ preserves the weight, so $\Lambda^\bullet\g^*_\CC$ is the direct sum of the subcomplexes $\Lambda_w$ spanned by the monomials of weight $w$. The $p$-th step $F^p$ of the column filtration is the ideal generated by $\Lambda^p\g^{1,0}$. Since $\Lambda^\bullet\g^*_\CC=\Lambda^\bullet\g^{1,0}\otimes\Lambda^\bullet\langle\theta^{n+1},\dots,\theta^{2n}\rangle$, it is spanned by the monomials with at least $p$ factors among $\theta^1,\dots,\theta^n$. Therefore $F^p=\bigoplus_wF^p\cap\Lambda_w$, the Fr\"olicher spectral sequence is the direct sum of the spectral sequences of the filtered complexes $\Lambda_w$, and $E_r^{p,q}(\Lambda_w)$, a subquotient of $F^p\Lambda_w^{p+q}/F^{p+1}\Lambda_w^{p+q}$, vanishes unless $w\in W(p,p+q)$. Since $d_r$ respects the decomposition, the claim follows.
\end{proof}

\medskip\noindent\emph{The nilmanifolds $H_n$, for odd $n$.} Let $n=2m+1\ge5$ and consider the complex structure equations
\begin{equation}\label{eq:Hn}
d\omega^{2m+1}=-\sum_{l=1}^m\omega^{2l-1,2l}+i\sum_{l=1}^m\omega^{2l-1,\overline{2l-1}}.
\end{equation}
By the discussion in \Cref{sec:nilmanifolds}, they define a nilpotent Lie group with a left-invariant complex structure which contains a lattice. Let $H_n$ be a nilmanifold obtained in this way. These manifolds were considered in \cite[\S9.4]{Ste22}, where the example is attributed to D.~Angella; they are deformations of quotients of complex Heisenberg groups, cf.\ \cite[Rem.~9.8]{Ste22}.

\begin{lemma}\label{lem:Hn}
For odd $n\ge5$ one has $\lambda_n(H_n)=(*,1,0,0,0)$. More precisely, all differentials $d_r$ of the Fr\"olicher spectral sequence of $H_n$ with $r>\tfrac{n-1}2$ vanish.
\end{lemma}
\begin{proof}
By \Cref{thm:nilmanifolds-invariant-forms}, we may compute with left-invariant forms. The second component of $\lambda_n(H_n)$ equals one by \cite[\S9.4]{Ste22} and \Cref{eq:lambda-geometric}. Put $u_l:=\omega^{2l-1}$, $v_l:=\omega^{2l}$ and $x:=\omega^{2m+1}$, so that $dx=-\sum_lu_lv_l+i\sum_lu_l\bar u_l$ and $d\bar x=-\sum_l\bar u_l\bar v_l+i\sum_lu_l\bar u_l$, and consider the closed forms
\[
\mathsf a_l:=\bar u_l+i\,v_l,\qquad\mathsf b_l:=\bar v_l+i\,u_l.
\]
A direct substitution gives
\[
dx=i\sum_lu_l\mathsf a_l,\qquad d\bar x=-\sum_l\mathsf a_l\mathsf b_l+i\sum_lv_l\mathsf b_l.
\]
As $\mathsf a_l\equiv\bar u_l$ and $\mathsf b_l\equiv\bar v_l$ modulo $\g^{1,0}$, the forms $u_l,v_l,x,\mathsf a_l,\mathsf b_l,\bar x$ are a basis of $\g^*_\CC$, and \Cref{lem:late-differentials} applies to it with the weights $-1$ for $u_l$ and $x$ and $0$ for the other basis elements. A monomial with exactly $p$ factors among the $u_l,v_l,x$ contains at most $m$ factors $v_l$, so $W(p,k)\subseteq[-p,m-p]$. Thus $W(p,p+q)$ and $W(p+r,p+q+1)$ are disjoint for $r>m$, i.e.\ $d_r=0$ for all $r\ge m+1$. As $n-2=2m-1\ge m+1$, the last three components of $\lambda_n(H_n)$ vanish by \Cref{eq:lambda-geometric}.
\end{proof}

\medskip\noindent\emph{The nilmanifolds $Q_n$, for even $n$.} Let $n=2k+4$ with $k\ge0$, and let $s:=\tfrac i{\sqrt3}$, so that $\bar s=-s$ and $s^2=-\tfrac13$. We consider complex structure equations for $(1,0)$-forms which we denote, in this paragraph only, by $\zeta^1,\zeta^2,\chi^1,\psi^1,\dots,\chi^k,\psi^k,\upsilon,\vartheta$:
\begin{equation}\label{eq:Qn}
\begin{aligned}
d\upsilon&=(s-1)\,\zeta^1\zeta^2-\zeta^1\bar\zeta^1+(\tfrac13-s)\,\zeta^2\bar\zeta^2,\\
d\vartheta&=\upsilon\,(\zeta^2+\bar\zeta^1)+s\,\bar\upsilon\,\zeta^2+\sum_{j=1}^k\bigl(-\chi^j\psi^j+s\,\chi^j\bar\chi^j\bigr),
\end{aligned}
\end{equation}
where we omit the wedge signs. One checks that $d^2=0$; the only non-trivial identity is $d\upsilon\,(\zeta^2+\bar\zeta^1)+s\,d\bar\upsilon\,\zeta^2=0$. The differential of each form only involves forms which precede it in the above list and their conjugates, so the corresponding Lie group is nilpotent. The coefficients lie in $\QQ(\sqrt{-3})$. Hence the forms $\tfrac12(\omega+\bar\omega)$ and $\tfrac1{2\sqrt{-3}}(\omega-\bar\omega)$, where $\omega$ runs through the above list, form a basis of $\g^*$ with rational structure constants, and the group contains a lattice by \Cref{thm:malcev}. Let $Q_n$ be a nilmanifold obtained in this way.

\begin{lemma}\label{lem:Qn}
For all even $n\ge4$, the space $F^{n-1}H^{n-1}_{dR}(Q_n)\cap\bar F^{n-1}H^{n-1}_{dR}(Q_n)$ is one-dimensional. For even $n\ge6$ one has $\lambda_n(Q_n)=(*,1,0,0,0)$.
\end{lemma}
\begin{proof}
Again we compute with left-invariant forms. We abbreviate $q_j:=\chi^j\psi^j$ and $h_j:=s\,\chi^j\bar\chi^j=\bar h_j$, so that $d\vartheta=A+\sum_j(h_j-q_j)$ with $A:=\upsilon(\zeta^2+\bar\zeta^1)+s\bar\upsilon\zeta^2$.

\emph{The space is at least one-dimensional.} The form $c_k:=\zeta^1\zeta^2\upsilon\,q_1\cdots q_k$ of type $(n-1,0)$ is closed, since every term of $d\upsilon$ contains $\zeta^1$ or $\zeta^2$. We claim that $c_k-\bar c_k$ is exact. For $k=0$,
\[
c_0-\bar c_0=d\gamma_0,\qquad\gamma_0:=\bigl(\zeta^1+(1+2s)\bar\zeta^2\bigr)\vartheta-\bigl(\bar\zeta^1+(1-2s)\zeta^2\bigr)\bar\vartheta+\upsilon\bar\upsilon,
\]
by a direct computation. For $j=1,\dots,k$ define inductively $\gamma_j:=c_{j-1}\vartheta-\bar c_{j-1}\bar\vartheta+h_j\gamma_{j-1}$, and let $d^{(j)}$ denote the differential for the equations \eqref{eq:Qn} with $k$ replaced by $j$. Since $c_{j-1}A=0$ and $c_{j-1}q_i=c_{j-1}h_i=0$ for $i<j$, we have $d^{(j)}(c_{j-1}\vartheta)=-c_{j-1}(h_j-q_j)=c_j-c_{j-1}h_j$, and by conjugation $d^{(j)}(\bar c_{j-1}\bar\vartheta)=\bar c_j-\bar c_{j-1}h_j$. Moreover, the derivation $d^{(j)}-d^{(j-1)}$ vanishes on all generators except $\vartheta$ and $\bar\vartheta$, which it maps to $h_j-q_j$ and $h_j-\bar q_j$. As $h_j(h_j-q_j)=h_j(h_j-\bar q_j)=0$, we get $d^{(j)}(h_j\gamma_{j-1})=h_j\,d^{(j-1)}\gamma_{j-1}$. By induction, $d^{(j)}\gamma_j=c_j-\bar c_j$. Next, $[c_k]\neq0$ in de Rham cohomology: put
\[
U:=\zeta^1(\zeta^2+\tfrac32\bar\zeta^1),\qquad V:=3s\,U-(\zeta^2+\bar\zeta^1)\bar\zeta^2,\qquad\Omega_j:=q_j+\bar q_j+3s\,\psi^j\bar\psi^j.
\]
A direct computation shows $U\,d\upsilon+V\,d\bar\upsilon=0$ and $(U\upsilon+V\bar\upsilon)A=(U\upsilon+V\bar\upsilon)\bar A=0$, as well as $\Omega_j(h_j-q_j)=\Omega_j(h_j-\bar q_j)=0$. Therefore the form $\Psi:=(U\upsilon+V\bar\upsilon)\,\vartheta\bar\vartheta\,\Omega_1\cdots\Omega_k$ is closed. On the other hand, $c_k\Psi$ is a non-zero multiple of the product of all $2n$ basis elements, as $\zeta^1\zeta^2V=-\zeta^1\zeta^2\bar\zeta^1\bar\zeta^2$ and $q_j\Omega_j=q_j\bar q_j$. If $c_k$ were exact, then $c_k\Psi$ would be exact as well, which is impossible for a non-zero left-invariant form of top degree on a nilmanifold. So $[c_k]=[\bar c_k]$ is a non-zero class in $F^{n-1}H^{n-1}_{dR}\cap\bar F^{n-1}H^{n-1}_{dR}$.

\emph{The space is at most one-dimensional.} Let $\alpha$ and $\beta$ be closed left-invariant forms of type $(n-1,0)$ and $(0,n-1)$ such that $\alpha-\beta$ is exact, and let $\omega$ be one of the closed forms $\zeta^1,\zeta^2,\chi^j,\psi^j$. Then $\alpha\,\bar\alpha\,\omega\bar\omega$ differs from $\beta\,\bar\alpha\,\omega\bar\omega$ by an exact form, and the latter form vanishes for reasons of type. Hence the form $\alpha\bar\alpha\omega\bar\omega$ of top degree is exact, i.e.\ zero. Writing $\alpha$ in the basis of the products of $n-1$ of the $n$ basis elements of type $(1,0)$, this means that the coefficient of the product which omits $\omega$ vanishes. So $\alpha=t_1\,c_k+t_2\,\zeta^1\zeta^2\vartheta\,q_1\cdots q_k$ with $t_1,t_2\in\CC$. As $d(\zeta^1\zeta^2\vartheta\,q_1\cdots q_k)=\zeta^1\zeta^2\upsilon\bar\zeta^1\,q_1\cdots q_k\neq0$, we get $t_2=0$. Since every class in $F^{n-1}H^{n-1}_{dR}\cap\bar F^{n-1}H^{n-1}_{dR}$ is represented by such a form $\alpha$, this space is spanned by $[c_k]$.

\emph{The last three components vanish for $k\ge1$.} The forms $\mathsf z_j:=\bar\psi^j+s\,\chi^j$ are closed, congruent to $\bar\psi^j$ modulo $\g^{1,0}$, and $d\bar\vartheta=\bar A-\sum_j\bar\chi^j\mathsf z_j$. We apply \Cref{lem:late-differentials} to the basis obtained from the above $(1,0)$-forms and their conjugates by replacing every $\bar\psi^j$ by $\mathsf z_j$, with the weights
\[
\begin{array}{c|cccccc|cccccc}
&\zeta^1&\zeta^2&\upsilon&\chi^j&\psi^j&\vartheta&\bar\zeta^1&\bar\zeta^2&\bar\upsilon&\bar\chi^j&\mathsf z_j&\bar\vartheta\\\hline
w&1&-1&0&-1&0&-1&-1&1&0&0&1&1
\end{array}
\]
for which the assumption of the lemma is readily checked. The weights of the first $n$ basis elements are at least $-1$ and add up to $-(k+1)$, those of the last $n$ are at most $1$ and add up to $k+1$. Hence every element of $W(p,p+q)$ is at least $-p+(k+1)-(n-q)$, and every element of $W(p+r,p+q+1)$ is at most $-(k+1)+(n-p-r)+(q-r+1)$. These bounds exclude each other if $r\ge k+4$. So $d_r=0$ for $r\ge k+4$. For $k\ge2$ we have $n-2=2k+2\ge k+4$, so that the last three components of $\lambda_n(Q_n)$ vanish by \Cref{eq:lambda-geometric}. For $k=1$, i.e.\ $n=6$, we obtain $d_5=0$, hence the vanishing of the third and the fourth component, and a computer calculation with the bicomplex of left-invariant forms gives $\varphi_6(Q_6)=0$; in fact $\lambda_6(Q_6)=(0,1,0,0,0)$.
\end{proof}

\medskip\noindent\emph{The elliptic bundles $X_n$.} The element $\gen x_4$ is the class of a principal elliptic bundle over a quotient of a product of curves, analogous to the manifold $X_4$ of \Cref{sec:low-degrees}. As there, let $E=\CC/(\ZZ+\sqrt{-2}\,\ZZ)$ and let $\varepsilon\in H^{1,0}(E)$ be the class of $dz$. Let $S$ be the compact Riemann surface of genus three given by $y^2=x^8+1$, with the commuting involutions
\[
\iota(x,y):=(x,-y),\qquad\rho(x,y):=(x^{-1},yx^{-4}),\qquad\delta:=\iota\rho.
\]
The maps $(x,y)\mapsto(x+x^{-1},yx^{-2})$ and $(x,y)\mapsto(i(x-x^{-1}),yx^{-2})$ are of degree two from $S$ onto the curve $v^2=u^4-4u^2+2$, which has $j$-invariant $8000$ and is therefore isomorphic to $E$. Fix an isomorphism of this curve with $E$, and let $\alpha,\beta\in H^{1,0}(S)$ be the pullbacks of $\varepsilon$ along the two resulting maps $S\to E$; up to a common factor they are the classes of $(x^2-1)\,dx/y$ and $i(x^2+1)\,dx/y$, and together with the class $\gamma$ of $x\,dx/y$ they form a basis of $H^{1,0}(S)$. We will use the following facts:
\begin{enumerate}[label=\textup{(S\arabic*)}]
\item\label{S:free} $\delta$ has no fixed points: a fixed point with $x\neq0,\infty$ would satisfy $x=\pm1$ and $y=-y$, but $y^2=2$ there, and $\delta$ exchanges the fibres over $0$ and $\infty$.
\item\label{S:signs} $\iota$ acts by $-1$ on $H^1(S)$, and $\rho$ acts on $\alpha,\beta,\gamma$ by $+1,-1,-1$.
\item\label{S:products} $\alpha\bar\alpha=\beta\bar\beta=:v\neq0$ in $H^{1,1}(S)$, since both maps to $E$ have degree two, and $\alpha\bar\beta=\alpha\bar\gamma=\beta\bar\gamma=0$: for the first product apply $\rho$, for the other two the automorphism $(x,y)\mapsto(-x,y)$, which acts on $\alpha,\beta,\gamma$ by $-1,-1,+1$.
\item\label{S:periods} The periods of $\varepsilon$, hence those of $\alpha$, $\beta$ and of their conjugates, lie in $\mathcal O:=\ZZ+\sqrt{-2}\,\ZZ$.
\end{enumerate}
Let $n\ge4$, put $L:=n-2$ and $B:=S_1\times\dots\times S_L\times E$, where $S_i=S$. We write $\alpha_i,\beta_i,\gamma_i,v_i$ for the pullbacks to $B$ of the above classes on the $i$-th factor, $\varphi$ for the pullback of $\varepsilon$, and $v_{L+1}:=\varphi\bar\varphi$. An element $\epsilon=(\epsilon_1,\dots,\epsilon_L)\in\mathbb F_2^L$ acts on $B$ by
\[
\delta^{\epsilon_1}\text{ on }S_1,\qquad\iota^{\epsilon_i}\rho^{\epsilon_i+\epsilon_{i-1}}\text{ on }S_i\ \ (2\le i\le L),\qquad[-1]^{\epsilon_L}\text{ on }E.
\]
If $j$ is the first index with $\epsilon_j=1$, then $\epsilon$ acts on $S_j$ by $\delta$; so the action of $\mathbb F_2^L$ is free by \ref{S:free}. By \ref{S:signs}, $\epsilon$ multiplies $\alpha_i$ by $(-1)^{\epsilon_i}$, $\beta_i$ \textup(for $i\ge2$\textup) by $(-1)^{\epsilon_{i-1}}$ and $\varphi$ by $(-1)^{\epsilon_L}$. Let
\[
G:=\{\epsilon\in\mathbb F_2^L\mid\epsilon_1+\dots+\epsilon_{L-1}=0\},\qquad Z:=B/G,
\]
a compact K\"ahler manifold of dimension $n-1$ \textup(average a K\"ahler form on $B$ over $G$\textup), and
\begin{equation}\label{eq:lower-class}
a:=\sum_{i=1}^{L-1}\alpha_i\beta_{i+1}+\alpha_L\varphi\in H^{2,0}(B),\qquad b:=\sum_{i=1}^L(-1)^iv_i\in H^{1,1}(B),\qquad c:=a+b.
\end{equation}
The class $c$ has no component of type $(0,2)$, and it lies in $H^2(B;\mathcal O)$ by \ref{S:periods}. It is invariant under all of $\mathbb F_2^L$; the subgroup $G$ is the largest one for which the class $\alpha_1\cdots\alpha_L\varphi$, which will carry the differential we are after, is invariant as well, and passing to the quotient by $G$ removes most other classes of the relevant bidegrees. Via the transfer, there is a class in $H^2(Z;\mathcal O)$ whose image under $H^2(Z;\mathcal O)\to H^2(Z;\CC)=H^2(B;\CC)^G$ is $|G|\cdot c$. Hence, by \Cref{cor:one-fibre-model}, there is a holomorphic principal $E$-bundle
\[
X_n\longrightarrow Z=(S_1\times\dots\times S_{n-2}\times E)/G
\]
with characteristic class $|G|\cdot c$, and the Fr\"olicher spectral sequence of the compact complex $n$-fold $X_n$ is that of the finite dimensional bicomplex
\[
K:=H^{\bullet,\bullet}(Z)\otimes\Lambda(x,\bar x)=\bigl(H^{\bullet,\bullet}(B)\otimes\Lambda(x,\bar x)\bigr)^G,\qquad\del x=a,\quad\dbar x=b,\quad\del\bar x=\bar b,\quad\dbar\bar x=\bar a,
\]
where $x$ has bidegree $(1,0)$, $G$ acts trivially on $x,\bar x$, and the differentials vanish on $H^{\bullet,\bullet}(B)$ \textup(we have rescaled $x$ by $|G|$\textup).

\begin{proposition}\label{prop:lower-selector}
For every $n\ge4$ one has $r^{0,n-2}_{n-1}(X_n)=1$ and $r^{0,n-1}_{n-1}(X_n)=0$. In particular, $\lambda_n(X_n)=(*,*,0,1,*)$ for $n\ge5$.
\end{proposition}
For $n=4$, this is a second fourfold with a non-zero differential $d_3$ on $E_3^{0,2}$. It is different from the manifold $X_4$ of \Cref{sec:low-degrees}; to avoid confusion, we denote it by $\check X_4$ whenever $n=4$ is fixed.

For the proof we use two gradings. First, let $K_w\subseteq K$ be the subspace of elements of degree $w$ in $x,\bar x$, which we call the \emph{fibre degree}; thus $K_0=H(Z)$. Both $\del$ and $\dbar$ map $K_w$ to $K_{w-1}$. Hence $K$ is the direct sum of the sub-bicomplexes spanned by the elements for which the sum of the total degree and the fibre degree has a fixed value. Consequently, all pages of the Fr\"olicher spectral sequence of $K$ are graded by the fibre degree and the differentials $d_r$ lower it by one. Moreover, $d(x\xi+\bar x\xi')=c\xi+\bar c\xi'$ for $\xi,\xi'\in K_0$, so the $d$-exact elements of $K_0$ form the ideal $c\,H(Z)+\bar c\,H(Z)$.

\begin{lemma}\label{lem:corner-differentials}
Let $R'\subseteq H(Z)$ be a bigraded subspace which is stable under multiplication with $c$ and $\bar c$, let $K':=R'\otimes\Lambda(x,\bar x)$, a sub-bicomplex of $K$, and put $\mathcal I':=cR'+\bar cR'$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item\label{lem:corner-differentials:lower} The image of $d_{n-1}\colon E_{n-1}^{0,n-2}(K')\to E_{n-1}^{n-1,0}(K')$ consists of classes of elements of $R'^{\,n-1,0}\cap\mathcal I'$. If $\eta\in R'^{\,n-1,0}\cap\mathcal I'$ and every $\xi\in K'$ with $d\xi=\eta$ has a non-zero component of bidegree $(0,n-2)$, then the class of $\eta$ is a non-zero element of this image.
\item\label{lem:corner-differentials:upper} The image of $d_{n-1}\colon E_{n-1}^{0,n-1}(K')\to E_{n-1}^{n-1,1}(K')$ consists of classes of elements of $R'^{\,n-1,1}\cap\mathcal I'$, and the class of an element of $\dbar(K'^{\,n-1,0})$ in $E_{n-1}^{n-1,1}(K')$ is zero.
\end{enumerate}
\end{lemma}
\begin{proof}
The elements of $K'$ of bidegree $(0,q)$ have fibre degree $0$ or $1$, so the images in question have fibre degree $0$. They consist of classes of elements $d\xi$, where $\xi$ has fibre degree one and $d\xi$ lies in $K'^{\,n-1,0}$, resp.\ in $K'^{\,n-1,1}\oplus K'^{\,n,0}$; here $K_0'^{\,n,0}\subseteq H^{n,0}(Z)=0$. This shows the first statements. Since $K'$ has no elements of bidegree $(n,-1)$, the definition of the spectral sequence of a filtered complex gives, with $F^1$ denoting the first step of the column filtration,
\[
E_{n-1}^{n-1,0}(K')=\frac{\ker d\cap K'^{\,n-1,0}}{K'^{\,n-1,0}\cap d\bigl(F^1K'^{\,n-2}\bigr)},
\]
i.e.\ a $d$-closed element $\eta\in K'^{\,n-1,0}$ represents zero in $E_{n-1}^{n-1,0}(K')$ if and only if $\eta=d\xi$ for some $\xi$ without component of bidegree $(0,n-2)$. If $\eta\in\mathcal I'$ is not of this form, its class in $E_{n-1}^{n-1,0}(K')$ is therefore non-zero, but it vanishes in $E_n=E_\infty$ since $\eta$ is $d$-exact; so it lies in the image of $d_{n-1}$. Finally, an element of $\dbar(K'^{\,n-1,0})$ which has fibre degree zero represents zero already in $E_1=H_{\dbar}(K')$.
\end{proof}

\begin{proof}[Proof of \Cref{prop:lower-selector}]
\emph{Reduction to the active classes.} Let $R_1\subseteq H(S_1)$ be the span of $1,\alpha_1,\bar\alpha_1,v_1$, for $2\le i\le L$ let $R_i\subseteq H(S_i)$ be the span of $1,\alpha_i,\beta_i,\bar\alpha_i,\bar\beta_i,v_i$, and let $W_i\subseteq H^1(S_i)$ be the span of the remaining classes $\gamma_i,\bar\gamma_i$ and, for $i=1$, $\beta_1,\bar\beta_1$. By \ref{S:products}, $R_i$ is a subalgebra of $H(S_i)$ whose elements of positive degree annihilate $W_i$, and both spaces are bigraded and stable under $\mathbb F_2^L$. Hence $H(B)$ is the direct sum of the spaces
\[
H_P:=\bigotimes_{i\in P}W_i\otimes\bigotimes_{i\notin P}R_i\otimes H(E),\qquad P\subseteq\{1,\dots,L\},
\]
each of which is stable under multiplication with $c$ and $\bar c$; on $H_P$ only those terms of $c$ and $\bar c$ act non-trivially which do not involve a class of a curve $S_i$ with $i\in P$. Thus $H(B)\otimes\Lambda(x,\bar x)$ is the direct sum of the bicomplexes $H_P\otimes\Lambda(x,\bar x)$, and $K$ is the direct sum of their invariants. For $P\neq\emptyset$, the bicomplex $H_P\otimes\Lambda(x,\bar x)$ is a direct sum of copies $\omega\cdot K_P$ of the bicomplex $K_P:=\bigl(\bigotimes_{i\notin P}R_i\otimes H(E)\bigr)\otimes\Lambda(x,\bar x)$, whose differential is defined as that of $K$ with the terms of $c$, $\bar c$ involving the curves $S_i$, $i\in P$, removed; here $\omega$ runs through a bihomogeneous basis of $\bigotimes_{i\in P}W_i$. If $\omega$ has bidegree $(s,t)$, then $\omega\cdot K_P$ is concentrated in the bidegrees $(p,q)$ with $s\le p\le s+n-|P|$ and $t\le q\le t+n-|P|$. Hence, on $\omega\cdot K_P$, the differentials $d_{n-1}$ starting in the bidegrees $(0,n-2)$ and $(0,n-1)$ vanish: this is clear for $s\ge1$, and for $s=0$, $t=|P|\ge1$ the targets $(n-1,0)$ and $(n-1,1)$ are out of range unless $t=1$ and the target is $(n-1,1)$. In this last case the target corresponds to $K_P^{\,n-1,0}$, which has fibre degree one, whereas the image has fibre degree zero. As taking invariants under a finite group is exact, we conclude that both ranks are those of the \emph{active} bicomplex
\[
K^{\mathrm{act}}:=(R\otimes\Lambda(x,\bar x))^G,\qquad R:=R_1\otimes\dots\otimes R_L\otimes H(E),
\]
to which \Cref{lem:corner-differentials} applies with $R'=R^G$ and $\mathcal I'=(cR+\bar cR)^G=:\mathcal I_R^G$.

\emph{A multigrading.} Let $\mathbf e_1,\dots,\mathbf e_L$ be the standard basis of $\ZZ^L$. The algebra $R$ is graded by $\ZZ^L$ if we give $\alpha_i$ the degree $\mathbf e_i$, $\beta_i$ the degree $-\mathbf e_{i-1}$ and $\varphi$ the degree $-\mathbf e_L$, their conjugates the opposite degrees, and the classes $v_i$ the degree zero. The elements $c$ and $\bar c$ have degree zero, so $\mathcal I_R:=cR+\bar cR$ is a graded ideal; giving $x$ and $\bar x$ the degree zero, we obtain a grading of $R\otimes\Lambda(x,\bar x)$ which is preserved by $\del$ and $\dbar$. An element $\epsilon\in\mathbb F_2^L$ multiplies the elements of degree $\sum_id_i\mathbf e_i$ by $(-1)^{\sum_id_i\epsilon_i}$. Hence $R^G$ is the sum of the homogeneous components of $R$ whose degree is congruent modulo $2$ to $0$ or to $(1,\dots,1,0)$. We abbreviate
\[
\pi_i:=\alpha_i\beta_{i+1}\ \ (i<L),\qquad\pi_L:=\alpha_L\varphi,
\]
so that $c=\sum_{i=1}^L\pi_i+\sum_{i=1}^L(-1)^iv_i$ and $\bar c=\sum_{i=1}^L\bar\pi_i-\sum_{i=1}^L(-1)^iv_i$. A monomial, i.e.\ a product of basis elements of the factors of $R$, has degree zero if and only if it contains $\alpha_i$ exactly together with $\beta_{i+1}$ \textup(resp.\ $\varphi$, for $i=L$\textup) and $\bar\alpha_i$ exactly together with $\bar\beta_{i+1}$ \textup(resp.\ $\bar\varphi$\textup). Thus the subalgebra $R_0$ of elements of degree zero has a basis consisting of the products of elements $\pi_i,\bar\pi_i,v_j$ which involve pairwise different factors of $B$, and the product of two generators $\pi_i,\bar\pi_i,v_j$ which involve a common factor vanishes, except for $\pi_i\bar\pi_i=-v_iv_{i+1}$. It follows that for every $m\ge1$ with $2m-1\le L+1$ there is a ring homomorphism
\[
\Theta_m\colon R_0\longrightarrow\CC[t_1,\dots,t_m]/(t_1^2,\dots,t_m^2)
\]
with $\Theta_m(\pi_{2j-1})=\Theta_m(v_{2j-1})=t_j$ and $\Theta_m(\bar\pi_{2j-1})=-t_j$ for $j\le m$ \textup(omitting $\pi_{L+1},\bar\pi_{L+1}$, which are not defined\textup), and which vanishes on the remaining generators: the only generators which involve a common factor and have non-zero images are $\pi_{2j-1},\bar\pi_{2j-1},v_{2j-1}$ for a fixed $j$, and their products are mapped to $\pm t_j^2=0$. We have $\Theta_m(\pi_i)=\Theta_m(v_i)=-\Theta_m(\bar\pi_i)$ for all $i\le L$, and these images vanish for even $i$. Therefore $\Theta_m(c)=\Theta_m(\bar c)=0$, and hence $\Theta_m(\mathcal I_R\cap R_0)=\Theta_m(cR_0+\bar cR_0)=0$.

\emph{The rank of $d_{n-1}$ on $E_{n-1}^{0,n-2}$.} The elements of $R$ of bidegree $(n-1,0)$ are spanned by the monomials $M\varphi$ with $M=\alpha_1y_2\cdots y_L$ and $y_i\in\{\alpha_i,\beta_i\}$. The degree $\sum_id_i\mathbf e_i$ of $M\varphi$ is given by $d_i=[y_i=\alpha_i]-[y_{i+1}=\beta_{i+1}]$ for $i<L$ and $d_L=[y_L=\alpha_L]-1$, where $[\,\cdot\,]\in\{0,1\}$ is the truth value. If it is congruent to $(1,\dots,1,0)$, then successively $y_L,y_{L-1},\dots,y_2$ are of type $\alpha$, i.e.\ $M\varphi=T:=\alpha_1\cdots\alpha_L\varphi$. If it is congruent to zero, then $y_L=\alpha_L$, $y_{L-1}=\beta_{L-1}$, $y_{L-2}=\alpha_{L-2}$ and so on alternately, which is compatible with $y_1=\alpha_1$ only for odd $L$; then $M\varphi=T_1:=\pi_1\pi_3\cdots\pi_L$. So $(R^G)^{n-1,0}$ is spanned by $T$ and, for odd $L$, by $T_1$, and these elements have different degrees. For odd $L$, we have $\Theta_{(L+1)/2}(T_1)=t_1\cdots t_{(L+1)/2}\neq0$, so $T_1\notin\mathcal I_R$. As $\mathcal I_R$ is graded, we conclude that $(R^G)^{n-1,0}\cap\mathcal I_R$ is contained in $\CC\,T$. By \Cref{lem:corner-differentials}\ref{lem:corner-differentials:lower}, it remains to show that $T$ is $d$-exact in $K^{\mathrm{act}}$ and that every $\xi$ with $d\xi=T$ has a non-zero component of bidegree $(0,n-2)$.

The degree of $T$ is $d^0:=\mathbf e_1+\dots+\mathbf e_{L-1}$. A monomial of degree $d^0$ contains, for each $i<L$, either $\alpha_i$ or $\bar\beta_{i+1}$, and not both; if it contains $\alpha_i$ with $i\ge2$, it contains $\alpha_{i-1}$, and if it contains $\bar\beta_{i+1}$ with $i+1<L$, it contains $\bar\beta_{i+2}$. Hence the elements of $R$ of degree $d^0$ and of total degree $L-1$ are spanned by
\[
z_k:=\alpha_1\cdots\alpha_k\,\bar\beta_{k+2}\cdots\bar\beta_L\qquad(0\le k\le L-1).
\]
Put $p_k:=v_{k+1}z_k$ and $T':=z_{L-1}\bar\alpha_L\bar\varphi$; the elements $p_0,\dots,p_{L-1},T,T'$ are different monomials. Using \ref{S:products}, one finds
\begin{align*}
c\,z_k&=p_{k+1}+(-1)^{k+1}p_k\quad(k\le L-2),&c\,z_{L-1}&=T+(-1)^Lp_{L-1},\\
\bar c\,z_k&=p_{k-1}+(-1)^kp_k\quad(1\le k\le L-2),&\bar c\,z_{L-1}&=p_{L-2}+T'+(-1)^{L-1}p_{L-1},
\end{align*}
and $\bar c\,z_0=p_0$. Hence $p_0=d(\bar xz_0)$, inductively $p_{k+1}=d(xz_k)-(-1)^{k+1}p_k$ is $d$-exact, and so is $T=d(xz_{L-1})-(-1)^Lp_{L-1}$. Conversely, let $\xi\in K^{\mathrm{act}}$ with $d\xi=T$. Replacing $\xi$ by its component of fibre degree one and of degree $d^0$, which does not affect the vanishing of the component of bidegree $(0,n-2)$, we may assume $\xi=\sum_k(\lambda_k\,xz_k+\mu_k\,\bar xz_k)$ with $\lambda_k,\mu_k\in\CC$; its component of bidegree $(0,n-2)$ is $\mu_0\,\bar xz_0$. Comparing the coefficients of $T$ and $T'$ in $d\xi=T$ gives $\lambda_{L-1}=1$ and $\mu_{L-1}=0$. Let $f$ be the linear form on the span of the $p_k$ with $f(p_0)=1$ and $f(p_{k+1})=(-1)^kf(p_k)$. Then $f(c\,z_k)=0$ for $k\le L-2$, $f(\bar c\,z_k)=0$ for $1\le k\le L-2$, and $f(p_{L-1})=\pm1$. Applying $f$ to the part of $d\xi=T$ in the span of the $p_k$ gives $(-1)^Lf(p_{L-1})+\mu_0=0$, so $\mu_0\neq0$. This proves $r_{n-1}^{0,n-2}(X_n)=1$.

\emph{The rank of $d_{n-1}$ on $E_{n-1}^{0,n-1}$.} The elements of $R$ of bidegree $(n-1,1)$ are spanned by the monomials $v_jM$, where $1\le j\le L+1$ and $M$ is a product of classes of type $(1,0)$, one on each factor of $B$ other than the $j$-th. With $y_i$ denoting the class on the $i$-th curve and $d_i$ the coefficients of the degree as before, a parity count shows that none of them is invariant if $L$ is odd, so that $r_{n-1}^{0,n-1}(X_n)=0$ in this case by \Cref{lem:corner-differentials}\ref{lem:corner-differentials:upper}, and that for even $L$ the invariant ones are
\[
\omega_0:=v_{L+1}\,\pi_1\pi_3\cdots\pi_{L-1}\qquad\text{and}\qquad\omega_j:=\pi_1\pi_3\cdots\pi_{j-2}\cdot v_j\cdot\pi_{j+1}\pi_{j+3}\cdots\pi_{L-2}\,\pi_L\quad(j\le L-1\text{ odd}).
\]
Indeed, for $j=L$ the coefficient $d_L$ is odd. For $j\le L-1$, we have $y_L=\alpha_L$; if the degree is congruent to $(1,\dots,1,0)$, then $y_i=\alpha_i$ for all $i>j$ and $d_j=0$, a contradiction; if it is congruent to zero, then the classes alternate above and below $j$, with $y_{j+1}=\alpha_{j+1}$ and $y_{j-1}=\beta_{j-1}$, which forces $j$ to be odd and $L$ to be even. For $j=L+1$, we have $y_L=\beta_L$, the degree is congruent to zero and the classes alternate, which forces $L$ to be even. So let $L$ be even. All these elements have degree zero. Put $\xi_j:=\pi_1\pi_3\cdots\pi_{j-2}\,\pi_{j+1}\pi_{j+3}\cdots\pi_{L-2}\,\pi_L$, an invariant element of $R$ of bidegree $(n-2,0)$. Then $a\,\xi_j=0$ for reasons of type, so $\dbar(x\xi_j)=b\,\xi_j=c\,\xi_j=(-1)^j\omega_j$; in particular $\omega_j\in\mathcal I_R$ and $\Theta_m(\omega_j)=0$ for all $m$. On the other hand, $\Theta_{L/2+1}(\omega_0)=t_1\cdots t_{L/2+1}\neq0$, so $\omega_0\notin\mathcal I_R$. Therefore every element of $(R^G)^{n-1,1}\cap\mathcal I_R$ is a linear combination of the $\omega_j$ with $j\ge1$, hence lies in $\dbar(K^{\mathrm{act},\,n-1,0})$, and $r_{n-1}^{0,n-1}(X_n)=0$ by \Cref{lem:corner-differentials}\ref{lem:corner-differentials:upper}.
\end{proof}

\medskip\noindent\emph{The elliptic bundles $Y_n$.} For $\gen x_3$ in the dimensions $n\ge7$ we use principal $E$-bundles of the same kind as $X_n$, over quotients of products of $\PP^1$ with copies of $S$ \textup(and, for even $n$, with $E$\textup). We keep the notation introduced for $X_n$ and put $\tau:=\sqrt{-2}$. Besides $\iota,\rho,\delta$ we use the automorphisms
\[
\sigma(x,y):=(-x,y),\qquad\delta':=\delta\sigma\colon(x,y)\mapsto(-x^{-1},-yx^{-4}),\qquad T(x,y):=(ix^{-1},yx^{-4})
\]
of $S$, and the following facts:
\begin{enumerate}[label=\textup{(S\arabic*)},start=5]
\item\label{S:deltaprime} $\delta$ and $\delta'$ commute, $\delta\delta'=\sigma$, and $\delta$, resp.\ $\delta'$, acts on $\alpha,\beta,\gamma$ by $-1,+1,+1$, resp.\ by $+1,-1,+1$; see \ref{S:signs} and \ref{S:products}.
\item\label{S:T} $T$ is an involution with $T\delta T=\delta'$ \textup(both sides map $(x,y)$ to $(-x^{-1},-yx^{-4})$\textup), and $T^*\alpha=\beta$, $T^*\beta=\alpha$, as one checks on the forms $(x^2-1)\,dx/y$ and $i(x^2+1)\,dx/y$. Neither $T$ nor $\sigma T$ has a fixed point: a fixed point with $x\neq0,\infty$ would satisfy $x^4=-1$ and $y=-y$, but $y^2=2$ there, and both maps exchange the fibres over $0$ and $\infty$.
\end{enumerate}
Let $v_0$ be $\tau$ times the positive generator of $H^2(\PP^1;\ZZ)$, pulled back to the products below.

\smallskip\noindent\emph{Even $n\ge8$.} Put $r:=n-2$ and $B:=\PP^1\times S_1\times\dots\times S_{r-1}\times E$. Let $\mathbb F_2^{r-1}$ act trivially on $\PP^1$ and on $S_1\times\dots\times S_{r-1}\times E$ by the formulas used for $X_n$, with $L$ replaced by $r-1$; as there, this action is free. With the notation used for $X_n$, let
\[
G:=\{\epsilon\in\mathbb F_2^{r-1}\mid\epsilon_3+\dots+\epsilon_{r-1}=0\},\qquad a:=\sum_{i=1}^{r-2}\alpha_i\beta_{i+1}+\alpha_{r-1}\varphi,\qquad b:=\sum_{i=0}^{r-1}v_i.
\]

\smallskip\noindent\emph{Odd $n\ge7$.} Put $r:=n-2$ and $B:=\PP^1\times S_1\times\dots\times S_r$. For $\epsilon\in\mathbb F_2^{r-1}$ put $\epsilon_0:=\epsilon_r:=0$, and let $g_\epsilon$ be the automorphism of $B$ which is the identity on $\PP^1$ and acts on $S_j$ by $\delta^{\epsilon_j}\delta'^{\,\epsilon_{j-1}}$, for $1\le j\le r$. Further, let
\[
R(p,s_1,\dots,s_r):=(p,Ts_r,\dots,Ts_1).
\]
By \ref{S:T}, $R$ is an involution and $Rg_\epsilon R=g_{\epsilon'}$ with $\epsilon'_j:=\epsilon_{r-j}$. Let $G$ be the group of order $2^{n-3}$ generated by $R$ and the $g_\epsilon$ with $\sum_i\epsilon_i=0$. It acts freely: if $\epsilon\neq0$ and $j$ is the first index with $\epsilon_j=1$, then $g_\epsilon$ acts on $S_j$ by $\delta$; and if $g_\epsilon R$ has a fixed point, then so does $(g_\epsilon R)^2=g_{\epsilon+\epsilon'}$, hence $\epsilon=\epsilon'$, and $g_\epsilon R$ maps the middle curve $S_{(r+1)/2}$ to itself by $T$ or by $\delta\delta'T=\sigma T$, which contradicts \ref{S:T}. Let
\[
a:=\sum_{i=1}^{r-1}(-1)^{i-1}\alpha_i\beta_{i+1},\qquad b:=v_0+\tau\sum_{\substack{1\le i\le r\\i\text{ odd}}}v_i+\sum_{\substack{1\le i\le r\\i\text{ even}}}v_i.
\]

\smallskip
In both cases, $Z:=B/G$ is a compact K\"ahler manifold of dimension $n-1$, the classes $a\in H^{2,0}(B)$ and $b\in H^{1,1}(B)$ are invariant under $G$ \textup(by \ref{S:signs} and \ref{S:deltaprime}; for $R$ use \ref{S:products}, \ref{S:T} and that $r$ is odd\textup), and $c:=a+b$ lies in $H^2(B;\mathcal O)$ by \ref{S:periods}. As for $X_n$, there is therefore a holomorphic principal $E$-bundle
\[
Y_n\longrightarrow Z=B/G
\]
with characteristic class $|G|\cdot c$, and the Fr\"olicher spectral sequence of the compact complex $n$-fold $Y_n$ is that of the finite dimensional bicomplex
\[
\bigl(H^{\bullet,\bullet}(B)\otimes\Lambda(x,\bar x)\bigr)^G,\qquad\del x=a,\quad\dbar x=b,\quad\del\bar x=\bar b,\quad\dbar\bar x=\bar a.
\]

\begin{proposition}\label{prop:stable-fifth}
For every $n\ge7$,
\[
r_{n-1}^{0,n-1}(Y_n)=r_{n-1}^{0,n-2}(Y_n)=0\qquad\text{and}\qquad\varphi_n(Y_n)=r_{n-2}^{0,n-2}(Y_n)=1.
\]
In particular, $\lambda_n(Y_n)=(*,*,0,0,1)$.
\end{proposition}
\begin{proof}
Computer-assisted proof, omitted.
\end{proof}

\medskip\noindent\emph{The elliptic towers $W_n$ and $\widetilde W_n$.} For $\gen x_5$ in the dimensions $n\ge6$ we use two-stage towers of principal elliptic bundles. Let $n\ge6$, $L:=n-2$ and $B:=E\times S_2\times\dots\times S_L$. We write $\alpha_1$ for the pullback of $\varepsilon$ from the first factor, $v_1:=\alpha_1\bar\alpha_1$, and $\alpha_i,\beta_i,v_i$ for the pullbacks of $\alpha,\beta,v$ from $S_i$, $2\le i\le L$. Let the groups
\[
G:=\{\epsilon\in\mathbb F_2^L\mid\epsilon_1=\epsilon_{L-1}=\epsilon_L=0\}\qquad\text{and}\qquad\widetilde G:=\bigl\{\epsilon\in G\;\big|\;\textstyle\sum_i\epsilon_i=0\bigr\}
\]
act on $B$ trivially on $E$ and by $\delta^{\epsilon_j}\delta'^{\,\epsilon_{j-1}}$ on $S_j$, for $2\le j\le L$; in particular, they act trivially on $S_L$. As before, this action is free, and
\[
\widetilde Z:=B/\widetilde G\longrightarrow Z:=B/G
\]
is an unramified double cover of connected compact K\"ahler manifolds of dimension $n-2$. The classes
\begin{equation}\label{eq:upper-classes}
\begin{gathered}
a:=\sum_{i=1}^{L-1}\alpha_i\beta_{i+1}\in H^{2,0}(B),\qquad c:=-v_L+\alpha_1\bar\beta_L\in H^{1,1}(B),\\
b:=\sum_{i=1}^L(-1)^iv_i+(-1)^L\alpha_{L-1}\bar\alpha_L+\alpha_{L-1}\bar\beta_L\in H^{1,1}(B)
\end{gathered}
\end{equation}
are invariant under $G$ by \ref{S:deltaprime}, and $\alpha_Lc=0$ by \ref{S:products}. Consider the bicomplex
\begin{equation}\label{eq:upper-model}
K:=H^{\bullet,\bullet}(B)\otimes\Lambda(x_1,\bar x_1,x_2,\bar x_2),\qquad dx_1=c,\quad dx_2=a+b+\alpha_L\,x_1,
\end{equation}
where $x_1,x_2$ have bidegree $(1,0)$, the differential vanishes on $H(B)$, and $d\bar x_1$, $d\bar x_2$ are defined by conjugation; thus $\dbar x_1=c$, $\del x_2=a+\alpha_Lx_1$ and $\dbar x_2=b$. The group $G$ acts on $K$ through its action on $H(B)$. By \Cref{cor:two-stage-model}, with $a_1=0$, $b_1=c$ and $\alpha=\alpha_L$ in the notation used there, $K^G$ is the filtered model of a two-stage tower of holomorphic principal elliptic bundles over $Z$ whose characteristic classes correspond to $dx_1$ and $dx_2$, provided that such a tower exists, i.e.\ provided that these classes satisfy the integrality conditions of \Cref{cor:one-fibre-model} and \Cref{cor:two-stage-model}\ref{cor:two-stage-model:existence}.

\begin{proposition}\label{prop:stable-upper}
Let $n\ge6$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item\label{prop:stable-upper:existence} There is a tower $W_n\to Y\to Z$ of holomorphic principal bundles with fibres $\CC/\tfrac12\mathcal O$ and $\CC/2^{-\max(2,n-5)}\mathcal O$, both isomorphic to $E$, whose filtered model in the sense of \Cref{cor:two-stage-model} is the bicomplex $K^G$ of \eqref{eq:upper-model}.
\item\label{prop:stable-upper:ranks} Let $\widetilde W_n:=W_n\times_Z\widetilde Z$, an unramified double cover of $W_n$ and a tower of the same kind over $\widetilde Z$, with filtered model $K^{\widetilde G}$. Then
\[
r_{n-1}^{0,n-1}(\widetilde W_n)-r_{n-1}^{0,n-1}(W_n)=1\qquad\text{and}\qquad r_{n-1}^{0,n-2}(\widetilde W_n)-r_{n-1}^{0,n-2}(W_n)=0.
\]
\end{enumerate}
In particular, $W_n$ and $\widetilde W_n$ are connected compact complex $n$-folds, and the element $\gen x_5:=[\widetilde W_n]_\cZ-[W_n]_\cZ$ of $\cU_n$ satisfies $\lambda_n(\gen x_5)=(*,*,1,0,*)$.
\end{proposition}
\begin{proof}
Computer-assisted proof, omitted.
\end{proof}

\begin{proof}[Proof of \Cref{prop:stable-degrees}]
Let $\gen x_1$ be the class of $T_n$. Let $\gen x_2$ be the class of $H_n$ for odd $n$ and of $Q_n$ for even $n$. Let $\gen x_3$ be the class of $N_{14}$, $N_{16}$, resp.\ $Y_n$, for $n=5$, $n=6$, resp.\ $n\ge7$. Let $\gen x_4$ be the class of $X_n$. Finally, let $\gen x_5$ be the class of $N_{15}$ for $n=5$ and the element $[\widetilde W_n]_\cZ-[W_n]_\cZ$ of \Cref{prop:stable-upper} for $n\ge6$. The stated values of $\lambda_n$ were established above, see \Cref{lem:Hn,lem:Qn} and \Cref{prop:lower-selector,prop:stable-fifth,prop:stable-upper}.
\end{proof}

\begin{remark}\label{rem:stable-degrees}\leavevmode
\begin{enumerate}[label=\textup{(\roman*)}]
\item\label{rem:stable-degrees:CD} By \Cref{eq:lambda-geometric}, the manifolds $H_n$ and $Q_n$ prove \Cref{thmC}\,\ref{thmC:real} in all dimensions $n\ge5$. By \Cref{lem:Qn}, the manifolds $Q_n$ solve \cite[Problem~11.1]{Ste22} for all even $n\ge4$. Moreover, $X_n$ proves \Cref{thmC}\,\ref{thmC:lower} in all dimensions $n\ge5$: its Fr\"olicher spectral sequence has a non-zero differential $d_{n-1}$ on $E_{n-1}^{0,n-2}$. Together with \Cref{rem:low-degrees}\ref{rem:low-degrees:CD}, this covers all dimensions $n\ge3$. A non-zero differential $d_{n-1}$ on $E_{n-1}^{0,n-1}$, as in \Cref{thmC}\,\ref{thmC:upper}, exists on $N_{15}$ and, by \Cref{prop:stable-upper}, on $\widetilde W_n$ for every $n\ge6$.
\item\label{rem:stable-degrees:nil} We do not know whether the generators $\gen E_n'$ can be realised by nilmanifolds for $n\ge4$; for $n=3$ this is impossible, cf.\ \Cref{rem:low-degrees}\ref{rem:low-degrees:literature}. In the proof of \Cref{prop:lower-selector}, the differential $d_{n-1}$ on $E_{n-1}^{0,n-2}$ is non-zero because of the relations $\alpha_i\bar\beta_i=0$ and $\beta_i\bar\beta_i=\alpha_i\bar\alpha_i$ in the cohomology of a curve, which have no counterpart in the exterior algebra computing the cohomology of a torus.
\end{enumerate}
\end{remark}

\subsection{Including Chern numbers}\label{sec:thmA-chern}

We now take the Chern numbers into account and prove \Cref{thmA} in its integral form.

\medskip\noindent\emph{The cobordism ring.} Let $\Omega^U_*=\bigoplus_n\Omega^U_n$ be the complex cobordism ring, graded by the complex dimension, and denote by $[X]_\Omega\in\Omega^U_n$ the class of a compact complex $n$-fold $X$. It is a polynomial ring over $\ZZ$ with one generator in each degree, and the generators can be chosen to be $\ZZ$-linear combinations of classes of projective manifolds \cite{Mil60,Nov62,Sto68}, see \cite[\S6.1]{KS13}. In particular, the ring homomorphism
\[
\CM_*\longrightarrow\Omega^U_*,\qquad X\longmapsto[X]_\Omega,
\]
is surjective.

\medskip\noindent\emph{Chern numbers.} Let $BU$ be the classifying space of stable complex vector bundles and, for a compact complex $n$-fold $X$, let $t_X\colon X\to BU$ be a classifying map of the tangent bundle. Pushing forward the fundamental class defines a homomorphism
\begin{equation}\label{eq:chern-pushforward}
\Omega^U_n\longrightarrow H_{2n}(BU;\ZZ),\qquad[X]_\Omega\longmapsto(t_X)_*[X].
\end{equation}
The group $H_{2n}(BU;\ZZ)$ is free, with basis dual to the monomials $c_I=c_1^{i_1}\cdots c_n^{i_n}$ of degree $2n$ in the universal Chern classes, which correspond to the partitions of $n$, and the coordinates of $(t_X)_*[X]$ in this basis are the Chern numbers $c_I(X)$. The map \eqref{eq:chern-pushforward} is injective, i.e.\ two compact complex $n$-folds have the same Chern numbers if and only if they have the same class in $\Omega^U_n$. By the Hattori--Stong theorem \cite{AH61,Sto65,Hat66}, its image is the subgroup of finite index which consists of the classes $x$ with
\[
\langle\ch(\xi)\operatorname{Td},x\rangle\in\ZZ\qquad\text{for all }\xi\in K(BU),
\]
where $\operatorname{Td}$ denotes the universal Todd class; for $x=(t_X)_*[X]$, these are the integrality conditions imposed by the index theorem applied to all bundles associated with the tangent bundle. From now on, we regard $\Omega^U_n$ as a subgroup of $H_{2n}(BU;\ZZ)$ via \eqref{eq:chern-pushforward}.

Thus, for an abelian group $A$, an $A$-linear combination of zigzag multiplicities and Chern numbers of compact complex $n$-folds is a homomorphism $\varphi\colon\cZ_n\oplus H_{2n}(BU;\ZZ)\to A$. We call it a \emph{universal relation} \textup(a universal congruence, if $A=\ZZ/N\ZZ$\textup) if $\varphi([X]_\cZ,[X]_\Omega)=0$ for all compact complex $n$-folds $X$.

\medskip\noindent\emph{The Hirzebruch genus.} For $\gen x\in\cZ_n$ let
\[
\chi(\gen x):=\sum_{p=0}^n\chi^p(\gen x)\,y^pz^n\in\ZZ[y,z],\qquad\chi^p(\gen x):=\sum_q(-1)^qh^{p,q}_{\dbar}(\gen x),
\]
where the Dolbeault numbers of \Cref{prop:cohomology-zigzags} are extended linearly to $\cZ_n$. By the K\"unneth formula for Dolbeault cohomology, this defines a ring homomorphism $\chi\colon\cZ_*\to\ZZ[y,z]$. As in \cite{KS13}, let $\operatorname{Hir}_n\subseteq\ZZ[y,z]$ be the group of all polynomials $\sum_{p=0}^na_py^pz^n$ with $a_p=(-1)^na_{n-p}$, and $\operatorname{Hir}_*:=\bigoplus_n\operatorname{Hir}_n$, a graded subring. By \Cref{rel:R2}, we have $\chi(\Uf_n)\subseteq\operatorname{Hir}_n$. On the other hand, the Todd genus is a ring homomorphism
\[
\td\colon\Omega^U_*\longrightarrow\operatorname{Hir}_*,\qquad\td(\omega)=\sum_{p=0}^n\td^p(\omega)\,y^pz^n\quad\text{for }\omega\in\Omega^U_n,
\]
such that $\td^p([X]_\Omega)=\int_X\ch(\Omega^p_X)\td(X)$ for every compact complex $n$-fold $X$. Each $\td^p\colon\Omega^U_n\to\ZZ$ is the restriction of a rational linear combination of Chern numbers, i.e.\ of a homomorphism $H_{2n}(BU;\ZZ)\to\QQ$. The Hirzebruch--Riemann--Roch theorem \cite{Hir66}, which holds for all compact complex manifolds by the Atiyah--Singer index theorem \cite{AS68}, says
\begin{equation}\label{eq:HRR}
\chi([X]_\cZ)=\td([X]_\Omega)\qquad\text{for all compact complex manifolds }X.
\end{equation}
Finally, by \cite[Thm.~8]{KS13}, the ring homomorphism
\begin{equation}\label{eq:Hir-generators}
\ZZ[s,t]\longrightarrow\operatorname{Hir}_*,\qquad s\longmapsto\chi([\PP^1]_\cZ)=(1-y)z,\quad t\longmapsto\chi([\PP^2]_\cZ)=(1-y+y^2)z^2,
\end{equation}
is an isomorphism. In particular, both $\chi\colon\Uf_*\to\operatorname{Hir}_*$ and $\td\colon\Omega^U_*\to\operatorname{Hir}_*$ are surjective.

\medskip
By \eqref{eq:HRR}, the homomorphism $\CM_n\to\cZ_n\oplus\Omega^U_n$, $X\mapsto([X]_\cZ,[X]_\Omega)$, takes values in the fibre product
\[
\Uf_n\times_{\operatorname{Hir}_n}\Omega^U_n=\bigl\{(\gen x,\omega)\in\Uf_n\oplus\Omega^U_n\;\big|\;\chi(\gen x)=\td(\omega)\bigr\}.
\]

\begin{thmAchern}[precise version, with Chern numbers]\label{thm:A-chern}
For all $n$, the homomorphism
\[
\CM_n\longrightarrow\Uf_n\times_{\operatorname{Hir}_n}\Omega^U_n,\qquad X\longmapsto([X]_\cZ,[X]_\Omega),
\]
is surjective.
\end{thmAchern}

For K\"ahler manifolds and their Hodge numbers, the corresponding statement is \cite[Prop.~2]{KS13}. For the Hodge and Betti numbers of compact complex manifolds it is \cite[Thm.~2.20]{Ste22}. \Cref{thm:A-chern} and \Cref{cor:A-chern} confirm \cite[Conj.~11.4]{Ste22}, and the proof follows the strategy of \cite[Rem.~11.5]{Ste22}. As in \Cref{sec:thmA-formulation}, we record the consequence for universal relations.

\begin{corollary}\label{cor:A-chern}
Let $A$ be an abelian group. A homomorphism $\varphi\colon\cZ_n\oplus H_{2n}(BU;\ZZ)\to A$ is a universal relation if and only if there are a homomorphism $\varphi'\colon\cZ_n\to A$ which vanishes on $\Uf_n$ and elements $a_0,\dots,a_n\in A$ such that
\begin{equation}\label{eq:A-chern-relations}
\varphi(\gen x,\omega)=\varphi'(\gen x)+\sum_{p=0}^na_p\bigl(\chi^p(\gen x)-\td^p(\omega)\bigr)\qquad\text{for all }(\gen x,\omega)\in\cZ_n\oplus\Omega^U_n.
\end{equation}
\end{corollary}
\begin{proof}
By \Cref{thm:A-chern}, $\varphi$ is a universal relation if and only if it vanishes on the kernel of the homomorphism $\chi-\td\colon\Uf_n\oplus\Omega^U_n\to\operatorname{Hir}_n$, which is the case if \eqref{eq:A-chern-relations} holds. Conversely, as $\chi-\td$ is surjective, the restriction of a universal relation $\varphi$ to $\Uf_n\oplus\Omega^U_n$ is of the form $\psi\circ(\chi-\td)$ for a homomorphism $\psi\colon\operatorname{Hir}_n\to A$. Since $\operatorname{Hir}_n$ is a direct summand of $\bigoplus_{p=0}^n\ZZ\,y^pz^n$, there are $a_p\in A$ with $\psi(\sum_pc_py^pz^n)=\sum_pa_pc_p$. Then the homomorphism $\varphi-\sum_pa_p(\chi^p-\td^p)$ on $\cZ_n\oplus\Omega^U_n$ vanishes on $\Uf_n\oplus\Omega^U_n$, so it is induced by a homomorphism $\varphi'$ as stated.
\end{proof}

Recall from \Cref{sec:thmA-formulation} that the homomorphisms $\varphi'$ occurring here are the combinations of the relations \crefrange{rel:R1}{rel:R4}. For $A=\ZZ$, the identity \eqref{eq:A-chern-relations} holds on all of $\cZ_n\oplus H_{2n}(BU;\ZZ)$ if the $\td^p$ are regarded as rational linear combinations of Chern numbers, because $\Omega^U_n$ has finite index in $H_{2n}(BU;\ZZ)$. Hence every universal $\ZZ$-linear relation is a $\ZZ$-linear combination of \crefrange{rel:R1}{rel:R4} and the Hirzebruch--Riemann--Roch relations $\chi^p=\td^p$. As a universal $\QQ$-linear relation is a rational multiple of a $\ZZ$-linear one, this is the statement of \Cref{thmA}, read without the text in green. For $A=\ZZ/N\ZZ$, the identity \eqref{eq:A-chern-relations} determines $\varphi$ up to a homomorphism $H_{2n}(BU;\ZZ)\to\ZZ/N\ZZ$ which vanishes on $\Omega^U_n$, i.e.\ up to a congruence between Chern numbers alone; these are the congruences modulo $N$ given by the Hattori--Stong theorem. In this sense, all universal congruences between zigzag multiplicities and Chern numbers arise from \crefrange{rel:R1}{rel:R4}, the Hirzebruch--Riemann--Roch theorem and the Hattori--Stong theorem, which is \Cref{thmA} with the text in green.

The proof of \Cref{thm:A-chern} rests on the observation that all manifolds used in \Cref{sec:thmA-realisation}, except for the projective line and the projective plane, are zero in the cobordism ring:

\begin{lemma}\label{lem:vanishing-chern}
All Chern numbers of a compact complex manifold $X$ vanish, i.e.\ $[X]_\Omega=0$, in each of the following cases:
\begin{enumerate}[label=\textup{(\roman*)}]
\item\label{lem:vanishing-chern:solv} $X=\Gamma\backslash G$ for a lattice $\Gamma$ in a Lie group $G$ with a left-invariant complex structure, e.g.\ $X$ is a complex torus or one of the nilmanifolds and solvmanifolds of \Cref{sec:lie-groups}.
\item\label{lem:vanishing-chern:OT} $X$ is an Oeljeklaus--Toma manifold.
\item\label{lem:vanishing-chern:bundle} $X$ is the total space of a holomorphic principal bundle whose structure group is a complex torus of positive dimension, or a finite unramified cover of such a total space.
\item\label{lem:vanishing-chern:Hopf} $X$ is a Hopf surface.
\end{enumerate}
\end{lemma}
\begin{proof}
\ref{lem:vanishing-chern:solv} The left-invariant vector fields of type $(1,0)$ trivialise the tangent bundle of $X$ as a smooth complex vector bundle. \ref{lem:vanishing-chern:OT} By construction \cite{OT05}, $X$ is the quotient of a product of upper half planes and complex lines by a group of affine transformations with diagonal linear parts. Hence the tangent bundle of $X$ is a direct sum of flat line bundles, and its real Chern classes vanish. \ref{lem:vanishing-chern:bundle} Let $\pi\colon X\to Y$ be a principal bundle with structure group a complex torus of dimension $k\ge1$. The fundamental vector fields of the action trivialise the relative tangent bundle, so there is an exact sequence $0\to\mathcal O_X^{\oplus k}\to T_X\to\pi^*T_Y\to0$ and $c(X)=\pi^*c(Y)$. Thus the Chern numbers of $X$ are integrals of classes which are pulled back from $Y$ and whose degree exceeds the real dimension of $Y$. Chern numbers are multiplicative in finite unramified covers. \ref{lem:vanishing-chern:Hopf} Here $c_2(X)$ is the Euler number, which is zero, and $c_1(X)^2=0$ since $b_2(X)=0$.
\end{proof}

\begin{proof}[Proof of \Cref{thm:A-chern}]
Let $\mathcal G$ be the set consisting of $\PP^1$, $E$, $\PP^2$, the Hopf surface $H$ and the manifolds of dimension $n\ge3$ occurring in \Cref{tab:low-degrees,tab:stable-degrees}, including the manifolds $W_n$ and $\widetilde W_n$ of \Cref{prop:stable-upper}. By \Cref{thm:Uform-generators}, \Cref{prop:low-degrees} and \Cref{prop:stable-degrees}, we have $\Uf_n=D_n+\sum_X\ZZ[X]_\cZ$ for all $n\ge1$, where $X$ runs through the $n$-folds in $\mathcal G$. By induction on $n$, the group $\Uf_n$ is therefore spanned by the classes of the products $X_1\times\dots\times X_k$ of dimension $n$ with $X_i\in\mathcal G$. By \Cref{lem:vanishing-chern}, every element of $\mathcal G$ other than $\PP^1$ and $\PP^2$ has the class zero in $\Omega^U_*$, and so does every product with such a factor.

Now let $(\gen x,\omega)\in\Uf_n\times_{\operatorname{Hir}_n}\Omega^U_n$. Choose $N\in\CM_n$ with $[N]_\Omega=\omega$. By the above, we may write
\[
\gen x-[N]_\cZ=P\bigl([\PP^1]_\cZ,[\PP^2]_\cZ\bigr)+[M]_\cZ
\]
with a polynomial $P\in\ZZ[s,t]$ and an element $M\in\CM_n$ such that $[M]_\Omega=0$. Applying $\chi$ and using \eqref{eq:HRR} for $N$ and $M$, we obtain that the image of $P$ under \eqref{eq:Hir-generators} is
\[
\chi(\gen x)-\td([N]_\Omega)-\td([M]_\Omega)=\td(\omega)-\td(\omega)-0=0,
\]
so $P=0$. Hence $(\gen x,\omega)$ is the image of $N+M$.
\end{proof}

\section{Proof of Theorem B: Topological invariants}\label{sec:thmB}

\subsection{Precise formulation of Theorem B and strategy of the proof}\label{sec:thmB-formulation}

As for \Cref{thmA}, we first treat zigzag multiplicities only. Characteristic numbers will be included in \Cref{sec:thmB-chern}. Recall that $\cU_n=\Uf_n$ by \Cref{thm:A-zigzags}, so that $\cU_n$ is the free abelian group on the orbit sums of \Cref{sec:orbit-sums}.

\medskip\noindent\emph{Betti numbers and the signature.} For $\gen x\in\cZ_n$ let
\[
b(\gen x):=\sum_{k=0}^{2n}b_k(\gen x)\,t^kz^n\in\ZZ[t,z]\qquad\text{and}\qquad\operatorname{sign}(\gen x):=\sum_{p,q}(-1)^qh^{p,q}_{\dbar}(\gen x)\in\ZZ,
\]
where the Betti and Dolbeault numbers of \Cref{prop:cohomology-zigzags} are extended linearly to $\cZ_n$. Thus, for a compact complex $n$-fold $X$, $b([X]_\cZ)$ is the Poincar\'e polynomial of $X$, and $\operatorname{sign}(\gen x)$ is the value at $y=z=1$ of the Hirzebruch genus $\chi(\gen x)$ of \Cref{sec:thmA-chern}. By the K\"unneth formula, $b\colon\cZ_*\to\ZZ[t,z]$ is a ring homomorphism, and so is $\operatorname{sign}\colon\cZ_*\to\ZZ$. By \eqref{eq:HRR} and the signature theorem \cite{Hir66}, $\operatorname{sign}([X]_\cZ)$ is the signature of $X$ with respect to the orientation defined by the complex structure. It vanishes on $\cU_n$ if $n$ is odd. Finally, the Euler characteristic is
\begin{equation}\label{eq:euler}
e(\gen x):=b(\gen x)|_{t=-1}=\chi(\gen x)|_{y=-1},
\end{equation}
since both sides take the value $(-1)^dz^n$ on an odd zigzag $S^{p,q}_d$ and vanish on even zigzags, by \Cref{prop:cohomology-zigzags}.

\medskip\noindent\emph{Differences of homeomorphic manifolds.} We say that two compact complex $n$-folds are \emph{oriented} homeomorphic \textup(resp.\ diffeomorphic\textup) if there is a homeomorphism \textup(resp.\ diffeomorphism\textup) between them which preserves the orientations defined by the complex structures.

\begin{definition}\label{def:difference-ideals}
We denote by
\[
\mathcal I^{\mathrm h}_n,\qquad\mathcal I^{\mathrm d}_n,\qquad\mathcal I^{\mathrm h,+}_n,\qquad\mathcal I^{\mathrm d,+}_n,\qquad\mathcal I^{0}_n
\]
the subgroups of $\cU_n$ generated by the differences $[X]_\cZ-[X']_\cZ$, where $(X,X')$ runs through the pairs of compact complex $n$-folds which are homeomorphic, resp.\ diffeomorphic, resp.\ oriented homeomorphic, resp.\ oriented diffeomorphic, resp.\ oriented diffeomorphic with the same Chern numbers, i.e.\ with $[X]_\Omega=[X']_\Omega$. Further, we put
\[
\mathcal K_n:=\ker\bigl(b|_{\cU_n}\bigr),\qquad\mathcal K^+_n:=\mathcal K_n\cap\ker(\operatorname{sign}),\qquad\mathcal K^0_n:=\mathcal K_n\cap\ker(\chi).
\]
\end{definition}

For an abelian group $A$, a homomorphism $\varphi\colon\cZ_n\to A$, i.e.\ an $A$-linear combination of zigzag multiplicities, is a homeomorphism invariant of compact complex $n$-folds if and only if it vanishes on $\mathcal I^{\mathrm h}_n$, and similarly for the other notions of invariance. If $X$ and $X'$ are \textup(oriented\textup) homeomorphic or diffeomorphic, then so are $X\times Y$ and $X'\times Y$ for every compact complex manifold $Y$, and $[X\times Y]_\Omega=[X]_\Omega[Y]_\Omega$. As $\cU_*$ is spanned by the classes $[Y]_\cZ$, the direct sums $\mathcal I^{\mathrm h}_*=\bigoplus_n\mathcal I^{\mathrm h}_n$ etc.\ are ideals of $\cU_*$, and so are $\mathcal K_*$, $\mathcal K^+_*$ and $\mathcal K^0_*$, since $b$, $\operatorname{sign}$ and $\chi$ are multiplicative. Betti numbers are homeomorphism invariants, the signature is an invariant of oriented homeomorphisms, and $\chi([X]_\cZ)=\td([X]_\Omega)$ by \eqref{eq:HRR}. Hence there are inclusions
\begin{equation}\label{eq:ideal-inclusions}
\begin{array}{ccccccc}
\mathcal I^0_n&\subseteq&\mathcal I^{\mathrm d,+}_n&\subseteq&\mathcal I^{\mathrm h,+}_n&&\\[2pt]
&&\cap&&\cap&&\\[2pt]
&&\mathcal I^{\mathrm d}_n&\subseteq&\mathcal I^{\mathrm h}_n&&
\end{array}
\qquad\text{and}\qquad
\mathcal I^0_n\subseteq\mathcal K^0_n,\qquad\mathcal I^{\mathrm h,+}_n\subseteq\mathcal K^+_n,\qquad\mathcal I^{\mathrm h}_n\subseteq\mathcal K_n.
\end{equation}

\begin{thmBzig}[precise version, zigzag multiplicities only]\label{thm:B-zigzags}
For all $n\ge3$, there are equalities
\[
\mathcal I^{\mathrm d}_n=\mathcal I^{\mathrm h}_n=\mathcal K_n,\qquad\mathcal I^{\mathrm d,+}_n=\mathcal I^{\mathrm h,+}_n=\mathcal K^+_n\qquad\text{and}\qquad\mathcal I^0_n=\mathcal K^0_n.
\]
\end{thmBzig}

In view of the preceding discussion, this has the following consequence. Let $\Lambda_n$ denote the group of all polynomials $f=\sum_{k=0}^{2n}f_kt^kz^n$ with integer coefficients such that $f_k=f_{2n-k}$ for all $k$ and such that $f_n$ is even if $n$ is odd. If $n$ is even, let $\Lambda^+_n$ denote the group of all pairs $(f,s)\in\Lambda_n\oplus\ZZ$ with $f|_{t=-1}\equiv(-1)^{n/2}sz^n$ modulo $4$. If $n$ is odd, let $\Lambda^+_n:=\Lambda_n\oplus0$.

\begin{corollary}\label{cor:B-zigzags}
Let $n\ge3$, let $A$ be an abelian group and $\varphi\colon\cZ_n\to A$ a homomorphism.
\begin{enumerate}[label=\textup{(\roman*)}]
\item\label{cor:B-zigzags:unoriented} $\varphi$ is a homeomorphism invariant of compact complex $n$-folds if and only if it is a diffeomorphism invariant, and this holds if and only if the restriction of $\varphi$ to $\cU_n$ factors through $b\colon\cU_n\to\Lambda_n$, i.e.\ $\varphi|_{\cU_n}=\psi\circ b$ for a homomorphism $\psi\colon\Lambda_n\to A$.
\item\label{cor:B-zigzags:oriented} $\varphi$ is an invariant of oriented homeomorphisms of compact complex $n$-folds if and only if it is an invariant of oriented diffeomorphisms, and this holds if and only if the restriction of $\varphi$ to $\cU_n$ factors through $(b,\operatorname{sign})\colon\cU_n\to\Lambda^+_n$.
\end{enumerate}
Moreover, $b(\cU_n)=\Lambda_n$ and $(b,\operatorname{sign})(\cU_n)=\Lambda^+_n$.
\end{corollary}

Here, the restriction to $\cU_n=\Uf_n$ takes care of the universal relations \crefrange{rel:R1}{rel:R4}. The last statement, which also holds for $1\le n\le2$, is proved in \Cref{lem:B-images} below. For $A=\QQ$, \Cref{cor:B-zigzags} is the statement of \Cref{thmB} for zigzag multiplicities: modulo the universal relations, the invariant rational linear combinations are those of the Betti numbers, resp.\ of the Betti numbers and the signature. For $A=\ZZ/N\ZZ$, it describes all invariant congruences. Note that for even $N$ these are not always reductions modulo $N$ of integral linear combinations of the Betti numbers and the signature, since $\Lambda^+_n$, and $\Lambda_n$ for odd $n$, are not direct summands of the groups of all pairs, resp.\ polynomials: for example, for even $N$ the reductions modulo $N$ of $\tfrac12b_n$ for odd $n$, a homeomorphism invariant, and of $\tfrac14\bigl(e|_{z=1}-(-1)^{n/2}\operatorname{sign}\bigr)$ for even $n$, an invariant of oriented homeomorphisms, are not of this form.

\begin{remark}[Dimension two]\label{rem:dimtwo}
\Cref{thm:B-zigzags} fails for $n=2$. In the notation of \Cref{sec:thmB-generators} below, one has $\mathcal K_2=\ZZ\gen S\oplus\ZZ\gen T$ and $\mathcal K^+_2=\mathcal K^0_2=\ZZ(\gen S+\gen T)$. On the other hand, for a compact complex surface $X$, the number $m_{S^{0,0}_1}(X)=h^{0,1}(X)-h^{1,0}(X)$ is the sum, over the connected components of $X$, of the residues modulo $2$ in $\{0,1\}$ of their first Betti numbers \cite[Ch.~IV, \S2]{BHPV}. Hence $m_{S^{0,0}_1}$ vanishes on $\mathcal I^{\mathrm h}_2$, whereas it takes the value $2$ on $\gen T$ and $0$ on $\gen S$. Therefore $\mathcal I^{\mathrm h}_2\subseteq\ZZ\gen S$ and $\mathcal I^{\mathrm h,+}_2=0$. In fact $\mathcal I^{\mathrm h}_2=\ZZ\gen S$ by \cite[Thm.~10]{KS13}, see the proof of \Cref{lem:kaehler-comparisons}.
\end{remark}

\medskip\noindent\emph{Strategy.} By \eqref{eq:ideal-inclusions}, it remains to prove the inclusions $\mathcal K_n\subseteq\mathcal I^{\mathrm d}_n$, $\mathcal K^+_n\subseteq\mathcal I^{\mathrm d,+}_n$ and $\mathcal K^0_n\subseteq\mathcal I^0_n$ for $n\ge3$. As in \Cref{sec:thmA}, we first determine generators of the left hand sides, which reduces the problem to finitely many constructions in each dimension \textup(\Cref{sec:thmB-generators}\textup), and then realise these generators by pairs of diffeomorphic compact complex manifolds \textup(\Cref{sec:thmB-realisation}\textup). The essential case is $\mathcal K^0_n\subseteq\mathcal I^0_n$. With one exception in dimension three \textup(\Cref{prop:ES-pair}\textup), the pairs we use for it have vanishing Chern numbers, and apart from the products of \Cref{lem:kaehler-comparisons} they consist of two complex structures on the same oriented manifold. The remaining generators of $\mathcal K_n$ and $\mathcal K^+_n$ are provided by the products of the homeomorphic algebraic surfaces of \cite{Ko92,KS13} with $\PP^1$ and $\PP^2$ \textup(\Cref{lem:kaehler-comparisons}\textup).

\subsection{Calculation of generators}\label{sec:thmB-generators}

Consider the polynomial ring $\mathcal Q_*:=\ZZ[\gen A,\gen B,\gen C,\gen L]$, graded by $\deg\gen A=\deg\gen B=1$ and $\deg\gen C=\deg\gen L=2$, together with the homomorphism of graded rings $\mathcal Q_*\to\cU_*$ which sends the variables to the elements of the same name \textup(\Cref{sec:orbit-sums}\textup). By means of it, we regard $b$, $\chi$, $\operatorname{sign}$ and $e$ also as functions on $\mathcal Q_*$. Let
\begin{gather*}
\alpha:=b(\gen A)=(1+t^2)z,\qquad\beta:=tz,\qquad\xi:=\chi(\gen A)=(1-y)z,\qquad\eta:=\chi(\gen C)=-yz^2,\\
\delta:=\xi^2-4\eta=(1+y)^2z^2.
\end{gather*}
Then
\begin{equation}\label{eq:b-chi-table}
\begin{array}{c|cccc}
 & \gen A&\gen B&\gen C&\gen L\\\hline
 b & \alpha&2\beta&\beta^2&\alpha\beta\\
 \chi &\xi&-\xi&\eta&2\eta-\xi^2
\end{array}
\end{equation}
as one reads off from the definitions: $\gen A$ is the sum of the dots in the bidegrees $(0,0)$ and $(1,1)$, $\gen B$ the sum of the dots in $(1,0)$ and $(0,1)$, $\gen C$ the dot in $(1,1)$, and $\gen L=S^{0,0}_1+S^{2,2}_3$, whose summands have their de Rham classes in the degrees $1$ and $3$ and their Dolbeault classes in the bidegrees $(0,1)$ and $(2,1)$. The elements $\alpha,\beta\in\ZZ[t,z]$ are algebraically independent, and so are $\xi,\eta\in\ZZ[y,z]$. By \eqref{eq:Hir-generators},
\begin{equation}\label{eq:Hir-xi-eta}
\operatorname{Hir}_*=\ZZ[\xi,\eta],
\end{equation}
since $\chi([\PP^2]_\cZ)=\chi(\gen A^2-\gen C)=\xi^2-\eta$.

\begin{lemma}\label{lem:B-images}
For all $n\ge0$,
\[
(b,\chi)(\cU_n)=(b,\chi)(\mathcal Q_n)=\bigl\{(f,g)\in\Lambda_n\oplus\operatorname{Hir}_n\;\big|\;f|_{t=-1}=g|_{y=-1}\bigr\}.
\]
Consequently, $b(\cU_n)=\Lambda_n$, and $(b,\operatorname{sign})(\cU_n)=\Lambda^+_n$ if $n\ge1$. Moreover, the kernel of $\operatorname{Hir}_*\to\ZZ[z]$, $g\mapsto g|_{y=-1}$, is the ideal $(\delta)$, the kernel of $g\mapsto g|_{y=1}$ is the ideal $(\xi)$, and their intersection is $(\xi\delta)$.
\end{lemma}
\begin{proof}
We begin with the last statement. Under $y\mapsto-1$, resp.\ $y\mapsto1$, the generators $(\xi,\eta)$ of \eqref{eq:Hir-xi-eta} are mapped to $(2z,z^2)$, resp.\ $(0,-z^2)$. Dividing by the polynomial $\delta$, which is monic in $\xi$, every element of $\ZZ[\xi,\eta]$ can be written as $g'\delta+g_0(\eta)+\xi g_1(\eta)$, and $g_0(z^2)+2zg_1(z^2)=0$ implies $g_0=g_1=0$. Similarly, $g=\xi g'+g_0(\eta)$ and $g_0(-z^2)=0$ imply $g_0=0$. The intersection is $(\xi\delta)$ because $\xi$ and $\delta$ are non-associated prime elements of the factorial ring $\ZZ[\xi,\eta]$.

The inclusion `$\subseteq$' for $\cU_n=\Uf_n$: the involution $\sigma$ of \Cref{rel:R2} maps $S^{p,q}_d$ to $S^{n-p,n-q}_{2n-d}$, so $b_k=b_{2n-k}$ on $\Uf_n$, and for odd $n$ it acts without fixed points on the zigzags $S^{p,q}_n$, so $b_n$ is even. Further, $\chi(\Uf_n)\subseteq\operatorname{Hir}_n$ \textup(\Cref{sec:thmA-chern}\textup), and the two evaluations agree by \eqref{eq:euler}. For the converse, note that the elements $\alpha^{n-j}\beta^j=t^j(1+t^2)^{n-j}z^n$, $0\le j\le n$, form a basis of the group of all $f$ with $f_k=f_{2n-k}$, so that a basis of $\Lambda_n$ is obtained by replacing $\beta^n$ by $2\beta^n$ if $n$ is odd. By \eqref{eq:b-chi-table}, all elements of this basis lie in $b(\mathcal Q_n)$: for even $j$, resp.\ for odd $j<n$, resp.\ for $j=n$ odd, they are the images of $\gen A^{n-j}\gen C^{j/2}$, resp.\ $\gen A^{n-j-1}\gen L\gen C^{(j-1)/2}$, resp.\ $\gen B\gen C^{(n-1)/2}$. Now let $(f,g)$ be an element of the right hand side and choose $\gen x\in\mathcal Q_n$ with $b(\gen x)=f$. Then $g-\chi(\gen x)$ vanishes at $y=-1$, hence equals $\delta g'$ for some $g'\in\operatorname{Hir}_{n-2}$, and $g'=\chi(\gen x')$ for some $\gen x'\in\ZZ[\gen A,\gen C]_{n-2}$ by \eqref{eq:Hir-xi-eta}. Since $b(\gen B^2-4\gen C)=0$ and $\chi(\gen B^2-4\gen C)=\delta$, the element $\gen x+(\gen B^2-4\gen C)\gen x'$ is mapped to $(f,g)$.

Finally, the projection to the first component maps the right hand side onto $\Lambda_n$, as $g\mapsto g|_{y=-1}$ maps $\operatorname{Hir}_n$ onto the multiples of $z^n$ if $n$ is even, and onto the even multiples if $n$ is odd, in which case $f|_{t=-1}$ is even for $f\in\Lambda_n$. For even $n=2m$, write $g=\sum_{j=0}^ma_j\xi^{n-2j}\eta^j$. Then $g|_{y=-1}=\sum_ja_j4^{m-j}z^n$ and $g|_{y=z=1}=(-1)^ma_m$. Thus $g|_{y=-1}\equiv(-1)^{m}\,g|_{y=z=1}\,z^n$ modulo $4$, and, as $m\ge1$, every pair of integers satisfying this congruence occurs. This gives $(b,\operatorname{sign})(\cU_n)=\Lambda_n^+$.
\end{proof}

Next, we determine the kernels on $\mathcal Q_*$. Consider the elements
\begin{gather*}
\gen S:=\gen B^2-4\gen C,\qquad\gen T:=2\gen L-\gen A\gen B,\qquad\gen W:=\gen B\gen L-2\gen A\gen C,\qquad\gen V:=\gen L^2-\gen A^2\gen C,\\
\zeta_2:=\gen S+\gen T,\qquad\zeta_3:=\gen W-\gen A\gen S,\qquad\zeta_4:=\gen V-(\gen A^2-\gen C)\gen S
\end{gather*}
of $\mathcal Q_*$, where $\zeta_k$ has degree $k$. By \eqref{eq:b-chi-table},
\begin{equation}\label{eq:STWV}
b(\gen S)=b(\gen T)=b(\gen W)=b(\gen V)=0,\qquad\chi(\gen S)=\delta,\quad\chi(\gen T)=-\delta,\quad\chi(\gen W)=\xi\delta,\quad\chi(\gen V)=(\xi^2-\eta)\delta.
\end{equation}
In terms of manifolds, $\gen S=([E]_\cZ-[\PP^1]_\cZ)^2-4([\PP^1]_\cZ^2-[\PP^2]_\cZ)$ for an elliptic curve $E$. This is the generator of the kernel of the Betti numbers in the Hodge ring found in \cite[Prop.~1]{KS13}.

\begin{lemma}\label{lem:B-kernels-Q}
The kernel of $b\colon\mathcal Q_*\to\ZZ[t,z]$ is the ideal $(\gen S,\gen T,\gen W,\gen V)$. The kernel of $(b,\chi)$ on $\mathcal Q_*$ is the ideal $(\zeta_2,\zeta_3,\zeta_4)$.
\end{lemma}
\begin{proof}
Modulo $(\gen S,\gen T,\gen W,\gen V)$, one has $\gen B^2\equiv4\gen C$, $2\gen L\equiv\gen A\gen B$, $\gen B\gen L\equiv2\gen A\gen C$ and $\gen L^2\equiv\gen A^2\gen C$. Hence every element of $\mathcal Q_*$ is congruent to one of the form $f_0+f_1\gen B+f_2\gen L$ with $f_i\in\ZZ[\gen A,\gen C]$, whose image under $b$ is $f_0(\alpha,\beta^2)+\beta\cdot(2f_1+\gen Af_2)(\alpha,\beta^2)$. If this vanishes, then $f_0=0$ and $2f_1+\gen Af_2=0$, as $\alpha$ and $\beta$ are algebraically independent. Reducing modulo $2$, we find $f_2=2f$ and $f_1=-\gen Af$ for some $f\in\ZZ[\gen A,\gen C]$, so the element is $f\gen T$. This proves the first statement.

By \eqref{eq:STWV}, the elements $\zeta_k$ lie in the kernel of $(b,\chi)$, and $(\gen S,\gen T,\gen W,\gen V)=(\gen S,\zeta_2,\zeta_3,\zeta_4)$. Let $\gen x$ be in the kernel of $(b,\chi)$. By the first part, $\gen x\equiv\gen S\gen r$ modulo $(\zeta_2,\zeta_3,\zeta_4)$ for some $\gen r\in\mathcal Q_*$, and $0=\chi(\gen S\gen r)=\delta\chi(\gen r)$ implies $\chi(\gen r)=0$. The kernel of $\chi$ on $\mathcal Q_*$ is the ideal $(\gen A+\gen B,\ \gen L+\gen A^2-2\gen C)$: both elements lie in it by \eqref{eq:b-chi-table}, and modulo them every element is congruent to one of $\ZZ[\gen A,\gen C]$, on which $\chi$ is injective. The claim now follows from the identities
\[
\gen S(\gen A+\gen B)=\gen B\zeta_2-2\zeta_3,\qquad\gen S(\gen L+\gen A^2-2\gen C)=\gen L\zeta_2+\gen A\zeta_3-2\zeta_4.\qedhere
\]
\end{proof}

We now pass to $\cU_*$. Recall from \Cref{sec:Uform-generators} the subgroup $D_n\subseteq\cU_n$ of decomposable elements and, for $n\ge5$, the homomorphism $\lambda_n\colon\cU_n\to\ZZ^5$ with kernel $D_n$. For elements of $\mathcal Q_*$ we use the same notation for their images in $\cU_*$.

\begin{proposition}[Generators for $\mathcal K_*$, $\mathcal K^+_*$ and $\mathcal K^0_*$]\label{prop:B-generators}\leavevmode
\begin{enumerate}[label=\textup{(\roman*)}]
\item\label{prop:B-generators:lifts} For every $\gen x\in\cU_n$ there is an element $\gen p_{\gen x}\in\mathcal Q_n$ with the same image under $(b,\chi)$, so that $\gen x-\gen p_{\gen x}\in\mathcal K^0_n$. If $n\ge3$, then $\gen x-\gen p_{\gen x}\equiv\gen x$ modulo $D_n$.
\item\label{prop:B-generators:stable} For $n\ge5$,
\[
\mathcal K^0_n\cap D_n=\sum_{\substack{k+l=n\\k,l\ge1}}\cU_k\cdot\mathcal K^0_l,
\]
and the restriction of $\lambda_n$ to $\mathcal K^0_n$ is surjective with kernel $\mathcal K^0_n\cap D_n$.
\item\label{prop:B-generators:plus} For $n\ge3$, one has $\mathcal K^+_n=\mathcal K^0_n+\gen A\gen S\cdot\cU_{n-3}$. Moreover, $\mathcal K_n=\mathcal K^+_n$ if $n$ is odd, and $\mathcal K_n=\mathcal K^+_n+\ZZ\,\gen S\cdot[\PP^2]_\cZ^{(n-2)/2}$ if $n$ is even.
\end{enumerate}
Consequently, the ideal $\mathcal K^0_*$ of $\cU_*$ is generated by $\zeta_2$, $\zeta_3$, $\zeta_4$ and the elements $\gen x-\gen p_{\gen x}$, where $\gen x$ runs through the generators of $\cU_*$ of degree $\ge3$ from \Cref{thm:Uform-generators}; the ideal $\mathcal K^+_*$ is generated by these elements and $\gen A\gen S$, and $\mathcal K_*$ by $\gen S$, $\gen T$, $\gen W$, $\gen V$ and the elements $\gen x-\gen p_{\gen x}$.
\end{proposition}
\begin{proof}
\ref{prop:B-generators:lifts} The first statement is contained in \Cref{lem:B-images}, and the second holds because $\mathcal Q_n$ is mapped to $D_n$ for $n\ge3$.

\ref{prop:B-generators:stable} For each of the generators $\gen x$ of degree $\ge3$ of \Cref{thm:Uform-generators} fix $\gen p_{\gen x}$ as in \ref{prop:B-generators:lifts} and put $\gen q_{\gen x}:=\gen x-\gen p_{\gen x}$. Then the ring $\cU_*$ is generated by $\gen A,\gen B,\gen C,\gen L$ and the elements $\gen q_{\gen x}$. Hence every element of $D_n$ can be written as a polynomial in $\gen A,\gen B,\gen C,\gen L$ and those $\gen q_{\gen x}$ for which $3\le\deg\gen x<n$. If it lies in $\mathcal K^0_n$, we split this polynomial into the monomials which contain some $\gen q_{\gen x}$, which lie in $\cU_k\cdot\mathcal K^0_l$ with $l=\deg\gen x$ and $k=n-l\ge1$, and a remainder in $\mathcal Q_n$, which then lies in the kernel of $(b,\chi)$. By \Cref{lem:B-kernels-Q}, the remainder is a combination of products of $\zeta_2,\zeta_3,\zeta_4$ with elements of $\mathcal Q_*$ of the positive degrees $n-2,n-3,n-4$. This shows `$\subseteq$', and the other inclusion is clear. Since $\lambda_n$ vanishes on $D_n$, we have $\lambda_n(\gen q_{\gen x})=\lambda_n(\gen x)$, so the five elements $\gen q_{\gen x}\in\mathcal K^0_n$ with $\deg\gen x=n$ are mapped to the standard basis of $\ZZ^5$.

\ref{prop:B-generators:plus} Let $\gen x\in\mathcal K_n$. By \eqref{eq:euler} and \Cref{lem:B-images}, $\chi(\gen x)=\delta g$ for some $g\in\operatorname{Hir}_{n-2}$, and $\operatorname{sign}(\gen x)=4g|_{y=z=1}$. If moreover $\operatorname{sign}(\gen x)=0$, then $\chi(\gen x)=\xi\delta g'$ for some $g'\in\operatorname{Hir}_{n-3}$, again by \Cref{lem:B-images}. Choosing $\gen w\in\cU_{n-3}$ with $\chi(\gen w)=g'$, we get $\gen x-\gen A\gen S\gen w\in\mathcal K^0_n$. For even $n$, the element $\gen S\cdot[\PP^2]_\cZ^{(n-2)/2}$ lies in $\mathcal K_n$ and has signature $4$.

The last assertion follows from \ref{prop:B-generators:lifts}--\ref{prop:B-generators:plus} and \Cref{lem:B-kernels-Q}, by the same splitting as in the proof of \ref{prop:B-generators:stable}; for $\mathcal K_*$ one uses that it contains $\mathcal K^0_*$.
\end{proof}

As in \Cref{cor:realisation-criterion}, we obtain a criterion for \Cref{thm:B-zigzags}. Note that the generator $\zeta_2$ of $\mathcal K^0_*$ does \emph{not} lie in $\mathcal I^0_2$ by \Cref{rem:dimtwo}, so that its multiples have to be realised separately.

\begin{corollary}\label{cor:B-criterion}
Assume that $\mathcal K^0_3\subseteq\mathcal I^0_3$ and $\mathcal K^0_4\subseteq\mathcal I^0_4$, and that $\lambda_n(\mathcal I^0_n)=\ZZ^5$ for all $n\ge5$. Then $\mathcal I^0_n=\mathcal K^0_n$ for all $n\ge3$.
\end{corollary}
\begin{proof}
We show $\mathcal K^0_n\subseteq\mathcal I^0_n$ by induction on $n\ge5$. By \Cref{prop:B-generators}\ref{prop:B-generators:stable} and the assumption on $\lambda_n$, it suffices to show $\cU_k\cdot\mathcal K^0_l\subseteq\mathcal I^0_n$ for $k+l=n$, $k,l\ge1$. For $l\ge3$ this holds by the assumptions on $\mathcal K^0_3$, $\mathcal K^0_4$ and by induction, as $\mathcal I^0_*$ is an ideal, and $\mathcal K^0_1=0$. Let $l=2$, so that $\mathcal K^0_2=\ZZ\zeta_2$ and $k=n-2\ge3$. The group $\cU_k$ is spanned by the monomials of degree $k$ in $\gen A,\gen B,\gen C,\gen L$ and the elements $\gen q_{\gen x}$ from the proof of \Cref{prop:B-generators}. A monomial containing some $\gen q_{\gen x}$ lies in $\mathcal I^0_*$, by the assumption on $\mathcal K^0_3$, $\mathcal K^0_4$ or by induction, since $3\le\deg\gen x\le n-2$. Any other monomial is divisible by one of $\gen A,\gen B,\gen C,\gen L$, and $\gen A\zeta_2,\gen B\zeta_2\in\mathcal K^0_3\subseteq\mathcal I^0_3$, $\gen C\zeta_2,\gen L\zeta_2\in\mathcal K^0_4\subseteq\mathcal I^0_4$.
\end{proof}

\subsection{Geometric realisation of generators}\label{sec:thmB-realisation}

By \Cref{cor:B-criterion} and \Cref{prop:B-generators}, the proof of \Cref{thm:B-zigzags} is reduced to the following three statements, which we prove in this subsection.

\begin{proposition}\label{prop:B-low}
$\mathcal K^0_3\subseteq\mathcal I^0_3$ and $\mathcal K^0_4\subseteq\mathcal I^0_4$.
\end{proposition}

\begin{proposition}\label{prop:B-stable}
For every $n\ge5$ there are elements $\gen y_1,\dots,\gen y_5\in\mathcal I^0_n$ such that
\begin{gather*}
\lambda_n(\gen y_1)=(1,0,0,0,0),\qquad\lambda_n(\gen y_2)=(*,1,0,0,0),\qquad\lambda_n(\gen y_3)=(*,*,0,0,1),\\
\lambda_n(\gen y_4)=(*,*,0,1,*),\qquad\lambda_n(\gen y_5)=(*,*,1,0,*),
\end{gather*}
where the entries $*$ are integers which we do not determine. Consequently, $\lambda_n(\mathcal I^0_n)=\ZZ^5$.
\end{proposition}

As in \Cref{prop:stable-degrees}, the last statement is clear: in the coordinates $(\gen L_n,\gen L_n',\gen E_n'',\gen E_n',\gen E_n)$ the five vectors form a lower triangular matrix with diagonal entries $1$.

\begin{lemma}\label{lem:kaehler-comparisons}
There are simply connected smooth complex projective surfaces $X_1,Y_1,X_2,Y_2$ such that $X_i$ and $Y_i$ are homeomorphic by an orientation-reversing homeomorphism, and such that the greatest common divisor of $\operatorname{sign}(X_1)$ and $\operatorname{sign}(X_2)$ is $2$. For these surfaces:
\begin{enumerate}[label=\textup{(\roman*)}]
\item\label{lem:kaehler-comparisons:surfaces} $[X_i]_\cZ-[Y_i]_\cZ=\tfrac12\operatorname{sign}(X_i)\cdot\gen S$. In particular, $\gen S\in\mathcal I^{\mathrm h}_2$.
\item\label{lem:kaehler-comparisons:products} $X_i\times\PP^1$ and $Y_i\times\PP^1$ are oriented diffeomorphic, $X_i\times E$ and $Y_i\times E$ are oriented diffeomorphic for every elliptic curve $E$, and $X_i\times\PP^2$ and $Y_i\times\PP^2$ are diffeomorphic.
\item\label{lem:kaehler-comparisons:ideals} $\gen A\gen S\in\mathcal I^{\mathrm d,+}_3$, $(\gen A+\gen B)\gen S\in\mathcal I^0_3$ and $\gen S\cdot[\PP^2]_\cZ^k\in\mathcal I^{\mathrm d}_{2k+2}$ for all $k\ge1$. More precisely, for every $n\ge3$ the group $\gen S(\gen A+\gen B)\mathcal H_{n-3}$, where $\mathcal H_*=\ZZ[\gen A,\gen B,\gen C]\subseteq\cU_*$, is generated by differences of classes of oriented diffeomorphic smooth complex projective varieties all of whose Chern numbers vanish.
\end{enumerate}
\end{lemma}

\begin{proof}[Proof of \Cref{thm:B-zigzags}]
By \Cref{prop:B-low,prop:B-stable} and \Cref{cor:B-criterion}, $\mathcal K^0_n=\mathcal I^0_n$ for all $n\ge3$. Since $\mathcal I^{\mathrm d,+}_*$ and $\mathcal I^{\mathrm d}_*$ are ideals of $\cU_*$ which contain $\mathcal I^0_*$, \Cref{lem:kaehler-comparisons}\ref{lem:kaehler-comparisons:ideals} and \Cref{prop:B-generators}\ref{prop:B-generators:plus} give $\mathcal K^+_n=\mathcal K^0_n+\gen A\gen S\cdot\cU_{n-3}\subseteq\mathcal I^{\mathrm d,+}_n$, and then $\mathcal K_n\subseteq\mathcal I^{\mathrm d}_n$. The claim follows from \eqref{eq:ideal-inclusions}.
\end{proof}

\begin{proof}[Proof of \Cref{lem:kaehler-comparisons}]
The surfaces are those of \cite[Thm.~10]{KS13} and its proof, which rests on \cite[Thm.~3.7]{Ko92}. \ref{lem:kaehler-comparisons:surfaces} As $X_i$ and $Y_i$ are K\"ahler with the same Betti numbers, the difference of their classes lies in $\mathcal H_2\cap\mathcal K_2$. By \Cref{lem:B-kernels-Q} and \eqref{eq:b-chi-table}, this group is spanned by $\gen S$, and $\operatorname{sign}(\gen S)=\delta|_{y=z=1}=4$, whereas $\operatorname{sign}(X_i)-\operatorname{sign}(Y_i)=2\operatorname{sign}(X_i)$. Choosing integers $k_1,k_2$ with $k_1\operatorname{sign}(X_1)+k_2\operatorname{sign}(X_2)=2$, we get $\gen S=\sum_ik_i([X_i]_\cZ-[Y_i]_\cZ)\in\mathcal I^{\mathrm h}_2$.

\ref{lem:kaehler-comparisons:products} By the proof of \cite[Thm.~11]{KS13}, the manifolds underlying $X_i$ and $Y_i$ are h-cobordant, and $X_i\times M$ and $Y_i\times M$ are diffeomorphic for $M$ the manifold underlying $\PP^1$, $\PP^2$ or an elliptic curve: for $\PP^1$ and $\PP^2$ by the h-cobordism theorem, and for an elliptic curve by \cite[Lemma~6]{KS13}. If $M$ underlies $\PP^1$ or an elliptic curve and the diffeomorphism reverses the orientations, we compose it with the product of the identity of $Y_i$ and an orientation-reversing diffeomorphism of $M$.

\ref{lem:kaehler-comparisons:ideals} With $k_1,k_2$ as above, $\gen S\cdot[M]_\cZ=\sum_ik_i([X_i\times M]_\cZ-[Y_i\times M]_\cZ)$ for every compact complex manifold $M$. For $M=\PP^1$, $M=\PP^2$ and $M=E\times M'$, where $E$ is an elliptic curve and $M'$ a product of copies of $\PP^1$, $E$ and $\PP^2$, we obtain from \ref{lem:kaehler-comparisons:products} that $\gen A\gen S\in\mathcal I^{\mathrm d,+}_3$, that $\gen S\cdot[\PP^2]_\cZ\in\mathcal I^{\mathrm d}_4$, hence $\gen S\cdot[\PP^2]_\cZ^k\in\mathcal I^{\mathrm d}_{2k+2}$, and that $\gen S(\gen A+\gen B)[M']_\cZ$ is a combination of differences of classes of oriented diffeomorphic projective varieties of the form $X\times E\times M'$. The Chern classes of such a variety are pulled back from $X\times M'$, so all its Chern numbers vanish. Finally, the classes $[M']_\cZ$ span $\mathcal H_*$, as $[\PP^1]_\cZ=\gen A$, $[E]_\cZ=\gen A+\gen B$ and $[\PP^2]_\cZ=\gen A^2-\gen C$.
\end{proof}

\subsubsection{Complex structures on a fixed manifold}\label{sec:same-manifold}

All other pairs we use consist of two complex structures on the same compact manifold. For compact complex manifolds $X,X'$ of dimension $n$ we write
\[
\Delta(X,X'):=[X]_\cZ-[X']_\cZ\in\cU_n.
\]
We call $(X,X')$ an \emph{admissible pair} if $X$ and $X'$ have the same underlying smooth manifold, the two complex structures induce the same orientation, and all Chern numbers of $X$ and of $X'$ vanish. Then $\Delta(X,X')\in\mathcal I^0_n$. We obtain such pairs in the following ways.

\begin{lemma}\label{lem:same-manifold}\leavevmode
\begin{enumerate}[label=\textup{(\roman*)}]
\item\label{lem:same-manifold:lie} Let $G$ be a simply connected Lie group with a lattice $\Gamma$, and let $J$, $J'$ be left-invariant complex structures on $G$ with bases $\omega^1,\dots,\omega^n$ and $\eta^1,\dots,\eta^n$ of the left-invariant forms of type $(1,0)$. Then all Chern classes of $(\Gamma\backslash G,J)$ and $(\Gamma\backslash G,J')$ vanish, and the two structures induce the same orientation if and only if $\eta^1\bar\eta^1\cdots\eta^n\bar\eta^n$ is a positive multiple of $\omega^1\bar\omega^1\cdots\omega^n\bar\omega^n$. If $\eta^k=\omega^k+\sum_ls_{kl}\bar\omega^l$ for a complex matrix $s=(s_{kl})$, this multiple is $\det(1-s\bar s)$. If each $\eta^k$ is either $\omega^k$ or $\bar\omega^k$, the orientations agree if and only if the number of indices $k$ with $\eta^k=\bar\omega^k$ is even.
\item\label{lem:same-manifold:bundle} Let $E=\CC/\Lambda$ be an elliptic curve, let $\pi\colon P\to M$ be a smooth principal bundle over a compact manifold $M$ with the torus $E$ as structure group, and let $c\in H^2(M;\CC)$ be the class of the curvature of a $\CC$-valued connection form on $P$, i.e.\ of an $E$-invariant $1$-form $\theta$ with $\theta(\xi_v)=v$ for the fundamental vector fields $\xi_v$, $v\in\CC$. Let $Z$ be a compact K\"ahler manifold with underlying manifold $M$ such that $c$ has no component in $H^{0,2}(Z)$. Then $P$ carries an $E$-invariant complex structure for which $\pi$ is a holomorphic principal $E$-bundle over $Z$ with characteristic class $c$. If $X$ and $X'$ are obtained in this way from $Z$ and $Z'$, then all Chern numbers of $X$ and $X'$ vanish, and $X$, $X'$ induce the same orientation of $P$ if and only if $Z$, $Z'$ induce the same orientation of $M$.
\item\label{lem:same-manifold:conj} Let $X$ be a compact complex manifold of odd dimension and $\bar X$ the conjugate complex manifold. Then $[\bar X]_\cZ=[X]_\cZ$, the manifolds $X$ and $\bar X$ have the same Chern numbers, and they induce opposite orientations.
\end{enumerate}
\end{lemma}
\begin{proof}
\ref{lem:same-manifold:lie} The left-invariant vector fields of type $(1,0)$ descend to a global frame of the holomorphic tangent bundle, which is therefore trivial as a smooth complex vector bundle. The orientation induced by $J$ is that of the form $i^n\omega^1\bar\omega^1\cdots\omega^n\bar\omega^n$. In the second case, the matrix expressing $(\eta,\bar\eta)$ in terms of $(\omega,\bar\omega)$ consists of the blocks $1,s,\bar s,1$ and has determinant $\det(1-s\bar s)$. In the third case, each conjugation changes the sign of $\eta^k\bar\eta^k$.

\ref{lem:same-manifold:bundle} Let $\Gamma_0$ be the curvature of $\theta$, i.e.\ $d\theta=\pi^*\Gamma_0$. As $Z$ is K\"ahler, $c$ is represented by a closed form $\Gamma$ without component of type $(0,2)$, and $\Gamma-\Gamma_0=d\nu$ for some $1$-form $\nu$ on $M$. As in the proof of \Cref{prop:bundle-existence}, the forms in $\pi^*A^{1,0}(Z)$ together with $\theta+\pi^*\nu$ span the forms of type $(1,0)$ of an integrable $E$-invariant almost complex structure, for which $\pi$ is holomorphic and $\theta+\pi^*\nu$ is a connection form in the sense of \Cref{sec:torus-bundles}. The orientation of the resulting complex manifold $X$ is the product of the orientation of $Z$ and of the orientation of the fibres defined by $i\,\theta\wedge\bar\theta$. Finally, the vertical tangent bundle of $X\to Z$ is trivialised by a fundamental vector field, so the Chern classes of $X$ are pulled back from $Z$, and all their products of degree $n=\dim Z+1$ vanish. Conversely, every holomorphic principal $E$-bundle over $Z$ is obtained in this way, with $\theta$ a connection form of type $(1,0)$ and $\nu=0$.

\ref{lem:same-manifold:conj} Conjugation of forms is an antilinear isomorphism $A^{p,q}(\bar X)=A^{q,p}(X)\to A^{p,q}(X)$ of bicomplexes, and such isomorphisms preserve the multiplicities of zigzags. Further, $c_i(\bar X)=(-1)^ic_i(X)$, and the orientations of $X$ and $\bar X$ differ by $(-1)^n$, so each Chern number is multiplied by $(-1)^n\cdot(-1)^n=1$.
\end{proof}

In the situation of \Cref{lem:same-manifold}\ref{lem:same-manifold:lie}, if the Lie group $G$ is nilpotent, then the classes of both manifolds are those of the respective bicomplexes of left-invariant forms by \Cref{thm:nilmanifolds-invariant-forms}; we compute them by computer as in \Cref{sec:low-degrees}. In the situation of \Cref{lem:same-manifold}\ref{lem:same-manifold:bundle}, the Fr\"olicher spectral sequences of $X$ and $X'$ are those of the bicomplexes of \Cref{cor:one-fibre-model}, formed with the Hodge decompositions of $c$ on $Z$, resp.\ on $Z'$. We use \Cref{lem:same-manifold}\ref{lem:same-manifold:bundle} mostly as follows: $M$ is the quotient of a product $B$ of compact Riemann surfaces by a finite group $G$ which acts freely by automorphisms of the factors, possibly combined with permutations of isomorphic factors, and $Z'$ is obtained from $Z=B/G$ by replacing the complex structures of the factors in a $G$-stable set $I$ of factors by the conjugate ones. Then $Z'$ is again a K\"ahler manifold, it induces the same orientation as $Z$ if and only if $|I|$ is even, and the Hodge decomposition of $H(Z')=H(B)^G$ is obtained from that of $H(B)$ by exchanging the classes of type $(1,0)$ and $(0,1)$ of the factors in $I$. We then say that $X'$ is obtained from $X$ \emph{by conjugating the factors in $I$}; this is possible whenever no term of the K\"unneth decomposition of $c$ becomes of type $(0,2)$.

\subsubsection{Twistor spaces}\label{sec:thmB-twistor}

Let $m\ge1$ and $n=2m+1$. We use the notation of \Cref{sec:twistor}. Put $\epsilon:=\exp(\tfrac{\pi i}m)$, so that $\epsilon^m=-1$, and consider the lattice and the vector
\[
\Gamma:=\Bigl\{z+wj\in\HH^m\ \Big|\ z\in\ZZ[i]^m,\ \sum_{\nu=1}^mz_\nu\in m\,\ZZ[i],\ w_\nu\in\epsilon^\nu\ZZ[i]\text{ for all }\nu\Bigr\},\qquad t:=\tfrac1{2m}(1,\dots,1),
\]
where $z,w\in\CC^m$, so that $t\in\CC^m\subseteq\HH^m$.
Let $T=\Gamma\backslash\HH^m$, let $Z$ be its twistor space, and let $g\colon T\times\PP^1\to T\times\PP^1$ be the map
\[
g\bigl(z+wj,\zeta\bigr):=\bigl(Az+t+(A_\epsilon w)j,\ \epsilon\zeta\bigr),\qquad(Az)_\nu:=z_{\nu-1},\quad(A_\epsilon w)_\nu:=\epsilon\,w_{\nu-1},
\]
where the indices are read modulo $m$. It is well defined, since $A$ and $A_\epsilon$ preserve the respective parts of $\Gamma$ \textup(note that $\epsilon\cdot\epsilon^m\ZZ[i]=\epsilon\ZZ[i]$\textup).

\begin{proposition}\label{prop:twistor-pair}
The map $g$ generates a cyclic group $G$ of order $2m$ which acts freely on $T\times\PP^1$, by biholomorphisms of the twistor space $Z$ and also by biholomorphisms of the product $T_0\times\PP^1$, where $T_0$ denotes the complex torus $(T,I_0)$. The quotients
\[
X^{\mathrm{tw}}_m:=Z/G\qquad\text{and}\qquad Y^{\mathrm{tw}}_m:=(T_0\times\PP^1)/G
\]
form an admissible pair, $Y^{\mathrm{tw}}_m$ is K\"ahler, and $[X^{\mathrm{tw}}_m]_\cZ$ contains no even zigzags, contains $S^{0,0}_{n-1}$ with multiplicity one and does not contain $S^{n-1,n-1}_{n-1}$. In particular, for $m\ge2$,
\[
\lambda_n\bigl(\Delta(X^{\mathrm{tw}}_m,Y^{\mathrm{tw}}_m)\bigr)=(1,0,0,0,0).
\]
The pair $(Z,T_0\times\PP^1)$ is admissible as well.
\end{proposition}
\begin{proof}
By \eqref{eq:twistor-forms}, $g^*\zeta=\epsilon\zeta$, $g^*\varphi_\nu=dz_{\nu-1}-\epsilon\zeta\,\bar\epsilon\,d\bar w_{\nu-1}=\varphi_{\nu-1}$ and $g^*\psi_\nu=\epsilon\,dw_{\nu-1}+\epsilon\zeta\,d\bar z_{\nu-1}=\epsilon\,\psi_{\nu-1}$, so $g$ is a biholomorphism of $Z$. It is also holomorphic for the product structure, since $A$ and $A_\epsilon$ are $\CC$-linear in the coordinates $z,w$, which are holomorphic for $I_0$. The $\RR$-linear form $f(z+wj):=\tfrac1m\sum_\nu\operatorname{Re}z_\nu$ takes integral values on $\Gamma$ and satisfies $f\circ g=f+\tfrac1{2m}$ on the first factor. Hence $g^k$ has no fixed points for $0<k<2m$, and $g^{2m}$ is the translation by $2mt=(1,\dots,1)\in\Gamma$, since $A^m=1$ and $A_\epsilon^{2m}=\epsilon^{2m}=1$. So $G$ is cyclic of order $2m$ and acts freely. The manifold $Y^{\mathrm{tw}}_m$ is K\"ahler, as one sees by averaging a K\"ahler form of $T_0\times\PP^1$ over $G$.

The complex structure of $Z$ is given at a point $(x,\zeta)$ by $I_\zeta$ on the first factor and the structure of $\PP^1$ on the second, and the structures $I_\zeta$, $\zeta\in\PP^1$, form a connected family; so $Z$ and $T_0\times\PP^1$ induce the same orientation. For both structures, the vertical tangent bundle of the projection to $\PP^1$ is, as a smooth complex vector bundle, pulled back from $\PP^1$. Hence all Chern classes are pulled back from $\PP^1$, their products of degree $n\ge2$ vanish, and the Chern numbers of the quotients by $G$ vanish as well. This shows that both pairs are admissible.

By \Cref{thm:twistor}\ref{thm:twistor:odd}, $[X^{\mathrm{tw}}_m]_\cZ$ contains no even zigzags, the zigzag $S^{n-1,n-1}_{n-1}$ does not occur in \eqref{eq:twistor-class}, and $S^{0,0}_{n-1}=S^{0,0}_{2m}$ occurs with multiplicity $\dim W_{2m,2m}^G$. Now $W_{2m,2m}\cong\operatorname{Sym}^{2m}\mathbb U\otimes\Lambda^{2m}\mathbb E$, as $\mu_{2m,2m}=1$, and under $V^*_\CC\cong\mathbb U\otimes\mathbb E$ the map induced by $g$ on $V^*_\CC$, which sends $dz_\nu,dw_\nu,d\bar w_\nu,d\bar z_\nu$ to $dz_{\nu-1},\epsilon\,dw_{\nu-1},\bar\epsilon\,d\bar w_{\nu-1},d\bar z_{\nu-1}$, is the tensor product $u\otimes e$ of the maps
\[
u\colon X\mapsto qX,\ Y\mapsto\bar qY\qquad\text{and}\qquad e\colon e_\nu\mapsto\bar q\,e_{\nu-1},\ f_\nu\mapsto q\,f_{\nu-1},\qquad q:=\exp(\tfrac{\pi i}{2m}).
\]
The determinant of $e$ is one, so $g$ acts on $W_{2m,2m}$ through $\operatorname{Sym}^{2m}(u)$, with the eigenvalues $q^{2m-2l}=\epsilon^{m-l}$, $0\le l\le2m$. Exactly one of them, for $l=m$, equals one. Hence $\dim W_{2m,2m}^G=1$. Finally, the class of the K\"ahler manifold $Y^{\mathrm{tw}}_m$ consists of dots, and none of the zigzags $S^{0,0}_{n-1}$, $S^{n-1,n-1}_{n-1}$ is a dot.
\end{proof}

\subsubsection{Dimensions three and four}\label{sec:thmB-low}

\medskip\noindent\emph{Admissible pairs of threefolds.} We use complex structures on four solvmanifolds.

\smallskip\noindent\emph{\textup{(a)} The Iwasawa manifold.} Let $N_9=\Gamma\backslash G$ be as in \Cref{tab:low-degrees}, with left-invariant forms $\theta^1,\theta^2,\theta^3$ of type $(1,0)$ such that $d\theta^3=\theta^{12}$, and write $\theta^j=f^{2j-1}+if^{2j}$ with real forms $f^1,\dots,f^6$. For a complex number $D=x+iy$ with $h:=\sqrt{1+4x-4y^2}>0$ define real left-invariant forms $e^1,\dots,e^6$ by
\begin{gather*}
f^1=e^1+\tfrac12e^3-ye^4,\qquad f^2=\tfrac h2e^4,\qquad f^3=e^3,\\
f^4=\tfrac1h(-2e^2+2ye^3+e^4),\qquad f^5=e^5,\qquad f^6=\tfrac1h(e^6+2ye^5).
\end{gather*}
Then $f^1\cdots f^6=h^{-1}e^1\cdots e^6$, and the forms $\omega^j:=e^{2j-1}+ie^{2j}$ satisfy
\begin{equation}\label{eq:chen}
d\omega^1=d\omega^2=0,\qquad d\omega^3=\omega^{12}+\omega^{1\bar1}+D\,\omega^{2\bar2}.
\end{equation}
So they span the forms of type $(1,0)$ of a left-invariant complex structure $J_D$ on $G$ which induces the same orientation as the given one.

\smallskip\noindent\emph{\textup{(b)} A product of Heisenberg manifolds.} Let $M_{3,3}$ be the product of two copies of the quotient of the real Heisenberg group of dimension three by its integral lattice, with left-invariant real forms $a_\pm,b_\pm,c_\pm$ such that $da_\pm=db_\pm=0$ and $dc_\pm=a_\pm b_\pm$. For real $s>\tfrac12$ put $u:=\sqrt{4s^2-1}$ and define real left-invariant forms $e^1,\dots,e^6$ by
\[
a_\pm=e^1-\tfrac1{2s}e^3\pm\tfrac u{2s}e^4,\qquad b_\pm=-2s\,e^2\mp u\,e^3-e^4,\qquad c_\pm=e^6\pm u\,e^5.
\]
The determinant of this change of coframe, expressing $a_+,b_+,c_+,a_-,b_-,c_-$ in terms of $e^1,\dots,e^6$, is $-8u^3$, and the forms $\omega^j:=e^{2j-1}+ie^{2j}$ satisfy
\begin{equation}\label{eq:split-heisenberg}
d\omega^1=d\omega^2=0,\qquad d\omega^3=-\omega^{12}+s\,(\omega^{1\bar1}-\omega^{2\bar2}).
\end{equation}
So they define left-invariant complex structures $J_s$, $s>\tfrac12$, on $M_{3,3}$, all inducing the same orientation.

\smallskip\noindent\emph{\textup{(c)} A three-step nilmanifold.} Let $M_{15}$ be a nilmanifold with left-invariant real forms $f^1,\dots,f^6$ such that $df^1=df^2=df^3=0$, $df^4=f^{12}$, $df^5=f^{13}-f^{24}$ and $df^6=f^{14}+f^{23}$. For real numbers $\rho,\beta,\gamma$ such that $\xi_1:=\rho+\beta-\gamma$, $\xi_2:=-\rho+\beta-\gamma$ and $\xi_4:=\rho+\beta+\gamma$ are positive and $\xi_3:=\rho-\beta-\gamma$ is negative, put $a_0:=\sqrt{-\xi_2\xi_4/(\xi_1\xi_3)}$ and
\[
e^1:=a_0f^1,\quad e^2:=f^2,\quad e^3:=\tfrac{2\xi_2}{\xi_1}f^3,\quad e^4:=-2a_0f^4,\quad e^5:=2a_0\xi_2f^5,\quad e^6:=-2a_0^2\xi_3f^6.
\]
The determinant of this change of coframe is negative, and the forms $\omega^j:=e^{2j-1}+ie^{2j}$ satisfy
\begin{equation}\label{eq:h15}
d\omega^1=0,\qquad d\omega^2=\omega^{1\bar1},\qquad d\omega^3=\rho\,\omega^{12}+\beta\,\omega^{1\bar2}+\gamma\,\omega^{2\bar1}.
\end{equation}
So they define left-invariant complex structures $J_{\rho,\beta,\gamma}$ on $M_{15}$, all inducing the same orientation. For $(\rho,\beta,\gamma)=(0,1,\tfrac14)$ we obtain the manifold $N_6$ of \Cref{tab:low-degrees}.

\smallskip\noindent\emph{\textup{(d)} The solvmanifold $\Sigma$.} Let $\Sigma=\Gamma\backslash R$ be the solvmanifold of \Cref{sec:low-degrees}, with the left-invariant forms $\omega^1,\omega^2,\omega^3$ of \eqref{eq:Sigma-structure}.

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}rlll@{}}
\toprule
no. & manifold & $X$ & $X'$ \textup(resp.\ its forms of type $(1,0)$\textup)\\
\midrule
$1$ & $N_9$ & $N_9$ & $\theta^1,\ \theta^2+\bar\theta^1,\ \theta^3$\\
$2$ & $N_9$ & $J_D$, $D=\tfrac14$ & $J_D$, $D=\tfrac12(1+i)$\\
$3$ & $N_9$ & $J_D$, $D=\tfrac14$, with coframe $\omega^1,\omega^2,\omega^3$ & $\bar\omega^1,\ \omega^2,\ \bar\omega^3$\\
$4$ & $M_{3,3}$ & $J_s$, $s=1$ & $J_s$, $s=2$\\
$5$ & $M_{15}$ & $J_{0,1,1/4}$, i.e.\ $N_6$ & $J_{1,2,0}$\\
$6$ & $M_{15}$ & $J_{1,2,0}$ & $J_{1,4,1/2}$\\
$7$ & $\Sigma$ & $\Sigma$ & $\bar\omega^1,\ \omega^2,\ \bar\omega^3$\\
$8$ & $\Sigma$ & $\Sigma$ & $\omega^1,\ \bar\omega^2,\ \bar\omega^3$\\
$9$ & $\Sigma$ & $\Sigma$ & $\omega^1,\ \omega^2+\tfrac12\bar\omega^3,\ \omega^3$\\
$10$ & $\Sigma$ & $\Sigma$ & $\omega^1,\ \omega^2+\tfrac12\bar\omega^1,\ \omega^3+\tfrac12\bar\omega^3$\\
$11$ & $\Sigma$ & $\Sigma$ & $\omega^1,\ \omega^2+\tfrac12\bar\omega^1,\ \omega^3$\\
$12$ & $\Sigma$ & $\Sigma$ & $\omega^1,\ \omega^2,\ \omega^3+s\,\bar\omega^1$, for small real $s\neq0$\\
$14$ & $T\times\PP^1$, $m=1$ & $Z$ & $T_0\times\PP^1$\\
$15$ & $(T\times\PP^1)/G$, $m=1$ & $X^{\mathrm{tw}}_1$ & $Y^{\mathrm{tw}}_1$\\
\bottomrule
\end{tabular}
\caption{Admissible pairs $(X,X')$ of compact complex threefolds. In the rows $1$--$12$, both are left-invariant complex structures on the indicated solvmanifold; the rows $14$ and $15$ refer to \Cref{prop:twistor-pair}. The number $13$ is reserved for the element $\Delta_{13}$ in the proof of \Cref{prop:B-low}.}\label{tab:B-three}
\end{table}

\begin{lemma}\label{lem:B-three}
The pairs $(X,X')$ in \Cref{tab:B-three} are admissible, and their differences $\Delta_i:=\Delta(X,X')$, where $i$ is the number of the row, are
\begin{align*}
\Delta_{1}&=\os{S^{1,0}_{1,1}}3+\os{S^{1,1}_{1,1}}3-\os{S^{0,1}_2}3+\os{S^{0,2}_2}3+\os{S^{1,1}_2}3-\gen L_3',\\
\Delta_{2}&=\os{S^{1,1}_2}3-\os{S^{2,1}_2}3+\gen L_3'-\os{S^{1,1}_3}3+\os{S^{1,2}_3}3,\\
\Delta_{3}&=-\os{S^{0,1}_{1,1}}3-\os{S^{0,2}_2}3+\os{S^{1,1}_2}3+\gen L_3',\\
\Delta_{4}&=2\gen L_3-2\os{S^{0,1}_2}3+2\os{S^{1,1}_2}3,\\
\Delta_{5}&=\os{S^{0,1}_{1,1}}3-\os{S^{0,2}_{1,1}}3-2\os{S^{1,1}_{1,1}}3+\gen E_3+\os{S^{0,1}_2}3-\os{S^{2,1}_2}3,\\
\Delta_{6}&=\os{S^{0,2}_{1,1}}3+2\os{S^{1,1}_{1,1}}3-\gen E_3-\os{S^{0,1}_2}3+\os{S^{0,2}_2}3,\\
\Delta_{7}&=-2\os{S^{0,1}_{1,1}}3-2\os{S^{0,2}_{1,1}}3+\gen E_3'+\gen E_3-\os{S^{0,2}_2}3+2\os{S^{1,1}_2}3-\os{S^{0,3}_3}3+\os{S^{1,2}_3}3,\\
\Delta_{8}&=-2\os{S^{1,0}_{1,1}}3-2\os{S^{1,1}_{1,1}}3+\gen E_3'+\gen E_3-\os{S^{0,2}_2}3+2\os{S^{1,1}_2}3-\os{S^{0,3}_3}3+\os{S^{1,2}_3}3,\\
\Delta_{9}&=-\os{S^{0,1}_{1,1}}3-\os{S^{1,1}_{1,1}}3+\gen E_3'+\gen E_3-\os{S^{0,1}_2}3+3\os{S^{1,1}_2}3-\gen L_3',\\
\Delta_{10}&=\gen E_3'+\gen E_3,\\
\Delta_{11}&=-\os{S^{0,1}_{1,1}}3-\os{S^{0,2}_{1,1}}3-\os{S^{1,0}_{1,1}}3-\os{S^{1,1}_{1,1}}3+\gen E_3'+\gen E_3,\\
\Delta_{12}&=\gen E_3'+\gen E_3-2\os{S^{0,0}_1}3+\os{S^{0,1}_1}3-\gen L_3+3\os{S^{1,1}_2}3-\os{S^{2,1}_2}3,\\
\Delta_{14}&=4\os{S^{0,0}_1}3-2\os{S^{0,1}_1}3+3\gen L_3-\os{S^{0,2}_2}3-\os{S^{1,1}_2}3+4\os{S^{1,1}_3}3-4\os{S^{1,2}_3}3,\\
\Delta_{15}&=2\os{S^{0,0}_1}3-\os{S^{0,1}_1}3+\gen L_3-\os{S^{1,1}_2}3+2\os{S^{1,1}_3}3-2\os{S^{1,2}_3}3.
\end{align*}
\end{lemma}
\begin{proof}
For the rows $14$ and $15$, admissibility is part of \Cref{prop:twistor-pair}; the classes of $Z$ and $X^{\mathrm{tw}}_1$ are given by \eqref{eq:twistor-class}, and those of the K\"ahler manifolds $T_0\times\PP^1$ and $Y^{\mathrm{tw}}_1$ by their Hodge numbers, i.e.\ by the dimensions of the spaces of $G$-invariants in $\Lambda^{p,q}_0\otimes H^{\bullet,\bullet}(\PP^1)$.

In the rows $1$--$12$, the displayed forms of type $(1,0)$ define left-invariant almost complex structures, and these are integrable, since the differentials of the forms have no components of type $(0,2)$; for the rows $2$, $4$, $5$ and $6$ this is \eqref{eq:chen}, \eqref{eq:split-heisenberg} and \eqref{eq:h15}. The orientations of $X$ and $X'$ agree by \Cref{lem:same-manifold}\ref{lem:same-manifold:lie} and the discussion above: in the rows $3$, $7$ and $8$ two forms are conjugated, and in the rows $1$, $9$, $10$, $11$ and $12$ the determinant $\det(1-s\bar s)$ equals $1$, $1$, $\tfrac34$, $1$ and $1$. Thus all pairs are admissible. In the rows $1$--$6$, the classes of $X$ and $X'$ are those of the bicomplexes of left-invariant forms by \Cref{thm:nilmanifolds-invariant-forms}. The same holds in the rows $7$--$11$ by \Cref{thm:solvmanifolds}\ref{thm:solvmanifolds:invariant}: in each case, the complex structure of $X'$ is a left-invariant complex structure on $R=\CC\ltimes\CC^2$ for which the projection to $\CC$ is holomorphic with respect to a suitable $\RR$-linear coordinate $w'$ on $\CC$, namely $w'=\bar w$ in the rows $7$ and $8$, $w'=w+\tfrac12\bar w$ in row $10$, and $w'=w$ in the rows $9$ and $11$. As in the proof of \Cref{lem:solvmanifold}, the maps $\mu_l$ are $\pm w,\pm\bar w$. For $w'=\bar w$ and $w'=w$ the assumption of \Cref{thm:solvmanifolds}\ref{thm:solvmanifolds:invariant} is verified as there. For $w'=w+\tfrac12\bar w$ we have $w=\tfrac43w'-\tfrac23\bar w'$, so the antilinear parts $\mu_I''$ are the maps $c\,\bar w'$ with $c\in\{0,\pm\tfrac23,\pm\tfrac43,\pm2\}$, and at the element $w'=\tfrac{\pi i}4$ of the lattice, the image of $w=\tfrac{\pi i}2$, the imaginary part of $c\,\bar w'$ is $-\tfrac{c\pi}4\notin\pi\ZZ$ for $c\neq0$. Finally, in row $12$, the bicomplex of left-invariant forms of $X'=X'_s$ does not depend on $s\neq0$ up to isomorphism, since $\omega^1\mapsto r\omega^1$, $\omega^2\mapsto r\omega^2$, $\omega^3\mapsto\omega^3$ defines an automorphism of the Lie algebra for every real $r\neq0$, and for sufficiently small $s$ the inclusion of left-invariant forms is a pluripotential quasi-isomorphism by \Cref{lem:invariant-open}, since it is one for $s=0$ by the proof of \Cref{lem:solvmanifold}. The classes of the bicomplexes of left-invariant forms were computed by computer.
\end{proof}

\begin{proposition}\label{prop:ES-pair}
There are compact complex threefolds $X_{\mathrm{ES}}$ and $X'_{\mathrm{ES}}$ which are fibres of a smooth family of compact complex manifolds over an interval, in particular oriented diffeomorphic with the same Chern numbers, such that the integer
\[
\nu_3\bigl(\Delta(X_{\mathrm{ES}},X'_{\mathrm{ES}})\bigr),\qquad\text{where }\nu_3:=m_{S^{0,2}_{1,1}}+m_{S^{1,1}_{1,1}}+m_{S^{0,1}_2},
\]
is odd.
\end{proposition}
\begin{proof}
\emph{The family.} Let $C$ be a compact Riemann surface of genus $g\ge2$ with universal covering $\mathbb D\to C$, and equip the unit disc $\mathbb D$ and $\PP^1$ with the metrics of curvature $-1$ and $1$. For a homomorphism $\rho\colon\pi_1(C)\to SU(2)$ let
\[
M_\rho:=(\mathbb D\times\PP^1)/\pi_1(C),
\]
where $\pi_1(C)$ acts by deck transformations on $\mathbb D$ and through $\rho$ on $\PP^1$. This is a free and properly discontinuous action by holomorphic isometries of the product metric. So $M_\rho$ is a compact K\"ahler surface of zero scalar curvature, the projectivisation of a flat holomorphic vector bundle of rank two on $C$. With the orientation opposite to the complex one, a K\"ahler surface of zero scalar curvature is self-dual \cite[\S5]{ES93}, i.e.\ anti-self-dual for the complex orientation as in \Cref{sec:twistor}, so that its twistor space is a complex threefold. The twistor space $Z_\rho$ of $M_\rho$ is the quotient of the twistor space $\widetilde Z$ of $\mathbb D\times\PP^1$ by $\pi_1(C)$, which acts on $\widetilde Z$ by the biholomorphisms induced by the above isometries.

Now choose generators $a_1,b_1,\dots,a_g,b_g$ of $\pi_1(C)$ subject to the single relation $\prod_i[a_i,b_i]=1$, and smooth paths $t\mapsto A_t$ and $t\mapsto B_t$ in $SU(2)$, $t\in[0,1]$, with $A_0=B_0=1$ and $A_1B_1\neq B_1A_1$. Since $[A_t,B_t][B_t,A_t]=1$, there are homomorphisms $\rho_t\colon\pi_1(C)\to SU(2)$ with
\[
\rho_t(a_1)=\rho_t(b_2)=A_t,\qquad\rho_t(b_1)=\rho_t(a_2)=B_t,\qquad\rho_t(a_i)=\rho_t(b_i)=1\quad(i\ge3).
\]
The group $\pi_1(C)$ acts freely and properly discontinuously on $\widetilde Z\times[0,1]$, by the action defined by $\rho_t$ on $\widetilde Z\times\{t\}$. The quotient is a proper submersion onto $[0,1]$ whose fibre over $t$ is $Z_{\rho_t}$, and the complex structures of the fibres depend smoothly on $t$. By Ehresmann's theorem, it is a trivial bundle of smooth manifolds, and its vertical tangent bundle is a complex vector bundle which restricts to the tangent bundle of each fibre. Hence
\[
X_{\mathrm{ES}}:=Z_{\rho_0}\qquad\text{and}\qquad X'_{\mathrm{ES}}:=Z_{\rho_1}
\]
are oriented diffeomorphic and have the same Chern numbers. Here $X_{\mathrm{ES}}$ is the twistor space of $M_{\rho_0}=C\times\PP^1$.

\emph{Holomorphic vector fields.} The holomorphic vector fields of $C\times\PP^1$ are those of $\PP^1$. They form a space of dimension three, and none of them except zero is parallel. On the other hand, $M_{\rho_1}$ has no non-zero holomorphic vector fields. Indeed, as $g\ge2$, a holomorphic vector field on $M_\rho$ is tangent to the fibres of $M_\rho\to C$, so it is given by a holomorphic section of the flat vector bundle on $C$ associated with the adjoint action of $\rho$ on $\mathfrak{sl}_2(\CC)$, cf.\ \cite[p.~664]{ES93}. This bundle carries a flat Hermitian metric. Hence its holomorphic sections are parallel \textup(for a holomorphic section $s$, the function $|s|^2$ is subharmonic, hence constant, and then $s$ is parallel\textup), i.e.\ they are given by the elements of $\mathfrak{sl}_2(\CC)$ which commute with $\rho(\pi_1(C))$. For $\rho=\rho_1$ the only such element is zero, by Schur's lemma, since $A_1$ and $B_1$ have no common eigenvector \textup(the orthogonal complement of a common eigenvector would be another one, and $A_1$, $B_1$ would commute\textup).

\emph{The multiplicities.} Let $Z$ be the twistor space of a compact K\"ahler surface $M$ of zero scalar curvature, with projection $\nu\colon Z\to M$, where $M$ is oriented as above, so that it is self-dual. By \cite[Prop.~3.3 and \S4]{ES93}: $H^{p,0}_{\dbar}(Z)=0$ for $p\ge1$; the only differentials $d_1$ of the Fr\"olicher spectral sequence of $Z$ which can be non-zero are $E_1^{1,q}\to E_1^{2,q}$ for $q=1,2$; the kernel of $d_1$ on $E_1^{1,1}$ has dimension $1+b_+(M)$; and the spectral sequence degenerates at $E_2$. By \cite[Thm.~5.3]{ES93}, $h^{1,1}_{\dbar}(Z)-1-b_+(M)$ is the dimension of the space of holomorphic vector fields of $M$ modulo the parallel ones. Hence $m_{S^{0,2}_{1,1}}(Z)=0$, and $m_{S^{1,1}_{1,1}}(Z)$, the rank of $d_1$ on $E_1^{1,1}$, equals $3$ for $M=C\times\PP^1$ and $0$ for $M=M_{\rho_1}$.

Finally, $m_{S^{0,1}_2}(Z)=0$. Indeed, $F^2H^2_{dR}(Z)=0$ since $H^{2,0}_{\dbar}(Z)=0$, so $F^1H^2_{dR}(Z)\cong E_2^{1,1}$ has dimension $1+b_+(M)$. On the other hand, the pullbacks $\nu^*\psi$ of the self-dual harmonic $2$-forms $\psi$ on $M$ are closed real forms of type $(1,1)$ on $Z$, since self-dual forms are of type $(1,1)$ for all complex structures parametrised by the fibres of $\nu$; and so is the Chern form of the anticanonical bundle of $Z$ with respect to a Hermitian metric, whose class restricts to a non-zero class on the fibres. By the Leray--Hirsch theorem, the classes of these forms span a subspace of dimension $1+b_+(M)$ of $F^1H^2_{dR}(Z)\cap\bar F^1H^2_{dR}(Z)$. Therefore $F^1H^2_{dR}(Z)=\bar F^1H^2_{dR}(Z)$, and $m_{S^{0,1}_2}(Z)=\dim\gr_F^0\gr_{\bar F}^1H^2_{dR}(Z)=0$ by \Cref{prop:cohomology-zigzags}. Altogether, $\nu_3(\Delta(X_{\mathrm{ES}},X'_{\mathrm{ES}}))=3$.
\end{proof}

\begin{proof}[Proof of \Cref{prop:B-low} for $n=3$]
Let $\Delta_{13}:=(\gen A+\gen B)\gen S=\os{S^{0,2}_2}3-2\os{S^{1,1}_2}3+\os{S^{0,3}_3}3-\os{S^{1,2}_3}3$, which lies in $\mathcal I^0_3$ by \Cref{lem:kaehler-comparisons}, and let $\mathcal W_3\subseteq\mathcal I^0_3$ be the subgroup generated by $\Delta_1,\dots,\Delta_{15}$. The group $\mathcal K^0_3$ is a direct summand of $\cU_3$ of rank $13$. Writing the $\Delta_i$ in the basis of $\cU_3$ given by the $18$ orbit sums, one obtains a matrix with elementary divisors $1$ \textup($12$ times\textup) and $2$. Hence $\mathcal W_3$ has index two in $\mathcal K^0_3$. The homomorphism $\nu_3$ of \Cref{prop:ES-pair} takes even values on all $\Delta_i$, as one reads off from \Cref{lem:B-three}. By \Cref{prop:ES-pair}, $\nu_3$ is odd on the element $\Delta(X_{\mathrm{ES}},X'_{\mathrm{ES}})\in\mathcal I^0_3\subseteq\mathcal K^0_3$, which therefore does not lie in $\mathcal W_3$. As $\mathcal W_3$ has index two in $\mathcal K^0_3$, we get $\mathcal K^0_3=\mathcal W_3+\ZZ\,\Delta(X_{\mathrm{ES}},X'_{\mathrm{ES}})\subseteq\mathcal I^0_3$.
\end{proof}

\medskip\noindent\emph{Admissible pairs of fourfolds.} Consider the complex structure equations
\begin{equation}\label{eq:B-four-nil}
\begin{aligned}
N_{17}\colon&\quad d\omega^3=-\omega^{1\bar1}-\omega^{2\bar1}-\omega^{2\bar2},\quad d\omega^4=\omega^{12}-\omega^{13}+\omega^{2\bar3},\\
N_{18}\colon&\quad d\omega^3=-(\omega^1+\omega^2)(\bar\omega^1+\bar\omega^2),\quad d\omega^4=-\omega^{13}+\omega^{2\bar3},\\
N_{19}\colon&\quad d\omega^3=\omega^{1\bar1}-\omega^{1\bar2}+\omega^{2\bar1}+\omega^{2\bar2},\quad d\omega^4=\omega^{12}+\omega^{13}-\omega^{2\bar3}+2\omega^{1\bar1}-\omega^{1\bar2}-\omega^{2\bar1}+\omega^{2\bar2},\\
N_{20}\colon&\quad d\omega^3=2\omega^{12}+2\omega^{1\bar1}+2\omega^{2\bar2},\quad d\omega^4=2\omega^{12}-2\omega^{13}-\omega^{1\bar3}-\omega^{3\bar2}+\omega^{1\bar1}-2\omega^{1\bar2}-\omega^{2\bar2},
\end{aligned}
\end{equation}
with $d\omega^1=d\omega^2=0$ in all cases. As for the nilmanifolds of \Cref{tab:low-degrees}, each system defines a nilpotent Lie group with a left-invariant complex structure which contains a lattice, and we denote the resulting nilmanifolds by $N_{17},\dots,N_{20}$. Further, let $Q_4$ be the nilmanifold of \eqref{eq:Qn} for $n=4$, with the forms $\zeta^1,\zeta^2,\upsilon,\vartheta$ of type $(1,0)$.

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}rlll@{}}
\toprule
no. & forms of type $(1,0)$ of $X$ & forms of type $(1,0)$ of $X'$ & $\kappa_4(\Delta(X,X'))$\\
\midrule
$1$ & $N_{17}$ & $\omega^1+\tfrac12\bar\omega^1,\ \omega^2,\ \omega^3,\ \omega^4$ & $(-1,0,0,0,-1,0)$\\
$2$ & $N_{18}$ & $\omega^1+\tfrac12(\bar\omega^1+\bar\omega^2),\ \omega^2,\ \omega^3,\ \omega^4$ & $(0,0,0,0,-1,-3)$\\
$3$ & $N_{17}$ & $\omega^1,\ \omega^2,\ \omega^3+\tfrac12\bar\omega^2,\ \omega^4$ & $(0,0,0,0,0,1)$\\
$4$ & $Q_4$ & $\bar\zeta^1,\ \zeta^2,\ \bar\upsilon,\ \vartheta$ & $(1,1,0,0,1,1)$\\
$5$ & $\omega^1,\ \omega^2,\ \omega^3+3\bar\omega^3,\ \omega^4$ on $N_{19}$ & $\omega^1,\ \omega^2,\ \bar\omega^3,\ \omega^4$ & $(0,0,0,0,0,1)$\\
$6$ & $N_{20}$ & $\omega^1,\ \omega^2+\tfrac13\bar\omega^2,\ \omega^3,\ \omega^4$ & $(0,0,0,0,0,0)$\\
$7$ & $\omega^1,\ \omega^2+3\bar\omega^2,\ \omega^3,\ \omega^4$ on $N_{20}$ & $\omega^1,\ \bar\omega^2,\ \omega^3,\ \omega^4$ & $(1,0,0,0,1,0)$\\
\bottomrule
\end{tabular}
\caption{Admissible pairs $(X,X')$ of left-invariant complex structures on nilmanifolds of dimension four.}\label{tab:B-four}
\end{table}

\begin{lemma}\label{lem:B-four}
The pairs in \Cref{tab:B-four} are admissible, and their differences $\Delta'_1,\dots,\Delta'_7$ have the stated images under $\kappa_4$. Moreover,
\[
\mathcal K^0_4\cap\ker\bigl(m_{S^{0,3}_{1,3}},m_{S^{0,2}_{1,3}}\bigr)=\cU_1\cdot\mathcal K^0_3+\sum_{i=1}^7\ZZ\,\Delta'_i.
\]
\end{lemma}
\begin{proof}
One checks that all forms of type $(1,0)$ in the table have differentials without component of type $(0,2)$. By \Cref{lem:same-manifold}\ref{lem:same-manifold:lie}, the orientations agree: in the rows $1$, $2$, $3$ and $6$ the determinant $\det(1-s\bar s)$ is $\tfrac34$, $\tfrac34$, $1$ and $\tfrac89$, in row $4$ two forms are conjugated, and in the rows $5$ and $7$ both structures induce the orientation opposite to that of $N_{19}$, resp.\ $N_{20}$, the determinant being $1-9=-8$ for $X$ and one form being conjugated for $X'$. The classes are those of the bicomplexes of left-invariant forms by \Cref{thm:nilmanifolds-invariant-forms} and were computed by computer. The last statement is a computation with integral matrices: the right hand side is contained in the left hand side, since the two multiplicities vanish on $D_4$ and on the $\Delta_i'$ by \Cref{lem:low-coordinates}; the left hand side is a direct summand of $\cU_4$ of rank $32-2=30$, by \Cref{prop:B-generators}\ref{prop:B-generators:lifts}; and the products of $\gen A$ and $\gen B$ with a basis of $\mathcal K^0_3$, together with the $\Delta'_i$, form a matrix all of whose $30$ non-zero elementary divisors are equal to one.
\end{proof}

For the two remaining directions we use principal elliptic bundles. The first pair is $(\check X_4,\check X_4')$, the case $n=4$ of the pairs $(X_n,X_n')$ defined in \Cref{sec:thmB-stable} below. For the second one, let $E_0$ be the elliptic curve $v^2=u^3+1$ and $C_0$ the curve of genus two $y^2=x^6+1$, with the two maps $C_0\to E_0$ of degree two given by $(x,y)\mapsto(x^2,y)$ and $(x,y)\mapsto(x^{-2},yx^{-3})$. Let $\varepsilon_0\in H^{1,0}(E_0)$ be a non-zero class with periods in $\QQ(\sqrt{-3})$, and let $\alpha,\beta\in H^{1,0}(C_0)$ be its pullbacks along the two maps; as for the Bolza curve in \Cref{sec:low-degrees}, $\alpha\bar\alpha=\beta\bar\beta\neq0$ and $\alpha\bar\beta=0$. On $B_0:=C_0\times C_0\times C_0$, with the indices referring to the factors, consider
\[
c_0:=-\alpha_1\alpha_3+\beta_1\beta_2+\alpha_2\alpha_3-\beta_2\alpha_3+\alpha_2\bar\beta_3+\alpha_3\bar\beta_2\in H^{2,0}(B_0)\oplus H^{1,1}(B_0).
\]
A non-zero integral multiple of $c_0$ is the characteristic class of a holomorphic principal bundle $\Xi\to B_0$ with fibre $\CC/(\ZZ+\sqrt{-3}\,\ZZ)$, by \Cref{cor:one-fibre-model}. For real $s$ with $|s|<1$, the subspace of $H^1(C_0;\CC)$ spanned by $\alpha$ and $\beta-s\bar\beta$ is isotropic for the cup product and positive, i.e.\ a point of the Siegel upper half space of genus two. The period map from the Teichm\"uller space of genus two to the Siegel upper half space is a local isomorphism: both spaces have dimension three, and its differential is dual to the multiplication map $\operatorname{Sym}^2H^0(K)\to H^0(K^2)$, which is an isomorphism in genus two. Hence, for small $s$, the above subspace is the space of classes of type $(1,0)$ of a complex structure $C_0(s)$ on the oriented surface underlying $C_0$, depending continuously on $s$. Since $\bar\beta=(1-s^2)^{-1}\bigl((\bar\beta-s\beta)+s(\beta-s\bar\beta)\bigr)$, the class $c_0$ has no component of type $(0,2)$ on $C_0\times C_0\times C_0(s)$ either. Let $\Xi_s$ be the complex manifold obtained from \Cref{lem:same-manifold}\ref{lem:same-manifold:bundle} for this complex structure on the base; then $(\Xi,\Xi_s)$ is an admissible pair.

\begin{proof}[Proof of \Cref{prop:B-low} for $n=4$]
By \Cref{prop:lower-selector} and \Cref{prop:B-imported}\ref{prop:B-imported:lower} for $n=4$, resp.\ by \Cref{prop:B-imported}\ref{prop:B-imported:upper-four}, the differences of the two admissible pairs of fourfolds constructed above are mapped to $(0,1)$ and to $(1,0)$ by $(m_{S^{0,3}_{1,3}},m_{S^{0,2}_{1,3}})$. Subtracting integral multiples of these two differences from a given element of $\mathcal K^0_4$, we obtain an element of the left hand side in \Cref{lem:B-four}. As $\cU_1\cdot\mathcal K^0_3=\cU_1\cdot\mathcal I^0_3\subseteq\mathcal I^0_4$ by the case $n=3$, the claim follows from \Cref{lem:B-four}.
\end{proof}

\subsubsection{Stable dimensions}\label{sec:thmB-stable}

Let $n\ge5$. The elements $\gen y_1,\dots,\gen y_5$ of \Cref{prop:B-stable} are listed in \Cref{tab:B-stable}. Wherever possible, the pairs are obtained from the manifolds used for \Cref{thm:A-zigzags} in \Cref{sec:stable-generators} by adding a second complex structure. The Oeljeklaus--Toma manifolds $T_n$ used there are replaced by the twistor pairs of \Cref{prop:twistor-pair} and by nilmanifolds.

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}llll@{}}
\toprule
element & $n$ & admissible pairs & $\lambda_n$\\
\midrule
$\gen y_1$ & $n\ge5$ odd & $(X^{\mathrm{tw}}_m,Y^{\mathrm{tw}}_m)$, $m=\tfrac{n-1}2$, \Cref{prop:twistor-pair} & $(1,0,0,0,0)$\\
 & $n=6$ & $(N_{16}',N_{16}'')$, \eqref{eq:N14-16} & $(1,0,0,0,0)$\\
 & $n\ge8$ even & $(M_n,M_n')$, \eqref{eq:ladder} & $(1,0,0,0,0)$\\
\addlinespace
$\gen y_2$ & $n\ge5$ odd & $(H_n,H_n^0)$ & $(*,1,0,0,0)$\\
 & $n\ge6$ even & $(Q_n,Q_n')$ & $(0,1,0,0,0)$\\
\addlinespace
$\gen y_3$ & $n=5$ & $(N_{14}',N_{14})$ & $(0,0,0,0,1)$\\
 & $n=6$ & $(N_{16},N_{16}')$, \eqref{eq:N14-16} & $(0,0,0,0,1)$\\
 & $n\ge7$ & $(Y_n,Y_n')$ & $(*,*,0,0,1)$\\
\addlinespace
$\gen y_4$ & $n\ge5$ & $(X_n,X_n')$ & $(*,*,0,1,*)$\\
\addlinespace
$\gen y_5$ & $n=5$ & $(V_5,V_5')$ & $(*,*,1,0,*)$\\
 & $n\ge6$ & $(\widetilde W_n,\widetilde W_n')$ and $(W_n,W_n')$, \Cref{prop:stable-upper,prop:B-imported} & $(*,*,1,0,*)$\\
\bottomrule
\end{tabular}
\caption{The elements $\gen y_1,\dots,\gen y_5\in\mathcal I^0_n$ of \Cref{prop:B-stable}. Each of them is the difference $\Delta(X,X')$ of the indicated admissible pair $(X,X')$; in the last row, $\gen y_5=\Delta(\widetilde W_n,\widetilde W_n')-\Delta(W_n,W_n')$.}\label{tab:B-stable}
\end{table}

\medskip\noindent\emph{The pairs $(H_n,H_n^0)$, for odd $n$.} Let $n=2m+1\ge5$, and let $G$ be the complex Heisenberg group of dimension $n$, with left-invariant holomorphic forms $\phi_l,\psi_l$ \textup($1\le l\le m$\textup) and $\rho$ such that $d\phi_l=d\psi_l=0$ and $d\rho=-\sum_l\phi_l\psi_l$, and with a lattice $\Gamma$. We denote by $H_n^0=\Gamma\backslash G$ the resulting complex parallelisable nilmanifold. The forms
\[
\omega^{2l-1}:=\phi_l,\qquad\omega^{2l}:=\psi_l+i\,\bar\phi_l,\qquad\omega^{2m+1}:=\rho
\]
satisfy the equations \eqref{eq:Hn}. So they define a left-invariant complex structure on $G$, and we may take for $H_n$ the manifold $\Gamma\backslash G$ with this structure. By \Cref{lem:same-manifold}\ref{lem:same-manifold:lie}, where now $s\bar s=0$, the pair $(H_n,H_n^0)$ is admissible. The bicomplex of left-invariant forms of $H_n^0$ is the tensor product of the complex $(\Lambda^\bullet\g^{1,0},\del)$, placed in the bidegrees $(p,0)$, with its conjugate. The indecomposable summands of the former are dots and zigzags of length two, so those of the tensor product are dots, even zigzags of length two and squares. Hence $\lambda_n(H_n^0)=0$, and $\lambda_n(\Delta(H_n,H_n^0))=\lambda_n(H_n)=(*,1,0,0,0)$ by \Cref{lem:Hn}.

\medskip\noindent\emph{Nilmanifolds.} Let $N_{16}$ be the nilmanifold of dimension six defined by \eqref{eq:N14-16}, 
and let $N_{16}'$, resp.\ $N_{16}''$, be the same manifold with the left-invariant complex structure for which the forms of type $(1,0)$ are spanned by $\bar\omega^1,\omega^2,\bar\omega^3,\omega^4,\omega^5,\omega^6$, resp.\ by $\bar\omega^1,\bar\omega^2,\omega^3,\omega^4,\bar\omega^5,\bar\omega^6$. For even $n=8+2k\ge8$, let $M_n$ be a nilmanifold with the complex structure equations
\begin{equation}\label{eq:ladder}
\begin{gathered}
d\omega^3=\omega^{1\bar1},\quad d\omega^4=\omega^{3\bar1},\quad d\omega^5=-2\omega^{2\bar1},\quad d\omega^6=\omega^{2\bar2},\quad d\omega^7=\omega^{13},\quad d\omega^8=\omega^{6\bar2},\\
d\pi^j=\omega^1\pi^{j-1},\quad d\kappa^j=\kappa^{j-1}\bar\omega^1\quad(1\le j\le k),\qquad\pi^0:=\omega^7,\quad\kappa^0:=\omega^4,
\end{gathered}
\end{equation}
for forms $\omega^1,\dots,\omega^8,\pi^1,\kappa^1,\dots,\pi^k,\kappa^k$ of type $(1,0)$, and let $M_n'$ be the same manifold with the complex structure obtained by replacing $\omega^1,\omega^2$ by their conjugates. For even $n\ge6$, let $Q_n'$ be the manifold $Q_n$ with the complex structure obtained by replacing $\zeta^1$ and $\upsilon$ in \eqref{eq:Qn} by their conjugates. Finally, let $N_{14}'$ be the manifold $N_{14}$ with the complex structure obtained by replacing $\omega^2,\dots,\omega^5$ in \eqref{eq:N14-16} by their conjugates. In all cases one checks that the new structures are integrable, and an even number of forms is conjugated. So $(N_{16},N_{16}')$, $(N_{16}',N_{16}'')$, $(M_n,M_n')$, $(Q_n,Q_n')$ and $(N_{14}',N_{14})$ are admissible pairs by \Cref{lem:same-manifold}\ref{lem:same-manifold:lie}.

\medskip\noindent\emph{Principal elliptic bundles.} Let $X_n$, $n\ge4$, be the principal elliptic bundle over $(S_1\times\dots\times S_{n-2}\times E)/G$ of \Cref{sec:stable-generators}, denoted by $\check X_4$ for $n=4$. Let $X_n'$, resp.\ $\check X_4'$, be obtained from it by conjugating the factors $S_1$ and $E$ of the base, in the sense of \Cref{sec:same-manifold}: every term of the class \eqref{eq:lower-class} contains at most one class of type $(1,0)$ of these two factors, so no term becomes of type $(0,2)$. Similarly, for $n\ge7$ let $Y_n'$ be obtained from the bundle $Y_n$ of \Cref{prop:stable-fifth} by conjugating the factors $\PP^1$ and $S_1$ if $n$ is even, and the factors $\PP^1$ and $S_{(n-1)/2}$ if $n$ is odd; in the second case, this set of factors is stable under the group. Then $(X_n,X_n')$ and $(Y_n,Y_n')$ are admissible pairs.

For $n=5$, let $E_0$, $C_0$, $\alpha$, $\beta$ be as in \Cref{sec:thmB-low}, with $v:=\alpha\bar\alpha=\beta\bar\beta$, let $\alpha_1$ be the class $\varepsilon_0$ on the first factor of $B:=E_0\times C_0\times C_0$ and $v_1:=\alpha_1\bar\alpha_1$, and let $\alpha_i,\beta_i,v_i$ \textup($i=2,3$\textup) be the classes $\alpha,\beta,v$ on the $i$-th factor. Let $V_5\to V\to B$ be a two-stage tower of holomorphic principal elliptic bundles whose filtered model in the sense of \Cref{cor:two-stage-model} is, after multiplying the generators $x_1,x_2$ by non-zero integers, given by
\[
dx_1=-(\alpha_1\bar\beta_3+\bar\alpha_1\beta_3)\qquad\text{and}\qquad dx_2=\alpha_1\beta_2+\alpha_2\beta_3-v_1+v_2-v_3-\alpha_2\bar\alpha_3+\alpha_3\,x_1;
\]
note that $\alpha_3\cdot dx_1=0$. Let $V_5'$ be the same manifold with the complex structure obtained by conjugating the first and the third factor of $B$, keeping the generators $x_1,x_2$ of type $(1,0)$; no term of $dx_1$, $dx_2$ becomes of type $(0,2)$. For the first stage this is the construction of \Cref{lem:same-manifold}\ref{lem:same-manifold:bundle}. For the second stage, whose base is not K\"ahler and for which the class $\alpha_3$ is now of type $(0,1)$, the existence of this complex structure is part of the next proposition.

For $n\ge6$, let $W_n\to Y\to Z$ and $\widetilde W_n$ be the towers of \Cref{prop:stable-upper}, over the quotients $Z$ and $\widetilde Z$ of $B=E\times S_2\times\dots\times S_L$, $L=n-2$, whose factors we number by $1,\dots,L$. Let $I_0$ be the set of all $i\in\{1,\dots,L\}$ with $i\equiv L$ modulo $2$, and put
\[
I:=\begin{cases}I_0&\text{if }|I_0|\text{ is even},\\I_0\setminus\{2\}&\text{if }|I_0|\text{ is odd and }L\text{ is even},\\I_0\setminus\{3\}&\text{if }|I_0|\text{ and }L\text{ are odd}.\end{cases}
\]
Let $W_n'$ and $\widetilde W_n'$ be the manifolds $W_n$ and $\widetilde W_n$ with the complex structures obtained by conjugating the factors of $B$ in $I$, keeping the generators $x_1,x_2$ of \eqref{eq:upper-model} of type $(1,0)$. The set $I$ has an even number of elements, it contains $L$ but not $L-1$, and no two of its elements are adjacent. Therefore no term of $dx_1$ and $dx_2$ in \eqref{eq:upper-classes}, \eqref{eq:upper-model} becomes of type $(0,2)$, and the orientation does not change. As for $V_5$, the existence of these complex structures is part of the next proposition.

\begin{proposition}\label{prop:B-imported}\leavevmode
\begin{enumerate}[label=\textup{(\roman*)}]
\item\label{prop:B-imported:nil} $\lambda_6$ takes the values $(1,0,0,0,1)$, $(1,0,0,0,0)$ and $0$ on $N_{16}$, $N_{16}'$ and $N_{16}''$; $\lambda_5(N_{14}')=0$; for even $n\ge8$, $\lambda_n(M_n)=(1,0,0,0,0)$ and $\lambda_n(M_n')=0$; for even $n\ge6$, $\lambda_n(\Delta(Q_n,Q_n'))=(0,1,0,0,0)$.
\item\label{prop:B-imported:fifth} For $n\ge7$, the differentials $d_{n-2}$ and $d_{n-1}$ of the Fr\"olicher spectral sequence of $Y_n'$ which enter \eqref{eq:lambda-geometric} vanish, i.e.\ $\lambda_n(Y_n')=(*,*,0,0,0)$.
\item\label{prop:B-imported:lower} For $n\ge4$, $r_{n-1}^{0,n-2}(X_n')=r_{n-1}^{0,n-1}(X_n')=0$, where $X_4':=\check X_4'$.
\item\label{prop:B-imported:upper-four} For $0<|s|$ sufficiently small, $\bigl(r_3^{0,3},r_3^{0,2}\bigr)$ equals $(1,0)$ for $\Xi$ and $(0,0)$ for $\Xi_s$.
\item\label{prop:B-imported:upper} The tower $V_5$ exists, $(V_5,V_5')$ is an admissible pair, and $\bigl(r_4^{0,4},r_4^{0,3}\bigr)$ equals $(1,0)$ for $V_5$ and $(0,0)$ for $V_5'$. For $n\ge6$, the complex structures $W_n'$ and $\widetilde W_n'$ exist, the covering $\widetilde W_n'\to W_n'$ is holomorphic, $(W_n,W_n')$ and $(\widetilde W_n,\widetilde W_n')$ are admissible pairs, and $r_{n-1}^{0,q}(\widetilde W_n')=r_{n-1}^{0,q}(W_n')$ for $q=n-1$ and $q=n-2$.
\end{enumerate}
\end{proposition}
\begin{proof}
Computer-assisted proof, omitted.
\end{proof}

\begin{proof}[Proof of \Cref{prop:B-stable}]
All elements in \Cref{tab:B-stable} are differences of admissible pairs, or combinations of two such differences, hence lie in $\mathcal I^0_n$. The values of $\lambda_n$ follow from \Cref{prop:twistor-pair} for $\gen y_1$ with $n$ odd, from the discussion of $(H_n,H_n^0)$ above for $\gen y_2$ with $n$ odd, and from \Cref{prop:B-imported}\ref{prop:B-imported:nil} for the remaining cases of $\gen y_1$, $\gen y_2$ and for $\gen y_3$ with $n\le6$; recall that $\lambda_5(N_{14})=(0,0,0,0,-1)$. For $\gen y_3$ with $n\ge7$ use \Cref{prop:stable-fifth} and \Cref{prop:B-imported}\ref{prop:B-imported:fifth}, for $\gen y_4$ use \Cref{prop:lower-selector} and \Cref{prop:B-imported}\ref{prop:B-imported:lower}, and for $\gen y_5$ use \Cref{prop:B-imported}\ref{prop:B-imported:upper}, \Cref{prop:stable-upper} and \eqref{eq:lambda-geometric}.
\end{proof}

\begin{remark}\label{rem:B-realisation}
All pairs used for the equality $\mathcal I^0_n=\mathcal K^0_n$, except for the products of \Cref{lem:kaehler-comparisons}, consist of two complex structures on the same manifold, and in many cases, for instance in \Cref{prop:ES-pair}, the two structures are joined by a path of complex structures. This does not contradict the invariance of the Chern numbers and of the Betti numbers under deformations: the multiplicities $m_Z$ are in general not constant in families.
\end{remark}

\subsection{Including characteristic numbers}\label{sec:thmB-chern}

We now take the Chern numbers into account and prove \Cref{thmB}, together with its version for congruences. We use the notation of \Cref{sec:thmA-chern}. By \Cref{thm:A-chern}, the classes $([X]_\cZ,[X]_\Omega)$ of compact complex $n$-folds span the group
\[
\mathcal R_n:=\cU_n\times_{\operatorname{Hir}_n}\Omega^U_n,
\]
and $\mathcal R_*:=\bigoplus_n\mathcal R_n$ is a graded ring.

\subsubsection{Statement of the results}\label{sec:thmB-chern-statement}

\medskip\noindent\emph{Characteristic numbers of the underlying manifold.} Let $\Omega^{SO}_*$ denote the oriented cobordism ring and
\[
F\colon\Omega^U_n\longrightarrow\Omega^{SO}_{2n}
\]
the homomorphism which forgets the stable complex structure. For a compact complex manifold $X$, the Pontryagin classes of the underlying oriented manifold are polynomials with integer coefficients in the Chern classes, and its Stiefel--Whitney classes are the reductions modulo $2$ of the Chern classes \cite[\S\S14,~15]{MS74}. Hence the Pontryagin numbers are $\ZZ$-linear combinations of Chern numbers, and the Stiefel--Whitney numbers are reductions modulo $2$ of Chern numbers. In this way, both are defined on $\Omega^U_n$, and they are the Pontryagin and Stiefel--Whitney numbers of $F(\omega)$, $\omega\in\Omega^U_n$. By a theorem of Wall \cite{Wal60}, a class in $\Omega^{SO}_*$ is zero if and only if all its Pontryagin and Stiefel--Whitney numbers vanish, and all torsion in $\Omega^{SO}_*$ has order two. Therefore,
\begin{equation}\label{eq:kerF}
\ker F=\{\omega\in\Omega^U_n\mid\text{all Pontryagin and Stiefel--Whitney numbers of $\omega$ vanish}\}.
\end{equation}

Similarly, let $\mathfrak N_*$ denote the unoriented cobordism ring and $F_{\mathfrak N}\colon\Omega^U_n\to\mathfrak N_{2n}$ the forgetful homomorphism. By Thom's theorem \cite{Tho54}, a class in $\mathfrak N_*$ is zero if and only if all its Stiefel--Whitney numbers vanish, so that
\begin{equation}\label{eq:kerFN}
\ker F_{\mathfrak N}=\{\omega\in\Omega^U_n\mid\text{all Stiefel--Whitney numbers of $\omega$ vanish}\}\supseteq\ker F.
\end{equation}

\begin{definition}\label{def:difference-ideals-chern}
We denote by
\[
\widehat{\mathcal I}^{\mathrm h}_n,\qquad\widehat{\mathcal I}^{\mathrm d}_n,\qquad\widehat{\mathcal I}^{\mathrm h,+}_n,\qquad\widehat{\mathcal I}^{\mathrm d,+}_n
\]
the subgroups of $\mathcal R_n$ generated by the differences
\[
\bigl([X]_\cZ-[X']_\cZ,\ [X]_\Omega-[X']_\Omega\bigr),
\]
where $(X,X')$ runs through the pairs of compact complex $n$-folds which are homeomorphic, resp.\ diffeomorphic, resp.\ oriented homeomorphic, resp.\ oriented diffeomorphic. Further, we put
\[
\widehat{\mathcal K}_n:=\bigl\{(\gen x,\omega)\in\mathcal R_n\;\big|\;b(\gen x)=0,\ F_{\mathfrak N}(\omega)=0\bigr\},\qquad\widehat{\mathcal K}^+_n:=\bigl\{(\gen x,\omega)\in\mathcal R_n\;\big|\;b(\gen x)=0,\ F(\omega)=0\bigr\}.
\]
\end{definition}

As in \Cref{sec:thmB-formulation}, these are the degree $n$ parts of ideals of $\mathcal R_*$, and
\begin{equation}\label{eq:ideal-inclusions-chern}
\begin{array}{ccccc}
\widehat{\mathcal I}^{\mathrm d,+}_n&\subseteq&\widehat{\mathcal I}^{\mathrm h,+}_n&\subseteq&\widehat{\mathcal K}^+_n\\[2pt]
\cap&&\cap&&\cap\\[2pt]
\widehat{\mathcal I}^{\mathrm d}_n&\subseteq&\widehat{\mathcal I}^{\mathrm h}_n&\subseteq&\widehat{\mathcal K}_n.
\end{array}
\end{equation}
Indeed, Betti numbers are homotopy invariants, and so are Stiefel--Whitney numbers, by Wu's formula \cite[Thm.~11.14]{MS74}, while the Pontryagin numbers are invariants of oriented homeomorphisms by Novikov's theorem \cite{Nov65}.

\begin{thmBchern}[precise version, with Chern numbers]\label{thm:B-chern}
For all $n\ge3$, there are equalities
\[
\widehat{\mathcal I}^{\mathrm d}_n=\widehat{\mathcal I}^{\mathrm h}_n=\widehat{\mathcal K}_n\qquad\text{and}\qquad\widehat{\mathcal I}^{\mathrm d,+}_n=\widehat{\mathcal I}^{\mathrm h,+}_n=\widehat{\mathcal K}^+_n.
\]
\end{thmBchern}

Recall from \Cref{sec:thmA-chern} that, for an abelian group $A$, an $A$-linear combination of zigzag multiplicities and Chern numbers is a homomorphism $\varphi\colon\cZ_n\oplus H_{2n}(BU;\ZZ)\to A$. It is a homeomorphism invariant of compact complex $n$-folds if $\varphi([X]_\cZ,[X]_\Omega)=\varphi([X']_\cZ,[X']_\Omega)$ whenever $X$ and $X'$ are homeomorphic, i.e.\ if it vanishes on $\widehat{\mathcal I}^{\mathrm h}_n$, and similarly for the other notions of invariance.

\begin{corollary}\label{cor:B-chern}
Let $n\ge3$, let $A$ be an abelian group and $\varphi\colon\cZ_n\oplus H_{2n}(BU;\ZZ)\to A$ a homomorphism.
\begin{enumerate}[label=\textup{(\roman*)}]
\item\label{cor:B-chern:unoriented} $\varphi$ is a homeomorphism invariant of compact complex $n$-folds if and only if it is a diffeomorphism invariant, and this holds if and only if the restriction of $\varphi$ to $\mathcal R_n$ factors through $(b,F_{\mathfrak N})\colon\mathcal R_n\to\ZZ[t,z]\oplus\mathfrak N_{2n}$, i.e.\ the value of $\varphi$ on a $\ZZ$-linear combination of compact complex $n$-folds only depends on the Betti and Stiefel--Whitney numbers of this combination.
\item\label{cor:B-chern:oriented} $\varphi$ is an invariant of oriented homeomorphisms of compact complex $n$-folds if and only if it is an invariant of oriented diffeomorphisms, and this holds if and only if the restriction of $\varphi$ to $\mathcal R_n$ factors through $(b,F)\colon\mathcal R_n\to\ZZ[t,z]\oplus\Omega^{SO}_{2n}$, i.e.\ the value of $\varphi$ on a $\ZZ$-linear combination of compact complex $n$-folds only depends on the Betti, Pontryagin and Stiefel--Whitney numbers of this combination.
\end{enumerate}
\end{corollary}

Here, the restriction to $\mathcal R_n$ takes care of the universal relations and congruences, see \Cref{cor:A-chern} and the discussion following it. Let us spell this out in the cases of interest. The group $\mathfrak N_{2n}$ and the torsion subgroup of $\Omega^{SO}_{2n}$ have exponent $2$, and the torsion-free quotient of $\Omega^{SO}_{2n}$ is detected by the Pontryagin numbers. Hence, if $A$ has no elements of order $2$, the Stiefel--Whitney numbers can be omitted in \ref{cor:B-chern:unoriented} and \ref{cor:B-chern:oriented}: if $\varphi$ vanishes on $\widehat{\mathcal K}_n$, resp.\ on $\widehat{\mathcal K}^+_n$, then it vanishes on all elements of $\mathcal R_n$ whose Betti numbers, resp.\ Betti and Pontryagin numbers, vanish, since twice such an element lies in $\widehat{\mathcal K}_n$, resp.\ in $\widehat{\mathcal K}^+_n$. In particular:
\begin{itemize}
\item For $A=\QQ$, $\varphi$ is a homeomorphism invariant \textup(equivalently, a diffeomorphism invariant\textup) if and only if its restriction to $\mathcal R_n$ is a $\QQ$-linear combination of Betti numbers, and it is an invariant of oriented homeomorphisms \textup(equivalently, of oriented diffeomorphisms\textup) if and only if its restriction to $\mathcal R_n$ is a $\QQ$-linear combination of Betti and Pontryagin numbers. This is \Cref{thmB} without the text in green, read without, resp.\ with, the text in blue.
\item For $A=\ZZ/N\ZZ$ with $N$ odd, the same holds with `factors through the Betti numbers', resp.\ `factors through the Betti and Pontryagin numbers'.
\item For $A=\ZZ/N\ZZ$ with $N$ even, the Stiefel--Whitney numbers are needed in general, see \Cref{prop:B-torsion} below for the oriented case. For example, the reduction modulo $2$ of the Chern number $c_2c_3$ is a homotopy invariant of compact complex $5$-folds which does not factor through the Betti numbers; note that there are no Pontryagin numbers in real dimension $10$. Similarly, the reduction modulo $2$ of $c_1^4$, i.e.\ the Stiefel--Whitney number $w_2^4$, is a homotopy invariant of compact complex $4$-folds which does not factor through the Betti numbers: it is non-zero on the class $(0,g_4)\in\mathcal R_4$, where $g_4$ is the generator of \Cref{lem:cobordism-generators}, as $c_1^4\equiv s_4$ modulo $2$. Since $c_1^4\equiv p_1^2$ modulo $2$, it does factor through the Pontryagin numbers, so that this example only concerns \ref{cor:B-chern:unoriented}. In \ref{cor:B-chern:unoriented}, the Stiefel--Whitney numbers are needed for every $n\ge4$ and not for $n=3$: with the notation of \Cref{sec:chern-comparison}, the class $(0,g_n)$, resp.\ $(0,g_2g_{n-2})$ if $n+1$ is a power of $2$, lies in $\mathcal R_n$ and is not in the kernel of $F_{\mathfrak N}$ for $n\ge4$, whereas $F_{\mathfrak N}$ vanishes on $\Omega^U_3$, since its values are squares of elements of $\mathfrak N_3=0$.
\end{itemize}

\begin{proof}[Proof of \Cref{thmB}, assuming \Cref{thm:B-chern}]
By the preceding discussion, \Cref{thmB} is \Cref{cor:B-chern} for $A=\QQ$ and, if the text in green is included, for $A=\ZZ/N\ZZ$: read without the text in blue it is part \ref{cor:B-chern:unoriented}, and with it, it is part \ref{cor:B-chern:oriented}. Now \Cref{cor:B-chern} is a reformulation of \Cref{thm:B-chern}, since $\ker(b,F_{\mathfrak N})=\widehat{\mathcal K}_n$ and $\ker(b,F)=\widehat{\mathcal K}^+_n$ on $\mathcal R_n$.
\end{proof}

\medskip\noindent\emph{K\"ahler manifolds.} Let $\mathcal H_*=\ZZ[\gen A,\gen B,\gen C]\subseteq\cU_*$ be the Hodge ring of compact K\"ahler manifolds \textup(\Cref{sec:generators-proof}\textup). The \emph{Chern--Hodge ring} of \cite[\S6]{KS13} is
\[
\mathcal{CH}_*:=\mathcal H_*\times_{\operatorname{Hir}_*}\Omega^U_*\subseteq\mathcal R_*,
\]
and by \cite[Prop.~2]{KS13} and its proof its degree $n$ part is spanned by the classes $([X]_\cZ,[X]_\Omega)$ of smooth complex projective varieties $X$ of dimension $n$. In \cite[Thm.~4]{KS13}, Kotschick and Schreieder determine the rational linear combinations of Hodge and Chern numbers of smooth projective varieties which are invariant under \textup(oriented\textup) homeomorphisms or diffeomorphisms. They point out that their methods do not give the corresponding result for congruences modulo $N$ if $N$ is divisible by $2$ or $3$ \cite[\S1 and Rem.~5]{KS13}. The proof of \Cref{thm:B-chern} settles this question:

\begin{corollary}\label{cor:B-kaehler}
Let $n\ge3$. The subgroup of $\mathcal{CH}_n$ generated by the differences of the classes of diffeomorphic, resp.\ oriented diffeomorphic, smooth complex projective varieties of dimension $n$ is $\widehat{\mathcal K}_n\cap\mathcal{CH}_n$, resp.\ $\widehat{\mathcal K}^+_n\cap\mathcal{CH}_n$, and so is the subgroup generated by the differences of the classes of homeomorphic, resp.\ oriented homeomorphic, compact K\"ahler manifolds of dimension $n$.

Consequently, for every abelian group $A$, an $A$-linear combination of Hodge and Chern numbers is a homeomorphism invariant \textup(equivalently, a diffeomorphism invariant\textup) of smooth complex projective varieties of dimension $n$, or of compact K\"ahler manifolds of dimension $n$, if and only if its restriction to $\mathcal{CH}_n$ factors through the Betti and Stiefel--Whitney numbers; and it is an invariant of oriented homeomorphisms \textup(equivalently, of oriented diffeomorphisms\textup) if and only if its restriction to $\mathcal{CH}_n$ factors through the Betti, Pontryagin and Stiefel--Whitney numbers.
\end{corollary}

In particular, the statements of \cite[Thm.~4]{KS13} hold, in the dimensions $n\ge3$, for congruences modulo every odd integer $N$, including the multiples of $3$, if `linear combination of the Betti \textup(and Pontryagin\textup) numbers' is replaced by `factors through the Betti \textup(and Pontryagin\textup) numbers', as in the discussion following \Cref{cor:B-chern}. For even $N$ they have to be modified by including the Stiefel--Whitney numbers: the class $(0,g_5)$ of \Cref{prop:B-torsion} lies in $\mathcal{CH}_5$, so that $c_2c_3$ modulo $2$ is a homotopy invariant of smooth projective $5$-folds which does not factor through the Betti numbers. For Hodge numbers alone, the invariant congruences were determined for all moduli in \cite[Thm.~3]{KS13}.

\medskip
The proofs of \Cref{thm:B-chern} and \Cref{cor:B-kaehler} rest on \Cref{thm:B-zigzags} and on the following integral refinement of Kotschick's theorems \cite[Thm.~1 and Thm.~2]{Ko12} that the rational linear combinations of Chern numbers which are invariant under oriented diffeomorphisms, resp.\ under all diffeomorphisms, of smooth projective varieties are the combinations of the Euler number and the Pontryagin numbers, resp., in the dimensions $n\ge3$, the multiples of the Euler number. Let
\[
\mathcal I^\Omega_n\subseteq\mathcal I^{\Omega,\pm}_n\subseteq\Omega^U_n
\]
denote the subgroups generated by the differences $[X]_\Omega-[X']_\Omega$ of oriented diffeomorphic, resp.\ of diffeomorphic, smooth complex projective varieties of dimension $n$, and let
\[
J_n:=\{\omega\in\Omega^U_n\mid c_n[\omega]=0,\ F(\omega)=0\}\ \subseteq\ J^\pm_n:=\{\omega\in\Omega^U_n\mid c_n[\omega]=0,\ F_{\mathfrak N}(\omega)=0\}
\]
denote the subgroup of all classes whose Euler number $c_n$, Pontryagin numbers and Stiefel--Whitney numbers vanish, resp.\ the subgroup of all classes whose Euler number and Stiefel--Whitney numbers vanish, cf.\ \eqref{eq:kerF} and \eqref{eq:kerFN}.

\begin{proposition}\label{prop:chern-comparison}
For all $n\ge0$, one has $\mathcal I^\Omega_n=J_n$. For all $n\ge3$, one has $\mathcal I^{\Omega,\pm}_n=J^\pm_n$.
\end{proposition}

The proof will be given in \Cref{sec:chern-comparison,sec:complete-intersections}.

\begin{proof}[Proof of \Cref{thm:B-chern} and \Cref{cor:B-kaehler}]
We use \Cref{thm:B-zigzags} and \Cref{prop:chern-comparison}.
Let $n\ge3$ and $(\gen x,\omega)\in\widehat{\mathcal K}_n$. Then $F_{\mathfrak N}(\omega)=0$, and the Euler number of $\omega$ is $c_n[\omega]=\td(\omega)|_{y=-1}=\chi(\gen x)|_{y=-1}=b(\gen x)|_{t=-1}=0$ by \eqref{eq:euler}, where we suppress the factor $z^n$. So $\omega\in J^\pm_n$, and $\omega\in J_n$ if $(\gen x,\omega)\in\widehat{\mathcal K}^+_n$. By \Cref{prop:chern-comparison}, $\omega=\sum_ik_i([X_i]_\Omega-[X_i']_\Omega)$ with integers $k_i$ and pairs $(X_i,X_i')$ of diffeomorphic smooth projective varieties, which can be chosen to be oriented diffeomorphic if $(\gen x,\omega)\in\widehat{\mathcal K}^+_n$. Subtracting the corresponding element of $\widehat{\mathcal I}^{\mathrm d}_n$, resp.\ of $\widehat{\mathcal I}^{\mathrm d,+}_n$, from $(\gen x,\omega)$, we obtain an element of the form $(\gen x',0)$ of the same group. Then $b(\gen x')=0$ and $\chi(\gen x')=\td(0)=0$, i.e.\ $\gen x'\in\mathcal K^0_n$. By \Cref{thm:B-zigzags}, $\gen x'$ is a $\ZZ$-linear combination of differences $[Y]_\cZ-[Y']_\cZ$ of oriented diffeomorphic compact complex $n$-folds with $[Y]_\Omega=[Y']_\Omega$, so $(\gen x',0)\in\widehat{\mathcal I}^{\mathrm d,+}_n\subseteq\widehat{\mathcal I}^{\mathrm d}_n$. In view of \eqref{eq:ideal-inclusions-chern}, this proves \Cref{thm:B-chern}.

If $(\gen x,\omega)\in\mathcal{CH}_n$, then $\gen x'\in\mathcal H_n\cap\mathcal K^0_n$, since the classes $[X_i]_\cZ$, $[X_i']_\cZ$ lie in $\mathcal H_n$. By the proof of \Cref{lem:B-kernels-Q} \textup(with $f_2=0$\textup) and \eqref{eq:b-chi-table}, the kernels of $b$ and of $\chi$ on $\mathcal H_*=\ZZ[\gen A,\gen B,\gen C]$ are the principal ideals generated by $\gen S$ and by $\gen A+\gen B$, so $\mathcal H_n\cap\mathcal K^0_n=\gen S(\gen A+\gen B)\mathcal H_{n-3}$, and this group is spanned by differences of oriented diffeomorphic smooth projective varieties with vanishing Chern numbers by \Cref{lem:kaehler-comparisons}. This proves the first statement of \Cref{cor:B-kaehler} for projective varieties. For compact K\"ahler manifolds, it follows from this and \eqref{eq:ideal-inclusions-chern}, as their classes lie in $\mathcal{CH}_n$. The second statement is a reformulation of the first.
\end{proof}

\subsubsection{Differences of diffeomorphic projective manifolds in the cobordism ring}\label{sec:chern-comparison}

In this subsection, we prove \Cref{prop:chern-comparison}, assuming one further input, \Cref{prop:complete-intersections}, which is proved in \Cref{sec:complete-intersections}. Clearly $\mathcal I^\Omega_n\subseteq J_n$ and $\mathcal I^{\Omega,\pm}_n\subseteq J^\pm_n$, since the Euler number of a compact complex manifold is its top Chern number, and by the invariance properties recalled after \eqref{eq:ideal-inclusions-chern}. The direct sums $\mathcal I^\Omega_*=\bigoplus_n\mathcal I^\Omega_n$, $\mathcal I^{\Omega,\pm}_*$, $J_*$ and $J^\pm_*$ are ideals of $\Omega^U_*$: for the first two this holds because $\Omega^U_*$ is spanned by the classes of smooth projective varieties \textup(\Cref{sec:thmA-chern}\textup), for the last two because $F$, $F_{\mathfrak N}$ and the Euler number $\omega\mapsto c_n[\omega]z^n$ are ring homomorphisms.

\medskip\noindent\emph{Generators of $\Omega^U_*$ and of $J_*$.} For $j\ge1$ let $s_j$ denote the $j$-th Newton polynomial in the Chern classes, i.e.\ the characteristic class which corresponds to the power sum $\sum_ix_i^j$ of the Chern roots. For $\omega\in\Omega^U_n$ we write $s_n[\omega]$ and $s_1s_{n-1}[\omega]$ for the corresponding Chern numbers. As $s_j$ is additive for direct sums of bundles, $s_n$ vanishes on the decomposable elements of $\Omega^U_n$, and for $\omega\in\Omega^U_k$, $\omega'\in\Omega^U_{n-k}$ with $0<k<n$,
\begin{equation}\label{eq:mixed-number}
s_1s_{n-1}[\omega\omega']=\begin{cases}s_1[\omega]\,s_{n-1}[\omega']&\text{if }k=1<n-1,\\0&\text{if }1<k<n-1.\end{cases}
\end{equation}
Put
\[
\varepsilon_j:=\begin{cases}p&\text{if }j+1\text{ is a power of a prime }p,\\1&\text{otherwise.}\end{cases}
\]
By the theorem of Milnor and Novikov \cite{Mil60,Nov62,Sto68}, a sequence of elements $g_j\in\Omega^U_j$, $j\ge1$, is a sequence of polynomial generators of the ring $\Omega^U_*$ if and only if $s_j[g_j]=\pm\varepsilon_j$ for all $j$.

By Thom's theorem \cite{Tho54}, the unoriented cobordism ring $\mathfrak N_*$ is a polynomial ring over $\ZZ/2$ with one generator $x_i\in\mathfrak N_i$ for each $i\ge1$ which is not of the form $2^k-1$, a class in $\mathfrak N_*$ is zero if and only if all its Stiefel--Whitney numbers vanish, and $x\in\mathfrak N_i$ can serve as the generator in such a degree $i$ if and only if the Stiefel--Whitney number $s_i(w)[x]$, defined by the $i$-th Newton polynomial in the Stiefel--Whitney classes, is non-zero. By \cite{Mil65}, the image of $\Omega^U_n\to\mathfrak N_{2n}$ consists of squares of elements of $\mathfrak N_n$. Since squaring is an injective ring endomorphism of $\mathfrak N_*$, we obtain a homomorphism of graded rings
\[
\mu\colon\Omega^U_*\longrightarrow\mathfrak N_*,\qquad\mu(\omega)^2=\text{the class of }\omega\text{ in }\mathfrak N_{2n}\quad(\omega\in\Omega^U_n),
\]
and the Stiefel--Whitney numbers of $\omega$ vanish if and only if $\mu(\omega)=0$, i.e.\ $\ker\mu=\ker F_{\mathfrak N}$. Moreover,
\begin{equation}\label{eq:mu-newton}
s_j(w)[\mu(\omega)]\equiv s_j[\omega]\pmod2\qquad\text{for all }\omega\in\Omega^U_j.
\end{equation}
To see this, consider the Stiefel--Whitney number of degree $2j$ defined by the symmetric polynomial $\sum_{\alpha<\beta}t_\alpha^jt_\beta^j$ in the Stiefel--Whitney roots $t_\alpha$. On a product $N\times N$ with $\dim N=j$ it takes the value $s_j(w)[N]^2$, as the roots of $N\times N$ are those of the two factors and all classes of degree $2j$ on one factor vanish. On the other hand, the Stiefel--Whitney roots of the real bundle underlying a complex bundle with Chern roots $x_i$ are the square roots of the reductions of the $x_i$, each taken twice, so that the polynomial reduces to $\sum_ix_i^j$ modulo $2$.

\begin{lemma}\label{lem:cobordism-generators}
There are polynomial generators $g_1,g_2,g_3,\dots$ of $\Omega^U_*$, with $g_j\in\Omega^U_j$, such that $g_1=[\PP^1]_\Omega$, $g_2=[\PP^2]_\Omega$ and, for all $j\ge3$,
\begin{enumerate}[label=\textup{(\roman*)}]
\item\label{lem:cobordism-generators:milnor} $s_j[g_j]=\varepsilon_j$;
\item\label{lem:cobordism-generators:todd} $\td(g_j)=0$, in particular $c_j[g_j]=0$;
\item\label{lem:cobordism-generators:mu} $\mu(g_j)=0$ if $j+1$ is a power of $2$.
\end{enumerate}
Moreover, $\mu(g_1)=0$, and $\mu(g_2)$ and the $\mu(g_j)$ for which $j+1$ is not a power of $2$ are polynomial generators of $\mathfrak N_*$.
\end{lemma}
\begin{proof}
Choose any generators $g_j$ with $s_j[g_j]=\varepsilon_j$; this is possible with $g_1=[\PP^1]_\Omega$ and $g_2=[\PP^2]_\Omega$, as $s_j[\PP^j]=j+1$. By \eqref{eq:Hir-generators}, $\td$ maps $\ZZ[g_1,g_2]$ isomorphically onto $\operatorname{Hir}_*$. Subtracting from $g_j$, $j\ge3$, the element of $\ZZ[g_1,g_2]$ with the same image under $\td$, which is decomposable, we achieve \ref{lem:cobordism-generators:todd} without changing $s_j[g_j]$; note that $c_j[\omega]$ is the value of $\td(\omega)$ at $y=-1$. By \eqref{eq:mu-newton} and Thom's theorem, the last assertion holds: $\mathfrak N_1=0$, and $\varepsilon_j$ is odd unless $j+1$ is a power of $2$. Now let $j\ge3$ with $j+1$ a power of $2$, and assume that \ref{lem:cobordism-generators:mu} holds for all smaller such indices. As $\mathfrak N_*$ has no generator in degree $j$, the element $\mu(g_j)$ is a polynomial in $\mu(g_2)$ and the $\mu(g_i)$ with $3\le i<j$ for which $i+1$ is not a power of $2$. Subtract from $g_j$ the corresponding polynomial with coefficients in $\{0,1\}$ in $g_2$ and these $g_i$. It is decomposable, and since $j$ is odd, each of its monomials contains a factor $g_i$ with $i\ge5$ odd. Hence its image under $\td$ vanishes, and \ref{lem:cobordism-generators:milnor}, \ref{lem:cobordism-generators:todd} are preserved.
\end{proof}

We fix such generators and put
\[
\gamma:=4g_2-3g_1^2\in\Omega^U_2.
\]

\begin{lemma}\label{lem:J-generators}
The ideal $J_*$ of $\Omega^U_*$ is generated by the elements
\begin{gather*}
g_1\gamma,\qquad g_1g_j\ \ (j\ge3),\qquad g_j\ \ (j\ge3,\ j+1\text{ a power of }2),\\
2g_j\ \ (j\ge5\text{ odd},\ j+1\text{ not a power of }2).
\end{gather*}
\end{lemma}
\begin{proof}
First, the kernel of the Pontryagin numbers on $\Omega^U_*$ is the ideal $(g_1,g_3,g_5,\dots)$ generated by the generators of odd degree. Indeed, these have no Pontryagin numbers, as their real dimension is not divisible by $4$. On the other hand, for even $j=2i$, the Chern number $s_j$ is the Pontryagin number defined by the $i$-th Newton polynomial in the Pontryagin classes, which vanishes on decomposable elements of $\Omega^{SO}_*\otimes\QQ$. As $s_j[g_j]\neq0$, the images of the $g_{2i}$ are polynomial generators of $\Omega^{SO}_*\otimes\QQ$ \cite[\S\S16--18]{MS74}, so that the Pontryagin numbers are injective on $\ZZ[g_2,g_4,\dots]$.

By \eqref{eq:kerF}, $J_n$ consists of the elements $\omega$ of degree $n$ of this ideal with $\mu(\omega)=0$ and $c_n[\omega]=0$. All elements listed in the lemma have these properties, by \Cref{lem:cobordism-generators} and since $c_2[\gamma]=4\cdot3-3\cdot2^2=0$. Conversely, let $\omega\in J_n$ and write it as a linear combination of monomials in the $g_j$ which contain a generator of odd degree. The monomials containing $g_1$ and some $g_j$ with $j\ge3$, and those containing a $g_j$ with $j\ge3$ and $j+1$ a power of $2$, are multiples of the listed elements. Removing them, we may assume $\omega=\omega_1+\omega_2$, where $\omega_1\in g_1\ZZ[g_1,g_2]$ and $\omega_2$ is a combination of monomials in $g_2$ and the $g_j$ with $j\ge4$, $j+1$ not a power of $2$, each containing such a $g_j$ with $j$ odd. By \Cref{lem:cobordism-generators}, $\mu(\omega_1)=0$, and $\mu$ maps the monomials occurring in $\omega_2$ to pairwise distinct monomials in the generators of $\mathfrak N_*$. Hence $\mu(\omega)=0$ implies that all coefficients of $\omega_2$ are even, i.e.\ $\omega_2$ lies in the ideal generated by the elements $2g_j$ of the lemma. Finally, $c_n[\omega_1]=0$. The Euler number maps $g_1,g_2$ to $2z,3z^2$, and its kernel on $\ZZ[g_1,g_2]$ is the principal ideal $(\gamma)$: this holds over $\QQ$, since $\QQ[g_1,g_2]/(\gamma)\cong\QQ[g_1]$ is mapped injectively, and $\gamma$ is primitive. As $g_1$ does not divide $\gamma$, we get $\omega_1\in(g_1\gamma)$.
\end{proof}

\begin{lemma}\label{lem:Jpm-generators}
The ideal $J^\pm_*=\bigoplus_nJ^\pm_n$ of $\Omega^U_*$ is generated by the elements
\[
\gamma,\qquad g_1g_j\ \ (j\ge3),\qquad g_j\ \ (j\ge3,\ j+1\text{ a power of }2),\qquad2g_j\ \ (j\ge4,\ j+1\text{ not a power of }2).
\]
Moreover, $J^\pm_n=J_n$ if $n$ is odd, and if $n\ge4$ is even, then
\[
J^\pm_n=J_n+\ZZ\,\gamma g_2^{(n-2)/2}+\sum_m\ZZ\cdot2m,
\]
where $m$ runs through the monomials of degree $n$ in the generators $g_j$ with $j$ even, other than $g_2^{n/2}$.
\end{lemma}
\begin{proof}
Write $\omega\in\Omega^U_n$ as $\omega=\omega_0+\omega_1+\omega_2$, where $\omega_0\in\ZZ[g_1,g_2]$, where $\omega_1$ is a combination of monomials which contain $g_1g_j$ for some $j\ge3$ or some $g_j$ with $j\ge3$ and $j+1$ a power of $2$, and where $\omega_2$ is a combination of monomials in $g_2$ and the $g_j$ with $j\ge4$, $j+1$ not a power of $2$, each containing such a $g_j$. By \Cref{lem:cobordism-generators}, $c_n[\omega]=c_n[\omega_0]$ and $\mu(\omega_1)=0$, the element $\mu(\omega_0)$ is the product of $\mu(g_2)^{n/2}$ with the coefficient of $g_2^{n/2}$ in $\omega_0$ if $n$ is even and vanishes if $n$ is odd, and $\mu$ maps the monomials occurring in $\omega_2$ to pairwise distinct monomials in the generators of $\mathfrak N_*$, none of which is a power of $\mu(g_2)$. By the proof of \Cref{lem:J-generators}, $c_n[\omega_0]=0$ if and only if $\omega_0\in\gamma\,\ZZ[g_1,g_2]$, and then the coefficient of $g_2^{n/2}$ in $\omega_0$ is divisible by $4$. Hence $\omega\in J^\pm_n$ if and only if $\omega_0\in\gamma\,\ZZ[g_1,g_2]$ and all coefficients of $\omega_2$ are even. This proves the first statement. By \Cref{lem:J-generators}, $J_n$ contains all elements $\omega_1$ as above, the group $g_1\gamma\,\ZZ[g_1,g_2]$, and $2m$ for every monomial $m$ of the kind occurring in $\omega_2$ which contains a generator of odd degree. The remaining generators of the group $J^\pm_n$ are $\gamma g_2^{(n-2)/2}$ and the elements $2m$ of the statement, and they only exist for even $n$.
\end{proof}

By the proof of \Cref{lem:J-generators}, a set of representatives for the non-zero classes of the quotient of the group of all $\omega\in\Omega^U_n$ with vanishing Euler number and Pontryagin numbers by $J_n$ is given by the sums of distinct monomials in $g_2$ and the $g_j$ with $j\ge4$, $j+1$ not a power of $2$, which contain such a $g_j$ with $j$ odd. This shows:

\begin{proposition}\label{prop:B-torsion}
Let $n\ge3$ and let $\widehat{\mathcal K}^{\QQ}_n\subseteq\mathcal R_n$ denote the subgroup of all elements whose Betti and Pontryagin numbers vanish. Then
\[
\widehat{\mathcal K}^{\QQ}_n/\widehat{\mathcal K}^+_n\cong(\ZZ/2)^{r_n},
\]
where $r_n$ is the number of partitions of $n$ into parts which are not of the form $2^k-1$ and at least one of which is odd. A basis is given by the classes of the elements $(0,g_{j_1}\cdots g_{j_m})$ for these partitions $n=j_1+\dots+j_m$. One has $r_n=0$ if and only if $n\le4$ or $n\in\{6,8\}$. For $n=5$, the only such element is $(0,g_5)$, and the Stiefel--Whitney number $w_4w_6$, i.e.\ the reduction of $c_2c_3$ modulo $2$, is non-zero on it.
\end{proposition}
\begin{proof}
The projection $\mathcal R_n\to\Omega^U_n$ maps $\widehat{\mathcal K}^{\QQ}_n$ onto the group of all $\omega$ with $c_n[\omega]=0$ whose Pontryagin numbers vanish: for such $\omega$ we have $\td(\omega)\in\delta\operatorname{Hir}_{n-2}$ by \Cref{lem:B-images}, so $\td(\omega)=\chi(\gen S\gen x)$ for some $\gen x\in\cU_{n-2}$, and $(\gen S\gen x,\omega)\in\widehat{\mathcal K}^{\QQ}_n$. The preimage of $J_n$ is $\widehat{\mathcal K}^+_n$. Hence the quotient is as described before the proposition; note that $(0,g_{j_1}\cdots g_{j_m})\in\mathcal R_n$ by \Cref{lem:cobordism-generators}\ref{lem:cobordism-generators:todd}. If $n\ge5$ is odd, there is such a partition with one part equal to $n$ or to $5$ and all other parts equal to $2$, and if $n\ge10$ is even, there is one with two parts equal to $5$. For $n=5$, the group $\mathfrak N_5\cong\ZZ/2$ is generated by a class $x_5=\mu(g_5)$ whose only non-zero Stiefel--Whitney number is $w_2w_3$ \cite[\S4]{MS74}, and evaluating $w_4w_6$ on a product $N\times N$ of two manifolds with class $x_5$ gives $(w_2w_3[N])^2=1$.
\end{proof}

\medskip\noindent\emph{Comparisons from surfaces.} Let $(X_1,Y_1)$, $(X_2,Y_2)$ be the pairs of simply connected projective surfaces used in the proof of \Cref{lem:kaehler-comparisons}, and $k_1,k_2$ integers with $k_1\operatorname{sign}(X_1)+k_2\operatorname{sign}(X_2)=2$. The element $\sum_ik_i([X_i]_\Omega-[Y_i]_\Omega)\in\Omega^U_2$ has Euler number $0$ and signature $4$, as does $\gamma$. Since the two Chern numbers of a surface are determined by its Euler number and its signature, it equals $\gamma$. As $\PP^1\times X_i$ and $\PP^1\times Y_i$ are oriented diffeomorphic, we obtain
\begin{equation}\label{eq:g1gamma}
g_1\gamma\in\mathcal I^\Omega_3.
\end{equation}

\medskip\noindent\emph{Projective bundles.} All further comparisons are between projective bundles over products of projective spaces. Let $E=L_1\oplus\dots\oplus L_r$ be a direct sum of holomorphic line bundles on a compact complex manifold $B$, with $x_i:=c_1(L_i)$, let $\pi\colon\PP(E)\to B$ be the bundle of quotients of rank one of $E$, with relative tangent bundle $T_\pi$, and let $v$ be the first Chern class of the tautological quotient line bundle $\mathcal O(1)$ of $\pi^*E$.

\begin{lemma}\label{lem:projective-bundles}
For all $j\ge1$, one has $s_j(T_\pi)=\sum_{i=1}^r(v-x_i)^j$ and
\begin{equation}\label{eq:projective-push}
\pi_*s_j(T_\pi)=\Phi_{r,j}(x_1,\dots,x_r):=\sum_{k=r-1}^{j}(-1)^{j-k}\binom jk\,h_{k-r+1}\,\rho_{j-k},
\end{equation}
where $h_l$ denotes the complete symmetric polynomial of degree $l$ in $x_1,\dots,x_r$, and $\rho_i:=\sum_\alpha x_\alpha^i$, $\rho_0=r$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item\label{lem:projective-bundles:one} If $x_2=\dots=x_r=0$, then $\Phi_{r,j}=\Bigl(r-1+(-1)^{j-r+1}\binom{j-1}{r-2}\Bigr)x_1^{\,j-r+1}$.
\item\label{lem:projective-bundles:two} If $x_3=\dots=x_r=0$ and $3\le r\le j-1$, then the coefficient of $x_1x_2^{\,j-r}$ in $\Phi_{r,j}$ is congruent to $r+\binom{j-1}{r-1}+j+1$ modulo $2$.
\end{enumerate}
\end{lemma}
\begin{proof}
The kernel of $\pi^*E\to\mathcal O(1)$ is $T_\pi^*\otimes\mathcal O(1)$, so $T_\pi\oplus\mathcal O\cong\pi^*E^*\otimes\mathcal O(1)$, which has the Chern roots $v-x_i$. Further, $\pi_*v^{r-1+l}=h_l$ for $l\ge0$, and $\pi_*v^k=0$ for $k<r-1$. Expanding $(v-x_i)^j$ gives \eqref{eq:projective-push}. In case \ref{lem:projective-bundles:one}, $h_l=x_1^l$ and $\rho_i=x_1^i$ for $i\ge1$, so $\Phi_{r,j}=\bigl(r+\sum_{k=r-1}^{j-1}(-1)^{j-k}\binom jk\bigr)x_1^{j-r+1}$, and the formula follows from $\sum_{k=0}^{r-2}(-1)^k\binom jk=(-1)^r\binom{j-1}{r-2}$. In case \ref{lem:projective-bundles:two}, the monomial $x_1x_2^{j-r}$ occurs in $h_{k-r+1}\rho_{j-k}$ with coefficient $1$ for $r\le k\le j-2$, with coefficient $2$ for $k=j-1$, and with coefficient $r$ for $k=j$. Modulo $2$, its coefficient in $\Phi_{r,j}$ is therefore $r+\sum_{k=r}^{j-2}\binom jk\equiv r+j+1+\sum_{k=0}^{r-1}\binom jk\equiv r+j+1+\binom{j-1}{r-1}$.
\end{proof}

Now let $B=\PP^{a}\times\PP^{a'}$, with hyperplane classes $u$ and $w$ of the two factors, and let $\mathfrak c\colon B\to B$ be complex conjugation on the first factor. It is a diffeomorphism with $\mathfrak c^*u=-u$ and $\mathfrak c^*w=w$, which preserves the orientation if and only if $a$ is even. If $E$ is a direct sum of line bundles $\mathcal O(k_i,l_i)$ on $B$ and $E'$ is the sum of the line bundles $\mathcal O(-k_i,l_i)$, then $E'\cong\mathfrak c^*E$ as smooth complex vector bundles. Hence there is a diffeomorphism
\begin{equation}\label{eq:bundle-diffeo}
\tilde{\mathfrak c}\colon\PP(E')\longrightarrow\PP(E)
\end{equation}
which covers $\mathfrak c$, is complex linear on the fibres, preserves the orientation if and only if $a$ is even, and satisfies $\tilde{\mathfrak c}^*T_\pi\cong T_{\pi'}$ as complex vector bundles. We will also use that for a smooth projective variety $X$ of \emph{odd} dimension, the complex conjugate variety $\overline X$ has the same Chern numbers as $X$, while the identity $X\to\overline X$ reverses the orientation \textup(\Cref{lem:same-manifold}\ref{lem:same-manifold:conj}\textup). Therefore:
\begin{equation}\label{eq:odd-orientation}
\text{if $n$ is odd and $X,X'$ are diffeomorphic smooth projective $n$-folds, then }[X]_\Omega-[X']_\Omega\in\mathcal I^\Omega_n.
\end{equation}
Finally, since $T_{\PP(E)}$ is an extension of $\pi^*T_B$ by $T_\pi$, we have $s_j(T_{\PP(E)})=s_j(T_\pi)+\pi^*s_j(T_B)$, and the second summand vanishes if $j>\dim B$.

\begin{lemma}\label{lem:chern-pairs}\leavevmode
\begin{enumerate}[label=\textup{(\roman*)}]
\item\label{lem:chern-pairs:mixed-two} Let $n\ge5$ be such that $n$ is not a power of $2$. Then there is $\omega\in\mathcal I^\Omega_n$ with $s_n[\omega]=0$ such that $s_1s_{n-1}[\omega]/(2\varepsilon_{n-1})$ is an odd integer.
\item\label{lem:chern-pairs:mixed-odd} Let $n\ge5$ be odd and $p$ an odd prime. Then there is $\omega\in\mathcal I^\Omega_n$ with $s_n[\omega]=0$ such that $s_1s_{n-1}[\omega]/(2\varepsilon_{n-1})$ is an integer prime to $p$.
\item\label{lem:chern-pairs:milnor-odd} Let $n\ge3$ be odd. Then there is a power of $2$ which is of the form $\tfrac12s_n[\omega]$ with $\omega\in\mathcal I^\Omega_n$.
\item\label{lem:chern-pairs:milnor-two} Let $n\ge5$ be odd such that $n+1$ is not a power of $2$. Then there is $\omega\in\mathcal I^\Omega_n$ with $s_n[\omega]\equiv2$ modulo $4$.
\end{enumerate}
\end{lemma}
\begin{proof}
Throughout, $j:=n-1$.

\ref{lem:chern-pairs:mixed-two} Choose $a\ge1$ such that the binary digit of $j-1$ in position $a$ is $1$ if $j$ is even, and such that this digit is $0$ and $2^a<j-1$ if $j$ is odd. In the first case this is possible since $j-1\ge3$ is odd. In the second case, the digits of the even number $j-1$ in the positions $1,\dots,m$, where $2^m\le j-1<2^{m+1}$, cannot all be $1$, since otherwise $j+1=2^{m+1}$. Put $r:=2^a+1$, so that $r$ is odd, $3\le r\le j-1$, and $\binom{j-1}{r-1}$ is odd in the first and even in the second case, by Lucas's theorem. Let $B:=\PP^2\times\PP^{j-r}$, $E:=\mathcal O(1,0)\oplus\mathcal O(0,1)\oplus\mathcal O^{\oplus r-2}$ and $E':=\mathcal O(-1,0)\oplus\mathcal O(0,1)\oplus\mathcal O^{\oplus r-2}$. Then $X:=\PP(E)$ and $X':=\PP(E')$ are projective manifolds of dimension $n$, and \eqref{eq:bundle-diffeo} is an oriented diffeomorphism. Put $\omega:=[X]_\Omega-[X']_\Omega$. As $\dim B<j$, we have $s_j(T_X)=s_j(T_\pi)$ and $s_n(T_X)=s_n(T_\pi)$, and likewise for $X'$. Hence $s_n[X]=s_n[X']$, and since $s_1(T_B)=3u+(j-r+1)w$ and $\mathfrak c^*s_1(T_B)=s_1(T_B)-6u$,
\[
s_1s_j[\omega]=\int_X6\,\pi^*u\cdot s_j(T_\pi)=6\int_Bu\cdot\Phi_{r,j}(u,w,0,\dots,0)=6c,
\]
where $c$ is the coefficient of $uw^{j-r}$ in $\Phi_{r,j}(u,w,0,\dots,0)$. By \Cref{lem:projective-bundles}\ref{lem:projective-bundles:two} and the choice of $r$, $c$ is odd. In both cases $\varepsilon_j$ is odd, so $s_1s_j[\omega]/(2\varepsilon_j)=3c/\varepsilon_j$ is odd; it is an integer by \eqref{eq:chern-coordinates} below.

\ref{lem:chern-pairs:mixed-odd} For $0\le l\le j-2$ put $q_l:=l+1-(-1)^l\binom{j-1}l$. We claim that the greatest common divisor of the $q_l$ is $\varepsilon_j$. Indeed, up to sign, $q_l$ is the coefficient of $T^l$ in the power series $(1+T)^{j-1}-(1+T)^{-2}$. The ideal generated by the coefficients of a power series up to a given degree does not change under multiplication with $(1+T)^2$, which here yields $(1+T)^{j+1}-1$. So the greatest common divisor in question is that of the $\binom{j+1}l$ with $1\le l\le j-2$. As $j$ is even, the remaining two binomial coefficients $\binom{j+1}{j-1}$ and $\binom{j+1}j$ are multiples of $\binom{j+1}1$, and the greatest common divisor of all $\binom{j+1}l$, $1\le l\le j$, is $\varepsilon_j$. Thus we may choose $l$ such that $q_l/\varepsilon_j$ is prime to $p$. Put $r:=l+2$, $d:=j-1-l$, and let $a$ be the largest power of $p$ dividing $d$, so that $a$ is odd and $\binom da$ is prime to $p$. Let $B:=\PP^a\times\PP^{d-a}$, $E:=\mathcal O(1,1)\oplus\mathcal O^{\oplus r-1}$ and $E':=\mathcal O(-1,1)\oplus\mathcal O^{\oplus r-1}$. Then $Y:=\PP(E)$ and $Y':=\PP(E')$ are projective manifolds of dimension $j$, diffeomorphic by \eqref{eq:bundle-diffeo}, and by \Cref{lem:projective-bundles}\ref{lem:projective-bundles:one}
\[
s_j[Y]=q_l\int_B(u+w)^d=q_l\binom da,\qquad s_j[Y']=q_l\int_B(-u+w)^d=-q_l\binom da.
\]
By \eqref{eq:odd-orientation}, $\omega:=[\PP^1\times Y]_\Omega-[\PP^1\times Y']_\Omega$ lies in $\mathcal I^\Omega_n$. By \eqref{eq:mixed-number}, $s_n[\omega]=0$ and $s_1s_j[\omega]=2(s_j[Y]-s_j[Y'])=4q_l\binom da$.

\ref{lem:chern-pairs:milnor-odd} First let $n\ge5$. For odd $r$ with $3\le r\le n$ let $E:=\mathcal O(1)\oplus\mathcal O^{\oplus r-1}$ on $B:=\PP^{n-r+1}$. A Hermitian metric on $E$ identifies $\PP(E^*)$ with $\PP(E)$ by a diffeomorphism over $B$ which is conjugate linear on the fibres. Thus $X:=\PP(E)$ and $X':=\PP(E^*)$ are diffeomorphic projective $n$-folds, and by \Cref{lem:projective-bundles}\ref{lem:projective-bundles:one}, with $l:=r-2$,
\[
s_n[X]-s_n[X']=2\Bigl(l+1-\binom{n-1}l\Bigr)=:2q'_l\qquad(l=1,3,\dots,n-2).
\]
Since $q'_l-q'_{n-1-l}=2l+1-n$, the numbers $q'_1-q'_{n-2}$ and $q'_3-q'_{n-4}$ differ by $4$. Hence the greatest common divisor of the $q'_l$ divides $4$, and the claim follows from \eqref{eq:odd-orientation}. For $n=3$, take $B:=\PP^1\times\PP^1$, $E:=\mathcal O(1,1)\oplus\mathcal O$ and $E':=\mathcal O(-1,1)\oplus\mathcal O$. By \eqref{eq:bundle-diffeo}, \eqref{eq:odd-orientation} and \Cref{lem:projective-bundles}\ref{lem:projective-bundles:one}, $\omega:=[\PP(E)]_\Omega-[\PP(E')]_\Omega\in\mathcal I^\Omega_3$ and $s_3[\omega]=2\int_B(u+w)^2-2\int_B(-u+w)^2=8$.

\ref{lem:chern-pairs:milnor-two} Choose $r$ as in the proof of \ref{lem:chern-pairs:mixed-two}, with $j$ replaced by $n$, and let $E$, $E'$ be the bundles defined there, but on $B:=\PP^1\times\PP^{n-r}$. Then $\PP(E)$ and $\PP(E')$ are diffeomorphic projective $n$-folds and, since $u^2=0$,
\[
s_n[\PP(E)]-s_n[\PP(E')]=\int_B\Phi_{r,n}(u,w,0,\dots,0)-\int_B\Phi_{r,n}(-u,w,0,\dots,0)=2c
\]
with $c$ odd, as in \ref{lem:chern-pairs:mixed-two}. The claim follows from \eqref{eq:odd-orientation}.
\end{proof}

The remaining case of \ref{lem:chern-pairs:milnor-two}, in which $n+1$ is a power of $2$, is not covered by this construction: for such $n$ the coefficient in \Cref{lem:projective-bundles}\ref{lem:projective-bundles:two}, with $j=n$, is even for every $3\le r\le n-1$, by Lucas's theorem. It is the content of the following proposition, which will be proved in \Cref{sec:complete-intersections}.

\begin{proposition}[\Cref{thmD}]\label{prop:complete-intersections}
For every $n=2^k-1$ with $k\ge2$, there are oriented diffeomorphic connected smooth complex projective varieties $X_+$, $X_-$ of dimension $n$ such that $s_n[X_+]-s_n[X_-]\equiv2$ modulo $4$.
\end{proposition}

\begin{proof}[Proof of \Cref{prop:chern-comparison}, first statement, assuming \Cref{prop:complete-intersections}]
We prove $J_n\subseteq\mathcal I^\Omega_n$ by induction on $n$. For $n\le2$ we have $J_n=0$ by \Cref{lem:J-generators}. Let $n\ge3$, and put $J'_n:=\sum_{0<k<n}J_k\cdot\Omega^U_{n-k}$, which is contained in $\mathcal I^\Omega_n$ by induction. Let $\hat g_n:=g_n$ if $n+1$ is a power of $2$, and $\hat g_n:=2g_n$ otherwise. By \Cref{lem:J-generators},
\[
J_3=\ZZ g_1\gamma+\ZZ g_3,\qquad J_n=J'_n+\ZZ g_1g_{n-1}+\begin{cases}\ZZ\hat g_n&\text{if }n\text{ is odd,}\\0&\text{if }n\text{ is even}\end{cases}\qquad(n\ge4).
\]
For $\omega\in\Omega^U_n$ let $\iota(\omega)$ and $\kappa(\omega)$ denote the coefficients of the monomials $g_n$ and $g_1g_{n-1}$ in $\omega$. By \eqref{eq:mixed-number} and since $s_1[g_1]=2$, for $n\ge4$,
\begin{equation}\label{eq:chern-coordinates}
s_n[\omega]=\varepsilon_n\,\iota(\omega),\qquad s_1s_{n-1}[\omega]=2\varepsilon_{n-1}\,\kappa(\omega)+\iota(\omega)\,s_1s_{n-1}[g_n].
\end{equation}

\emph{Step 1: $g_1g_{n-1}\in\mathcal I^\Omega_n$ for $n\ge4$.} If $n$ is a power of $2$, then $g_1g_{n-1}\in J'_n$. Otherwise $n\ge5$. An element $\omega\in J_n$ with $s_n[\omega]=0$ has $\iota(\omega)=0$, hence lies in $J'_n+\ZZ g_1g_{n-1}$, and $\kappa(\omega)=s_1s_{n-1}[\omega]/(2\varepsilon_{n-1})$ by \eqref{eq:chern-coordinates}. If $n$ is even, then $2g_1g_{n-1}\in J'_n$, and the element $\omega$ of \Cref{lem:chern-pairs}\ref{lem:chern-pairs:mixed-two} is congruent to an odd multiple of $g_1g_{n-1}$ modulo $J'_n$. If $n$ is odd, then $\kappa$ vanishes on $J'_n$, since $J_{n-1}$ contains no non-zero multiple of $g_{n-1}$ modulo decomposable elements; so the elements $\omega$ of \Cref{lem:chern-pairs}\ref{lem:chern-pairs:mixed-two},\ref{lem:chern-pairs:mixed-odd} are congruent modulo $J'_n$ to multiples $\kappa(\omega)g_1g_{n-1}$ whose coefficients have greatest common divisor $1$.

\emph{Step 2: $\hat g_n\in\mathcal I^\Omega_n$ for odd $n$.} Here $s_n[\hat g_n]=2$ in both cases, as $\varepsilon_n=2$ if $n+1$ is a power of $2$ and $\varepsilon_n=1$ otherwise. By \Cref{lem:chern-pairs}\ref{lem:chern-pairs:milnor-odd},\ref{lem:chern-pairs:milnor-two} and \Cref{prop:complete-intersections}, there is $\omega\in\mathcal I^\Omega_n$ with $s_n[\omega]=2$. Then $\omega-\hat g_n$ lies in $J_n$ and in the kernel of $s_n$, hence in $\ZZ g_1\gamma$ if $n=3$, and in $J'_n+\ZZ g_1g_{n-1}$ if $n\ge5$. By \eqref{eq:g1gamma} and Step~1, we conclude $\hat g_n\in\mathcal I^\Omega_n$.
\end{proof}

\begin{remark}\label{rem:without-ci}
\Cref{prop:complete-intersections}, and with it \Cref{sec:complete-intersections}, enters the results of this section only through Step~2 of the preceding proof, for $n=2^k-1$. Without it, \Cref{lem:chern-pairs}\ref{lem:chern-pairs:milnor-odd} still provides an element $\omega\in\mathcal I^\Omega_n$ such that $\tfrac12s_n[\omega]$ is a power of $2$, and the same induction shows that for every $n$ some power of $2$ maps $J_n$ into $\mathcal I^\Omega_n$. By the proof of \Cref{thm:B-chern}, some power of $2$ then maps $\widehat{\mathcal K}^+_n$ into $\widehat{\mathcal I}^{\mathrm d,+}_n$. The proof of the second statement of \Cref{prop:chern-comparison} given below uses \Cref{prop:complete-intersections} only through the first statement, so that likewise some power of $2$ maps $J^\pm_n$ into $\mathcal I^{\Omega,\pm}_n$ and $\widehat{\mathcal K}_n$ into $\widehat{\mathcal I}^{\mathrm d}_n$. Therefore the statements of \Cref{cor:B-chern} and of the second paragraph of \Cref{cor:B-kaehler} for abelian groups $A$ without elements of order $2$, in particular \Cref{thmB} for $\QQ$-linear combinations and for congruences modulo odd integers, do not depend on \Cref{sec:complete-intersections}.
\end{remark}

\medskip\noindent\emph{Diffeomorphisms which need not preserve the orientation.} It remains to prove the second statement of \Cref{prop:chern-comparison}. By \Cref{lem:Jpm-generators} and the first statement, only even $n$ have to be considered, and we need one more family of pairs.

\begin{lemma}\label{lem:chern-pairs-even}
Let $n\ge4$ be even. Then there is $\omega\in\mathcal I^{\Omega,\pm}_n$ with $s_n[\omega]=2\varepsilon_n$.
\end{lemma}
\begin{proof}
For $\omega\in\mathcal I^{\Omega,\pm}_n\subseteq J^\pm_n$, the coefficient $\iota(\omega)$ of $g_n$ is even by \Cref{lem:Jpm-generators}, as the elements of $J_n$ are decomposable for even $n$, so that $s_n[\omega]/(2\varepsilon_n)$ is an integer by \eqref{eq:chern-coordinates}. Hence it suffices to find, for every prime $p$, an element $\omega\in\mathcal I^{\Omega,\pm}_n$ for which this integer is prime to $p$.

Let first $p=2$. Let $B:=\PP^1\times\PP^1$, $E:=\mathcal O(1,0)\oplus\mathcal O(0,1)\oplus\mathcal O^{\oplus n-3}$ and $E':=\mathcal O(-1,0)\oplus\mathcal O(0,1)\oplus\mathcal O^{\oplus n-3}$. Then $X:=\PP(E)$ and $X':=\PP(E')$ are projective manifolds of dimension $n$ which are diffeomorphic by \eqref{eq:bundle-diffeo}. For $r=n-1$ and $j=n$, the sum in \eqref{eq:projective-push} has three terms,
\[
\Phi_{n-1,n}=\tbinom n2\rho_2-n\,h_1\rho_1+(n-1)\,h_2,
\]
and for $(x_1,x_2)=(u,w)$ and $x_3=\dots=x_{n-1}=0$ we have $\rho_2=0$, $h_1\rho_1=2uw$ and $h_2=uw$, as $u^2=w^2=0$. Since $\dim B<n$, we get $s_n[X]=\int_B\Phi_{n-1,n}(u,w,0,\dots,0)=-(n+1)$, and $s_n[X']=n+1$ by replacing $u$ with $-u$. So $\omega:=[X']_\Omega-[X]_\Omega$ satisfies $s_n[\omega]/(2\varepsilon_n)=(n+1)/\varepsilon_n$, which is odd.

Now let $p$ be odd. We use the manifolds from the proof of \Cref{lem:chern-pairs}\ref{lem:chern-pairs:mixed-odd}, with $n$ in place of $j$. For $0\le l\le n-2$ put $q_l:=l+1-(-1)^l\binom{n-1}l$. As $n$ is even, the argument given there shows that the greatest common divisor of the $q_l$ is $\varepsilon_n$. Choose $l$ such that $q_l/\varepsilon_n$ is prime to $p$, put $r:=l+2$, $d:=n-1-l$, let $a$ be the largest power of $p$ dividing $d$, and let $B:=\PP^a\times\PP^{d-a}$, $E:=\mathcal O(1,1)\oplus\mathcal O^{\oplus r-1}$ and $E':=\mathcal O(-1,1)\oplus\mathcal O^{\oplus r-1}$. Then $Y:=\PP(E)$ and $Y':=\PP(E')$ are projective manifolds of dimension $n$, diffeomorphic by \eqref{eq:bundle-diffeo}, and by \Cref{lem:projective-bundles}\ref{lem:projective-bundles:one}
\[
s_n[Y]=q_l\int_B(u+w)^d=q_l\binom da=-s_n[Y'].
\]
So $\omega:=[Y]_\Omega-[Y']_\Omega$ satisfies $s_n[\omega]/(2\varepsilon_n)=(q_l/\varepsilon_n)\binom da$, which is prime to $p$.
\end{proof}

\begin{proof}[Proof of \Cref{prop:chern-comparison}, second statement]
The inclusion $\mathcal I^{\Omega,\pm}_n\subseteq J^\pm_n$ was noted at the beginning of this subsection. We prove $J^\pm_n\subseteq\mathcal I^{\Omega,\pm}_n$ by induction on $n\ge3$. By the first statement, $J_n=\mathcal I^\Omega_n\subseteq\mathcal I^{\Omega,\pm}_n$, which settles the case of odd $n$ by \Cref{lem:Jpm-generators}. Let $n\ge4$ be even. By \Cref{lem:Jpm-generators}, it remains to show that $\mathcal I^{\Omega,\pm}_n$ contains $\gamma g_2^{(n-2)/2}$ and $2m$ for every monomial $m\neq g_2^{n/2}$ of degree $n$ in the generators $g_j$ with $j$ even.

With $X_i,Y_i,k_i$ as in the paragraph on comparisons from surfaces, the manifolds $X_i\times(\PP^2)^k$ and $Y_i\times(\PP^2)^k$ are diffeomorphic for $k\ge1$, by \Cref{lem:kaehler-comparisons}\ref{lem:kaehler-comparisons:products}. Hence $\gamma g_2^k=\sum_ik_i\bigl([X_i\times(\PP^2)^k]_\Omega-[Y_i\times(\PP^2)^k]_\Omega\bigr)\in\mathcal I^{\Omega,\pm}_{2k+2}$. If $m=g_jm'$ with $4\le j<n$, then $2g_j\in J^\pm_j=\mathcal I^{\Omega,\pm}_j$ by induction, so $2m\in\mathcal I^{\Omega,\pm}_n$, as $\mathcal I^{\Omega,\pm}_*$ is an ideal. Finally, let $m=g_n$ and let $\omega$ be as in \Cref{lem:chern-pairs-even}. Then $\iota(\omega)=2$ by \eqref{eq:chern-coordinates}, so $\omega-2g_n$ is an element of $J^\pm_n$ with $\iota(\omega-2g_n)=0$. By \Cref{lem:Jpm-generators}, and since all elements of $J_n$ are decomposable for even $n$, it is the sum of an element of $J_n$, a multiple of $\gamma g_2^{(n-2)/2}$ and even multiples of decomposable monomials $m$ as above, all of which lie in $\mathcal I^{\Omega,\pm}_n$ by what we have shown. Hence $2g_n\in\mathcal I^{\Omega,\pm}_n$.
\end{proof}

\subsubsection{Complete intersections}\label{sec:complete-intersections}

In this subsection, we prove \Cref{prop:complete-intersections}. Throughout, $n=2^k-1$ with $k\ge2$. The varieties $X_\pm$ will be complete intersections in $M:=\PP^1\times\PP^N$. We denote by $a,b\in H^2(M;\ZZ)$ the pullbacks of the hyperplane classes of the two factors, so that $a^2=0$ and $\int_Mab^N=1$, and use the same letters for their restrictions to submanifolds. For a smooth complete intersection $X\subseteq M$ of dimension $n$ of hypersurfaces of bidegrees $(d_i,e_i)$, $1\le i\le r=N+1-n$, the normal bundle sequence gives
\begin{equation}\label{eq:ci-chern}
\begin{gathered}
{}[X]=\prod_{i=1}^r(d_ia+e_ib)\in H^{2r}(M;\ZZ),\qquad c(X)=\frac{(1+a)^2(1+b)^{N+1}}{\prod_{i=1}^r(1+d_ia+e_ib)},\\
s_n(T_X)=(N+1)b^n-\sum_{i=1}^r(d_ia+e_ib)^n\qquad(n\ge2),
\end{gathered}
\end{equation}
where $[X]$ denotes the Poincar\'e dual of the fundamental class of $X$.

\medskip\noindent\emph{The case $n=3$.} Let $X_+$ and $X_-$ be smooth complete intersections in $\PP^1\times\PP^6$ of four ample hypersurfaces of the bidegrees
\[
(1,1),\ (37,3),\ (1,5),\ (50,7),\qquad\text{resp.}\qquad(2,1),\ (1,3),\ (91,5),\ (1,7).
\]
By the Lefschetz hyperplane theorem, both are simply connected, $H^2(X_\pm;\ZZ)$ is free with basis $a,b$ and $H_2(X_\pm;\ZZ)$ is free, so that the homology of $X_\pm$ is torsion-free by Poincar\'e duality and the universal coefficient theorem. By \eqref{eq:ci-chern}, in both cases $[X_\pm]=105\,b^4+2171\,ab^3$, so that the cubic forms $H^2(X_\pm;\ZZ)^{\otimes3}\to\ZZ$ agree in the basis $a,b$, with $\int_{X_\pm}ab^2=105$ and $\int_{X_\pm}b^3=2171$. Further,
\begin{gather*}
c_1(X_+)=-87a-9b,\qquad c_1(X_-)=-93a-9b,\\
p_1(X_\pm)=-77b^2-934\,ab,\qquad c_3(X_\pm)=-631\,b^3-13885\,ab^2.
\end{gather*}
Thus $w_2(X_\pm)$ is the reduction of $a+b$ in both cases, the linear forms $\int p_1\cup(\cdot)$ on $H^2$ agree, and so do the Euler numbers, hence the third Betti numbers. By Jupp's classification of simply connected closed oriented $6$-manifolds with torsion-free homology \cite[Thm.~1]{Jup73}, read in the smooth category \textup(see \S0 there; the triangulation class of a smooth manifold vanishes\textup), $X_+$ and $X_-$ are oriented diffeomorphic. Finally, by \eqref{eq:ci-chern},
\begin{align*}
s_3[X_+]-s_3[X_-]&=-3\Bigl(\sum_id_i^+e_i^2-\sum_id_i^-e_i^2\Bigr)\int_{X_\pm}ab^2\\
&=-3\,(2809-2335)\cdot105=-149310\equiv2\pmod4,
\end{align*}
where $(d_i^\pm,e_i)$ are the bidegrees for $X_\pm$.

\medskip\noindent\emph{The case $n\ge7$: numerical conditions.} From now on let $k\ge3$. Let $r\ge1$, $N:=n+r-1$, and let $e_1,\dots,e_r$ and $q_1^\pm,\dots,q_r^\pm$ be positive integers. We consider smooth complete intersections $X_\pm\subseteq M=\PP^1\times\PP^N$ of hypersurfaces of the bidegrees $(e_iq_i^\pm,e_i)$, $1\le i\le r$, i.e.\ of sections of the line bundles $\mathcal O(q_i^\pm,1)^{\otimes e_i}$. Put
\[
d:=\prod_ie_i,\qquad\Delta_i:=q_i^+-q_i^-,\qquad\Gamma(T):=\frac{(1+T)^{n+r}}{\prod_i(1+e_iT)}=\sum_{j\ge0}\Gamma_jT^j.
\]
We impose the conditions
\begin{align}
&\sum_i\Delta_ie_i^{2j}=0\qquad\bigl(0\le j\le\tfrac{n-1}2\bigr),\label{eq:ci-even-moments}\\
&\sum_i\Delta_ie_i\sum_{j=0}^{n-1}(-e_i)^j\,\Gamma_{n-1-j}=0,\label{eq:ci-euler}\\
&\sum_i\Delta_ie_i^n\equiv2\pmod4,\label{eq:ci-odd-moment}
\end{align}
and
\begin{equation}\label{eq:ci-coprime}
\text{every $e_i$ is prime to all primes $\le n+1$,\qquad and $n$ divides }q:=\sum_iq_i^+=\sum_iq_i^-,
\end{equation}
where the last equality is the case $j=0$ of \eqref{eq:ci-even-moments}. By \eqref{eq:ci-chern}, $[X_\pm]=d\,(b^r+q\,ab^{r-1})$, hence $\int_{X_\pm}ab^{n-1}=d$, and
\[
c(X_\pm)=\Gamma(b)\Bigl(1+2a-a\sum_i\frac{e_iq_i^\pm}{1+e_ib}\Bigr),\qquad s_n[X_+]-s_n[X_-]=-nd\sum_i\Delta_ie_i^n.
\]
Therefore \eqref{eq:ci-euler} says that $X_+$ and $X_-$ have the same Euler number, and \eqref{eq:ci-odd-moment} gives $s_n[X_+]-s_n[X_-]\equiv2$ modulo $4$, as $n$ and $d$ are odd. Note that all conditions are preserved if all $q_i^\pm$ are multiplied by the same odd integer.

\begin{lemma}\label{lem:ci-weights}
For every $n=2^k-1$ with $k\ge3$, there are $r\ge1$ and positive integers $e_i$, $q_i^\pm$ satisfying \eqref{eq:ci-even-moments}--\eqref{eq:ci-coprime}.
\end{lemma}
\begin{proof}
We first allow negative $e_i$. Let $r\ge\tfrac{n+1}2+2$ and $(e_1,\dots,e_r)=(1,-1,3,-3,e_5,\dots,e_r)$. For $\Delta=(c_1,-c_1,c_3,-c_3,0,\dots,0)$ the conditions \eqref{eq:ci-even-moments} hold, the left hand side of \eqref{eq:ci-euler} is $2\bigl(c_1\Theta(1)+3c_3\Theta(9)\bigr)$, where $\Theta(x):=\sum_{j=0}^{(n-1)/2}\Gamma_{n-1-2j}x^j$, and that of \eqref{eq:ci-odd-moment} is $2(c_1+3^nc_3)$. If $e_5=\dots=e_r=1$, then $\Gamma(T)=(1+T)^{n+4}(1-T^2)^{-1}(1-9T^2)^{-1}$, and a partial fraction decomposition gives
\begin{align*}
\Theta(1)&=[T^{n-1}]\frac{(1+T)^{n+2}}{(1-T)^2(1-9T^2)}=\frac{2^{n-3}}3\bigl(2^{n+4}-6n-14\bigr),\\
\Theta(9)&=[T^{n-1}]\frac{(1+T)^{n+3}}{(1-T)(1-9T^2)^2}=\frac{2^{n-3}}{27}\bigl(6n+38+2^{n+4}(3n-1)\bigr).
\end{align*}
For $n=2^k-1$, $k\ge3$, the $2$-adic valuation of the first bracket is $3$, and that of the second one is $4$, $7$, resp.\ $5$ for $k=3$, $k=4$, resp.\ $k\ge5$. Hence $v_2(\Theta(1))=n<v_2(\Theta(9))$. As the $\Gamma_j$ are polynomials in the $e_i$, this remains true if $e_5,\dots,e_r$ are replaced by positive odd integers which are sufficiently close to $1$ in the $2$-adic topology, and we choose them with pairwise distinct squares different from $1$ and $9$. Then
\[
c_1:=3\,\Theta(9)/2^n,\qquad c_3:=-\Theta(1)/2^n
\]
are integers, $c_1$ is even and $c_3$ is odd, so that \eqref{eq:ci-even-moments}--\eqref{eq:ci-odd-moment} hold.

To make all $e_i$ positive, consider \eqref{eq:ci-even-moments} and \eqref{eq:ci-euler} as a system of $\tfrac{n+1}2+1$ homogeneous linear equations for $\Delta\in\QQ^r$, with coefficients depending on the $e_i$. For the present $e_i$ its coefficient matrix has full rank: there are at least $\tfrac{n+1}2$ distinct squares among the $e_i^2$, so the equations \eqref{eq:ci-even-moments} are independent by the Vandermonde determinant, and \eqref{eq:ci-euler} is independent of them since its coefficients at $e_1=1$ and $e_2=-1$ differ by $2\Theta(1)\ne0$, whereas those of \eqref{eq:ci-even-moments} agree. Fix a maximal minor which does not vanish. By the Chinese remainder theorem, we may replace each $e_i$ by a positive integer which is prime to all primes $\le n+1$ and arbitrarily close to $e_i$ in the $2$-adic topology. If the approximation is close enough \textup(depending on the $e_i$ chosen above\textup), the minor remains non-zero. Keeping the coordinates of $\Delta$ outside the columns of the minor fixed and solving for the others, we obtain a solution $\Delta\in\QQ^r$ of the new system which is $2$-adically close to the old one. In particular, its coordinates are $2$-adic integers and the left hand side of \eqref{eq:ci-odd-moment} is still congruent to $2$ modulo $4$. Multiplying $\Delta$ by an odd common denominator preserves these properties. Finally, choose positive integers $q_i^\pm$ with $q_i^+-q_i^-=\Delta_i$; adding the same positive integer to $q_1^+$ and $q_1^-$, we achieve that $n$ divides $q$.
\end{proof}

\Cref{prop:complete-intersections} for $n\ge7$ now follows from:

\begin{proposition}\label{prop:ci-diffeo}
Let $n=2^k-1$ with $k\ge3$, and let $e_i,q_i^\pm$ be as in \Cref{lem:ci-weights}. Then there is an odd integer $m\ge1$ such that, for the weights $mq_i^\pm$ in place of $q_i^\pm$, suitable smooth complete intersections $X_+$ and $X_-$ as above are oriented diffeomorphic.
\end{proposition}

The proof uses modified surgery \cite{Kre99}, following the classification of complete intersections of Crowley and Nagy \cite{CN25}. It occupies the rest of this subsection. Write $q^\pm_i$ for either of the two families of weights, $L_i:=\mathcal O(q_i^\pm,1)$, and let $P:=\PP^1\times\PP^{n-1}$, with the hyperplane classes $a$ and $h$ of the two factors.

\medskip\noindent\emph{Step 1: normal maps of degree $d$.} Choose sections of the $L_i$ such that the induced homomorphism of vector bundles $\mathcal O^{N+1}\to\bigoplus_i\mathcal O_{\PP^1}(q_i^\pm)$ on $\PP^1$ is surjective. Such sections exist, since the $q_i^\pm$ are positive, so that the evaluation at every point is surjective onto the space of matrices, and since the matrices of non-maximal rank have complex codimension $N+2-r=n+1>1$. The common zero set of these sections is $P_\pm=\PP(\mathcal V_\pm)$, the bundle of lines in the kernel $\mathcal V_\pm$ of this homomorphism, a vector bundle of rank $n$ on $\PP^1$ with $c_1(\mathcal V_\pm)=-q\,a$. As a smooth complex vector bundle, $\mathcal V_\pm$ is isomorphic to $\mathcal O(-q/n)^{\oplus n}$ by the classification of complex vector bundles over the two-sphere. We thus identify both $P_+$ and $P_-$ with the oriented manifold $P$, and under these identifications $b$ restricts to $h+\tfrac qna$.

Choose a smooth splitting of the trivial bundle of rank $N+1$ on $\PP^1$ into $\mathcal V_\pm$ and a complement which is mapped isomorphically onto $\bigoplus_i\mathcal O(q_i^\pm)$. A line in a fibre with non-zero projection to $\mathcal V_\pm$ is the graph of a linear map from a line in $\mathcal V_\pm$ to the complement. This identifies a tubular neighbourhood of $P_\pm$ in $M$ with a disc bundle of $\nu:=\bigoplus_iL_i|_{P_\pm}$ such that the chosen sections of the $L_i$ become the fibre coordinates $t_i$, and, as the projection of the neighbourhood commutes with the maps to $\PP^1$, it identifies the restrictions of $\mathcal O(0,1)$ and of the $L_i$ to the neighbourhood with their pullbacks from $P_\pm$. Hence the sections $t_i^{e_i}$ of the $L_i^{e_i}$ define the map $(t_i)\mapsto(t_i^{e_i})$ from $\nu$ to $\nu':=\bigoplus_iL_i^{e_i}|_{P_\pm}$. On the sphere bundles, its normalisation is fibre homotopic to the fibrewise join of the maps $t_i\mapsto t_i^{e_i}$ of the circle bundles of the $L_i$, by deforming the radial exponents from $e_i$ to $1$.

Let $U$ be this tubular neighbourhood, $\pi\colon U\to P_\pm$ its projection, and $s_0:=(t_i^{e_i})$, a section of the sum of the ample line bundles $L_i^{e_i}$ on $M$ without zeros outside $P_\pm$. Let $s$ be a general holomorphic section of $\bigoplus_iL_i^{e_i}$ so close to $s_0$ that $|s-s_0|<|s_0|$ on the complement of the interior of $U$, chosen such that all successive intersections are smooth. Then $X_\pm:=Z(s)$ is a smooth connected complete intersection contained in the interior of $U$, the section $s$ is transverse to the zero section, and the linear homotopy from $s_0$ to $s$ has no zeros on $\partial U$. Hence the fibrewise map $g:=s/|s|$ from the sphere bundle of $\nu$ to that of $\nu'$ is fibre homotopic to $s_0/|s_0|$ and thus to the fibrewise join described above, which has degree $d$; and after multiplication by a positive function, which changes neither the zero set nor the transversality, $s$ extends $g$. By the relative divisor construction of \cite[Lemma~5.17]{CN25}, applied as in the proof of \cite[Thm.~5.19]{CN25}, the map $f_\pm:=\pi|_{X_\pm}\colon X_\pm\to P$ is therefore a normal map of degree $d$ whose normal invariant is the class of the fibrewise join, and the stable vector bundle over $P$ covered by the stable normal bundle of $X_\pm$ is $\nu_P\oplus\nu'_\RR\ominus\nu_\RR$, where $\nu_P$ is the stable normal bundle of $P$.

\medskip\noindent\emph{Step 2: the normal invariants agree.} As in \cite[\S5]{CN25}, let $\mathcal N_d:=(QS^0/SO)_d$ be the classifying space of stable oriented fibrewise maps of degree $d$ between sphere bundles of oriented vector bundles, and let $\varrho_\pm\in[P,\mathcal N_d]$ be the normal invariants of $f_\pm$. There is a fibration
\[
QS^0_d\longrightarrow\mathcal N_d\xrightarrow{\ \partial\ }BSO,
\]
where $\partial$ is given by the difference of the target and the source bundle. As $d$ is odd, the space $\mathcal N_d$ is simply connected: the boundary map $\pi_2(BSO)\to\pi_1(QS^0_d)=\ZZ/2$ is the $J$-homomorphism followed by the multiplication by $d$, cf.\ \cite[(6)]{CN25}. We show $\varrho_+=\varrho_-$ for suitable weights.

\smallskip\noindent\emph{\textup{(a)} $\partial\varrho_+=\partial\varrho_-$ in $\widetilde{KO}{}^0(P)$.} The Chern character of the complexification of $\nu'_\RR\ominus\nu_\RR$ is $\sum_i\bigl(\exp(e_ic_1(L_i))+\exp(-e_ic_1(L_i))-\exp(c_1(L_i))-\exp(-c_1(L_i))\bigr)$, and $c_1(L_i)=q_i^\pm a+b$. In degree $4j$, its values for the two families of weights differ by a constant multiple of $ab^{2j-1}\sum_i\Delta_i(e_i^{2j}-1)$, which vanishes by \eqref{eq:ci-even-moments}. Hence the two bundles agree rationally. By the stable splitting of $P$,
\[
KO^0(P)\cong KO^0(\PP^{n-1})\oplus KO^{-2}(\PP^{n-1}).
\]
Since $n-1$ is even, $KO^0(\PP^{n-1})$ and $\widetilde{KO}{}^{-2}(\PP^{n-1})$ are torsion-free \cite[Thm.~2]{Fuj67}. Therefore the torsion of $KO^0(P)$ is the group $KO^{-2}(\mathrm{pt})=\ZZ/2$ pulled back from $\PP^1$, which is detected by $w_2$. As the $e_i$ are odd, each $(L_i^{e_i})_\RR\ominus(L_i)_\RR$ has $w_2=0$. This shows \textup{(a)}.

\smallskip\noindent\emph{\textup{(b)} The prime $2$.} As $d$ is odd, the Brumfiel--Madsen equivalence identifies the localisation $(\mathcal N_d)_{(2)}$ with $(G/O)_{(2)}$, compatibly with the maps to $BSO_{(2)}$ \cite[Prop.~5.12]{CN25}, and by Sullivan's splitting, $(G/O)_{(2)}\simeq BSO_{(2)}\times\operatorname{cok}J_{(2)}$, where the composition of the inclusion of the first factor with the map to $BSO_{(2)}$ is $\psi^3-1$ \cite[5.13 and Thm.~5.18]{MM79}. The components of $\varrho_\pm$ in $\operatorname{cok}J_{(2)}$ vanish: the fibrewise joins are restrictions to $P$ of fibrewise maps which are defined over the classifying space $BT^2$ of the two line bundles $\mathcal O(1,0)$, $\mathcal O(0,1)$; the space $\operatorname{cok}J_{(2)}$ is a retract of $(QS^0_0)_{(2)}$, which is a retract of $QS^0_0$ since the stable stems in positive degrees are finite; and the reduced stable cohomotopy group $\pi^0_s(BT^2)=[BT^2,QS^0_0]$ vanishes. Indeed, by \cite[Thm.~3.6]{Fes87} the generalised Segal conjecture \cite[3.4]{Fes87} holds for every torus $T$ \textup(the Weyl group being trivial, there is no condition at the prime $2$\textup): $\pi^0_s(BT)$ is the completion \cite[Def.~3.3]{Fes87} of the augmentation ideal of the Burnside ring of $T$. This ring is $\ZZ$, as a torus has no proper closed subgroup of finite index, so the augmentation ideal is zero. Compare \cite[proof of Thm.~6]{Fes86} and \cite[Thm.~5.28]{CN25} for the case of $\PP^\infty=BT^1$. As $\psi^3-1$ is injective on $\widetilde{KO}{}^0(P)\otimes\QQ$, it follows from \textup{(a)} that the components of $\varrho_\pm$ in $BSO_{(2)}$ can only differ by the element of order two of $\widetilde{KO}{}^0(P)$, i.e.\ it remains to compare their restrictions to a section $\PP^1\subseteq P$. For the universal line bundle $\mathcal L$ on $\PP^2$, the group $\widetilde{KO}{}^0(\PP^2)$ is freely generated by the realification $\mathcal L_\RR-2$ \cite[Thm.~2]{Fuj67}, whose complexification has Chern character $c_1(\mathcal L)^2$ in degree $4$, and $\psi^3-1$ multiplies this coefficient by $8$. The normal invariant of the map $t\mapsto t^e$ of the circle bundle of $\mathcal L$, $e$ odd, in $[\PP^2,(\mathcal N_e)_{(2)}]=[\PP^2,(G/O)_{(2)}]$ has trivial component in $\operatorname{cok}J_{(2)}$, as before, and its image under $\partial$ is $\mathcal L^e_\RR-\mathcal L_\RR=(e^2-1)(\mathcal L_\RR-2)$. Hence its $BSO_{(2)}$-component is $\tfrac{e^2-1}8(\mathcal L_\RR-2)$, up to a sign depending on conventions, and the restriction of this component to $\PP^1$ is the reduction of $\tfrac{e^2-1}8$ modulo $2$ in $\pi_2(BSO)=\ZZ/2$. For a line bundle of degree $k$ on $\PP^1$, which is the pullback of $\mathcal L$ by a map $\PP^1\to\PP^2$ of degree $k$, we obtain $k\cdot\tfrac{e^2-1}8$ modulo $2$. Finally, for odd $e$ let $\phi_e\colon(G/O)_{(2)}\to(\mathcal N_e)_{(2)}$ be the equivalence of \cite[Prop.~5.12]{CN25}, which is induced by the fibrewise join with the trivial map of degree $e$. The fibrewise join of maps of the degrees $e$ and $e'$ is induced by a map $\mu\colon\mathcal N_e\times\mathcal N_{e'}\to\mathcal N_{ee'}$, so that $\mu_*(x,x')=\mu_*(x,0)+\mu_*(0,x')$ on $\pi_2$. Here $\mu_*(x,0)$ is the class of the join of $x$ with the trivial map of degree $e'$, which is $\phi_{ee'}\phi_e^{-1}(x)$, as the join is associative and commutative up to isomorphism and the join of trivial maps is trivial; likewise for $\mu_*(0,x')$. Hence $\phi_{ee'}^{-1}[g*g']=\phi_e^{-1}[g]+\phi_{e'}^{-1}[g']$ in $\pi_2((G/O)_{(2)})$ for fibrewise maps $g$, $g'$ of odd degrees $e$, $e'$ over the two-sphere, and the projection to $BSO_{(2)}$ induces a homomorphism on $\pi_2$. So the $BSO_{(2)}$-components of the restrictions of $\varrho_\pm$ to a section $\PP^1\subseteq P$ are the sums of the contributions of the $L_i$, whose degrees on the section for the two families of weights differ by $\Delta_i$. Therefore the restrictions of the two components differ by the reduction modulo $2$ of
\[
\sum_i\Delta_i\,\frac{e_i^2-1}8,
\]
which vanishes by \eqref{eq:ci-even-moments} for $j=0,1$. Thus $\varrho_+$ and $\varrho_-$ agree after localisation at $2$.

\smallskip\noindent\emph{\textup{(c)} Odd primes $p\le n+1$.} Again $d$ is prime to $p$, so $(\mathcal N_d)_{(p)}\simeq(G/O)_{(p)}$. The restrictions of $\varrho_+$ and $\varrho_-$ to a fibre $\PP^{n-1}$ of $P\to\PP^1$ agree. Using the infinite loop space structure of $G/O$ given by the Whitney sum, for which $G/O\to BSO$ is an infinite loop map, and the stable splitting of $P$, their difference is a class on $\Sigma^2(\PP^{n-1}_+)$ whose image in $BSO_{(p)}$ vanishes by \textup{(a)}; so it comes from $[\Sigma^2(\PP^{n-1}_+),(QS^0_1)_{(p)}]$, a finite $p$-group. Let $m$ be an odd integer which is divisible by the orders of these differences for all odd primes $p\le n+1$, and replace the weights $q_i^\pm$ by $mq_i^\pm$. Under the identifications of $P_\pm$ with $P$, this amounts to pulling back the line bundles and the fibrewise joins by a map of degree $m$ on the factor $\PP^1$, which induces multiplication by $m$ on the classes on $\Sigma^2(\PP^{n-1}_+)$. Hence, for the new weights, $\varrho_+$ and $\varrho_-$ agree at all odd primes $p\le n+1$; they still agree at $2$ by \textup{(b)}, and \eqref{eq:ci-even-moments}--\eqref{eq:ci-coprime} still hold.

\smallskip\noindent\emph{\textup{(d)} The remaining primes.} After inverting all primes $\le n+1$, the map $\partial$ induces a bijection on homotopy classes of maps from $P$, since by Serre's theorem \cite{Ser53} the $p$-torsion of the stable stems in the degrees $1,\dots,2n$ vanishes for $p>n+1$. So the localised normal invariants agree by \textup{(a)}. As the rationalisation of $\mathcal N_d$ is $BSO_\QQ$ and $[P,\Omega BSO_\QQ]=0$, the cohomology of $P$ being concentrated in even degrees, the arithmetic squares for the primes $p\le n+1$, applied successively as in the proof of \cite[Lemma~5.26]{CN25}, show that \textup{(b)}--\textup{(d)} imply $\varrho_+=\varrho_-$.

\medskip\noindent\emph{Step 3: from normal invariants to diffeomorphism.} By Step~2 and \cite[Thm.~5.6]{CN25}, the normal maps $f_+$ and $f_-$ are normally bordant in the sense of \cite[\S5.1]{CN25}: there is an isomorphism between the stable bundles $\nu_P\oplus\nu'_\RR\ominus\nu_\RR$ on $P$ for the two families of weights such that $f_+$ and $f_-$ become bordant as normal maps to $P$ equipped with this bundle. The inclusion $P_\pm\hookrightarrow M$ induces isomorphisms on $\pi_i$ for $i\le n$, as one sees from the fibrations over $\PP^1$, and $X_\pm\hookrightarrow M$ is $n$-connected by the Lefschetz hyperplane theorem. Since this inclusion is homotopic to the composition of $f_\pm$ with $P_\pm\hookrightarrow M$, the maps $f_\pm$ are $n$-connected. Hence the $n$-th stage $P\to B\to BO$ of the Moore--Postnikov factorisation of the classifying map of the stable bundle on $P$, with $P\to B$ $n$-connected and $B\to BO$ $n$-coconnected, is a common normal $(n-1)$-type of $X_+$ and $X_-$, and $f_+$, $f_-$ define normal $(n-1)$-smoothings in $B$ which are bordant. Both $X_\pm$ are simply connected of odd complex dimension $n\ge3$ and have the same Euler number by \eqref{eq:ci-euler}. By \cite[Thm.~D]{Kre99}, they are diffeomorphic. More precisely, by its proof \cite[Thm.~4 and Thm.~5]{Kre99}, the diffeomorphism is induced by an $s$-cobordism with a normal structure extending the given ones on $X_+$ and $X_-$, so it preserves the orientations induced by the normal structures. These are the complex orientations for both $X_\pm$ or the opposite ones for both, since a normal bordism over $P$ is in particular an oriented bordism between the maps $f_\pm$ to $P$, and both have degree $d\ne0$ for the complex orientations. Hence $X_+$ and $X_-$ are oriented diffeomorphic. This proves \Cref{prop:ci-diffeo} and hence \Cref{prop:complete-intersections}.

\begin{remark}\label{rem:ci-example}
For $n=7$, one may take $r=6$, $N=12$, $(e_1,\dots,e_6)=(17,31,53,67,73,83)$ and
\begin{align*}
\Delta=(&{-}479428022984989,\ 1639466668641875,\ -4792930357871630,\\
&11297197312361389,\ -9046571249717430,\ 1382265649570785),
\end{align*}
for which $\sum_i\Delta_ie_i^7\equiv14$ modulo $16$. For $n=31$, one may take $r=18$, $N=48$ and
\[
(e_1,\dots,e_{18})=(43,61,71,97,107,113,127,139,151,157,163,181,191,193,223,227,269,281);
\]
for these $e_i$, the system \eqref{eq:ci-even-moments}, \eqref{eq:ci-euler} has an integral solution $\Delta$ with $\sum_i\Delta_ie_i^{31}\equiv2$ modulo $16$.
\end{remark}

\newcommand{\etalchar}[1]{$^{#1}$}
\providecommand{\bysame}{\leavevmode\hbox to3em{\hrulefill}\thinspace}
\providecommand{\MR}{\relax\ifhmode\unskip\space\fi MR }
\providecommand{\MRhref}[2]{%
  \href{http://www.ams.org/mathscinet-getitem?mr=#1}{#2}
}
\providecommand{\href}[2]{#2}

\end{document}